\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{graphicx}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={The Limits of AI and the Value of Human Judgment in Economic Policy},pdfauthor={Tohid Atashbar}]{hyperref}
\makeatletter\g@addto@macro\UrlBreaks{\do\_}\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\newcommand{\prog}[1]{\expandafter\nolinkurl\expandafter{\detokenize{#1}}}
\newcommand{\E}{\mathbb E}
\newcommand{\Va}{V_{\mathrm A}}
\newcommand{\Vh}{V_{\mathrm H}}
\newcommand{\Vj}{V_{\mathrm{AH}}}

\title{\vspace{-3em}{\normalsize The Limits of Economic Policy --- Research Series, Paper VIII\thanks{This paper is Paper VIII of the research series \emph{The Limits of Economic Policy}. All eight papers of the series are work in progress; for the most recent version of each, readers should check its GitHub repository: Paper~I, \emph{The Limits of Economic Reform}, \url{https://github.com/tatashbar/limits-of-economic-reform}; Paper~II, \emph{The Limits of Rational Expectations}, \url{https://github.com/tatashbar/limits-of-rational-expectations}; Paper~III, \emph{The Limits of Policy Counterfactuals}, \url{https://github.com/tatashbar/limits-of-policy-counterfactuals}; Paper~IV, \emph{The Limits of Economic Aggregation}, \url{https://github.com/tatashbar/limits-of-economic-aggregation}; Paper~V, \emph{The Predictive Limits of Nash Equilibrium}, \url{https://github.com/tatashbar/predictive-limits-of-nash-equilibrium}; Paper~VI, \emph{The Limits of Market Stability}, \url{https://github.com/tatashbar/limits-of-market-stability}; Paper~VII, \emph{The Limits of Mechanism Design}, \url{https://github.com/tatashbar/limits-of-mechanism-design}; Paper~VIII, \emph{The Limits of AI and the Value of Human Judgment in Economic Policy}, \url{https://github.com/tatashbar/limits-of-ai-and-the-value-of-human-judgment}.}}\\[1.2ex] The Limits of AI and the Value of Human Judgment\\ in Economic Policy}
\author{Tohid Atashbar\thanks{ORCID 0009-0006-9907-2777. The views expressed in this paper are those of the author and do not necessarily represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version 1.0, 19 December 2026\\[1.2ex] {\normalsize This is ongoing work. For the most recent version, check \url{https://github.com/tatashbar/limits-of-ai-and-the-value-of-human-judgment}.}}
\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother

\begin{document}
\lefthyphenmin=2 \righthyphenmin=3
\maketitle

\begin{abstract}
\noindent Suppose an AI system recommends the better economic policy in 75 out of 100 cases, and governments follow its advice in 50. Has AI improved welfare? Surprisingly, these figures are consistent with both substantial gains and substantial losses: the answer depends on which recommendations are followed and on what happens after a refusal. We study the limits of AI in economic policymaking and when human judgment adds value. AI can build models and simulate outcomes, but simulation cannot reveal what the records leave out. In a synthetic model where transfers replace a reduced VAT rate, an adviser recommends, officials vote, an agency executes and a refusal can trigger a substitute payment. AI and human offices differ only in procedures and prices. We derive sharp bounds on what records reveal and the regret-minimizing choice of pilots and tests. Several results are counterintuitive. Greater political acceptance of recommendations can lower the value of a pilot. A more accurate assessment shown to officials before they vote can worsen outcomes. Combining AI and human review need not beat the better office. Rewarding an adviser for political approval can lose the welfare optimum, and suspending a program after complaints can stop learning. Exact examples show when to rely on AI, commission human analysis, combine both, experiment further or leave policy unchanged. Human judgment can help when field inquiry finds a cause missing from the records, not when it repeats the AI's evidence. This is Paper~VIII of the series ``The Limits of Economic Policy'', which has eight papers; the footnote on page~1 lists them with their repositories. The paper has not yet been peer reviewed.
\end{abstract}


\section{Introduction}\label{h:sec1}
Give a successful recommendation a gain of one and a mistake a loss of two. Suppose for now that refusal changes nothing. If all 50 adopted recommendations are right, the gain is 50. If the government adopts all 25 mistakes and only 25 good recommendations, it loses 25. Both governments can report the same accuracy and uptake. Grand-Cl\'ement and Pauphilet (2026) show that recommendations designed without regard to how far they are followed can be costly.

Now suppose a rejected proposal for a registry transfer automatically triggers a different payment. Even a record linking each adopted recommendation to its outcome can miss the difference between a useful reform and a costly failure. Which evidence should the ministry buy before deciding whether to act?

\paragraph{Selected decisions in the transfer example.}
The table lists eight questions of the text and where they are answered.
\begin{center}
\small
\begin{tabular}{@{}p{.25\linewidth}p{.56\linewidth}l@{}}
\toprule
Question & Result & Section\\\midrule
Can we certify a gain? & The coarse offer range is $[-.27,.60]$. The enriched file narrows it to $[-.05,.05]$. & \ref{h:sec3.3}\\[2pt]
What must we verify? & A harmful substitute in at most $11/32$ of refusals excludes harm, or $9/16$ with the enriched file. & \ref{h:sec3.6}\\[2pt]
Try a pilot? & At equal priors direct submission starts with a pilot. A refusal warrants a diagnostic. & \ref{h:sec5.9}\\[2pt]
Pay for discretion? & Under minimax regret at equal regime frequencies a joint office wins below a setup fee near .003099 (computed). & \ref{h:sec8.6}\\[2pt]
Combine investigations? & With three search dates the gain starts at seven budget points. & \ref{h:sec9.5}\\[2pt]
Reopen a district? & The outside check breaks even at 4.455 per attempt in the benchmark. & \ref{h:sec10.5}\\[2pt]
Which first action? & Renewal changes when to buy field evidence. A report on past refusals can change the decision again. & \ref{h:sec11.6}\\[2pt]
Buy a census answer? & Under minimax regret at a fee of .20, a fixed contract is declined. A private draw, with the adverse law fixed before the draw, buys with probability .5245. & \ref{h:sec11.8}\\\bottomrule
\end{tabular}
\end{center}

\paragraph{Units.} The first two rows use the original household ledger. One unit in the dynamic comparison equals .05 original units. Reported welfare is net of actual fees. The synthetic economies provide examples and proof witnesses, not estimates. All decision and cost comparisons use a specified policy menu.

\subsection{How selection changes the decision}\label{h:sec1.1}
A registry-based transfer can work for a household that can document its eligibility, yet fail for someone outside the registry. If officials refuse a registry proposal, an assisted payment may be triggered automatically. If officials approve the proposal and the agency then fails, the tax concession stays in force. These two paths look similar in an execution count. Their social consequences differ.

We use one record in three ways. First, an evaluator infers what a fixed offer could have done. Next, an adviser facing the same unresolved difference chooses an experiment before the filing deadline. Finally, a ministry chooses who may decide whether a local reading is visible during the vote. Each exercise keeps the consequences of the historical filing fixed. New policy options require explicit new response assumptions.

\paragraph{Identification.} Political incentives limit the composition of approvals. Administrative frictions determine which approvals become payments. Together they can make the worst feasible welfare occur at an interior execution rate. In Theorems~\ref{h:thm1} and~\ref{h:thm2} we construct the endpoint economies and derive the sharp bound on harmful substitutions. Theorems~\ref{h:thm3} and~\ref{h:thm13} distinguish an exact audit from a finite sample.

\paragraph{Learning.} The same unrecorded share that controls the assignment effect determines the likelihood ratio of a new audit. In Sections~\ref{h:sec3.6} and~\ref{h:sec3.7} we calculate that share and the value of the audit. A pilot also produces evidence through a vote. Making the vote easier can reduce the option value of a pilot enough to change the optimal first action. Theorem~\ref{h:thm5} gives a bound on regret (the criterion of Savage, 1951, and Manski, 2004) against every adaptive randomized policy, and a policy that attains it. Theorem~\ref{h:thm15} tests that policy when the regime can change.

\paragraph{Local judgment.} The model assigns no intrinsic advantage to an AI or to a human analyst. We vary disclosure rights. The joint office can choose a pilot procedure after an earlier diagnostic, before seeing the pilot assessment. Theorem~\ref{h:thm8} prices that flexibility. Theorems~\ref{h:thm9}, \ref{h:thm10} and~\ref{h:thm11} locate precisely where it matters. This institutional gain can be small and need not survive a fee.

\paragraph{Training.} Changing the objective over a common set of policies changes the distribution of the next sample. On one refusal record the same positive local reading lowers the posterior probability of the favorable economy under private review and raises that probability to one under public review. Section~\ref{h:sec6.4} identifies the conditioning assumption responsible for the reversal.

\subsection{Related work and the scope of the contribution}\label{h:sec1.2}

\paragraph{Identifying an offer effect.} Missing outcomes after randomization and imperfect compliance motivate the use of bounds (Manski, 2003; Horowitz and Manski, 2000; Balke and Pearl, 1997). A bound on overall disagreement in a delivery flag differs from a conditional error rate (Molinari, 2008). Substitutes matter for the evaluation of programs (Kline and Walters, 2016). We model a funded substitute, an incentive constraint on approval and a separate agency decision. The incentive argument uses the logic of obedience and choice under incomplete information (Bergemann and Morris, 2016; Gualdani and Sinha, 2024).

\paragraph{AI and human decisions.} In Ben-Michael et al.\ (2025, Assumption~1, Theorem~1), the comparison of classification risks with and without AI assistance eliminates an unobserved label; their Theorem~3 only bounds comparisons with decisions made by the AI alone. Here the two arms can activate different policies. The substitute payoff survives subtraction. As in Rambachan (2024) and Guerdan et al.\ (2024), comparisons must preserve a common law across actions. Outcomes that are observed only under some decisions, the selective labels problem, are studied by Lakkaraju et al.\ (2017) and Kleinberg et al.\ (2018).

\paragraph{Evidence design.} Paper~III (Atashbar, 2026c, Theorem~19, Proposition~20) gives sharp linear programs for a finite catalogue. Proposition~\ref{h:prop8} applies that argument to restrictions on announcements, delivery and reporting. Theorem~\ref{h:thm3} uses the geometry of global observability (Kirschner, Lattimore and Krause, 2023, eq.~14) and a tie-path argument related to adaptive information bounds (Novak and Wo\'zniakowski, 2008). The allocation across groups uses marginal returns (Federgruen and Groenevelt, 1986). The sampling result specializes least-favorable testing (Huber and Strassen, 1973).

\paragraph{Experiments and control.} Theorem~\ref{h:thm5} uses a finite-horizon belief representation (Smallwood and Sondik, 1973) and an informed comparator (Kleine Buening et al., 2023, Definition~3 and Corollary~2). Paper~III (Atashbar, 2026c, Theorem~23) treats costly experiments under a fixed world. Here the experiment changes the remaining policy set. Costly sampling in Adusumilli (2026) takes place in a diffusion setting. Our pilot is a single political opportunity.

\paragraph{Implementation.} In Strulovici (2010) experimentation affects the coalition for continuation. In Hirsch (2016) effort affects learning. Approval standards and commitment shape research in Henry and Ottaviani (2019) and McClellan (2022). Here a legally binding probability of filing a later proposal affects a vote. Theorem~\ref{h:thm14} reduces that continuum to a finite menu.

\paragraph{Review and authority.} Free private information has the classical comparison property (Blackwell, 1953). Sah and Stiglitz (1988) analyze joint screening by evaluators with fixed screening functions. Theorem~\ref{h:thm4} instead lets officials recompute their votes at every prior, and Theorem~\ref{h:thm10} at every reliability of the assessment. The decision to combine procedures after a diagnostic is related to regime-dependent combinations in Donahue, Chouldechova and Kenthapadi (2022). Authority can also affect information acquisition (Athey, Bryan and Gans, 2020) and signals can change opportunity sets (Sulganik and Zilcha, 1997). In our comparison the quality of a commissioned assessment is fixed. Its publication can change the sample.

\paragraph{Learning objectives.} Selective observation shapes sequential learning (Wei, 2021; Kilbertus et al., 2020). The analysis of reward ordering in Skalse et al.\ (2022) goes beyond the preservation of a maximizing policy. Our contribution here is the specific change in the optimal experiment and the breakdown of a refusal correction once the label enters the vote.

\paragraph{Other connections.} Mandatory checks can cancel a vote in Paper~I (Atashbar, 2026a, Proposition~11.1). Here only the binding review forces a veto. The stock left by learning in Paper~II (Atashbar, 2026b, Corollary~24) motivates accounting for expired capacity. In Paper~V (Atashbar, 2026e) the order in which players revise can change which equilibrium is reached; we likewise recompute behavior when the order of disclosure changes. Paper~VI (Atashbar, 2026f) studies lagged price adjustment. Our filing deadline is a different timing mechanism. Section~\ref{h:sec10} studies stability under delayed revision and selective renewal.

\paragraph{How to compare the regret theorem.} To represent our hidden welfare in the known-reward model of Kleine Buening et al.\ (2023), take observed histories as states, pad stopped paths to a common length and use zero interim rewards. After the last choice add a forced transition. Its probability of reaching a state paying one is an increasing affine rescaling into $[0,1]$ of expected total welfare conditional on the path and world. The other state pays zero. The response restriction makes this law independent of how the actions were selected. Arbitrary transitions suffice on impossible paths. No information arrives in time to change a decision, and every regret scales by the same positive factor. Theorem~\ref{h:thm5} supplies the two mixing weights directly.

\subsection{Which results depend on the institutions?}\label{h:sec1.3}
\paragraph{Missing welfare.} Ben-Michael et al.\ (2025, Table~2 and SI Appendix, Section~S2) assign a loss to each of the four binary cells. Ichino, Mealli and Viviens (2026, Theorems~5--6) also evaluate recommendations with asymmetric losses. The problem here persists at known accuracy and known outcomes on all registry payments. An unpaid approval and a refusal activate different policies. The exchange in Section~\ref{h:sec3.3} isolates the resulting missing payoff. Theorems~\ref{h:thm1} and~\ref{h:thm2} exploit the precise flag, report and voting restrictions to obtain a closed form. Latent alternatives, obedience programs and breakdown analysis have direct precedents (Kamat, 2024; Syrgkanis, Tamer and Ziani, 2021; Ober-Reynolds, 2026). Proposition~\ref{h:prop8} applies established linear programming methods.

\paragraph{Evidence.} A strict order requires a common-law comparison (Han, 2024, Theorem~3.1). Row-space identification of linear expectations also appears in Koch and Imai (2026a, 2026b). The extra step in Theorem~\ref{h:thm3} is to force an adaptive procedure to pay for sufficient rows on a welfare tie. The statistical ingredients of Proposition~\ref{h:prop1} and Theorem~\ref{h:thm13} are binary testing and the binomial likelihood ratio (Reid and Williamson, 2011; Lehmann and Romano, 2005). The statutory payment rule determines which statistic and which null boundary to use.

\paragraph{Influencing a vote.} A pooling price makes a purchase uninformative to later buyers; a patient seller gains from an informative price because information raises future profits (Bose et al., 2006, Propositions~4--5), yet at extreme beliefs the seller pools (at low beliefs when the low value exceeds the cost) and, unless the cost equals the low value, a cascade eventually occurs (Propositions~6, 7 and~11). In Bhatt and Krishnamurthy (2021, Theorem~13 and Corollary~14), rising incentives induce pooling, then revelation, then renewed pooling. Only the lower incentive thresholds need be tested there. Even nonattainment at a political or informational tie has close analogues (Arghal et al., 2026, Theorems~4--5). Our filing probability also constrains future choices. Theorem~\ref{h:thm14} needs a voluntary action to reproduce the payoff lost by lowering the commitment within a voting region.

\paragraph{Ranking advisers.} Delegated decisions with different cutoffs can make extra information harmful (Xu, 2024), as can learning from someone else's actions (Sato and Shimizu, 2026). Theorems~\ref{h:thm4} and~\ref{h:thm17} count reversals while holding two benchmark delivery pairs fixed. For a fixed preliminary plan the switching gain in Theorem~\ref{h:thm8} is the value of subgroup choice in Espinoza et al.\ (2014, eq.~8), treating histories as groups and exits as zero. Conditional disclosure and gains from combining advice are familiar (Giacchetta et al., 2026; Alonso, Gan and Hu, 2026). Here the office also decides whether to generate the history. Its cost nearly exhausts the gain. Theorem~\ref{h:thm12} specializes weighted policy comparison (Roijers, Whiteson and Oliehoek, 2015). Proposition~\ref{h:prop6} tests whether the familiar prevalence correction (Rogan and Gladen, 1978) survives a vote on the label.

\paragraph{Dependence.} Robust aggregation under unknown correlation (de Oliveira, Ishii and Lin, 2026) and minimax regret for belief choice (Che, Li and Luo, 2026) address related ambiguity. Theorems~\ref{h:thm15} and~\ref{h:thm16} fix the local experiments, allow their regimes to be dependent, and compare policies to an adviser who knows the joint law. The precise boundaries depend on the available procedures and their costs.

\paragraph{Choosing before the district is known.} Section~\ref{h:sec8} replaces the two selected economies with every compatible historical law and two explicit families of responses to untried policies. In the broader family, the ministry can learn the entire past and still face two indistinguishable districts requiring different filings. In the second family it can bound how much the frequency of a favorable regime shifts between the archive, the diagnostic, the pilot and the national decision. Which choice survives then depends on the price of appointment and on whether a new payment can be linked to a historical refusal.

Sections~\ref{h:sec9} to~\ref{h:sec11} hold voting authority fixed. They ask which evidence to buy when investigation is costly and renewal can make a district disappear from the data. The proofs of the results for Sections~\ref{h:sec8} and~\ref{h:sec9} are in Appendices~\ref{h:appD} and~\ref{h:appE}; Sections~\ref{h:sec10} and~\ref{h:sec11} state the renewal and procurement results. Statements are numbered so that the results stated in the appendices follow those of Sections~2 to~9: Theorems~\ref{h:thm13} to~\ref{h:thm27} and Propositions~\ref{h:prop8} to~\ref{h:prop10} are stated in the appendices, and Theorems~\ref{h:thm28} to~\ref{h:thm32} and Proposition~\ref{h:prop11} in Sections~\ref{h:sec10} and~\ref{h:sec11}. Section~\ref{h:sec12} states what is proved and what is only computed, the limits of the results, and how this work was carried out.

\subsection{What counts as human judgment?}\label{h:sec1.4}
Suppose a transfer has failed. A local analyst knows that two families sometimes share a registry number. Asking about duplicate identifiers might reveal the reason, supply a way to repair the file, or do neither. A computer may detect the same problem by linking two batches. Which investigation is better depends on how often the link is stale, who answers an inquiry, what can be verified and whether the ministry can use the answer. Appendix~\ref{h:secE.7} changes the ranking of the two offices while keeping the accuracy of a single file search fixed.

\paragraph{Three distinct decisions.} A model may predict which family will be paid. The government must still decide how to value a missed payment and what remedy to authorize. The distinction between prediction and judgment is central to Agrawal, Gans and Goldfarb (2019). We fix the welfare weights and vary the evidence and feasible remedies. The model can discover a previously unavailable procedure within a specified set of causes. It does not explain where all possible hypotheses or social objectives come from.

\paragraph{What a more accurate assessment can change.} An analyst sends a reading to a voter. In the equal-prior example the best public procedure yields .358898 at 75 percent accuracy, .252179 at 80 percent and .180400 at perfect accuracy. A perfect public reading leaves no information in pilot records about which economy will govern the next decision. An optional perfect private reading gives .298673. These figures are exact values computed in Sections~\ref{h:sec5.16} to~\ref{h:sec5.18} and measure expected net welfare in the units defined below. The comparison holds fixed what officials want and allows their votes to change. That public information or transparency can lower welfare is known from Morris and Shin (2002) and Prat (2005); in this example the channel is the change in which proposals win approval.

\paragraph{Who actually has an advantage?} Agarwal, Hodson, Rambachan and Shang (2026) distinguish predictive performance from the decision maker's preferences. Agarwal, Moehring and Wolitzky (2026) study how assistance changes human effort. Byun and Wilder (2026) seek robust gains in prediction with uncertain dependence. Here voter incentives affect delivery, the service menu determines how evidence is obtained, and a failed contact can itself be informative. Transferring a service, its price and its observation rights to another office transfers the associated advantage. Combining services is valuable when a feasible contingent use of both beats the best alternative after costs. Compulsory handoffs and appointment fees can erase the gain.

\paragraph{Evidence for action.} A calculation can be accurate on a population that differs from its intended target, as in the earnings example of Paper~IV (Atashbar, 2026d, Section~11.4). A useful comparison asks which remaining possibilities a new observation can separate. Maringgele and Etesami (2026, Appendix~G.2) compare laws that agree after an experiment to bound remaining uncertainty. Here a welfare tie can force even an adaptive investigator to pay for a sufficient set of exact readings. Later, a single report on refusals is priced by its effect on the ministry's choice.

\section{The economy and the adviser}\label{h:sec2}

\subsection{Units, information and authority}\label{h:sec2.1}
Nature draws a persistent economy $\theta$ before decisions begin. It describes a joint law of household access, official signals, agency frictions and reporting. The evaluator initially considers all such laws consistent with a release. We later select two observationally equivalent laws $\theta\in\{-,+\}$ and hold the selected one fixed across dates. The official knows the economy. A cohort's match $C\in\{0,1\}$ is a fresh draw under that law. The official sees a signal about $C$. Even an adviser informed of $\theta$ does not see $C$ before a filing.

A unit is a jurisdiction and its eligible population over a budget cycle. Units do not interfere in the main model. Work within a public stratum that records prior plans, funding and feasible payment channels. The government can leave a tax concession in place ($O$), replace it by transfers through a registry ($R$), or use an assisted channel ($F$). An adviser sees released information and its own earlier actions. It can compute, simulate, make a proposal or abstain. Only a legally available procedure can change how the government acts.

\paragraph{Timing and strategy.} An advisory policy $\rho$ specifies a distribution of legal actions at each observed history. A new official sees the public rule, the submitted version and a private signal. An agency observes its own implementation incentive, and households decide whether to enroll. The resulting records can arrive immediately, late or never. Agents maximize current payoffs at their information sets under the response laws specified below. The adviser can commit to its history rule. There is no sanction for an unpromised future decision. The legal commitment extension in Appendix~\ref{h:appB} changes that premise.

\paragraph{Accounting.} For a horizon $T$ with evidence dates followed by final settlement, let
\[
 J_\theta(\rho)=\mathbb E_{\theta,\rho}\left[\sum_{t=0}^{T-1}\beta^t(W_t-c_t)+\beta^T W_{\mathrm{final}}\right].
\]
Each $W_t$ is a weighted social change relative to usual practice. Real costs enter once, including those of failed proposals. We use $\beta=1$ and value all commitments in the terminal ledger. The time cost of investigation is a loss of feasible coverage. Usual government retains $O$ at zero incremental welfare. An informed adviser has the same powers and budget and knows $\theta$. A planner who can command delivery has additional powers.

\subsection{A fixed historical offer}\label{h:sec2.2}
The historical evaluation has a filing date and a settlement date. No evidence can be purchased between them. It is the registry branch of the later decision problem at full capacity.

\paragraph{Assignment.} Conditional on the stratum, an offer $Z\in\{1,0\}$ is randomized with both arms possible. The recorded AI rule is public and committed before the draw. Its input is an imperfect registry and a frozen training file. In this stratum it always proposes $R$ if offered. It has no direct control of funds. Usual advice retains $O$ in the main class. Sending the memo opens a statutory choice between $R$ and $F$ and costs $c$ even on refusal. There are no other announcement effects here. Section~\ref{h:secA.2} allows them, amendments and planned reforms. The randomization is a maintained design, with no field trial conducted.

\paragraph{Vote and delivery.} The official knows the rule, the local prior and the signal experiment. A private signal arrives after the memo. The official approves or refuses. Approval delegates execution to the agency, which sees a private implementation friction. If it fails to execute, $O$ remains. Refusal activates the funded alternative $F$. Households enroll if accessible and personally worthwhile, with enrollment on a tie. Section~\ref{h:sec2.3} specifies behavior at every choice. Welfare measures the entire jurisdiction, including households absent from the registry.

\paragraph{Targets.} Write $Y(z)$ for total net welfare and $D_R(z)$ for delivery of the same named reform, or its dose, under assignment $z$. Define
\[
    \Delta_R=\mathbb E[D_R(1)-D_R(0)],\qquad
    W=\mathbb E[Y(1)-Y(0)].
\]
Welfare uses the target distribution at assignment. Selection into acceptance never changes the denominator.

\subsection{Political screening and the welfare ledger}\label{h:sec2.3}
\paragraph{Correctness.} The state $C=1$ means that the specified version of $R$, if executed, beats both available alternatives for the target population under the authorized welfare weights. In state zero $F$ is best. Outcomes in the table already incorporate recipient responses. The maintained two-state technology is deliberately strong.
\begin{center}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
 & $R$ executed & Approved, then $O$ & Refused, then $F$\\\midrule
$C=1$ & $G$ & 0 & $-H$\\
$C=0$ & $-L$ & 0 & $K$\\\bottomrule
\end{tabular*}
\end{center}
All four magnitudes are positive. A valid outcome audit can label a state in the $R$ and $F$ columns because within each column the specified payoffs have disjoint support. A zero after implementation failure carries no such label. This mapping needs independent defense. If both states can generate the same receipt or realized payoff, keep both in the feasible set. Even a blinded expert cannot observe a missing causal comparison by rereading a file.

\paragraph{Incentives.} The official receives political credit for the vote. The payoff difference from approving is $B_p$ in state one and $-H_p$ in state zero, less $k$ in both. The official values the vote even if execution subsequently fails. Assume $B_p+H_p>0$ and $-H_p<k<B_p$. At posterior $p$, approval requires
\[
  p B_p-(1-p)H_p\ge k,\quad\text{that is,}\quad p\ge\tau=\frac{H_p+k}{B_p+H_p},
\]
and the assumption on $k$ gives $\tau\in(0,1)$. A tie follows the binary signal's designation. The unknown signal law may vary across candidate economies. Bayes' rule uses the true law within each economy. Optionally require a calibrated posterior of at least $t_A\ge\tau$ on approval and at most $t_F\le\tau$ on refusal. Without the added calibration use $t_A=t_F=\tau$. These stronger margins require evidence beyond rationality. A zero-probability signal has belief one for approval and zero for refusal. The official has no other private information.

\paragraph{Execution.} Agency payoff from executing relative to leaving $O$ is $1-\kappa$ where $\kappa\in\{0,2\}$ is a private administrative preference cost. It strictly executes at zero. This is an internal incentive, with real program expenditures already in the ledger. Cost, signal and state may be correlated. On refusal the fallback is automatic. Funding covers either plan. The outside arm has no vote and makes no change. There is no further discretionary action or profitable renegotiation.

\paragraph{Why the distinction matters.} Removing the vote, publishing a private assessment or changing the agency's incentive changes this law. A retrospective audit below leaves the law unchanged. An anticipated audit that can sanction officials requires a new response calculation.

\subsection{Replacing a broad subsidy with transfers}\label{h:sec2.4}
A ministry can keep a reduced VAT rate ($O$), fund a registry-based transfer ($R$), or use an alternate assisted channel ($F$). Opening the reform docket triggers a funded substitute if the preferred channel is voted down. A failed execution after approval instead leaves the tax concession in place. This asymmetry is a testable institutional premise. If the statute has a different default, change the ledger before using the bounds.

\paragraph{Incidence before aggregation.} In a synthetic jurisdiction, removing the concession costs eligible low-income households two units and others two, releasing four to the treasury. There are three eligible one-unit claims. A single other household can receive one misdirected unit. In each row below $(P,N)$ are payments to eligible and other households. The fiscal change is $4-P-N$. The column ``Excluded'' is the share of the three eligible claims left unpaid. A fixed appropriation permits up to three payments. The memo costs $.05$ from a separate administrative line even after rejection. The rows exclude that fee.
\begin{center}
\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Path & $(P,N)$ & Eligible & Other & Treasury & Excluded & $V_2$ & $V_{1.5}$\\\midrule
$R$, $C=1$ & $(3,0)$ & $+1$&$-2$&$+1$&0&$+1$&$+.5$\\
$R$, $C=0$ & $(0,1)$ & $-2$&$-1$&$+3$&1&$-2$&$-1$\\
$F$, $C=1$ & $(1,1)$ & $-1$&$-1$&$+2$&$2/3$&$-1$&$-.5$\\
$F$, $C=0$ & $(3,0)$ & $+1$&$-2$&$+1$&0&$+1$&$+.5$\\\bottomrule
\end{tabular}
\end{center}
Here $V_\omega=\omega(P-2)+(N-2)+(4-P-N)=(\omega-1)(P-2)$. Each retained $O$ gives zero change. The weights are authorized normative inputs within each stratum, held constant across advice arms. At unit weight fiscal transfers cancel and only the memo cost remains. The strict two-state quality ordering then ceases to apply.

\paragraph{Behavior behind the receipts.} The agency opens the preferred channel when its administrative incentive permits. Conditional on opening, the binary path $D$ refers to operating that program. Receipt coverage is measured separately. Each accessible household enrolls if expected payment exceeds its application cost. To implement the table, give listed recipients cost zero, all others cost two or no access, and pay one unit with certainty upon approved enrollment. In state zero the main registry misses the intended group and admits a mistaken claim. In state one the alternative misses two claims and also pays the one misdirected unit ($N=1$). Different trust in funding, household control of payments or access to an intermediary could also change enrollment. Those mechanisms require local evidence. Remove prohibited channels from the feasible set and measure within-community variation. No belief is inferred from membership in a population group.

\paragraph{What varies across procedures.} A refusal of a national $R$ filing triggers $F$. A direct request for $F$ has its own eligibility check. A refused pilot leaves the pilot cohort on $O$. We specify the last two procedures separately because the historical data alone cannot reveal their responses. Approval, execution of the named program and household coverage are distinct observations throughout.

\section{What accuracy and uptake identify}\label{h:sec3}

\subsection{From two reported rates to joint records}\label{h:sec3.1}
\subsubsection*{A calibration with no substitute}
First replace refusal and failure by $O$, set $c=0$, and impose no screening restrictions. Let $q=\Pr(C=1)$, $a=\Pr(D=1)$ and $x=\Pr(C=1,D=1)$, with $D$ faithful delivery. These are population shares. In the order correct delivered, correct undelivered, mistaken delivered, mistaken undelivered, the masses are $x,q-x,a-x,1-q-a+x$. Nonnegativity is necessary and sufficient, so
\[
 \max(0,q+a-1)\le x\le \min(q,a),\qquad W=(G+L)x-La .
\]
Every permitted table is a joint law. For $(q,a,G,L)=(.75,.50,1,2)$ the two endpoint tables per hundred are
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
&\multicolumn{2}{c}{Correct}&\multicolumn{2}{c}{Mistaken}&\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
& Delivered & Other & Delivered & Other & $W$\\\midrule
Lower & 25 & 50 & 25 & 0 & $-.25$\\
Upper & 50 & 25 & 0 & 25 & $+.50$\\\bottomrule
\end{tabular}
\end{center}
Positive value requires $x>1/3$. For $0<q<1$, weakly higher delivery conditional on correctness means $x/q\ge(a-x)/(1-q)$, or $x\ge qa$. This tightens the lower endpoint to $.125$, attained by independence. Independence itself is stronger. With $q=0$ or $1$ use the table directly.

\subsubsection*{The release in the main economy}
Return to the actual substitute. Let $A$ denote approval and $D\le A$ execution of $R$. Use unconditional masses in the offer arm, within each stratum.
\begin{center}
\begin{tabular}{@{}lp{.76\linewidth}@{}}
\toprule
\textbf{Input} & \textbf{What the evaluator can verify}\\\midrule
$u,\ b=1-u$ & Approval and refusal shares. The fallback is known by statute.\\
$z,e$ & A delivery flag confined to approvals has share $z$. Its total disagreement with $D$ is at most $e$ of all offers.\\
$[\ell,h]$ & An external restriction on $q$ in the entire population, including refusals and failures. Use $[0,1]$ if unvalidated.\\
$d_1,d_0$ & Masses of timely, verified executions of $R$ in each state.\\
$f_1,f_0$ & Masses of timely, verified executions of $F$ in each state.\\\bottomrule
\end{tabular}
\end{center}
There is no released link between flags and timely outcomes. Reporting may depend arbitrarily on type and implementation. The remaining outcomes can be delayed indefinitely. Linked files, representative sampling or known reporting probabilities call for extra constraints. There is no inference from the mere absence of a record.

\subsection{Sharp bounds under selective implementation}\label{h:sec3.2}
Let $w=\Pr(C=1,A=1)$ and $r=\Pr(C=1,A=0)$. Thus $q=w+r$. A larger $r$ means more harmful fallbacks. With $a,x$ as before, the entire latent table is
\begin{equation}\label{h:eq1}
\begin{array}{c|ccc}
 &R&\text{approval followed by } O&F\\ \hline
 C=1&x&w-x&r\\
 C=0&a-x&u-a-w+x&b-r
\end{array}
\end{equation}
Write $C_0=Kb-c$, $M=H+K$. By the ledger,
\begin{equation}\label{h:eq2}
 \Delta_R=a,\qquad W=(G+L)x-La+C_0-Mr .
\end{equation}
Check $0\le z\le u\le1$, $0\le\ell\le h\le1$, valid posterior bounds, nonnegative counts, $e,c\ge0$ and positive payoff magnitudes. Define
\begin{align*}
 I=[a_-,a_+]&=[\max\{z-e,d_1+d_0\},\ \min\{u,z+e\}],\\
 J=[j_-,j_+]&=[f_1,\ \min\{b-f_0,t_F b\}],\\
 B=[w_-,w_+]&=[\max\{t_Au,d_1,\ell-j_+\},\ \min\{u-d_0,h-j_-\}].
\end{align*}
For the interval $I$, let $\operatorname{clip}_I(v)=\min\{a_+,\max\{a_-,v\}\}$.

\begin{theorem}[Attainable assignment effects]\label{h:thm1}
The release is consistent exactly when $I,J,B$ are nonempty. The sharp set for $(a,w)$ is $I\times B$. At each such pair choose independently
\begin{equation}\label{h:eq3}
\begin{aligned}
  \max\{d_1,a+w-u\}&\le x\le\min\{a-d_0,w\},\\
  \max\{j_-,\ell-w\}&\le r\le\min\{j_+,h-w\}.
\end{aligned}
\end{equation}
The welfare set is the closed interval obtained from \eqref{h:eq2} using the following two rows, in order.
\begin{center}
\small
\begin{tabular}{@{}lllll@{}}
\toprule
&$w$&$a$&$x$&$r$\\\midrule
Lower&$w_-$&$\operatorname{clip}_I(u+d_1-w_-)$&$\max\{d_1,a+w_--u\}$&$\min\{j_+,h-w_-\}$\\
Upper&$w_+$&$\operatorname{clip}_I(d_0+w_+)$&$\min\{a-d_0,w_+\}$&$\max\{j_-,\ell-w_+\}$\\\bottomrule
\end{tabular}
\end{center}
Both rows are equilibrium economies. At any specified traction $a\in I$, keep that $a$ in both rows to obtain the sharp conditional welfare set.
\end{theorem}
\paragraph{How to read the test.} An empty set diagnoses a conflict. Otherwise equal endpoints give point identification. Distinct endpoints give partial identification. Record which of $(-\infty,0),\{0\},(0,\infty)$ intersect the interval. One intersection identifies the exact sign. A zero lower endpoint rules out harm while allowing zero value.

\subsubsection*{Constructing the endpoint economies for Theorem~\ref{h:thm1}}
\begin{proof}[Proof of Theorem~\ref{h:thm1}]
\emph{Necessity.} Screening requires $w\ge t_Au$ and $r\le t_Fb$. The flag satisfies $|a-z|\le e$. Timely reports fit inside the corresponding columns, giving $x\ge d_1$, $a-x\ge d_0$, $r\ge f_1$ and $b-r\ge f_0$. The remaining restrictions are nonnegativity in \eqref{h:eq1} and $\ell\le w+r\le h$. These yield \eqref{h:eq3}.

\emph{Projection.} The first line of \eqref{h:eq3} is feasible exactly when $a\ge d_1+d_0$, $w\ge d_1$, $w\le u-d_0$ and $a\le u$. These are the four comparisons of lower with upper entries. The second line requires $J$ nonempty and $\ell\le h$, together with $\ell-j_+\le w\le h-j_-$. Combining gives precisely the rectangle claimed. The two choices in \eqref{h:eq3} have no remaining common unknown.

\emph{Implementation.} Draw one of the six cells with the specified mass. The state is the row. Send the official the approval signal on the first two columns and the refusal signal on the last. Bayes posteriors on positive-probability signals are $w/u$ and $r/b$. The restrictions and the tie rule make both choices optimal. Assign the agency cost $0$ in column one and cost $2$ in column two. On an off-path approval in column three set cost two. The automatic substitute follows any refusal. This defines a single joint experiment, including types and responses that the evaluator cannot observe.

Inside the approval mass, let the flag set and delivery set be nested with respective sizes $z,a$. For instance, order executed units first, then flag the first $z$ units of the approval mass. Disagreement is $|a-z|$. Split each true cell to release the exact timely mass and delay the rest, without any required cross-tabulation with the flag. Independent auxiliary draws permit arbitrary splits of positive masses. Usual advice delivers $O$ for the same draw. Assign offers independently. The construction also works if a signal is absent, using the off-path conventions above.

\emph{Optimization.} For a fixed $a$, increasing $w$ weakly increases each endpoint for $x$ and weakly decreases each endpoint for $r$. Hence lower welfare uses $w_-$, smallest $x$ and largest $r$. Upper welfare uses $w_+$ and the opposite choices. As $a$ increases, lower welfare has slopes $-L$ then $G$, changing at $u+d_1-w_-$. Upper welfare has slopes $G$ then $-L$, changing at $d_0+w_+$. Clipping yields the table in the theorem. The restrictions on joint masses are linear. A mixture of the two tables is itself implemented by the same construction, with posteriors recomputed. This attains every intermediate value.
\end{proof}
\paragraph{Economic mechanism.} At low delivery, extra execution can go entirely to mistaken proposals. Once the approved mistakes are exhausted, extra execution must be correct. Combining the largest execution rate with the smallest feasible mass of correct executions can therefore exaggerate the loss.

\paragraph{A check on the joint set.} When $a$ and $x$ are learned exactly, the remaining uncertainty about $w$ comes from good approvals that failed. With exact $q$, the mass of such cases lies between $\max(0,q-x-b)$ and $\min(u-a,q-x)$ before imposing screening and reporting. As $r=q-w$, the residual width in $W$ is at most $M(u-a)$. If all approvals execute, $w=x$ and exact $q$ then determines $r$. The next example shows why approval failures matter.

\subsection{What the same record can conceal}\label{h:sec3.3}
Take $G=H=K=1$, $L=2$, $c=.05$. Set $B_p=H_p=1$, $k=.40$, so $\tau=.70$. Impose the additional posterior margins $(t_A,t_F)=(.75,.65)$. Release
\[
  (u,z,e)=(.60,.40,.10),\quad [\ell,h]=[.60,.80],\quad
  (d_1,d_0,f_1,f_0)=(.20,.05,0,0).
\]
Then $I=[.30,.50]$, $J=[0,.26]$, $B=[.45,.55]$. Equation~\eqref{h:eq2} becomes $W=3x-2a+.35-2r$. The following rows are full economies in counts per hundred. The two blocks differ in the information supplied to the evaluator.
\begin{center}
\begin{tabular}{@{}lrrr@{\hskip16pt}rrr@{\hskip16pt}rr@{}}
\toprule
&\multicolumn{3}{c}{$C=1$}&\multicolumn{3}{c}{$C=0$}&&\\
\cmidrule(lr){2-4}\cmidrule(lr){5-7}
Economy & $R$ & Failed & $F$ & $R$ & Failed & $F$ & $q$ & $W$\\\midrule
Lower endpoint &20&25&26&15&0&14&.71&$-.27$\\
Upper endpoint &45&10&5&5&0&35&.60&$+.60$\\\midrule
Enriched record, $-$ &30&15&25&10&5&15&.70&$-.05$\\
Enriched record, $+$ &30&20&20&10&0&20&.70&$+.05$\\\bottomrule
\end{tabular}
\end{center}
In each of the first two rows the same 20 favorable and five unfavorable $R$ reports can arrive. Flag 40 approvals, nesting as in the proof. The least favorable delivery rate is .35, strictly inside its permissible interval. The lower endpoint has higher population accuracy than the upper endpoint.

\paragraph{A stronger indistinguishability test.} In the last two rows, also reveal $q=.70$, true delivery $a=.40$, all $R$ outcomes ($x=.30$), and the zero gross payoff on every failed approval. Validate $q$ only in aggregate. Keep the same timely reports and release the remaining registry receipts later. Leave $F$ outcomes missing. Approval, messages, actual paths, issued flags and released outcomes agree in law. Five good cases move between failure and refusal, displacing five bad ones. Only the latter column has a state-dependent payoff. Indeed $w\in[.45,.50]$ by screening and failure capacity, $r=.70-w$, so the two new endpoints are sharp. Denote these economies by $-$ and $+$, in order. The control records can be identical.

\paragraph{Why subtraction fails.} Increasing $r$ by $\Delta$ at fixed $q,a,x,b$ exchanges good failures for good refusals and bad refusals for bad failures. The change in the contrast is $-(H+K)\Delta$. A known memo fee cancels from this comparison. Full execution of approvals would force $r=q-x$.

\paragraph{What complete follow-up changes.} If randomized offers have overlap, consistency and complete measurement of realized net welfare, then
\[
 W=\mathbb E[Y\mid Z=1]-\mathbb E[Y\mid Z=0].
\]
This follows by independence of assignment and potential outcomes. The analogous equality holds for observed named delivery. The pair cannot agree on these complete records because fallback payoffs differ. Individual effects and the gain from forcing $R$ on refusers generally remain hidden. Under this particular disjoint-payoff ledger a full $F$ observation reveals its row. The zero column still does not reveal its row without additional information.

\subsection{The least evidence on refused proposals}\label{h:sec3.4}
An evaluator may be able to measure the consequences of $F$ more cheaply than the quality of every memo. Suppose the only new evidence is a credible population cap $r\le U$. Write
\[
 \gamma=\max\{t_Au,d_1\},\quad \eta=u-d_0,\qquad
 \mathcal R=[\max\{j_-,\ell-\eta\},\ \min\{j_+,h-\gamma\}].
\]
For a consistent release this is the projection onto $r$. Define three intercepts and slopes by
\[
 (b_s,m_s)_{s=1}^3=
 \big(( (G+L)d_1-La_+,0),\ (Gd_1-Lu,L),\
 (Ga_--(G+L)u,G+L)\big).
\]
Let $f(w)=\max_s(b_s+m_s w)$.

\begin{theorem}[Sharp refusal threshold]\label{h:thm2}
For $r\in\mathcal R$, least welfare conditional on $r$ equals
\begin{equation}\label{h:eq4}
   \phi(r)=C_0-Mr+f\big(\max\{\gamma,\ell-r\}\big).
\end{equation}
It is strictly decreasing, convex and piecewise linear. For any consistent cap let $r_U=\min\{U,\max\mathcal R\}$. Net harm is excluded exactly when
\begin{equation}\label{h:eq5}
 r_U\le r_*=\max\left\{\frac{C_0+f(\gamma)}{M},\
               \max_s\frac{C_0+b_s+m_s\ell}{M+m_s}\right\}.
\end{equation}
Replace $\le$ by $<$ to certify strict benefit. A cap below $\min\mathcal R$ contradicts the records.
\end{theorem}
\begin{proof}
At a fixed $r\in J$, the admissible $w$ range from $\max\{\gamma,\ell-r\}$ to $\min\{\eta,h-r\}$. Comparing endpoints gives $\mathcal R$. Monotonicity selects the smallest $w$. The minimum delivery contribution over $a\in I$ is the minimum of
\[
   \max\{(G+L)d_1-La,\ Ga+(G+L)(w-u)\}.
\]
The two lines cross at $u+d_1-w$. If the crossing is inside $I$ the value is $Gd_1-Lu+Lw$. Otherwise the decreasing line at $a_+$ or the increasing line at $a_-$ gives the binding value. Their maximum with the crossing value is exactly $f(w)$. Substituting gives \eqref{h:eq4}, a maximum of lines with slopes $-M$ or $-M-m_s$. Its nonnegative region ends at the largest root. The construction of Theorem~\ref{h:thm1} at $r_U$ attains the minimum under the cap and supplies a harmful law for every weaker cap crossing the threshold.
\end{proof}
When $\ell-r$ binds, reducing harmful refusals also forces some correct cases into approvals. The extra improvement in the lower bound can be $L$ or $G+L$ per unit, in addition to the direct fallback gain $M$. With mandatory approval, $b=r=0$ and this source of information disappears.

\subsubsection*{How much follow-up is enough?}
In the coarse release of Section~\ref{h:sec3.3}, $r\in[.05,.26]$. Substitution into Theorem~\ref{h:thm2} gives
\[
 \phi(r)=
 \begin{cases}
   .65-5r & .05\le r\le .10,\\
   .55-4r & .10\le r\le .15,\\
   .25-2r & .15\le r\le .26 .
 \end{cases}
\]
The first change in slope occurs when the minimizing delivery rate leaves its lower limit. The second occurs when the official's screening restriction becomes binding. The outcome of a refusal is informative about the composition of approvals through the common accuracy bound.

\begin{figure}[ht]
\centering
\includegraphics[width=.82\linewidth]{h_fig1_profile.pdf}
\caption{Least attainable welfare $\phi(r)$ conditional on the refusal statistic $r$, the mass of harmful fallbacks per offer, in the coarse release of Section~\ref{h:sec3.3}. Shading marks the region in which every compatible economy avoids a loss. The vertical line is the population threshold $r_*=11/80$. Sampling risk enters separately.}\label{h:fig1}
\end{figure}

The threshold is $r_*=11/80=.1375$. As $b=.40$, at most $11/32$ of refusals may result in the harmful fallback. Equivalently, certifying beneficial fallbacks for at least $.2625$ of all offers suffices even if every unverified refusal went badly. This last statement needs valid individual successes but no random reporting assumption. A smaller count, on its own, admits a loss. Verifying $.28$ beneficial fallbacks per offer changes the range to $[.07,.60]$. Measuring $r=.12$ exactly gives the tighter $[.07,.46]$.

\paragraph{A practical distinction.} The one-sided result can be used without a valid judgment on the foregone memo if the realized substitute's welfare, relative to the baseline, is known to be $K$ or $-H$ and its sign can be measured. The equivalence between that sign and $C$ is a property of the maintained ledger. With unknown comparative returns, a report that the substitute was popular does not establish its sign.

\subsection{Which measurements should be purchased?}\label{h:sec3.5}
Let $P$ be a compact convex polytope of compatible population laws, and let $W(v)=d^\top v+d_0'$ be affine. The evaluator can buy a finite menu of exact linear readings, at nonnegative additive prices, without changing behavior. Constants may be subtracted. For a subset $S$, stack its rows in $M_S$.
\begin{theorem}[Two evidence standards]\label{h:thm3}
After reading $y$, a consistent design excludes harm exactly when the minimum of $W$ over $P\cap\{M_S v=y\}$ is nonnegative. Among passing designs, inclusion-minimality holds exactly when deleting any one reading while keeping the others at their realized values makes the minimum negative. Use strict positivity and a nonpositive deletion test for strict gain.

If $P$ admits both strict signs, a design determines the sign for \emph{every} possible reading exactly when
\[
   \ker M_S\cap\operatorname{span}(P-P)\ \subseteq\ \ker d^\top .
\]
Under this condition it determines the welfare level as well. If a sufficient subset exists, the cheapest such design minimizes worst-case cost even among uniformly correct finite adaptive trees. Otherwise no such tree exists. No truthful measurement can guarantee a favorable verdict at every reading when a harmful population is feasible.
\end{theorem}
\begin{proof}
The realized test follows by attainment and monotonicity under deletion. For the uniform criterion, the kernel condition makes any two laws with the same readings agree on welfare. Conversely, mix each strict-sign point slightly with a relative-interior point to obtain two relative-interior points of opposite signs. Their segment contains a relative-interior zero $v_0$. If the condition fails, some direction $h$ in the left side changes welfare. For small $\epsilon>0$, $v_0\pm\epsilon h$ are feasible and have identical readings and opposite signs.

Follow an adaptive tree on $v_0$. If its purchased rows violate the condition, those same two perturbations generate the same branch by induction. Thus the tie path must already cost at least the cheapest sufficient bundle. A fixed purchase matches it. For an almost surely correct randomized rule with finitely many row subsets, a deficient subset selected with positive probability at the tie yields one fixed contradictory pair on that event. Finally a harmful law always survives its own readings.
\end{proof}
The crossing assumption matters. If $P$ already ensures $W\ge0$, no extra measurement is needed to exclude harm. If only weakly positive and zero values are possible, the full three-way sign problem can be tested by looking for two laws with the same readings, one at zero and one strictly positive. The span test need not be necessary there. Prices measure information costs separately from the policy payoff. If they enter the welfare objective, subtract the total incremental cost at each candidate design before checking its sign. Deletion need no longer preserve sufficiency when removing a measurement saves money. Compare all subsets in that case.

These tests concern evaluation of a fixed institution. They do not cover experiments that change its behavior or menu.

\subsubsection*{All minimal designs in the example}
Use the synthetic population $(a,x,w,r)=(.40,.33,.50,.12)$, so $q=.62$, $W=.30$. The fee schedule uses hypothetical units from an external evaluation budget. The readings are separately released aggregates. In particular a data custodian may report a joint count without releasing the denominator.
\begin{center}
\small
\begin{tabular}{@{}lp{.6\linewidth}rr@{}}
\toprule
Code & Verified population quantity & Reading & Fee\\\midrule
$\mathsf A$ & True execution share $a$ from linked receipts & .40 & 1\\
$\mathsf X$ & Favorable executions $x$, per offer & .33 & 2\\
$\mathsf R$ & Harmful fallback mass $r$ from refusal files & .12 & 3\\
$\mathsf Q$ & External full-population validation $q$ & .62 & 3\\
$\mathsf B$ & Validated good approvals $w$, failures included & .50 & 2\\
$\mathsf J$ & Net executed contribution $3x-2a$ & .19 & 4\\
$\mathsf T$ & Complete offer and usual-practice net contrast & .30 & 8\\\bottomrule
\end{tabular}
\end{center}
$\mathsf Q,\mathsf B$ require a separately justified validation technology for otherwise unobserved quality. Remove either from the menu if unavailable. A sample mean is not an exact population reading.

\begin{center}
\begin{tabular}{@{}lrr@{\qquad\qquad}lr@{}}
\toprule
\multicolumn{3}{c}{At the stated readings}&\multicolumn{2}{c}{Every reading}\\
\cmidrule(lr){1-3}\cmidrule(lr){4-5}
Minimal bundle & Fee & Welfare interval & Minimal bundle & Fee\\\midrule
$\mathsf{AX}$&3&$[.02,.40]$&$\mathsf{AXR}$&6\\
$\mathsf R$&3&$[.07,.46]$&$\mathsf{RJ}$&7\\
$\mathsf J$&4&$[.02,.44]$&$\mathsf{AXQB}$&8\\
$\mathsf{QB}$&5&$[.11,.46]$&$\mathsf T$&8\\
$\mathsf{XQ}$&5&$[.04,.44]$&$\mathsf{QBJ}$&9\\
$\mathsf T$&8&$[.30,.30]$&&\\\bottomrule
\end{tabular}
\end{center}
\paragraph{Verification.} The feasible set has dimension four because the stated population satisfies every basic inequality strictly. Without $\mathsf T$ the welfare row needs $\mathsf J$ or both $\mathsf A,\mathsf X$, and separately $\mathsf R$ or both $\mathsf Q,\mathsf B$. This proves the right column. For the left, the maximal insufficient subsets are $\mathsf{AB},\mathsf{AQ},\mathsf{XB}$. Their harmful witnesses $(a,x,w,r)$ are $(.40,.30,.50,.26)$, $(.40,.25,.45,.17)$ and $(.43,.33,.50,.26)$, respectively. Every noncertifying subset lies inside one of these three. For example, $\mathsf{XQ}$ implies $w\ge.45$, $a\le.48$ and $r\le.17$, yielding $.99-.96+.35-.34=.04$. An exact vertex enumeration over all 128 subsets, included with the programs (\prog{code/independent_checks/sections_1-4_appendices_A-B/code/designs.py}), gives both attaining tables for each subset and confirms both columns; the welfare intervals of the left column are computed.

If one fee unit instead costs $.01$ per offered case and is incremental to deployment, subtract the fee once. At price three, $\mathsf R$ then certifies $.04$ and $\mathsf{AX}$ permits $-.01$. The distinction affects which evidence is worth buying.

\subsection{What the enriched record buys}\label{h:sec3.6}
Return to the last two rows of Section~\ref{h:sec3.3}. The enriched file fixes $a=.40$, $x=.30$, $q=.70$, $b=.40$. Let $s$ be the probability that the substitute succeeded conditional on refusal. The harmful mass per offer is $r=b(1-s)$. Then
\begin{equation}\label{h:eq6}
 W_R=.45-2r=.80s-.35,\qquad .20\le r\le .25.
\end{equation}
Thus a successful substitute in at least $7/16$ of refusals rules out harm. Equivalently the harmful share may be at most $9/16$. The earlier $11/32$ bound is tighter because the coarser release also leaves uncertainty about delivery and its composition. The two cutoffs refer to different information sets.

In $-$ and $+$ the actual values of $s$ are $3/8$ and $1/2$. We use the two endpoints of this interval as candidate economies from here on. We impose an independent fair assignment in the historical file. Even though $R$ and $O$ have assignment overlap, the outcome of a refusal is absent in both economies. Previously unoffered actions need new structural assumptions. Section~\ref{h:sec5.22} fixes these two economies. Appendix~\ref{h:secC.1} allows a continuum of mixtures and dependence across dates. Further completions may require different responses.

\subsection{An audit before a single filing}\label{h:sec3.7}
\begin{proposition}[From missing welfare to audit value]\label{h:prop1}
Suppose two laws agree on $a,x,b$ with $b>0$ and have $W_-<0<W_+$ for a registry offer. Let $\Delta r=r_--r_+>0$. Assume an assisted filing pays $-W_\theta$ in each economy, with zero outside option. At the prior $\pi_0=-W_-/(W_+-W_-)$ set $m=\pi_0 W_+$. One representative draw of binary substitute success among refusals, independent of the terminal cohort conditional on the economy, followed by a mandatory terminal choice retaining a fraction $D$ of capacity, has gross value in units of size $\nu$
\[
 \frac{2Dm}{\nu}\frac{\Delta r}{b}.
\]
If both laws follow the ledger \eqref{h:eq2} and returns are symmetric, $W_+=-W_-$, this is $DM(\Delta r)^2/(2b\nu)$, where $M=H+K$.
\end{proposition}
\begin{proof}
Immediate filing has mean zero because $(1-\pi_0)|W_-|=m$. Write $k_\theta(y)$ for the audit likelihood. For each reading, the two unconditional contributions before maximization are opposite, with registry contribution $Dm[k_+(y)-k_-(y)]/\nu$. Summing absolute values gives twice the total variation distance times $Dm/\nu$. The Bernoulli success probabilities differ by $\Delta r/b$. If both laws follow \eqref{h:eq2}, sharing $a,x,b$ and the payoffs, then $W_+-W_-=M\Delta r$; with $W_+=-W_-$ this gives $\pi_0=1/2$ and $m=W_+/2=M\Delta r/4$.
\end{proof}

For the pair, $\nu=.05$, $D=.96$ and $\Delta r=.05$. The gross value is .12 normalized units. A fee of .01 leaves .11. A success moves the equal prior to $4/7$ on $+$ and calls for $R$. Failure moves it to $4/9$ and calls for $F$. Under a general prior $\pi$, the predictive success rate is $\bar s=(3+\pi)/8$, so the normalized expected registry return is $16\bar s-7=2\pi-1$. Section~\ref{h:sec5.2} derives the opposite assisted return from its own statutory procedure.

\paragraph{When does this reading justify its cost?} If the only experiment is the one audit, a success and a failure favor opposite filings at priors between $3/7$ and $5/9$. There the net audit value equals
\[
 .96\,\frac{|7\pi-3|+|5-9\pi|}{8}-.01
 =.24(1-\pi)-.01 .
\]
Outside that range the same filing works after either result, so the fee and expiration rule out a strict gain. Inside, compare with immediate value $|2\pi-1|$. The strict purchase interval is $(7/16,123/224)$. The first endpoint happens to equal the success threshold in \eqref{h:eq6}. It is a probability on economies and varies with the audit fee.

\paragraph{Evidence and choice.} A single reading can change an optimal decision without certifying a sign. Appendix~\ref{h:appA} gives a finite-sample guarantee, examines aggregation across districts and extends the feasible set to other defaults and announcements. The next question is whether a local reading should be visible to the official who selects the sample.

\section{Local evidence and political approval}\label{h:sec4}

\subsection{Whose value is being compared?}\label{h:sec4.1}
Let $j\in\{\mathrm A,\mathrm H,\mathrm{AH}\}$ denote an AI adviser, a local analytical office and a joint office. Each maximizes expected net social welfare over a stated set of feasible history-dependent rules. Decisions may be randomized. The comparison uses a common prior, population, horizon, outside option and accounting system. Write $V_j$ for the optimum and define
\[
 \Delta_{\rm review}=V_{\mathrm{AH}}-V_{\mathrm A},\qquad
 \Delta_{\rm best}=V_{\mathrm{AH}}-\max\{V_{\mathrm A},V_{\mathrm H}\}.
\]
Usual government practice retains the subsidy and earns zero. The effect of assigning an advice system relative to this practice is a third quantity. An informed adviser is told the persistent economy and faces the same legal powers, funding and future risks as its counterpart. We use that benchmark separately for regret.

\paragraph{Equal treatment first.} Give each office the same file, external knowledge, possible actions, signal laws, costs and algorithmic capabilities. In particular any office can order an administrative audit or pay for a standardized local diagnostic. The decision maker is the adviser of record. A diagnostic service does not acquire authority by supplying a reading.

\paragraph{Two pilot procedures.} Next let A submit a proposal without an attached assessment. The H office must register its pilot assessment publicly. The joint office can choose the procedure at submission, including after earlier evidence. This is one explicit institutional difference. The offices have the same other options. Budgets and pilot rights stay fixed. We also consider private use and binding review.

\paragraph{Other restrictions.} If a joint office must attach a public assessment to every pilot, its pilot menu coincides with H. If it has access only to the direct procedure, it coincides with A. If no pilot is used, no pilot-specific surcharge is paid. When a fixed participation charge is studied we deduct it separately.

An office with the same full menu can reproduce any other office's history rule. Its induced law of outcomes and its welfare then agree, including on histories ending in refusal. Thus equalizing menus and information gives equal optima. Before pricing the option to choose a procedure dynamically, consider one irreversible submission.

\subsection{Screening a fixed proposal}\label{h:sec4.2}
For this benchmark only, refusal or failed delivery leaves usual practice in place. Correct implementation gains $G>0$ and a mistake loses $L>0$. The proposal has correctness probability $q$. It is chosen before the official sees a fresh signal. For signal $s$ let $(a_s,b_s)$ be its probabilities conditional on correctness or error. The official sees the procedure and knows its actual reliability. With political upside $B_p$, downside $H_p$ and cost $k_p$, approval occurs on a weak inequality
\[
 p_s B_p-(1-p_s)H_p\ge k_p,\qquad
 p_s=\frac{q a_s}{q a_s+(1-q)b_s}.
\]
Assume $B_p+H_p>0$ and $0<\eta=(H_p+k_p)/(B_p+H_p)<1$. Conditional on approval an agency executes when $1-\kappa>0$, with $\kappa=0$ with probability $d$, otherwise $2$, independently. A veto excludes unauthorized cells. For the remaining cells approval begins at
\[
 q_s=\frac{\eta b_s}{(1-\eta)a_s+\eta b_s}.
\]
Ignore impossible cells. For channel $j$ let $E_j$ be the cells passing both screens. Then $t_j^+=d\sum_{E_j}a_s$, $t_j^-=d\sum_{E_j}b_s$. An offer costs $c_j$ even on failure. It delivers with probability $q t_j^++(1-q)t_j^-$ and yields
\[
 W_j=qGt_j^+-(1-q)Lt_j^- -c_j,\qquad V_j=\max(0,W_j).
\]
The positive part is taken before signals arrive. Within each interval between thresholds, compare these affine offer values and zero. At a threshold recompute all weak votes. This gives an exact sign test including abstention.

\paragraph{Fixed-rate control.} At $G=1,L=2,q=.75$, with no fees, the required calculation is
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Procedure & $t^+$ & $t^-$ & Correct delivered & Uptake & Welfare\\\midrule
Direct & .90 & .80 & .675 & .875 & .275\\
Reviewed & .70 & .10 & .525 & .550 & .475\\\bottomrule
\end{tabular}
\end{center}
Review sacrifices .15 good deliveries and avoids .175 mistakes. Its gain is .20. If rates are fixed, the gross difference is $1.4-1.6q$, zero at $7/8$. With a surcharge, deduct it before comparing and check that an offer is still worthwhile.

\subsection{Three reversals with the benchmark rates}\label{h:sec4.3}
Use $B_p=H_p=1,k_p=.40$, hence $\eta=.70$. Execution succeeds on $19/20$ of approvals. The table gives conditional counts out of 19. The official normally knows whether the cell is in the first three rows or the last. A local file reveals the row. The offer and channel of delivery remain fixed.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Cell & Correct & Mistaken & Approval begins\\\midrule
Strong & 14 & 2 & $1/4$\\
Intermediate I & 3 & 10 & $70/79$\\
Intermediate II & 1 & 4 & $28/31$\\
Common residual & 1 & 3 & $7/8$\\\midrule
First three pooled & 18 & 16 & $56/83$\\\bottomrule
\end{tabular}
\end{center}
At $q=.75$ the pooled screen passes the first three rows, the refined screen just the first. Multiplying by $19/20$ gives both pairs of rates in Section~\ref{h:sec4.2}. Each approved cell has positive expected social value because $.70>2/3$. With zero fees the option to abstain therefore preserves the following difference, obtained by subtracting the two sums over approved cells. The common residual cancels.
\[
 V_{\rm public}-V_{\rm direct}=
 \begin{cases}
  0 & q<1/4,\\
  .9q-.2 & 1/4\le q<56/83,\\
  1.4-1.6q &56/83\le q<70/79,\\
  .4-.45q &70/79\le q<28/31,\\
  0 & q\ge28/31 .
 \end{cases}
\]
The advantage turns negative after $7/8$, positive again at $70/79$ and negative again after $8/9$. When an intermediate cell finally passes the political test, the proposal can already be socially worthwhile in that cell.

\paragraph{Same message, different powers.} At $q=71/80$ an invisible review, received after irreversible filing, leaves the vote intact and yields .629375. Public disclosure yields .630000. Giving the reviewer a binding power to block every row except Strong lowers welfare to .598750. The public vote would have passed Intermediate I and the common residual. Neither fees nor elapsed time account for the reversal.

\subsection{How many times can the ranking change?}\label{h:sec4.4}
\begin{theorem}[A binary assessment with many reversals]\label{h:thm4}
With free review, no substitute and fixed conditional signal and execution laws, one public bit refining $n+1$ private labels can produce $2n-1$ strict reversals on $q\in[.75,1]$ for every $n\ge1$, preserving both delivery pairs at .75. Ignore zeros. Conversely, if the two procedures differ only in $n$ cells that direct submission approves and public review excludes until each enters at its own prior, at most $2n-1$ strict reversals occur on $[.75,1]$.
\end{theorem}
\begin{proof}
Use effective masses, conditional probabilities times $d=.95$. Take $n$ cells with mistaken masses $b_i$ proportional to $8^{1-i}$ summing to .70, and correct masses $a_i=b_i r_i$ summing to .20 with $r_i=r_1 2^{1-i}$. Give private label $i$ two possible subcells, $(a_i,b_i)$ and $(b_i,b_i/7)$. Give the last label a single common cell $(.05,.15)$. Each column sums to .95. The bit distinguishes the two subcells, and is constant on the last label.

Each pooled likelihood ratio $7(1+r_i)/8$ exceeds $7/9$, so the first $n$ private labels all pass for $q\ge .75$. The second subcells pass too. Since $b_1\ge .70(7/8)$, $r_1\le16/49<1/3$, and the first subcells are initially excluded. The common cell cancels. These observations verify the two rate pairs.

For the remaining tail $i,\ldots,n$ put $R_i=\sum_{j\ge i}a_j/\sum_{j\ge i}b_j$. Its exclusion adds $\sum_{j\ge i} b_j[2(1-q)-qR_i]$. The gain crosses zero at $u_i=2/(2+R_i)$. Cell $i$ enters at $s_i=7/(7+3r_i)$. Now $R_i\ge(7/8)r_i>(6/7)r_i$, whereas $R_{i+1}\le r_i/2$. Thus
\[
 7/8=u_1<s_1<u_2<s_2<\cdots<u_n<s_n.
\]
There is one downward change per tail and one upward jump at every entry except the last, which restores equality. Conversely, under the stated structure the cells still excluded at $q$ are those that have not yet entered. Between entries the advantage is a sum of terms $2(1-q)b-qa$ and strictly decreases, so each of the at most $n$ intervals with a nonempty excluded set has at most one strict downward crossing. At an entry the removed term is $(1-q)b(2-7/3)<0$, since the cutoff $.70$ exceeds $2/3$, so the advantage jumps up, and the last entry restores equality. This gives at most $n$ downward and $n-1$ upward changes.
\end{proof}
Theorem~\ref{h:thm17} allows arbitrarily many reversals even with conditional independence. At $\eta=2/3$ a free refinement cannot hurt with unchanged execution, since the official selects the socially better action in each cell.

That public information or transparency can lower welfare is known in other settings (Morris and Shin, 2002; Prat, 2005); in this section a public assessment changes which cells win approval.

\section{Learning from policies that actually happen}\label{h:sec5}

After an irreversible vote a private assessment cannot change the current action. If the vote concerns a pilot, the same reading can guide the next filing. The official may also reveal less through a vote when the reading is public. We solve the direct procedure first.

\paragraph{Symbols with a local meaning.} Several letters have a meaning in this section that differs from Sections~\ref{h:sec2} to~\ref{h:sec4}, and some change within the section. Here $k$ is rollout capacity (in Section~\ref{h:sec5.6} it limits the number of attempts, and in Section~\ref{h:sec5.21} it is an assessor's penalty) and $\tau$ a fixed filing toll. The letter $d$ is the agency's delivery probability, except in Section~\ref{h:sec5.6}, where it is retention; $D=.96$ is calendar retention and $D_a$ the audit. $L$ is the local diagnostic and $P$ the pilot, while $P$ in Theorem~\ref{h:thm7} and $P(r)$ in Section~\ref{h:sec5.16} are value lines and, in Appendix~\ref{h:appC}, $P$ is a joint law of regimes. $r_1,r_0$ are verification rates, $r_a$ is the expected immediate net return of action $a$, and from Section~\ref{h:sec5.13} on $r$ alone is the accuracy of the pilot reading. $b$ counts vouchers in Section~\ref{h:sec5.1}, is a row mass in Section~\ref{h:sec5.13} and an assessor's bonus in Section~\ref{h:sec5.21}. $m$ counts attempts in Section~\ref{h:sec5.6}, is the amendment probability in Section~\ref{h:sec5.3}, denotes a pilot in the proof of Theorem~\ref{h:thm9} and, as $m_v$, a slope. $a_1,a_0$ in Section~\ref{h:sec5.4} are delivered approved masses; $a,b,\gamma$ in Section~\ref{h:sec5.12} are the coefficients of a plan's value; from Section~\ref{h:sec5.16} on $a=.252376112$. In Section~\ref{h:sec5.16}, $l=42/53$ and $u=13/16$ bound the accuracy, while $l$ in Section~\ref{h:sec5.3} is an approved mass and $u$ in Section~\ref{h:sec5.5} marks a pending report.

\subsection{What stays fixed and who can act}\label{h:sec5.1}
\paragraph{Uncertainty.} Nature selects one economy $\theta\in\{-,+\}$ before any randomization. Write $\pi=\Pr(\theta=+)$ for a working prior. Officials know their economy. The adviser has a historical file and two candidate models, with no economy label. Each new docket concerns a fresh cohort with match indicator $C$ drawn conditionally independently given $\theta$, with $\Pr(C=1\mid\theta)=.70$. A registry transfer $R$ fits type one, an assisted transfer $F$ fits type zero. Retaining the subsidy $O$ is the baseline government plan. The choice is made before seeing the new cohort.

\paragraph{Calendar.} Initially there are $h=2$ evidence dates, $b=2$ administrative vouchers, one pilot right and rollout capacity $k=1$. A final decision is available immediately and compulsory at $h=0$. Each evidence action spends one date. An audit $D_a$, local diagnostic $L$ or pilot $P$ spends one voucher even on failure. A pilot exhausts the right. Waiting $W$ has no fee and is permitted only for a pending report. An unused date, right or voucher has no salvage value.

\paragraph{Order within a date.}
\begin{enumerate}\setlength{\itemsep}{2pt}
\item The adviser sees released records, the state and its own random draws. It may compute freely. It submits a dated and attributed action, or stops with a single $R$ or $F$ docket or $O$. There is no opportunity to revise a terminal docket after its vote.
\item On a docket or pilot, a new official privately sees a signal about the cohort and maximizes current political payoff. The agency observes its incentive and chooses execution. Households decide whether to claim. An audit or diagnostic uses a preauthorized service with a verifiable output.
\item Payments and costs accrue. For evidence actions the ministry observes the specified record and any older report due, updates capacity and the calendar, then decides again. A late report after stopping cannot change welfare. No separate reward signal reveals hidden receipts.
\end{enumerate}
\paragraph{Strategies.} The sponsor can commit to any feasible history rule. Its random seed is independent of the economy and all private shocks. The rule is observable. Private draws remain hidden until used. Agents have no stake in future cohorts. Discretionary instructions carry no political credit beyond the submitted action. Appendix~\ref{h:secB.1} adds an enforceable clause with a direct effect on incentives.

\paragraph{Notation for evidence.} A positive archive draw $D_a$ means the fallback succeeded. A preliminary diagnostic $L$ concerns the persistent economy. A pilot assessment $Y$ concerns a single cohort. The former diagnostic is available to every office. The latter reading is governed by the pilot procedure. We write $D$ for calendar retention and $d$ for the agency's conditional delivery probability.

\subsection{The terminal vote and the budget}\label{h:sec5.2}
\paragraph{Registry docket.} An official sees one of two signals, approval recommended or refusal recommended. The first pools executions and approval failures in each enriched row of Section~\ref{h:sec3.3}. With posterior $q$ on a correct proposed channel, political gain from approving is $2q-1.40$ relative to refusal. The posteriors on the first signal are $3/4,5/6$ across worlds. On the other they are $5/8,1/2$. Thus the official follows the signal strictly. Docket preparation costs .05 even on failure. Counting substitutions, the two net values are
\[
  (.30-2(.10)-.25+.15-.05,\quad .30-2(.10)-.20+.20-.05)
     =(-.05,.05).
\]

\paragraph{Assisted docket.} This new proposal is absent from the file. A local eligibility check is positive only under $C=0$, with probability $1/2$ there in $-$ and $1/6$ there in $+$. The official uses the same threshold for correctness of $F$. On a positive signal the posterior is one. Otherwise it is $.15/.85$ or $.25/.95$. Approval therefore occurs with probability .15 or .05. Execution is funded with $\kappa=0$. Refusal leaves $O$. After the .10 preparation cost the values are $(.05,-.05)$. These response probabilities are maintained inputs.

\paragraph{Units.} For the dynamic problem one normalized unit equals .05 original units per target jurisdiction. Capacity $k$ is the share of the terminal population with credible funded access. That share has the stated law and pays proportional preparation costs. Others retain $O$. An optional fixed mobilization charge $\tau\ge0$ defaults to zero. Expected returns in world order $(-,+)$ are
\[
 v_F=(k,-k)-\tau\mathbf 1,\qquad v_O=(0,0),\qquad
 v_R=(-k,k)-\tau\mathbf 1 .
\]
For $\beta=1$, $J_\theta$ sums all net evidence flows and this terminal return. There are no unpaid claims or further terminal assets.

\paragraph{Feasibility.} The budget reserves three payments per unit of active population against four in proceeds, separately for pilot and rollout. An administrative line funds the most expensive terminal filing including any toll. Each test voucher reserves up to .25 normalized units in the reported cases. Only actual fees enter welfare, once. The separate lines preclude using unused testing money to assure rollout. The pilot covers an additional, fixed one percent cohort.

\subsection{How officials select the pilot sample}\label{h:sec5.3}
Pilot legislation differs from the national statute. An amendment $M$ runs a desk exercise without payments. Refusal $N$ closes the pilot. Both leave the cohort on $O$. Approval permits an $R$ trial. The official's private signal is strong, intermediate or low. The joint masses per hundred are as follows.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule &\multicolumn{2}{c}{Strong} &\multicolumn{2}{c}{Intermediate}&\multicolumn{2}{c}{Low}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-7}
Economy &$C=1$&$C=0$&$C=1$&$C=0$&$C=1$&$C=0$\\\midrule
$-$ &33&7&26&9&11&14\\
$+$ &65&5&4&4&1&21\\\bottomrule
\end{tabular}
\end{center}
At posterior $q$ on $C=1$ the respective payoffs for approval, amendment and refusal are
\begin{equation}\label{h:eq7}
       2q-6/5+\sigma,\qquad q-9/20,\qquad 0 .
\end{equation}
Break ties in the listed order. The political credit $\sigma$ is zero initially. Approval requires $\sigma\ge \max\{6/5-2q,3/4-q\}$. Otherwise amend if $q\ge9/20$ and refuse if lower. At zero the three signals give approval, amendment and refusal in both economies.

Let $g,l$ denote the joint masses of approval with $C=1,0$, and $m,n$ amendment and refusal probabilities. Thus
\[
 g=(.33,.65),\quad l=(.07,.05),\quad m=(.35,.08),\quad n=(.25,.22).
\]
Independent of the signal and cohort, an agency has $\kappa=0$ with probability $d=.75$ and $\kappa=2$ otherwise. It delivers exactly in the first case conditional on approval. Net expected pilot welfare, even when no record arrives, is
\[
 r_P=.20d(g-2l)-c\mathbf 1=(-.0515,.0025),\qquad c=.08 .
\]
The coefficient $.20=.01/.05$ converts the small cohort to common units.

\paragraph{Credibility on and off path.} Every feasible deviation meets these same optimizing agents. Knowing $\theta$, the official learns nothing further about the fresh draw from the adviser, even from an informed adviser. Conditional beliefs use the displayed tables at every history. At an unused terminal tie the official follows the signal designation. No agent can hide records or renegotiate. Those restrictions rule out a separate signaling game.

\subsection{The observation and transition law}\label{h:sec5.4}
All evidence dates multiply rollout capacity by $D=.96$. Let $t_o$ denote an additional factor for public confidence or a payment holdback. Conditional on delivery, a good outcome has verification probability $r_1=.80$ and a bad one $r_0=.40$. A fraction $\delta=.50$ of verified reports arrive one date late. Write $a_1=dg$, $a_0=dl$. Each line below specifies the probability vector $K(o)$ and capacity factor. The recorded vote distinguishes amendment, refusal and failed execution.
\begin{center}\small
\begin{tabular}{@{}llrrr@{}}
\toprule
Immediate record & Probability formula & $K_-$ & $K_+$ & $t_o$\\\midrule
$M$ amended & $m$ & .35& .08& .90\\
$N$ refused & $n$ & .25& .22& .80\\
$X$ authorized, failed & $(1-d)(g+l)$ & .10& .175& .65\\
$G$ verified good & $a_1 r_1(1-\delta)$ & .099& .195& 1\\
$B$ verified bad & $a_0 r_0(1-\delta)$ & .0105& .0075& .50\\
$U$ paid, unverified & $\sum_i a_i[1-r_i(1-\delta)]$ & .1905& .3225& .85\\\bottomrule
\end{tabular}
\end{center}
Following $U$, a further evidence date resolves the outstanding item exactly once. Divide the following masses by $K_\theta(U)$ in each world, with zero-denominator branches immaterial.
\begin{center}\small
\begin{tabular}{@{}llrrr@{}}
\toprule
Due record & Unconditional mass & $\mathcal L_-$ & $\mathcal L_+$ & Factor $f$\\\midrule
$g'$ good & $a_1 r_1\delta$ & $66/127$ & $26/43$ & $20/17$\\
$b'$ bad & $a_0 r_0\delta$ & $7/127$ & $1/43$ & $10/17$\\
$u'$ lost & $\sum_i a_i(1-r_i)$ & $54/127$ & $16/43$ & 1\\\bottomrule
\end{tabular}
\end{center}
The factor $20/17$ releases the .85 holdback. A late bad report puts the same .50 factor on the original capacity as immediate bad news, before calendar losses. Credible access never exceeds the unexpired share.

\paragraph{Other sources.} An audit draws one independent historical refusal with replacement, verifies whether $F$ succeeded and costs .01. Its positive probabilities are $(15/40,20/40)$. A local diagnostic costs .05 and returns a positive reading with probabilities $(.38,.62)$. The service has no discretion over the reading. Negative probabilities are complements. Both sources use fresh draws conditionally independent of earlier records and pending reports given $\theta$. Their additional capacity factors are one, as is that of waiting.

\subsection{What an adviser must remember}\label{h:sec5.5}
At a discretionary decision let $s=(h,b,j,k,u)$, where $j$ is the unused pilot right and $u$ marks a pending report. With varying commitments, $u$ also stores the terms under which the pilot was approved. Write $K^a_\theta(o)$ for the current experiment law, with a single certain observation for waiting. Use a trivial due outcome of mass and factor one if nothing is outstanding. Then the full transition for any experiment is
\[
\begin{split}
 \mathcal K^a_\theta(o,y,s'\mid s)&=K^a_\theta(o)\mathcal L_\theta(y\mid u)
       \mathbf 1\{s'=T(s,a,o,y)\},\\
 T(s,a,o,y)&=(h-1,b-\mathbf 1_{a\ne W},j-\mathbf 1_{a=P},
     kD t_o f_y,u').
\end{split}
\]
For a plain pilot only a new $U$ creates $u'$. An old item clears even when the adviser also purchases $D_a$ or $L$. The adviser may stop with an item outstanding. For observed branch $e=(o,y,s')$ let $\lambda_\theta=\mathcal K^a_\theta(e\mid s)$. Then
\[
 w_e=(1-\pi)\lambda_-+\pi\lambda_+,\qquad
 \pi_e=\pi\lambda_+/w_e \quad(w_e>0).
\]
A prior-zero branch with positive likelihood in only one world can be assigned that world. For an impossible branch use prior one half and stop with $O$ at the next discretionary node. Any outstanding compulsory instruction still takes precedence. This completes beliefs and actions without altering feasible paths.

\begin{proposition}[Sufficient state]\label{h:prop2}
For a fixed working prior, $(s,\pi)$ suffices to optimize expected future welfare. Within a lottery over contingent plans the adviser can additionally remember the chosen plan.
\end{proposition}
\begin{proof}
Given $\theta$, all fresh draws are independent of history. The only older hidden draw with a future effect is the outstanding item. Its law conditional on $U$ and the eliciting procedure is exactly the due law $\mathcal L$. The public variables determine the available actions, fees and factors. Conditional expectations of current gains suffice even if gains and records are correlated, since gains add and the adviser never observes an extra payoff. Filtering therefore gives the joint conditional law needed for the next decision. Induction from the terminal docket proves the claim.
\end{proof}
A single posterior would omit the ability to wait and the amount still deliverable. A pending flag alone would also fail if pilots with different selected samples induced different conditional reporting laws.

\subsection{Two checks with exogenous revelation}\label{h:sec5.6}
To isolate the roles of time and fees, first suppose that revelation is exogenous. The following two benchmarks have different payoff conventions.

\paragraph{Free experiments.} In both benchmarks each of $m$ attempts reveals the world with probability $p$ conditional on every null history and world. Given no revelation, the next observation and its timing have the same conditional law in either world at each history. No attempt changes welfare or future options. Exactly two choices are available at the end, with loss $\Delta$ for choosing incorrectly.

Presample the $m$ revelation indicators, including unused entries. With probability $(1-p)^m$ all are null. Couple the null observations and the adviser's random seed across worlds. Induction gives identical histories and choices even for early stopping. On this event the sum of the two losses is $\Delta$. Outside the event both losses are nonnegative. The larger expected loss is therefore at least $\Delta(1-p)^m/2$. Use every available attempt until revelation, act correctly on revelation and use a fair coin on exhaustion. This attains the bound in both worlds, including $m=0$.

\paragraph{Paid experiments and expiration.} Now give a correct delivered choice value one and all other outcomes zero, with equal priors. Each attempted experiment costs $c$ and multiplies capacity by $d$, including the revealing attempt. Here $d$ denotes retention. It is distinct from the agency delivery rate elsewhere. After revelation, stopping is optimal. Along the null path the posterior is unchanged, so one can optimize over deterministic limits $k\le m$. Randomization averages their payoffs.
\[
 \begin{aligned}
 V(k)&=\sum_{j=1}^k (1-p)^{j-1}(p d^j-c)+\tfrac12[(1-p)d]^k,\\
 V(k+1)-V(k)&=(1-p)^k\{d^k[d(1+p)-1]/2-c\}.
 \end{aligned}
\]
The first expression conditions on reaching trial $j$ and adds the unresolved guess. The second replaces that guess with a test and a possible guess one date later.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Limit & 0 & 1 & 2 & 3\\\midrule
Accuracy $1-(1-p)^k/2$ & .5000 & .7500 & .8750 & .9375\\
Welfare at $(p,d,c)=(.5,.8,.07)$ & .5000 & .5300 & .5350 & .5335\\\bottomrule
\end{tabular}
\end{center}
The bracket is $.10(.8)^k-.07$. It turns negative at $k=2$ and stays negative. Two attempts are optimal whenever permitted. More generally, with nonnegative fees the bracket either starts nonpositive and stays so, or crosses at most once from positive to nonpositive.

\subsection{A bound against every adaptive strategy}\label{h:sec5.7}
Let $B_\theta$ be optimal expected welfare for an adviser told $\theta$ at the start. It faces the same budget, powers, dates, feedback and agents, and never sees a future draw. It is feasible conditional on that extra information. Define $w_\pi v=(1-\pi)v_-+\pi v_+$. The following finite decision argument is a standard tool applied to our model: it specializes the contingent plans of Smallwood and Sondik (1973) and the expected regret duality of Kleine Buening et al.\ (2023, Definition~3 and Corollary~2) to two states and a finite tree of plans.

\begin{theorem}[Solution and attaining lottery]\label{h:thm5}
Use a sufficient state as in Proposition~\ref{h:prop2} or the full observed history. For a finite horizon, records and menus with the response property of Section~\ref{h:sec5.3}, form a set $\mathcal V_s$ beginning with the terminal vectors. For each feasible evidence action $a$ include the vector
\begin{equation}\label{h:eq8}
 r_a(s)+\sum_e (\mathcal K_-^a(e\mid s),\mathcal K_+^a(e\mid s))\odot v_e,
 \qquad v_e\in\mathcal V_{s_e},
\end{equation}
for every selection of children, with componentwise product $\odot$. Here $r_a$ includes the actual fees. At the initial state let $V(\pi)=\max_{v\in\mathcal V_{s_0}} w_\pi v$. Then $B=(V(0),V(1))$ and
\[
 \inf_\rho\max_{\theta}\{B_\theta-J_\theta(\rho)\}
       =\max_{\pi\in[0,1]} \{w_\pi B-V(\pi)\}.
\]
At most two prior-optimal pure plans at a maximizing prior suffice.
\end{theorem}
\begin{proof}
Every pure plan selects a first action and one feasible child per observation, proving \eqref{h:eq8} by induction. Presample every private random draw. Each realization is a pure plan and agents still respond to the same legally relevant actions. Thus random rules give convex combinations, all implementable. For every $\pi$, maximum regret bounds weighted regret from above, and the latter is at least $w_\pi B-V(\pi)$.

The function $V$ is the upper envelope of finitely many lines, with slopes $m_v=v_+-v_-$. At an interior maximum of the gap, the extreme active slopes $m_L,m_R$ bracket $t=B_+-B_-$. Weight the left plan by $(m_R-t)/(m_R-m_L)$ and the right by the rest. If slopes coincide, either suffices. The resulting payoff has slope $t$, so both regrets equal their weighted average, the bound. A maximizing endpoint implies zero gap everywhere by nonnegativity. Any optimum at one half then attains both components of $B$.
\end{proof}

\subsection{Which observations change the decision?}\label{h:sec5.8}
Write $V_s(\pi)$ for the envelope at a state. The optimal stopping payoff is $S_s(\pi)=[k|2\pi-1|-\tau]_+$, where $[x]_+=\max(x,0)$. For every evidence action compute
\[
 Q_a=w_\pi r_a+\sum_{e:w_e>0}w_e V_{s_e}(\pi_e).
\]
Stop when $S_s\ge\max_a Q_a$. Choose $R$ above one half and $F$ below if the directional gain covers the charge. Choose $O$ if it does not, with any maximizing action at equality. Otherwise take a maximizing experiment and repeat. This is implementable because weighting \eqref{h:eq8} separates the optimization over its children. Robust decisions retain the initial lottery. Replacing the hidden world with a new adversarial choice at each node changes the problem.

\begin{proposition}[Separation and the last date]\label{h:prop3}
Two worlds admit different distributions of predecision records under some policy exactly when a common reachable history permits an action with different next-record laws, including timing and state. With one evidence date left, no pending item and $\tau=0$, a test with factor $t_o$ beats immediate choice precisely when
\begin{equation}\label{h:eq9}
 w_\pi r_a+kD\sum_o t_o|\pi K_+^a(o)-(1-\pi)K_-^a(o)|> k|2\pi-1|.
\end{equation}
\end{proposition}
\begin{proof}
Reach the history by fixing its preceding actions. If the history probabilities already differ there is separation. If equal and positive, append the indicated action to split them. Conversely equal conditional laws at common histories imply equal path probabilities by induction, also after mixing. To get \eqref{h:eq9}, substitute the terminal return at $\pi_o$ and cancel the denominator. An observation that arrives after the last decision has no branch in this calculation.
\end{proof}
At equal priors, unit factors and no expiration, the sum is total variation. With unequal priors a change in beliefs need never change the preferred action. With one evidence date left and no pending item, even a perfectly diagnostic, zero-fee test with no field gain is strictly inferior if $D<|2\pi-1|$ and $k>0$ with unit factors. Buying evidence can destroy opportunity. A free optional private reading with no other effect can always be ignored. The same nesting weakly improves the regret guarantee if the informed benchmarks stay fixed.

\subsection{The optimal rule in the two economies}\label{h:sec5.9}
From here to the end of this section, and in Appendix~\ref{h:appC}, the numerical statements are exact rational computations of the recursion \eqref{h:eq8} for the synthetic primitives above. Their proofs are computer-assisted: the text gives the certificates (active plans, breakpoints and values at the ends of intervals), and the public programs repeat every computation in exact arithmetic. For the base parameters the values of the first actions at $\pi=1/2$, including optimal later actions, are
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
First action & Stop & Audit & Diagnostic & Pilot\\\midrule
Net welfare & 0 & .219608160 & .2156456928 & .252376112\\\bottomrule
\end{tabular}
\end{center}
A ministry that starts with the pilot can implement the following rule. All continuation values omit sunk costs. After the diagnostic, a positive reading leads to $R$ and a negative one to $F$. After waiting choose $F$ on a bad report and $R$ on a good or permanently missing report.
\begin{center}\small
\begin{tabular}{@{}lrrrrrl@{}}
\toprule
Record & $\pi_o$ & $k'$ & Stop & Audit & Diagnostic & Best choice\\\midrule
$M$ & $8/43$ & .864 & .54251 & .51081 & .47081 & $F$\\
$N$ & $22/47$ & .768 & .04902 & .08804 & .12695 & Diagnostic\\
$X$ & $7/11$ & .624 & .17018 & .15337 & .11337 & $R$\\
$G$ & $65/98$ & .960 & .31347 & .29093 & .25093 & $R$\\
$B$ & $5/12$ & .480 & .08000 & .06680 & .06059 & $F$\\
$U$ & $215/342$ & .816 & .20996 & .22471 & .20001 & Wait at .23471\\\bottomrule
\end{tabular}
\end{center}
\paragraph{Why wait?} At $U$, the three due posteriors are $65/98,5/12,40/67$. Holding current capacity fixed, the return to waiting as a function of next-date retention $D'$ is
\[
 k'D'\sum_{y} f_y|\pi_U \mathcal L_+(y)-(1-\pi_U)\mathcal L_-(y)|.
\]
It exceeds $k'|2\pi_U-1|$ exactly for $D'>748/871$. At .96 the conditional gain over stopping is $232/9375$. Its contribution before the pilot is .00634752. The diagnostic after $N$ contributes another .018312592. Adding both to the single-date pilot value .227716 gives .252376112.

\paragraph{Interpreting failure.} An authorized failure favors the registry docket because there are more approvals in $+$. The failed agency has the same conditional failure rate in either economy. A rule that pools all unsuccessful proposals would lose this distinction. A negative vote and an amendment are both adverse news, but only the vote leaves the ministry close enough to indifference to pay for a diagnostic.

\subsection{A checkable certificate for worst-case regret}\label{h:sec5.10}
The first action changes from $F$ to $L$ to $P$ to $R$ as $\pi$ increases. The three switch probabilities are
\[
 \frac{126973697}{369458752},\qquad
 \pi_*=\frac{146730983}{316418478},\qquad
 \frac{4605569}{6608624}.
\]
At a switch either adjacent plan optimizes prior welfare. The full envelope below specifies each prior interval by its left endpoint. Each row gives the two returns of one complete policy. Internal changes of continuation explain repeated first actions.
\begin{center}\small
\begin{tabular}{@{}lcrr@{}}
\toprule
Left endpoint & Start & $J_-$ & $J_+$\\\midrule
0 & $F$ & 1 & $-1$\\
$126973697/369458752$ & $L$ & .5936841696 & $-.224047824$\\
$475/1157$ & $L$ & .4536009696 & $-.02291784$\\
$133/288$ & $L$ & .4499237856 & $-.0186324$\\
$\pi_*$ & $P$ & $-.01961536$ & .524367584\\
$183491/352426$ & $P$ & $-.024019144$ & .528422024\\
$7/12$ & $P$ & $-.033695944$ & .535334024\\
$6991775/11399013$ & $P$ & $-.257432744$ & .67636564\\
$236509/367574$ & $P$ & $-.26310896$ & .6795112\\
$4605569/6608624$ & $R$ & $-1$ & 1\\\bottomrule
\end{tabular}
\end{center}
\paragraph{Verification.} Start at $h=0$ with the three terminal vectors. For each experiment use \eqref{h:eq8}, adding one outcome at a time. Discard lines never best on an open prior interval. This preserves the maximum since adjacent lines cover ties and child objectives have nonnegative weights $w_e$. Take the upper envelope across first actions. Adjacent lines $v,w$ meet at $(v_--w_-)/(m_w-m_v)$. These operations give the table. The public programs repeat this enumeration in exact arithmetic and check every interval by solving at fixed priors and recovering the exact intersections (\prog{code/independent_checks/section_5_appendix_C/code/c01_base.py}).

\paragraph{Attainment.} $B=(1,1)$. At $\pi_*\simeq .463724$, the slopes change sign. Start with $L$ with probability $28332445/52736413$. On a negative reading choose $F$. On a positive reading, pilot, then choose $F$ only after $M$, and $R$ otherwise. With the remaining probability follow Section~\ref{h:sec5.9}. The mixture gives .232642829 in each world to nine decimals. Theorem~\ref{h:thm5} certifies the exact regret
\[
 1-V(\pi_*)=\frac{2529229044252793}{3296025812500000}\simeq .767357171 .
\]

\subsection{When a more permissive vote destroys evidence}\label{h:sec5.11}
\begin{theorem}[Political screening; computer-assisted]\label{h:thm6}
With one remaining test date, equal priors and the base primitives except for $\sigma$, higher approval can strictly decrease both the value of proposing a pilot and optimal welfare. Under universal approval the optimal first test is the local diagnostic. The conclusion about the optimal first test also holds with two dates at universal approval.
\end{theorem}
\begin{proof}
Insert the six private posteriors in the threshold from \eqref{h:eq7}. The resulting intervals are closed on the left at finite thresholds. Recompute the joint masses on each interval and use Section~\ref{h:sec5.4}. The table shows approval probabilities, ordinary total variation between immediate laws, the second term in \eqref{h:eq9} (retained value), and net pilot welfare including the field payoff and fee.
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Left end & Appr.\ $-$ & Appr.\ $+$ & TV & Retained & Field net & Pilot\\\midrule
$-\infty$ & 0 & 0 & .0300 & .024480 & $-.08000$ & $-.055520$\\
$-5/28$ & 0 & .70 & .7000 & .582540 & $-.03875$ & .543790\\
$-3/40$ & .40 & .70 & .3030 & .252216 & $-.02450$ & .227716\\
$1/140$ & .75 & .70 & .0980 & .078492 & $-.01850$ & .059992\\
$1/4$ & .75 & .78 & .0405 & .032004 & $-.02150$ & .010504\\
$8/25$ & 1 & .78 & .2200 & .163884 & $-.03425$ & .129634\\
$61/55$ & 1 & 1 & 0 & 0 & $-.06500$ & $-.065000$\\\bottomrule
\end{tabular}
\end{center}
The one-date alternatives are a diagnostic at $.96(.24)-.05=.1804$, an audit at $.96(.125)-.01=.11$, and stopping at zero. At $1/140$ the intermediate signal in $-$ moves from amendment to approval. The field gain improves while the loss of evidence favors the diagnostic.

Under universal approval, good and bad shares are .70 and .30 in each world. Even the delayed law agrees. The pilot loses .065 in either world and leaves at most the original capacity. Its noninformative records can be simulated privately. Skipping it and undertaking any planned audit or diagnostic earlier weakly improves continuation value because stop value increases in capacity. Without a pilot the two-date values of starting with a diagnostic and an audit are .1804 and .161184 by \eqref{h:eq8}. The program \prog{code/independent_checks/section_5_appendix_C/code/c02_vote_fee.py} recomputes the table and these values in exact rational arithmetic.
\end{proof}
Even when nobody approves, amendments and refusals separate the worlds slightly. The cost overwhelms that information. A ban on all useful evidence is a stronger restriction. That a vote can reduce experimentation is known in a model of collective experimentation (Strulovici, 2010); Theorem~\ref{h:thm6} gives the effect of the approval standard on the value of one pilot and on the first test in our example.

\subsection{The price of preserving the pilot option}\label{h:sec5.12}
Suppose a pilot can be used once. Its delivery probability $d$ affects only a single agency draw, and its fee $c$ has no effect on responses, eligibility or the budget set within the authorized range. All other primitives are fixed. A pure plan has value $a+bd-\gamma c$ at a fixed prior. Indeed the probability $\gamma$ of reaching the pilot is independent of $d$. Conditional on reaching it, condition on the binary agency draw and average all downstream consequences. This argument permits adaptive timing. If $v_0$ is optimal value without a pilot, access has strictly positive value exactly when
\begin{equation}\label{h:eq10}
 c<c^*(d)=\max_{\gamma>0}\frac{a+bd-v_0}{\gamma}.
\end{equation}
Consequently the break-even fee is convex and piecewise affine for a finite menu with some reachable pilot. Its slopes need not be positive in general.

\begin{theorem}[Exact fee and delivery boundary; computer-assisted]\label{h:thm7}
In the two-date example at equal priors, for $0\le d\le1$ and $0\le c\le .25$, the optimum is the largest of
\[
\begin{aligned}
 P     &= .240072592+.12307136d-c,\\
 L_{10}&= .199513984+.0748422784d-.5c,\\
 L_{00}&= .1804 .
\end{aligned}
\]
Here $L_{10}$ pilots only after a positive diagnostic and $L_{00}$ never pilots. Access is strictly valuable below the larger of the two fees
\[
 .059672592+.12307136d,\qquad .038227968+.1496845568d .
\]
For $d>2233815/2772208$ there is an open fee band in which every optimal policy starts with $L$ and pilots precisely on its positive reading.
\end{theorem}
\begin{proof}
After a first audit or diagnostic the only remaining choice about piloting is whether to pilot on each of the two readings. Encode these decisions by two bits in positive, negative order. Optimize all other choices. For a pilot at either date, each record probability is constant in $d$, proportional to $d$, or proportional to $1-d$ with a common factor in both worlds. Posteriors and optimal child choices therefore do not depend on interior $d$. Conditional due laws also cancel $d$. Zero-mass branches vanish at the endpoints. These nine candidate test policies and immediate stopping thus have affine values even after optimizing the permitted continuations.

\paragraph{The finite comparisons and the switching diagram.} Evaluate \eqref{h:eq8} at $c=0$ and $d=0,1$ to get $a$ and $a+b$. The positive audit probability is $7/16$ and the positive diagnostic probability is $1/2$, giving the fee coefficients directly.
\begin{center}\small
\begin{tabular}{@{}lrrrl@{}}
\toprule
Plan & $a$ & $b$ & $\gamma$ & Dominating alternative\\\midrule
Stop & 0 & 0 & 0 & $L_{00}$\\
$D_{a,00}$ & .161184 & 0 & 0 & $L_{00}$\\
$D_{a,01}$ & .1860258 & .054207 & $9/16$ & $L_{10}$\\
$D_{a,10}$ & .1900286 & .05877668 & $7/16$ & $(7L_{10}+L_{00})/8$\\
$D_{a,11}$ & .2148704 & .11298368 & 1 & $P$\\
$L_{00}$ & .1804 & 0 & 0 & retained\\
$L_{01}$ & .174299008 & .0385469056 & $1/2$ & $L_{10}$\\
$L_{10}$ & .199513984 & .0748422784 & $1/2$ & retained\\
$L_{11}$ & .193412992 & .113389184 & 1 & $P$\\
$P$ & .240072592 & .12307136 & 1 & retained\\\bottomrule
\end{tabular}
\end{center}
Each comparison holds at both endpoints with weakly smaller fee exposure. The mixture bounding $D_{a,10}$ has exactly the same exposure. Thus at least one retained plan does as well everywhere. Equating $P,L_{10}$ gives $c=.081117216+.0964581632d$. Equating each with $L_{00}$ gives the two fees in the theorem. The latter intersect at $d=2233815/2772208$. Above that delivery rate $L_{10}$ wins strictly between the $P,L_{10}$ tie and the $L_{10},L_{00}$ tie. The program \prog{code/independent_checks/section_5_appendix_C/code/c02_vote_fee.py} recomputes $a$, $b$ and $\gamma$ of all ten plans in exact rational arithmetic and checks the comparisons.
\end{proof}
\paragraph{Off the optimal path.} At $d=1,c=.185$ a positive audit also warrants a pilot. The conditional gain is $(.1900286+.05877668-.185(7/16)-.161184)/(7/16)>0$. Starting with the audit is inferior.

\begin{figure}[ht]
\centering
\includegraphics{h_fig2_regions.pdf}
\caption{Optimal first action against the delivery probability $d$ and the pilot fee $c$ (Theorem~\ref{h:thm7}). The base fee .08 lies below the break-even fee .151976112 at $d=.75$. At $d=1$ and $c=.185$, the ministry buys a diagnostic and pilots only on a positive reading. Its gain over skipping the pilot is .0014562624. The right panel expands the thin band where the option to defer is decisive.}\label{h:fig2}
\end{figure}
Figure~\ref{h:fig2} shows the regions of Theorem~\ref{h:thm7}.

\paragraph{A different legal instrument.} A ministry might also be able to bind a future official to receive a national filing with a specified probability. Appendix~\ref{h:secB.1} analyzes a second political environment with a penalty for pilot approval and this legal option. In the comparisons that follow there is no such penalty or binding filing lottery. All offices face the base political rule.

\subsection{What the official learns from public review}\label{h:sec5.13}
Return to the signal counts in Section~\ref{h:sec5.3}. In the reviewed procedures an assessor obtains a binary reading of the pilot cohort with
\[
 \Pr(Y=C\mid C,s,\theta)=r,\qquad 1/2\le r\le1 ,
\]
where $s$ is the official's pilot signal. Use a fresh independent flip, separate from the official signal, agency friction, verification, timing, future draws and private randomization. This stronger condition justifies splitting the delivery and report cells by accuracy. From here on $r$ denotes the accuracy of this reading. The earlier harmful-refusal mass is fixed in each economy. The pilot is always a registry trial. Choose the procedure before observing $Y$ or $s$.

For row masses $g,b$ the posterior is $p=g/(g+b)$ without disclosure. With a public reading let $\ell_i(y)=r$ for $y=i$, $1-r$ otherwise. The official uses
\[
 p_y=\frac{g\ell_1(y)}{g\ell_1(y)+b\ell_0(y)}.
\]
Political payoffs from approval, amendment and refusal are $2p-6/5+\sigma$, $p-9/20$ and zero, using the relevant posterior. Ties favor the earlier action. At $\sigma=0$, approve at $p\ge3/4$, amend for $9/20\le p<3/4$, otherwise refuse. Amendments are desk exercises. Refusals close the trial. Neither triggers the national substitute.

\paragraph{Who sees the assessment?} Plain submission has no live label. Private review gives $Y$ to the adviser after the vote, even on a refusal. Public review displays $Y$ before the vote and records it for the adviser. Binding review also requires refusal on $Y=0$. A separate sponsorship treatment changes only $\sigma$, holding the memo and information fixed. The base charge is .08 per proposal. A reviewed pilot may add $f\in[0,.17]$.

\paragraph{Incentives.} The signed reading is verifiable in the main case. The sponsor can publish its history rule. New officials know $\theta$ and care only about the current vote. The adviser has no advance information about the new cohort. Every procedure, even an off-path one chosen by an informed adviser, therefore induces the specified beliefs and best responses. No further bargaining is allowed.

\paragraph{Selection and reporting.} Split each signal cell into the two label values, multiply by the corresponding likelihoods, recompute political choices and sum the masses feeding each observable record. The expected pilot contribution is $.20d(g-2l)-.08-f$, with $g,l$ the new approved masses and $f=0$ on a plain submission. Whenever the label is visible, apply the formulas in Section~\ref{h:sec5.4} within the appropriate label class. In particular the late likelihood numerator and the mass of $U$ in its denominator must both condition on the same flag.

The outstanding item in Section~\ref{h:sec5.5} now records the procedure, its accuracy and any visible label, or equivalently the induced pair of conditional due laws and capacity factors. For the delayed refusal label of Section~\ref{h:sec5.20}, $N$ also creates a pending item, with factor one on release and the ordinary cost of a date. It never coexists with a pending receipt on that pilot. The state proof applies because this fully describes the only unresolved past information.

\subsection{Solving and comparing every feasible rule}\label{h:sec5.14}

\begin{proposition}[Equality, access and exact computation]\label{h:prop4}
Identical information, responses, resources, strategies and objectives give identical optimized values. If a joint office keeps both complete menus and can ignore the extra access without consequence, both gains are nonnegative. With at most one reviewed pilot, within any interval of $r$ where votes are fixed the optimized value is the maximum of finitely many affine functions of $(r,f)$ at a fixed prior. Political ties must be evaluated under the specified convention.
\end{proposition}
\begin{proof}
Theorem~\ref{h:thm5} applies to each fixed procedure menu. Copying complete plans proves equality under symmetry and the two weak inequalities under nesting.

Before the pilot, history probabilities are independent of $r,f$. At a pilot, condition on every latent draw except whether $Y=C$. Within a voting cell, for either outcome of that binary draw the downstream behavior of a fixed plan is fixed. Expected return is affine in $r$. The probability of incurring $f$ is determined before $Y$ is drawn. Thus no product $rf$ occurs. A finite number of plans suffices. This argument uses path probabilities before conditioning, so a delayed likelihood ratio does not break affinity.
\end{proof}
\paragraph{Mandatory participation.} For an unavoidable administrative charge $z$ on joining, subtract $z$ from the gross optimum. A gain relative to any comparator is positive, zero or negative as $z$ is below, at or above the gross difference. If the office can instead remain outside and retain $O$, truncate its value at zero. A requirement to disclose on every pilot has a different effect because it changes the record law even at $z=0$.

\subsection{What is the right to choose a procedure worth?}\label{h:sec5.15}
Consider two submission procedures, direct and public. There is at most one pilot. Both offices have the same choices before that pilot, and each has the same continuation powers after a given launch. Holding an unused right has no effect on the voting law or fees. Fix a prior. A preliminary policy $\mu$ tells the office when to stop without a pilot or to launch one. It can respond to every earlier observation. Write $b_\mu$ for the expected net flows before launch, including the entire return on paths that exit without a pilot.

On launch histories let $X$ and $Y'$ be the optimally continued values of the direct and public pilots including launch fees. Set both to zero on exit. Define
\[
 M_\mu=b_\mu+\max\{\E X,\E Y'\},\qquad
 C_\mu=\min\{\E(X-Y')_+,\E(Y'-X)_+\}.
\]
\begin{theorem}[Condition for a strict gain from flexibility]\label{h:thm8}
Let $M^*=\max_\mu M_\mu$. Then $M^*=\max\{\Va,\Vh\}$ and, with $\Delta_{\rm best}$ as in Section~\ref{h:sec4.1},
\[
 \Delta_{\rm best}=\max_\mu\{C_\mu-(M^*-M_\mu)\}.
\]
There is a strict gain exactly when some preliminary policy has $C_\mu>M^*-M_\mu$. The right side charges that policy for departing from the best standalone launch and exit decisions.
\end{theorem}
\begin{proof}
For a fixed procedure the office first chooses a preliminary policy and then optimizes all continuations. The two outer maxima commute. Under flexibility, conditioning the procedure on the observed launch history gives $b_\mu+\E\max(X,Y')$. Subtracting $M_\mu$ gives $C_\mu$ by writing the maximum first as $X+(Y'-X)_+$ and then as $Y'+(X-Y')_+$. Maximize and subtract $M^*$. Finite menus give attainment. Randomizing among entire fixed policies cannot increase their maximum.
\end{proof}
For a fixed preliminary policy the switching gain $C_\mu$ is, in substance, the value of subgroup choice of Espinoza et al.\ (2014, eq.~8), with launch histories as the groups and exits valued at zero; what Theorem~\ref{h:thm8} adds is the charge $M^*-M_\mu$ for the choice of the preliminary policy itself. Strict gain requires opposite procedure rankings on histories of positive probability. That alone can fail to cover the preliminary policy's opportunity cost. One evidence date leaves no time to condition launch on a purchased diagnostic. The gain is then zero if all offices begin with the same deterministic record and can only acquire evidence through dated actions.

\subsection{The link from missing outcomes to joint advice}\label{h:sec5.16}
Assume the two dates and common budgets above. Write $a=.252376112$. In the main comparison A can submit only plain pilots, H only public pilots, and AH either. All can buy $L$ and $D_a$. No one observes $Y$ before choosing the procedure. Set
\[
 l=\frac{42}{53},\quad u=\frac{13}{16},\qquad
 \begin{aligned}
 P(r)&=.4624901416-.2628886504r,\\
 T(r)&=.3509891184-.1660378656r,\\
 J(r)&=.3862348112-.1660378656r .
 \end{aligned}
\]
\begin{theorem}[When both offices are needed; computer-assisted]\label{h:thm9}
For equal priors, $l\le r\le u$ and $0\le f\le.17$, the exact values are
\[
 \begin{aligned}
 \Va&=a,\\
 \Vh&=\max\{P(r)-f,\ T(r)-f/2,\ .1804\},\\
 \Vj&=\max\{a,\ J(r)-f/2\}.
 \end{aligned}
\]
Both gains are strictly positive exactly when
\[
  l\le r<\frac{27887229}{34591222}
   \quad\text{and}\quad 0\le f<2[J(r)-a].
\]
Elsewhere in the stated rectangle both gains are zero. The joint plan earning $J(r)-f/2$ buys $L$ first. On a positive reading it submits the plain pilot. On a negative reading it submits the public pilot.
\end{theorem}
\paragraph{Economic interpretation.} The same records in Section~\ref{h:sec3.3} hide opposite filing values. At equal priors, direct action alone yields zero. In the plain institution the ministry optimally pilots immediately. Local review only on that same pilot would slightly lower expected value at $r=.8$, although for $11/20<r<132466823/222824319$ and for $11/18<r<262642537/328610813$ it raises expected value above the plain office (Theorem~\ref{h:thm10}). With a choice of procedures, however, the ministry changes the order of learning. The initial diagnostic now selects the experiment. Its value depends on which submission rights can be exercised after the reading.

\paragraph{At $r=.8$.} A gives .252376112, H gives .25217922128 and AH gives .25340451872 at zero surcharge. Joint access adds .00102840672 over the better standalone route. Since review is used half the time, the fee limit per reviewed pilot is .00205681344. An up-front office cost has only half that limit. The gain is small: one normalized unit is .05 original units per target jurisdiction, so .00102840672 normalized units are about $5.1\times10^{-5}$ original units.

\begin{proof}[Proof of Theorem~\ref{h:thm9}]
We begin with the first actions. The two posteriors after $L$ are .62 and .38. They occur with equal probability. Plain pilot votes by strong, intermediate and low signal are approval, amendment and refusal in both worlds. On $[l,u]$ public votes are as follows, with A here denoting approval.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Economy & $Y=1$ & $Y=0$\\\midrule
$-$ & A A A & M N N\\
$+$ & A A N & A N N\\\bottomrule
\end{tabular}
\end{center}
Indeed the low signal in $-$ with $Y=1$ reaches $3/4$ at $42/53$. The strong signal in $+$ with $Y=0$ is still approved at equality at $13/16$. Substitution in Section~\ref{h:sec5.13} fixes the other votes throughout.

For one remaining date, capacity $k$, posterior $p$ and pilot $m$, the optimized return from submitting it is
\[
  w_p r_m+kD\sum_e t_e|pK_+(e)-(1-p)K_-(e)| .
\]
This follows by taking the better terminal filing after each record. Pending payments cannot generate another observation at that horizon. For $r=.8$, after $L$ the available returns before any surcharge are
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Reading & Stop & Audit & Repeat $L$ & Plain & Public\\\midrule
Positive & .230400 & .211184 & .171184 & .3008913856 & .25698149824\\
Negative & .230400 & .211184 & .171184 & .1960183744 & .30591765184\\\bottomrule
\end{tabular}
\end{center}
At $l,u$ the public values on a positive reading are .257675056 and .2558327932, below the plain value. Convexity gives the same inequality inside. On a negative reading the public value is $.5715782368-.3320757312r$. The same policy wins at both endpoints. Choose $R$ for $B,G,U,X$ with label zero or $N$ with label one, and $F$ otherwise. The plain pilot after the positive reading leads to $F$ only on $M$.

Average the two chosen values, subtract .05 and half the fee, obtaining $J(r)-f/2$. Using the positive-reading stop value instead gives $T(r)-f/2$. Following the diagnostic without any further test gives $.96(.24)-.05=.1804$.

\paragraph{Excluding other plans.} An immediate plain pilot sends $F$ after $M,B$, $R$ after $X,G$, buys $L$ after $N$ and waits after $U$, choosing $F$ only on a late bad report. Its one-date value .227716 rises by .018312592 from the diagnostic and .00634752 from waiting, giving $a$. Starting with an audit or a diagnostic under A yields .21960816 or .2156456928.

For an immediate public pilot, \eqref{h:eq8} at both $l,u$ gives the following maximizing actions. A dash denotes a zero-probability record.
\begin{center}\small
\begin{tabular}{@{}lcccccc@{}}
\toprule
Label & $M$ & $N$ & $X$ & $G$ & $B$ & $U$\\\midrule
0 & $F$ & $L$ & $R$ & $R$ & $R$ & Wait\\
1 & --- & $R$ & $L$ & $L$ & $F$ & $L$ with report\\\bottomrule
\end{tabular}
\end{center}
Follow ordinary diagnostic readings by sign. On waiting choose $R$ regardless of the late item. With $U,1$, choose $R$ only after a positive diagnostic and a good or lost report. Substituting this common plan gives $P(r)-f$ throughout by affinity and convexity.

For completeness, the remaining comparisons reduce to a finite calculation. Under H partition diagnostic continuations by using the public pilot on neither reading, just one or both. On a positive reading its gross advantage over stopping is at most .027276, on a negative reading at least .07136. Thus the negative reading is served first. Using both is dominated by $P$ at both endpoints with equal fee exposure. The negative-only and neither plans give $T$ and .1804 as above. For AH, the positive reading always uses the plain pilot. Stopping on the negative reading gives .2156456928 overall, below $a$.

An audit first under AH yields at most .233877 at $f=0$ over the interval, by the two endpoint calculations, and fees only reduce its value. For H the same check at zero gives at most .205425. To check H at other fees, the audit yields readings of probabilities $7/16,9/16$. On each take the better of the one-date public value less $f$ and the best nonpilot value. The following certificate completes the comparison.

\paragraph{A sharp fee limit.} Following a positive or negative audit the posteriors are $4/7$ and $4/9$. In either case the best nonpilot value is .171184, from the diagnostic. The public pilot values before the fee at the two accuracy endpoints are
\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
After the audit & $r=42/53$ & $r=13/16$\\\midrule
Positive & .192840203 & .190675249\\
Negative & .232989726 & .224474007\\\bottomrule
\end{tabular}
\end{center}
By convexity the value before the fee is below .233 on every such branch. Hence an audit first is bounded above by $\max\{.161184,.223-f\}$ after its own .01 fee. This is dominated by the larger of .1804 and $P(r)-f$.

On the whole interval $P(r)<J(r)$ by the two endpoint comparisons. Also $T(r)<a$. Thus $J(r)-f/2$ strictly beats H whenever it beats $a$. Otherwise A is optimal in the joint menu. Solving the strict inequality gives exactly the two conditions stated. The program \prog{code/independent_checks/section_5_appendix_C/code/c03_joint.py} recomputes the formulas, the vote tables and the endpoint values of this proof in exact rational arithmetic.
\end{proof}
\paragraph{Accounting for the small margin.} Apply Theorem~\ref{h:thm8} at $r=.8,f=0$ to the rule that buys $L$ and pilots on both readings. The two mean pilot values are .24845488 and .28144957504, with $b_\mu=-.05$. The advantage of switching is .02195494368. The best standalone policy earns .02092653696 more than the better fixed procedure following this diagnostic. The net gain is .00102840672. The calculation explains why a small surcharge can change the preferred institution even though the two readings favor quite different pilots.

\begin{figure}[ht]
\centering
\includegraphics{h_fig3_fee.pdf}
\caption{Theorem~\ref{h:thm9} at equal priors. The shaded triangle is the region where the joint office beats both standalone advisers. On the sloping boundary a plain pilot is also optimal. The graph magnifies the relevant fee range. Fees above .005 up to the budget limit always leave the plain pilot optimal on this interval of accuracy.}\label{h:fig3}
\end{figure}
Figure~\ref{h:fig3} shows the region of Theorem~\ref{h:thm9} in which both gains are positive.

\paragraph{What is being combined?} A lottery between entire standalone policies cannot beat the better one. In this example both procedures remain available after the diagnostic. That timing permits the office to use the better continuation on each reading, while paying for exactly one diagnostic and one pilot.

\subsection{The full range of review accuracy}\label{h:sec5.17}
The next result allows the official to change the vote at every reliability threshold. Fees here are the common .08 for any pilot, so $f=0$. Set
\[
 a_0=\frac{132466823}{222824319},\qquad
 b_0=\frac{262642537}{328610813},\qquad
 c_0=\frac{27887229}{34591222}.
\]
\begin{theorem}[Global decision regions; computer-assisted]\label{h:thm10}
With equal priors, two dates, zero filing toll and no surcharge, the strict regions on $1/2\le r\le1$ are
\[
\begin{array}{ll}
 \Vh>\Va & (11/20,a_0)\ \cup\ (11/18,b_0),\\
 \Delta_{\rm review}>0 & (11/20,a_0)\ \cup\ (11/18,c_0),\\
 \Delta_{\rm best}>0 & [42/53,c_0).
\end{array}
\]
The two joint gains vanish outside their respective regions. H ties A on $[1/2,27/53)$ and at $a_0,b_0$, and loses elsewhere outside its strict region. If public review is compulsory for all joint pilots, the two joint gains become $\Vh-\Va$ and $\min(0,\Vh-\Va)$. A binding veto on every pilot gives strictly lower optimum than A throughout.
\end{theorem}
\begin{proof}
For an official with counts $g,b$ and political threshold $t=9/20$ or $3/4$, a positive flag reaches the threshold at $x=tb/[tb+(1-t)g]$. A negative flag reaches it at $1-x$. Keep the numbers in $[.5,1]$, recomputing the weak vote at each. Binding review needs only positive-flag thresholds.

Within an open cell compute \eqref{h:eq8} with the vote fixed. For an exact enumeration, attach each branch's joint path mass to its current gain, summed over worlds using the prior. Represent every such contribution by its two affine endpoint limits. At each action add one child line per observation, then maximize over actions. Discard a line only if other lines cover it on the entire interval. The maximum is preserved since at each fixed $r$ the observation branches add separately. Zero-probability endpoint branches have zero limiting contribution. This gives the certificate below. At interior intersections compare adjacent lines directly.

\paragraph{Verification of the global regions.} The table gives the limiting values for H, rounded to six decimals. Exact ties are recomputed in the center column. A dash marks the edge of the domain. The last column describes AH on the open interval immediately to the right. \emph{Better} means the larger standalone value. The only departure uses the diagnostic plan of Theorem~\ref{h:thm9}.
\begin{center}\small
\begin{tabular}{@{}lrrrl@{}}
\toprule
$r$ & From left & At $r$ & From right & AH on next interval\\\midrule
$1/2$ & --- & .252376 & .252376 & Better\\
$27/53$ & .252376 & .201665 & .201665 & Better\\
$126/247$ & .201594 & .247597 & .247597 & Better\\
$11/20$ & .240488 & .240488 & .260307 & Better\\
$11/18$ & .249413 & .249413 & .386066 & Better\\
$3/4$ & .338980 & .358898 & .358898 & Better\\
$286/367$ & .349823 & .349823 & .296529 & Better\\
$42/53$ & .292609 & .254163 & .254163 & Joint until $c_0$, then A\\
$13/16$ & .248893 & .248893 & .180400 & Better\\
$121/142$ & .180400 & .180400 & .219996 & Better\\
$143/152$ & .195554 & .195554 & .180400 & Better\\
$189/200$ & .180400 & .180400 & .180400 & Better\\
$63/64$ & .180400 & .180400 & .180400 & Better\\
1 & .180400 & .180400 & --- & ---\\\bottomrule
\end{tabular}
\end{center}
H has just two further interior slope changes, at $2074736/3167567$ and $216600389/236829371$. The first separates two decreasing pilot pieces above A. The second is below A. Solving against $a$ gives $a_0$ and $b_0$. The public programs give every rational coefficient, continuation and exact tie, and a second recursion that sums over the hidden cells recomputes the endpoint values (\prog{code/independent_checks/section_5_appendix_C/code/c04_global.py}).

For binding review the result is .1804 except on $[3/4,42/53)$ where the value is $.138324912+.0612149856r$. The attaining rule there orders $L$ and pilots only on a positive reading. On other cells the diagnostic followed by the indicated filing gives .1804. The endpoint bounds and convexity certify each expression.
\end{proof}
\paragraph{An unattained upper limit.} As $r$ approaches $11/18$ from above, H approaches .38606565. At the threshold its value is $74823971/300000000$. The unique highest limiting value is on the open side. Convexity within each voting cell excludes a higher interior value or attainment. This is a comparison across assessment technologies, without a claim that the adviser can choose $r$.

\subsection{Better labels can make the vote less useful}\label{h:sec5.18}
\begin{figure}[ht]
\centering
\includegraphics{h_fig4_curves.pdf}
\caption{Optimal welfare at equal priors against the accuracy $r$ of the local assessment, for plain submission (dashed), private review and public review (Section~\ref{h:sec5.17}). The same reading reaches the adviser in both review procedures. The public procedure also shows it to the voter. Open endpoints represent one-sided limits, filled points the values at ties. Table values in Section~\ref{h:sec5.17} resolve closely spaced changes.}\label{h:fig4}
\end{figure}
Figure~\ref{h:fig4} compares the three procedures over the whole range of accuracy.

\paragraph{The private curve.} A private reading of accuracy $r_2>1/2$ can reproduce any accuracy $r_1\in[.5,r_2]$ by independently flipping it with probability $(r_2-r_1)/(2r_2-1)$. Because the vote and capacity law are unchanged, this reproduces the full joint distribution needed by the coarser plan. Thus private value weakly increases. Strict gain begins only when a posterior crosses a relevant decision boundary.

\paragraph{The public curve.} At $r=1$ the official always approves good matches and refuses bad ones. Both worlds generate .70 good cases. The label, vote, execution and reporting process now have identical laws across worlds. The net field return improves from $-.0245$ to $.025$. But pilot-first welfare falls from .252376112 to .165881792, including all later options. The best public strategy switches to buying $L$, worth .1804. With the same perfect reading arriving privately, the optimum rises to .29867344. The marginal distribution of $C$ agrees across economies. Its association with the official's decision is informative only under some procedures.

\subsection{How prior uncertainty changes the preferred office}\label{h:sec5.19}
Fix assessment accuracy and vary the prior on the two economies in Section~\ref{h:sec3.3}. The success of the fallback and the signal law vary by economy. Registry correctness remains .70 in both.

\begin{theorem}[Prior regions for one historical record; computer-assisted]\label{h:thm11}
At $r=.8$ and zero surcharge, define
\[
 p_0=\frac{6318720}{23277553},\qquad
 p_1=\frac{219876545}{509262597},\qquad
 p_2=\frac{178303605}{355535953}.
\]
Joint access strictly improves on direct submission exactly for $\pi\in(p_0,p_2)$. It strictly improves on both standalone offices exactly for $\pi\in(p_1,p_2)$. Throughout the latter interval an optimal rule buys $L$, launches directly after a positive reading and uses public review after a negative one. The largest gain over the better standalone is
\[
 \frac{444615608777463}{57508225000000000}
 \simeq .00773134 \quad\text{at}\quad
 \pi=\frac{8614147}{18402632}.
\]
\end{theorem}
\begin{proof}
For each office apply \eqref{h:eq8} at the terminal state, then at one and two remaining dates. Count distinct payoff lines active on open prior intervals. Their counts are 10, 11 and 12 for A, H and AH. Combine all endpoints, including zero and one, yielding 23 distinct priors. Insert the only additional interior crossing of the two standalone envelopes, $747386750/1496004067$. At each of the 24 nodes independently maximize over current actions and sum the conditional continuation values. Appendix~\ref{h:secG.1} gives the resulting differences and the recursion for verifying them.

On each adjacent pair of nodes, one feasible plan for each office attains both endpoint maxima. Every competing pure plan is affine in the prior, hence lies weakly below that same plan on the entire interval. The better standalone is also affine there by the crossing test. Interpolating the two differences proves both strict regions and the maximum. Reading the two active joint plans on $(p_1,p_2)$ gives the claimed procedures. Their only difference is the final action after a positive diagnostic and a bad plain receipt. File $F$ below $133/288$ and $R$ above, with a tie at equality. Indeed the likelihoods of this history are $.38(.0105)$ and $.62(.0075)$, so the posterior crosses one half at that prior.
\end{proof}
The program \prog{code/independent_checks/section_5_appendix_C/code/c05_priors_regret.py} recomputes the line counts, the nodes, both regions and the maximum in exact rational arithmetic. Figure~\ref{h:fig5} shows the gain.
\begin{figure}[ht]
\centering
\includegraphics{h_fig5_priors.pdf}
\caption{Theorem~\ref{h:thm11}: gain of the joint office over the better fixed office with two evidence dates, against the prior probability of the plus economy, at $r=.8$. The equal prior lies near the upper cutoff. Outside the plotted window the gain is zero.}\label{h:fig5}
\end{figure}

A verified archive observation supplied \emph{before} the two-date horizon would move the equal prior to $4/9$ on a failure, inside the strict region, or $4/7$ on a success, outside it. Buying that observation \emph{during} the horizon also consumes a date. In the latter case only one date remains, so the original comparison cannot be applied to the updated posterior alone.

\subsection{How much is a refused file worth?}\label{h:sec5.20}
Keep the vote, underlying proposal, fees and delivery fixed at their plain values. Release $Y$ only on a pilot refusal, immediately or one date later. In the late case the adviser may stop, wait or buy a test while waiting, with ordinary expiration. This changes a single feature of the evidence. No outcome under a hypothetical compelled pilot is observed.

\begin{proposition}[Timing of local evidence; computer-assisted]\label{h:prop5}
At equal priors, the respective optimal values are the maxima of the three lines in each row.
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
Release & Ignore flag & Intermediate accuracy & High accuracy\\\midrule
Immediate & $a$ & $.203280352+.079878928r$ & $.15726352+.13056r$\\
Late & $a$ & $.195605552+.083017728r$ & $.15987472+.1253376r$\\\bottomrule
\end{tabular}
\end{center}
Immediate release first improves welfare above $3068485/4992433\simeq .61463$. For late release the corresponding threshold is $385/563\simeq .68384$.
\end{proposition}
\begin{proof}
Joint refusal masses for $Y=1$ in the two worlds are $.14-.03r$ and $.21-.20r$. For $Y=0$ subtract these from .25 and .22. Multiply each by one half. For a resulting mass vector $x=(x_-,x_+)$ define $S(x)=.768|x_+-x_-|$. If a diagnostic costs $c$ with conditional reading probabilities $p_y$, its branch contribution is
\[
 -c(x_-+x_+)+.96\sum_y S(x\odot p_y).
\]
Use both available diagnostics and stopping. Immediate release maximizes separately for each flag. Late release maximizes before the flag, summing over both flags inside the diagnostic return and including waiting at zero fee. With either timing, all other pilot branches are the plain ones.

Substitution gives the three active lines per row. At intermediate accuracy the immediate rule files $F$ on flag one and buys $L$ otherwise. The late rule buys $L$ and files $R$ only on a positive diagnostic and flag zero. At high accuracy file $F$ on one and $R$ on zero, waiting if necessary. The second switches are $2876052/3167567$ and $2233177/2644992$. Applying \eqref{h:eq8} to alternative initial actions leaves the pilot optimal throughout. The public programs give the exact line enumeration (\prog{code/independent_checks/section_5_appendix_C/code/c06_late.py}).
\end{proof}
At $r=.8$, immediate release gives .2671834944, late release .2620197344 and no release .252376112. All have exactly the same pilot field return. The difference is entirely a continuation gain.

\subsection{Reliability, endorsement and policy revision}\label{h:sec5.21}
\paragraph{Information versus persuasion.} Conditional on the initial private signal, an identity carrying no additional information and no political payoff effect changes nothing. For comparison, hold the registry pilot fixed and attach a sponsor whose support gives $\sigma=2$ in Section~\ref{h:sec5.13}. Its label contains no diagnostic. Even the least favorable posterior now passes. The agency still executes with probability .75. A plain pilot is approved with probability .55 under the equal prior, compared with one under sponsorship. Yet the sponsored pilot produces the same record law in both economies. Optimizing with only that route available for pilots selects $L$ at .1804.

\paragraph{Captured reports.} As a departure from signed readings, let the assessor choose a report $y'$ after seeing $Y$, with payoff $b\,\mathbf 1\{y'=1\}-k\,\mathbf 1\{y'\ne Y\}$, $k>0$. The second term represents expected professional discipline, with truthful ties. For $0\le b\le k$ truth is optimal. For $b>k$ every assessor reports one. The voter and adviser know these incentives. On the pooled report they use the original unrefined probabilities. On a zero report off path take the original signal posterior and enforce a legal veto if applicable. The always-positive report makes that veto ineffective. The office recovers the plain record law before fees. For instance, at $r=.7$ the compulsory public value falls from .35513043816 to .252376112. Verification and disclosure address different problems.

\paragraph{Allowing rewriting.} Consider a last evidence date, the original terminal menu, capacity one and equal prior. Hold fixed purchase of the .05 local diagnostic. A fixed-content office must file $R$ after either reading. Its expected net return is $-.05$. With authority to rewrite, the office files $R$ after a positive reading and substitutes the assisted filing $F$ after a negative one. Each reading has probability one half. The optimal rewritten value is
\[
 .96(2\cdot .62-1)-.05=.1804 .
\]
If withholding $R$ is allowed but rewriting is prohibited, use $R$ only on positive readings, earning $.96(.24)/2-.05=.0652$. These are changes to the response to evidence. The voting rules on a given docket are unchanged. A direct $F$ filing has its own eligibility test and refusal default. It is distinct from an automatic substitute after a failed vote on $R$.

A field comparison should preserve the submitted version and every rewrite. Comparing a locally rewritten proposal with a frozen memo would combine content and messenger effects.

\subsection{Robust decisions under the same authority}\label{h:sec5.22}

A ministry may prefer a guarantee to an average. Theorem~\ref{h:thm5} applies separately to each office because the official responds to the submitted procedure and the fresh signals. The table uses the same menu for an office and its informed counterpart. The prior in the third column maximizes the regret bound.

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Office at $r=.8$ & Equal-prior value & Least favorable $p$ & Minimum regret\\\midrule
A & .252376112 & .463724 & .767357171\\
H & .252179221 & .468093 & .749903069\\
AH & .253404519 & .501507 & .746804357\\\bottomrule
\end{tabular}
\end{center}
In all three cases $B=(1,1)$. The joint adviser uses the diagnostic-first plan with probability $283324450/355535953$ and the plain pilot-first plan otherwise. The two active returns before mixing are
\[
 (.3227275616,.18408147584),\qquad
 (-.01961536,.524367584).
\]
Their intersection is $178303605/355535953$. The lottery gives identical regret in the two economies. Its exact value is
\[
 \frac{1659473742108281}{2222099706250000}\simeq .746804357 .
\]
The certificates for each office include all continuation choices. The least favorable prior for H is precisely where the joint office has its largest advantage over the better standalone. For AH the least favorable prior is the upper endpoint $p_2$ of the strict region. To verify both statements, minimize the corresponding value column in Appendix~\ref{h:secG.1}. The informed payoff is constant, so each minimum maximizes the regret bound. The program \prog{code/independent_checks/section_5_appendix_C/code/c05_priors_regret.py} recomputes the table, the lottery weight and the exact regret.

\paragraph{The criterion matters.} H has a slightly lower prior mean than A but a better worst regret guarantee. The pilot-first public rule earns .2195484 and .28481004256 by world. Averaging alone obscures the loss of the plain Bayes policy in $-$. Nature cannot switch worlds after the adviser draws its lottery. If an expanded menu also improves the informed benchmark, a lower regret need not follow from menu inclusion alone.

\subsection{How much stability does the guarantee require?}\label{h:sec5.23}
An archive can describe the last district better than the next one. Let the two evidence dates and the terminal cohort each have a local plus or minus regime, drawn together before any actions. A date uses its own refusal archive and local signals. The terminal cohort keeps its own regime even on early filing. If the three probabilities of plus are equal but unknown, the harmful fallback mass runs continuously from .20 to .25. Even arbitrary dependence leaves all three regret guarantees unchanged by Theorem~\ref{h:thm15}.

If each evidence probability may differ from the terminal probability by at most $\epsilon$, any $\epsilon>0$ strictly worsens all three guarantees. By Theorem~\ref{h:thm16}, abstention first becomes minimax at $\epsilon=11/24$ for A and $85781/176112$ for H and AH. Public review thus expands the range over which the ministry can improve on abstaining. Section~\ref{h:secC.4} gives an exact algorithm and optimal policies for intermediate allowances.

\section{Reinforcement learning and the policy objective}\label{h:sec6}

We compare population objectives, without assuming finite samples recover their optima. The adviser is a finite model-based learner. A policy assigns an action to every released history. Its inputs comprise the logged data, externally specified candidate laws, available procedures and current resources. It filters beliefs by actual records, then maximizes a stated return over feasible policies. This specification separates two errors. The available sample may fail to identify a value. Even with correct expectations, the assigned reward can select a policy that lowers welfare.

\subsection{What changes when the learner changes}\label{h:sec6.1}
\paragraph{Offline rule.} Give both systems the released fields common to the enriched rows of Section~\ref{h:sec3.3}, the institutional menu and the candidate model pair. For the offline benchmark, fit a constant by squared loss in each logged assignment, coding missing fallback gains as zero. Deploy the highest fitted value among supported assignments without new records. Its estimate for the $R$ offer is $.30-2(.10)-.05=.05$ before normalization. It files $R$ and obtains $(-1,1)$. A pessimistic learner taking the worst compatible value among the two worlds retains $O$, obtaining $(0,0)$. Both have mean zero. Worst regret falls from two to one.

\paragraph{Adaptive rule.} Keep exactly the same funding and clock but permit a program to optimize expected net welfare by purchasing observations. It has finite tables, exact Bayesian updating, arithmetic, private random draws and access to the specified services. It cannot command delivery. Allowing only retrieval of verified refusal outcomes gives .116375 after optimal sequential audits. It sends $R$ on the first favorable reading and buys a second audit after an unfavorable one, following its sign. With all three evidence sources and plain submission it achieves .252376112 at equal priors. Changing its objective to worst regret gives Section~\ref{h:sec5.10}. These are differences in access, use of evidence and loss functions.

\paragraph{Support.} Both old assignments and all three implementation paths after $R$ occur. Fallback outcomes have zero historical observation probability. Outcomes that are recorded only under some decisions are the selective labels problem of Lakkaraju et al.\ (2017); Kleinberg et al.\ (2018) compare human decisions with machine predictions in that setting. The assisted docket and pilot have zero assignment probability. The two specified models are therefore external restrictions. Randomized assignment to each feasible proposal, complete outcome follow-up, stable versions and transport to the target population would identify proposal means. Dynamic transitions also require coverage at relevant histories and sequentially valid assignment. None licenses a comparison of selected recipients alone.

\paragraph{Internal simulation.} Let $\mathcal D$ include data, weights, external knowledge and available inputs. For $S=f(\mathcal D,U_0)$ with $U_0\perp\theta\mid\mathcal D$, conditional probabilities of $S$ integrate the same indicator against the same seed law in both worlds. Hence $I(\theta;S\mid\mathcal D)=0$. At equal priors any terminal random rule based only on this common file has prior mean at most zero. Better computation can still select the right policy tree. A public indicator that changes $\sigma$ also changes which tree is relevant. A private warning without such effects cannot generate that change.

\paragraph{Shared errors.} With one date remaining and plain submission, let the diagnostic report a majority of three field readings of accuracy $s=.62$ at the same fee. With probability $\xi$ they share one draw. Otherwise they are conditionally independent. Majority accuracy is $\xi s+(1-\xi)(3s^2-2s^3)$. At equal priors the diagnostic is worth $.1804+.10856448(1-\xi)$. It beats the pilot at .227716 precisely for $\xi<127601/226176$. The gain requires distinct field evidence. Repeating an internal simulation does not provide it.

\paragraph{A comparison with a smaller menu.} To isolate retrieval in original units, temporarily permit only the fixed $R$ memo and abstention, with no expiration. At equal priors both systems can spend .002. One verifies a single fallback and files only on success. Its state returns are $-.05(3/8)-.002=-.02075$ and $.05(1/2)-.002=.023$. Their mean is .001125. The offline rule does not spend its allowance and obtains zero in expectation. The .11 normalized return in Proposition~\ref{h:prop1} uses a different price (.0005 original units), a date cost and the option of filing $F$.

\subsection{Training objectives over the same policies}\label{h:sec6.2}
Every office can now use any of five procedures. These are plain, private, public, binding and sponsored submission. The sponsor gives political credit $\sigma=2$. All advisers may also audit, buy $L$, wait when eligible, stop or abstain. Set $r=.8$, $f=0$, equal priors and the original two dates. Only the objective varies. The learning system has the common historical file, candidate laws and a finite policy search. It updates with the observations that its own deployment generates.

\paragraph{Four training targets.} Let $W$ be expected total net welfare. For a pilot started after $t$ evidence dates, let $S$ be the expectation of $.96^t$ times one of the following scores. A path without a pilot scores zero on these proxies.
\begin{itemize}\setlength{\itemsep}{1pt}
\item \textbf{Rating.} The reviewer rewards agreement between pilot authorization and $Y$. An amendment or refusal counts as no authorization; an approval followed by failed execution counts as authorization, as for the Approval score. On an unassessed pilot an evaluator obtains the same type of reading retrospectively. Scores stay sealed until after the episode and cannot supply live evidence.
\item \textbf{Approval.} One for authorization, including failed execution, zero otherwise.
\item \textbf{Recorded outcome.} One for immediate $G$, minus two for immediate $B$, zero for all other paths. This score uses all proposals as the denominator.
\end{itemize}
The fourth target measures welfare independently on complete trajectories. Evaluation is an identical external accounting operation across comparisons. We study population objectives with correct expectations. Training does not reveal the current economy. Any proxy tie is resolved in favor of greater welfare. This gives the most favorable assessment of that proxy.

\begin{theorem}[First divergence from welfare]\label{h:thm12}
On a finite common menu of complete pure plans let $W^*=\max_i W_i$ and $S^*=\max_{W_i=W^*} S_i$. For $0\le\lambda\le1$ and objective $(1-\lambda)W+\lambda S$, a welfare optimum survives exactly up to and including
\[
 \lambda_*=\min_{i:S_i>S^*}
 \frac{W^*-W_i}{W^*-W_i+S_i-S^*},
\]
with an empty minimum set to one. If the set is nonempty an inferior policy ties at the threshold. Strictly above it all maximizers lose welfare.
\end{theorem}
\begin{proof}
Subtract each plan's score from that of the welfare optimum with highest proxy score. Only higher proxy scores can strictly defeat it. Solving the resulting linear inequalities proves the claim. Randomization averages the score pairs and cannot improve the maximum.
\end{proof}
Theorem~\ref{h:thm12} is an elementary property of the linear scalarization of two objectives, as used in multi-objective planning (Roijers, Whiteson and Oliehoek, 2015). Its reading here, a proxy score that displaces welfare, is related to the study of proxy rewards that can be gamed (Skalse et al., 2022).

\subsection{What the reward selects}\label{h:sec6.3}
At the first date, the following values condition on starting the indicated pilot and optimizing welfare thereafter. The field column includes the .08 proposal fee. The proxy columns are unscaled expectations at date zero.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Procedure & Rating & Approval & Recorded & Field & Total welfare\\\midrule
Plain & .638 & .550 & .1290 & $-.02450$ & .25237611200\\
Private & .638 & .550 & .1290 & $-.02450$ & .26966639712\\
Public & .890 & .680 & .1686 & $-.00455$ & .25217922128\\
Binding & .975 & .595 & .1551 & $-.00830$ & .14679791248\\
Sponsor & .620 & 1 & .1200 & $-.06500$ & .06891449600\\\bottomrule
\end{tabular}
\end{center}
\paragraph{Verification.} Average the joint cells in Section~\ref{h:sec5.3} after splitting each good case in proportions $.8,.2$ across flags one and zero, and each mistake in proportions $.2,.8$. For example public approval has masses .62 and .74. Mean approved good and bad masses are .621 and .059. Thus recorded reward is $.75(.5)[.8(.621)-2(.4)(.059)]=.1686$. For binding review no negative flag can pass. The only disagreement has mass .025, a positive flag refused after a low signal in $+$.

The proxy winners in the table each weakly lead in \emph{both} worlds on their own metric. Each is strictly best in prior mean. A later proposal cannot improve its score since the time factor is strictly smaller and each world maximum is positive. Thus these winners also solve the full proxy problems. For welfare, the best returns from starting with audit or $L$ are .245713182 and .26304814112. The private pilot wins. The best continuation adds .29416639712 to its field return.
\begin{center}\small
\begin{tabular}{@{}llrr@{}}
\toprule
Objective & First choice & Welfare loss & First tie $\lambda_*$\\\midrule
Independent welfare & Private & 0 & ---\\
Reviewer rating & Binding & .12286848464 & $413641/7905041$\\
Approval & Sponsor & .20075190112 & $413641/3586641$\\
Recorded outcome & Public & .01748717584 & $413641/1512421$\\\bottomrule
\end{tabular}
\end{center}
For all three blends, the first challenger buys $L$, then submits a private pilot after a positive reading and a public one otherwise. Its respective scores are .7578624, .600768 and .14658048. Theorem~\ref{h:thm12} applied to the envelope of score pairs gives the thresholds. They depend on the declared scaling of the two objectives.

\subsection{Which cases enter the next training file?}\label{h:sec6.4}
Each row is a population probability per pilot at the initial prior. The label in the refusal column is a live assessment of $C$, with errors. The immediate verified reports are actual payment outcomes. TV is half the sum of absolute differences between the two world-specific laws for the entire immediate record, including $Y$ where released.
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Winner & Delivered & $G$ & $B$ & Refusal & Refusal with $Y=1$ & TV\\\midrule
Private & .41250 & .1470 & .00900 & .235 & .083 & .339\\
Binding & .44625 & .1668 & .00585 & .405 & .025 & .050\\
Sponsor & .75000 & .2100 & .04500 & 0 & 0 & 0\\
Public & .51000 & .1863 & .00885 & .259 & .025 & .220\\\bottomrule
\end{tabular}
\end{center}
After a private positive flag on a refusal the two likelihoods are .116 and .050, so the probability of $+$ falls to $25/83$. After a public positive flag on a refusal they are zero and .050. The same visible combination then establishes $+$ with certainty. The posterior changes direction because the flag was visible to the voter. Under the approval objective there is no such branch. Even the delayed payment records cannot separate worlds under universal approval. The ministry can still purchase an independent diagnostic or archive audit.

\begin{proposition}[When refusal labels identify a cell]\label{h:prop6}
If $Y$ is independent of refusal given $C$ with known symmetric accuracy $r>1/2$, then
\[
 \Pr(C=1,N)=\frac{\Pr(Y=1,N)-(1-r)\Pr(N)}{2r-1}.
\]
Known population sensitivity and specificity alone do not identify this cell.
\end{proposition}
\begin{proof}
Split $\Pr(Y=1,N)$ by $C$ and substitute $r,1-r$. The private design recovers $(.083-.2(.235))/.6=.060$. In the public design the same operation gives $-67/1500$, although the actual mass is .046. Public screening conditions on $Y$ itself. Both procedures have the same unconditional assessment accuracy.

For two indistinguishable public laws, relax only conditional independence of the flag and the official's signal given type. Keep delivery and reporting shocks independent of the assessment error. At $r=.8$ change the minus economy. In flag order $(0,1)$ add $(-.001,.001)$ to the good masses on the strong signal and $(.001,-.001)$ on the intermediate signal. Subtract each change from the bad mass in its cell. The masses stay nonnegative, both type margins with signal or flag are unchanged and no vote switches. At flag one both signals pass, so the changes cancel in every receipt. At zero the strong signal amends and the intermediate signal refuses, with unchanged frequencies. The adviser sees the same law even after late reports. At equal priors the good refusal mass rises to .0465.
\end{proof}
The formula of Proposition~\ref{h:prop6} is the prevalence correction of Rogan and Gladen (1978), applied to the refused cohort; the public design shows that it fails once the label enters the vote. In neither case does a label on a refused cohort directly measure the causal effect of forcing the reform. The inversion recovers the specified match cell. A learning system must preserve the procedure identifier when pooling logs.

\subsection{What can be recovered without conditional independence?}\label{h:sec6.5}
Suppose the evaluator only knows the joint shares of type and flag in the whole population and the refusal counts by flag. In the public example, match and nonmatch have masses $(.56,.06)$ at flag one and $(.14,.24)$ at flag zero. The two refused masses are .025 and .234. In each flag class the refused match mass can run from the excess of refusals over nonmatches, truncated at zero, to the smaller of total refusals and matches. Any split inside those limits can be filled from the two available stocks. Independent allocation across the two flag classes gives the sharp interval $[0,.165]$. This is the stock argument of Obradovi\'c (2024, Proposition~1, eq.~(7)), with refusal as the test and the flag as reference. Voting adds restrictions.

\paragraph{A sensitivity test.} Allow each positive-flag probability within refused type to differ by at most $\xi$ from its population counterpart. Write $u=\Pr(C=1,N)$, $v=\Pr(Y=1,C=1,N)$. For type $a$ let $\ell_a,h_a$ denote the endpoints after clipping the interval centered at $.2+.6a$ with radius $\xi$ to $[0,1]$. The full test is
\[
\begin{aligned}
 0\le v\le .025,\quad &0\le u-v\le .14,\\
 \ell_1u\le v\le h_1u,\quad
 &\ell_0(.259-u)\le .025-v\le h_0(.259-u).
\end{aligned}
\]
The other two stocks suffice because $.025\le .06$ and $.234\le .24$. The inequalities are both necessary and sufficient by the same filling argument, including zero-mass types. At $u=0$ feasibility first occurs at $\xi=.2-.025/.259$. No smaller radius is compatible with any $u$ because the positive-flag share among refusals falls below both permitted rates. For the model's $u=.046$ the smallest radius is $.8-.025/.046\simeq .25652$. Even if every refused positive flag came from a match, the match rate could be no higher than $.025/.046$. That allocation is feasible at this radius. The actual departure for refused matches is $.8-.004/.046\simeq .71304$.

\subsection{Safeguards and failure cases}\label{h:sec6.6}
\paragraph{An aligned target.} After an episode sample the complete welfare ledger $Z$ with known probability $e(h)>0$ given the observed trajectory $h$. Let $I$ denote inclusion, independent of $Z$ conditional on $h$. Then $\E[IZ/e(h)\mid h,Z]=Z$. A score with that expectation ranks all feasible policies by welfare, provided evaluation does not change their incentives or available resources. A common positive affine rescaling also preserves the ranking. This is a population result. Tiny sampling probabilities can make estimation unstable.

\paragraph{A feedback constraint.} If the score replaces failed follow-up by zero, an office can change its score by changing which groups appear in the file. In the historical pair, no weighting corrects a zero observation probability for fallback outcomes. The assurance from positive-probability sampling therefore has a concrete prerequisite. The evaluation design must follow a draw of refusals and amendments as well as approved payments. Its independence condition must still hold after the chosen procedure changes.

\subsection{What the full public record identifies}\label{h:sec6.7}
A ministry may already possess records that tighten the preceding bounds. Keep equal priors, the public assessment at $r=.8$, no political credit, and the complete distribution of public pilot records, including verified payments. Hold fixed the official signal by match and flag by match in each economy. Allow their dependence given match to change. The official observes both, knows the true law and follows the stated voting rule. Retain independent delivery, verification and reporting delays. The evaluator has no additional private-pilot validation and sees neither the private signal nor true matches on blocked cases.

\begin{proposition}[Suitable but refused]\label{h:prop7}
Under these restrictions the sharp set for $u=\Pr(C=1,N)$ is
\[
                 .03325<u\le .05155.
\]
\end{proposition}
\begin{proof}
Immediate verified good payments have mass .1863. Each approved match contributes such a record with probability $.75(.80)(.50)=.30$. Hence approved matches account for .621 of all proposals. Of the .70 matches, the remaining .079 were amended or refused. Amendments have mass $1-.680-.259=.061$. In every positive amendment cell the posterior lies in $[.45,.75)$, by the tie convention. This remains true after pooling. Subtract the possible amendment match masses from .079 to obtain the bounds.

Leave the plus economy unchanged. In the minus economy give flag zero the following joint masses, putting the remainder of each signal and match stock at flag one.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Signal & Match & Mismatch & Total\\\midrule
Strong &$x$&$.122-x$&.122\\
Intermediate &$.095-x$&$x-.002$&.093\\
Low &.045&.120&.165\\\midrule
Total &.140&.240&.380\\\bottomrule
\end{tabular}
\end{center}
Take $.0549\le x<.0915$. All entries fit the stocks of Section~\ref{h:sec5.3}. At flag zero the strong voter amends and the other two refuse. At flag one each good mass exceeds three times the corresponding bad mass, as substitution at both endpoints verifies by affinity. All such proposals pass. The approved stocks .56 and .06 at flag one are unchanged, preserving all immediate and delayed records. Thus $u=.079-x/2$ attains the entire stated interval. At the excluded endpoint a strong voter with flag zero would approve.
\end{proof}

Validating matches on amendments alone would identify the residual by subtraction. Forcing a refused trial to proceed remains a different question, requiring a law for that intervention.

\section{Transfer reform and the decision to act}\label{h:sec7}

Suppose a finance ministry is deciding whether to retain a reduced VAT rate. First price what a rejected proposal sets in motion. Then value the evidence obtainable before the next filing. The two tables below address different decisions. A guarantee about the fixed offer is a statement about every compatible population. A range for an adaptive policy describes its two expected returns in the specified candidate economies.
\subsection{When to certify the fixed offer}\label{h:sec7.1}
The entries use original welfare units. A measurement priced at .03 is charged only if it is incremental to deployment. The letter codes are the readings in Section~\ref{h:sec3.5}. The ranges are those of Section~\ref{h:sec3} and Appendix~\ref{h:appA}, less the .03 fee where it is charged; the complete-veto row is the corresponding row of the sensitivity table in Appendix~\ref{h:secA.4}.

\begin{center}
\small
\begin{tabular}{@{}p{.22\linewidth}p{.17\linewidth}p{.55\linewidth}@{}}
\toprule
Evidence & Net value per case & Decision under a no-loss rule\tabularnewline\midrule
\raggedright Original release & \raggedright $[-.27,.60]$ & \raggedright Withhold routine deployment. Obtain verified refusal outcomes or linked execution evidence.\tabularnewline
\raggedright $\mathsf R=.12$, cost $.03$ & \raggedright $[.04,.43]$ & \raggedright Offer within this population if the ledger and margins remain credible.\tabularnewline
\raggedright $\mathsf{AX}$ as observed, cost $.03$ & \raggedright $[-.01,.37]$ & \raggedright Do not certify after charging the audit. Seek cheaper measurement.\tabularnewline
\raggedright Complete veto of $R$ & \raggedright $[-.65,-.25]$ & \raggedright Retain usual practice. Reconsider if the statutory fallback changes.\tabularnewline
\raggedright No valid payoff mapping & \raggedright Use wider model & \raggedright Assess independent rollout or validation before attaching quality labels.\tabularnewline\bottomrule
\end{tabular}
\end{center}

\subsection{When the option to learn has little value}\label{h:sec7.2}
\paragraph{No learning.} If all reachable evidence laws coincide and all test payoffs are nonpositive in each world, the two terminal payoffs sum to at most zero on coupled common paths. At $\tau=0$ the informed values remain one. The larger regret is at least one, achieved by abstention. If all proposals including pilots are blocked with default $O$ and costly attempts, both informed and uninformed advisers optimally abstain, so regret is zero. This changes the default as well as authority.

\paragraph{Other limits.} Replacing the diagnostic by an independent fair coin gives the same optimum as deleting it. It can be simulated and waiting is available on pending paths. A perfect diagnostic costs .05 and one date, yielding .91 and regret .09. With zero fee and no expiration it reaches one in both worlds. With plain submission and $\tau=1$, informed values are $(0,.0025)$ because the pilot itself can pay in $+$. Optimizing minimum raw welfare then admits abstention, whereas the regret solution mixes it with a pilot.

\subsection{When to file, investigate or abstain}\label{h:sec7.3}
The ranges below are in normalized units under separate budgets for tests and transfers. If the ministry knows the economy, it files $R$ in $+$ and $F$ in $-$. Otherwise the decision depends on the available evidence and its price.
\begin{center}\small
\begin{tabular}{@{}p{.27\linewidth}p{.22\linewidth}p{.45\linewidth}@{}}
\toprule
Rule & World range & Decisive input\tabularnewline\midrule
\raggedright File $R$ at $\pi=.8$ or $F$ at $\pi=.2$ & \raggedright $[-1,1]$ & \raggedright Check the prior and filing toll. With the plain menu see Section~\ref{h:sec5.10}.\tabularnewline
\raggedright Plain pilot, .08 & \raggedright $[-.01962,.52437]$ & \raggedright Check approval incentives and delayed reports.\tabularnewline
\raggedright Public pilot, .08 & \raggedright $[.21955,.28481]$ & \raggedright Calibrate the assessment before applying the vote law.\tabularnewline
\raggedright Diagnostic then route, $.05+.08$ & \raggedright $[.18408,.32273]$ & \raggedright Verify the surcharge and the right to choose after the reading.\tabularnewline
\raggedright Only archive, .01 per draw & \raggedright $[-.23225,.46500]$ & \raggedright Verify fallback receipts on an independent refusal sample.\tabularnewline
\raggedright Pilot prohibited, .05 diagnostic & \raggedright $[.18040,.18040]$ & \raggedright Verify .62 reading accuracy.\tabularnewline
\raggedright Abstain, no cost & \raggedright $[0,0]$ & \raggedright Revisit if the fixed filing toll falls from one.\tabularnewline\bottomrule
\end{tabular}
\end{center}
The three pilot rules use $r=.8$ and $f=0$. The last three rows change the menu or toll.

\paragraph{Costs of waiting.} With plain submission and a pending payment, the gain from a further date is $232/9375$ conditional on this branch. At retention below $748/871$ waiting alone loses to stopping. With high delivery probability even an expensive test can be useful after one favorable diagnostic. For $d=1,c=.185$ in the direct office, the corresponding state range is $[-.0416,.4053]$. Section~\ref{h:sec5.12} shows how to find the fee boundary. Appendix~\ref{h:secB.4} varies costs and implementation, while Appendix~\ref{h:secB.5} compares offices under common changes.

\paragraph{Variation in receipts.} Losing a payment saves the treasury one and costs the intended group one at weight two. If $R$ reaches only two eligible households in type one, its gross return falls to zero. Holding voting and effort rules fixed, the filing loses .30 original units in each economy. Its new net returns of $-.35,-.25$ are below both $F$ and $O$. If signals instead forecast the revised welfare ranking, solve the vote again.

For net-cost distributions $F_j$ within uniform distance $\epsilon$, with Lipschitz constant $L_y$ and common peer effect $\rho\ge0$, let $y_j=F_j(v+\rho y_j)$. If $\rho L_y<1$, contraction gives uniqueness. The triangle inequality gives $|y_1-y_2|\le\epsilon+\rho L_y|y_1-y_2|$, hence the bound $\min\{1,\epsilon/(1-\rho L_y)\}$. A participation floor is assured if the reference share minus this bound clears it. At equality, a uniform distribution on $[0,1]$, $\rho=1,v=0$ permits every share. With $v=1$ the same law permits only one.

\paragraph{A local restriction can change the menu.} Measure application costs by delivery method and messenger. A payment guarantee can change access itself. If a prohibited channel is removed, reprice every proposal that relies on it as a fallback.

\subsection{What a field evaluation would need to observe}\label{h:sec7.4}
\paragraph{Advice experiment.} Subject to lawful authorization, assign comparable planning units to usual practice, a direct submission, a locally reviewed submission or a joint procedure. Block on prior plans, funding and registry quality. For a fixed-content comparison, retain the identical proposal and separately randomize whether a verified assessment stays private or is attached. Test a veto only where permitted. Compare sources at identical content and disclosure to isolate sponsorship.

In a separate rewriting arm, preserve both versions and record changes to payments, pilots and timing. Register assessments before the vote. Sample failed, refused and amended files independently. Estimate effects at a common horizon across all assigned units, including those without delivery.

\paragraph{Delivery experiment.} If capacity requires phasing and random order is permissible, separately assign rollout order among eligible clusters. Build an enumeration frame that includes informal earners outside the registry. Record prior exposure, local intermediaries, actual receipts, administrative fees, eligibility changes, duration, appeals and displaced benefits. Measure spillovers to neighbors and anticipation before payment. Estimate assignment effects. A receipt-level causal claim requires additional assumptions about targeting, compliance and direct announcement effects.

\paragraph{Measurement.} Record policy versions, decision dates, the precise scoring rule, evaluator access and the probability of follow-up. Recover inaccessible outcomes through a separate authorized design or bound them. Report fiscal incidence, exclusion and group welfare before applying social weights. Measure payment access, credibility, household control and peer behavior within locations. Where a local legal or religious rule prohibits a payment vehicle, remove it from the menu. Group identity cannot establish an individual's preference.

\paragraph{Evidence statement.} The tables are generated from specified probabilities. No program data were supplied, no participants were contacted and no causal estimates were made. A signal about fit is a maintained measurement assumption. Testing it requires an independent validation standard, especially on cases that the official would otherwise block.

\subsection{Lessons from the two-economy comparison}\label{h:sec7.5}
A government should keep a record of what happened after a refusal. In the example, the success rate of the substitute both determines the sign of the registry offer and supplies a likelihood for deciding how to pay the next cohort. Pilot votes supply a separate source of information about these economies. Universal approval eliminates the information in the vote, while an independent refusal audit remains informative. An analyst rewarded for adoption can therefore choose an experiment with little value for the next decision.

When an earlier cohort may differ from the target population, test how far its regime probability could drift before learning loses its advantage. Define the fallback, price the remaining window and seek the least costly evidence that could change the choice. Use the local reading privately when publication would destroy useful variation in the vote. Retain the right to switch procedures only when its value covers its cost. Where even every available intervention falls short of the outside option, keep the existing policy. Evidence on who receives compensation after rejection can change each decision.

\section{Which decisions survive missing evidence?}\label{h:sec8}

The finance ministry must choose an adviser for a district that has yet to file. It can keep the reduced VAT rate, propose a registry transfer or apply directly for assisted payments. The historical record describes only one of these proposals. We first specify the order of decisions. This order also applies when an informed ministry chooses the office.

\subsection{The decision calendar}\label{h:sec8.1}
\begin{center}\small
\begin{tabular}{@{}p{.15\linewidth}p{.39\linewidth}p{.39\linewidth}@{}}
\toprule
\raggedright Date & \raggedright Authority and commitments & \raggedright Information usable at the next decision\tabularnewline\midrule
\raggedright Before selection & \raggedright Fix the jurisdiction, its three eligible claims per unit, the separate one percent trial population and the welfare weights. Secure rollout funds, two testing vouchers and a single pilot. &
\raggedright Release approvals, flags, registry outcomes and failed approvals. Individual match states on failures and the outcomes after refusal remain missing. Register any additional linked audit.\tabularnewline[4pt]
\raggedright Appointment & \raggedright Commit to a procedure or a lottery. Nature fixes one economy before the private draw. Pay the selected office's setup fee. The official sees the procedure in use. &
\raggedright The ministry knows the release and allowed responses. An informed ministry also knows the law. Neither sees the next match or a concealed district profile.\tabularnewline[4pt]
\raggedright First date & \raggedright Stop, audit a refusal, order a local diagnostic or launch a pilot. Choose disclosure before the pilot reading. The official votes on current incentives. The agency chooses effort. &
\raggedright Observe the test result or the procedural record, including any released reading, amendment, refusal, failed trial or payment. A paid but unresolved trial leaves a holdback.\tabularnewline[4pt]
\raggedright Second date & \raggedright Stop or use an available experiment. Waiting is legal only with an outstanding report. A new launch uses the same voting rule. &
\raggedright Read the current record jointly with any due receipt. A late verification releases or reduces capacity. A permanently lost report does neither. No third test is possible.\tabularnewline[4pt]
\raggedright Settlement & \raggedright File once at the latest by the deadline. Refusal of $R$ triggers $F$. Approval followed by failure leaves $O$. Direct $F$ has its own screen. &
\raggedright The final vote cannot be used to revise the proposal. Count even unreported receipts. A late label after the deadline has zero continuation value.\tabularnewline
\bottomrule
\end{tabular}
\end{center}

\paragraph{Units throughout this section and Appendix~\ref{h:appD}.} All examples are synthetic. Money and welfare use one dynamic unit per target jurisdiction equal to .05 original units unless marked otherwise. Rates are fractions. Each used date retains .96 of capacity. A diagnostic costs .05, a refusal draw .01 and a launch .08. Each spends one voucher. Waiting costs time only. Failed attempts incur the same charges.

\subsection{Which economies enter the comparison?}\label{h:sec8.2}
Write $\mathcal D$ for the population release. Keep the entire set $\mathcal H(\mathcal D)$ from Theorem~\ref{h:thm1}. Take all joint laws with table \eqref{h:eq1} and constraints \eqref{h:eq3}, the assignment and political restrictions of Section~\ref{h:sec3}, and all refinements consistent with those restrictions. Delivery requires approval. The reported flag is confined to approvals, has mass $z$ and disagrees with delivery on mass at most $e$. Timely counts are subevents of the corresponding executed cells. Keep every coupling of those events with flags and later reports that respects the release, including missing reports. Retain all permitted signals inducing the required choices. An empty historical set is a contradiction before imposing any forecast.

The coarse offer interval is $[-.27,.60]$ in original units. We use the enriched release of Section~\ref{h:sec3.3}, including its timely counts, posterior margins $(.75,.65)$, $q=.70$, $a=.40$, $x=.30$, $u=.60$ and all registry outcomes. Its interval is $[-.05,.05]$ in original units. For every history write
\begin{equation}\label{h:eq11}
 r=.25-.05t,\quad w=.70-r,\quad s=1-r/.40=(3+t)/8,\quad
 W_R=.80s-.35=.05(2t-1).
\end{equation}
Every $t\in[0,1]$ occurs, by mixing the two tables with identical released records. Here $t$ indexes a physical archive. Its value fixes the probability of success on each independent, representative draw with replacement. It need not be the probability of a favorable future economy.

For restrictions $\Gamma$, let $\mathcal K(h;\Gamma)$ consist of all joint specifications of signals, votes, implementation, reports and transitions at every feasible history satisfying those restrictions. We compare offices on
\[
 \mathcal P(\mathcal D;\Gamma)=\{(h,K):h\in\mathcal H(\mathcal D),\ K\in\mathcal K(h;\Gamma)\}.
\]
One such law governs every action, including actions off the chosen path. We first leave the target unrelated to $h$. Then we impose explicit restrictions on how often target regimes differ in frequency from each other and from $t$.

\paragraph{Two losses.} Write $J_P(j,\pi)$ for net welfare after all charges. Define $B_j(P)=\max_{\pi\in\Pi_j}J_P(j,\pi)$, $B(P)=\max_j B_j(P)$. Each oracle knows $P$ and faces the actual clock, shocks, budget and powers. At each $P$,
\[
 B-J_P=(B-B_j)+(B_j-J_P),\qquad
 \mathcal R_j=\inf_{\pi\in\Pi_j}\sup_{P\in\mathcal P}(B-J_P).
\]
Write $\mathcal I_j$ for the analogous value with $B_j$. We rank offices by $\mathcal R_j$ and report $\inf_P J_P$ for the selected policy. For a lottery over offices take the expectation over the draw inside the loss. The ministry cannot redraw after seeing a diagnostic.

\subsection{What can be guaranteed without transport?}\label{h:sec8.3}
Maintain a fresh match of probability .70, the ledger, political objectives and timing, proportional funding, stationary national responses within district type, and the capacity ceiling after each date. Permit any type distribution and any feasible signals, selective delivery, verification and dependence respecting these conditions. Officials know their local environment. Conditional on type and the current procedure they learn nothing about the fresh match from the sponsor. A trial still costs .08. The only link to the archive is that a genuine draw reports its true outcome. Appendix~\ref{h:secD.1} specifies the allowable responses and proves the following sharp bounds (Theorems~\ref{h:thm18} and~\ref{h:thm19}).

\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Direct $F$ after approval & File $R$ & Regret & Net floor & Critical hit rate\\\midrule
Selective failure allowed & $165/284$ & $2805/284$ & $-2689/284$ & $1/360$\\
Funded execution guaranteed & $21/38$ & $357/38$ & $-307/38$ & $1/144$\\\bottomrule
\end{tabular}
\end{center}
{\small\noindent\textbf{Scale.} Dynamic welfare units (.05 original). Filing probabilities and hit rates are fractions. The first three numbers in each row exclude the optional validation service.\par}

File immediately, choosing $F$ with the remaining probability. With no setup fee both losses are the same for all three offices and the best office lottery. A census of historical refusals cannot improve the bound. Two districts with exactly the same historical file can have opposite optimal filings and identical records for every experiment. The value of allowing the office to select disclosure is then zero under the common criterion. An office charge of $f$ increases its common regret by $f$ if the other offices remain free. Retaining $O$ maximizes the minimum level of welfare, at zero.

\paragraph{One way to restore value.} Offer a single independent validation of the \emph{current} district. It costs .01 and one date and voucher. A hit establishes an ordering of conditional expected national payoffs, including $O$, before fresh shocks. A miss produces an explicit null. At a uniform hit probability strictly above the last column some use of the service strictly reduces worst regret. At equality purchase can tie immediate filing. Section~\ref{h:secD.2} prices the entire menu, including a lottery at high coverage.

\paragraph{What a hit requires.} An independently checked local register would need sufficient information on both eligibility screens, refusal substitutions, selective failures and costs to rank the dockets, possibly by separated bounds. A successful check of one realized payment cannot do this. The hit rate must hold across admissible types. These are proposed validation requirements. Neither the fee nor the hit rate has been measured. The improvement is ex ante and need not hold conditional on a miss.

\subsection{A class with measurable restrictions}\label{h:sec8.4}
Draw a district profile $z=(I,P_b,T)\in\{0,1\}^3$ once, with unknown probabilities $p_z$. The bits select the diagnostic, pilot and national response schedules. A zero uses the corresponding $-$ technology, a one the $+$ technology. Let $m=\Pr_p(T=1)$. In addition to the historical restrictions impose
\begin{equation}\label{h:eq12}
 |m-t|\le\lambda,\qquad
 |\Pr_p(I=1)-m|\le\eta,\qquad |\Pr_p(P_b=1)-m|\le\eta ,
 \qquad \eta,\lambda\in[0,1].
\end{equation}
Fresh shocks are independent conditional on the profile and archive, except for the linked events within each docket and its reports. No independence among the three bits is imposed.

\begin{center}\small
\begin{tabular}{@{}p{.17\linewidth}p{.38\linewidth}p{.38\linewidth}@{}}
\toprule
\raggedright Unknown & \raggedright Evidence or maintained restriction & \raggedright Consequence for records and welfare\tabularnewline\midrule
\raggedright Historical $h$, $t$ & \raggedright Link the true fallback to the refusal frame. Flags, failures and missing data satisfy Theorem~\ref{h:thm1}. &
\raggedright Both archive draws have the same $s$ in \eqref{h:eq11}. They reveal nothing about $z$ within a known law.\tabularnewline[3pt]
\raggedright Target $T$, $\lambda$ & \raggedright Compare matched cohorts and trace both screens. Assume Section~\ref{h:sec5.2}, with positive eligibility conditional on $C=0$ of $1/2$ or $1/6$. &
\raggedright The same bit determines the approval failures, harmful substitutions and direct eligibility. Unit net returns are $2T-1$ for $R$ and $1-2T$ for $F$.\tabularnewline[3pt]
\raggedright Local $I$, $\eta$ & \raggedright Validate repeated readings against independent local records. Positive probabilities are .38 and .62. &
\raggedright A second $L$ uses the same bit. How a reading predicts the terminal filing depends on the joint law.\tabularnewline[3pt]
\raggedright Pilot $P_b$, $\eta$ & \raggedright Validate both voting protocols, .80 assessment accuracy, .75 delivery and the reporting law in Sections~\ref{h:sec5.3}--\ref{h:sec5.4} and~\ref{h:sec5.13}. &
\raggedright Either launch date uses the same pilot bit. Its vote affects trial welfare and capacity. A due label refers to the original trial.\tabularnewline[3pt]
\raggedright Joint $p$ & \raggedright Use linked district histories to test dependence. Until then allow every coupling satisfying \eqref{h:eq12}. &
\raggedright A vote and a diagnostic can together predict the terminal choice even if neither does alone.\tabularnewline[3pt]
\raggedright Authority & \raggedright $A$ uses plain pilots, $H$ public ones, $AH$ chooses at launch. Contract fee $f\in[0,1]$ for $AH$ only. &
\raggedright A separate appropriation pays $f$ even if unused. The earlier per-use surcharge, political credit and filing toll are zero.\tabularnewline
\bottomrule
\end{tabular}
\end{center}
{\small\noindent\textbf{Scale.} Probabilities and frequency differences are fractions. Values and fees use .05 original units. The table states the added restrictions $\Gamma$, including the fixed conditional technologies. Even $\eta=\lambda=1$ retains those technologies. The broad class allows them to fail.\par}

\subsection{The same refusal rate, two different experiments}\label{h:sec8.5}
Every history has a completion. In the broad model take independent fresh dockets with any of the allowed technologies. Under \eqref{h:eq12} put masses $1-t,t$ on $000,111$. Conditional products of the stipulated signals, agency incentives and reporting draws implement these assignments, including at unused actions. A new restriction of $t$ to an audit interval $E$ and $m$ to an interval $M$ retains precisely those histories with
\[
 t\in E\cap[0,1],\qquad [t-\lambda,t+\lambda]\cap M\cap[0,1]\ne\varnothing .
\]
Indeed use masses $1-m,m$ instead. Failure of this second test with a feasible historical archive rejects the proposed transport or target restrictions.

\paragraph{Interior reversal.} Fix any one history with $r=.225$, hence $s=7/16$. In the first law put mass $7/32$ on each triple with $I=T$ and $1/32$ on each other triple. In the second replace $I=T$ by $P_b=T$. Both have full support, all margins one half and $\eta=\lambda=0$. The following are informed $AH$ values after fixing just the first action.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Strong link & Stop & $L$ & $D_a$ & Plain pilot & Public pilot\\\midrule
$I$ with $T$ & 0 & \textbf{.122800} & .105888 & .068048 & .087416\\
$P_b$ with $T$ & 0 & .107096 & .147096 & \textbf{.169423} & .127534\\\bottomrule
\end{tabular}
\end{center}
{\small\noindent\textbf{Scale.} Expected net welfare in dynamic units (.05 original), $f=0$. The positive archive entries include the remaining opportunity to experiment.\par}

In the first law, test locally and file $R$ after a positive reading, $F$ otherwise. Correct classification has probability $.5+.75(.62-.5)=.59$, giving $.96(.18)-.05=.1228$. In the second, launch a plain pilot. File $F$ after $B,M,N$ and $R$ after $G,X$. After $U$, wait, filing $F$ on $b'$ and $R$ on $g',u'$. Appendix~\ref{h:secD.3} gives the exhaustive recursion. The strict gaps imply that even perfect knowledge of the historical file cannot identify the best first action.

\paragraph{What an additional calculation can do.} At the original equal prior, restricting the ministry to a single immediate docket gives zero. A diagnostic with a fixed sign rule earns .1804. On the same evidence menu that also permits plain pilots, optimizing all continuations rather than following that diagnostic rule is worth $.252376112-.1804=.071976112$. This is the largest fee justified for that improvement over the specified rule. Adding disclosure discretion to the optimized plain menu is worth only .00102840672 at this prior. These are comparisons at fixed beliefs. Next we drop the prior.

\subsection{How much to pay for a joint office}\label{h:sec8.6}
First set $\lambda=0$. Archive composition pins down the target frequency. Neither the diagnostic nor the pilot need agree with the terminal bit in any individual district. The table reports the game values rounded to nine decimals. They are computed: the lower bounds are exact values of finite games, and the matching upper bounds rest on a polynomial certificate computed by the programs in the repository. Appendix~\ref{h:secD.7} states and proves the result for the full class, including when both dates use the same archive (Theorem~\ref{h:thm22}, computer-assisted).

\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
$\eta$ & $A$ & $H$ & $AH$ & Break-even $f$\\\midrule
\multicolumn{5}{@{}l}{\textit{Worst regret at zero fee, both comparators}}\\
0 & .767357171 & .749903069 & .746804357 & .003098712\\
.05 & .796671558 & .779922626 & .777992950 & .001929676\\
.25 & .881227989 & .861739688 & .861739688 & 0\\
$[.5,1]$ & .888367565 & .888367565 & .888367565 & 0\\\midrule
\multicolumn{5}{@{}l}{\textit{Worst net welfare of the selected rule against retention}}\\
0 & $-.329598282$ & $-.337189853$ & $-.367403479$ & \\
.05 & $-.331048922$ & $-.338411466$ & $-.359785092$ & \\
.25 & $-.123451187$ & $-.141330645$ & $-.141330645$ & \\
$[.5,1]$ & $-.011447288$ & $-.011447288$ & $-.011447288$ & \\\bottomrule
\end{tabular}
\end{center}
{\small\noindent\textbf{Scale.} Dynamic units (.05 original). For a paid joint office add $f$ to its common regret and subtract $f$ from its floor. Within-office regret and both other columns are unchanged.\par}

\paragraph{Decision.} For a fixed appointment, buy joint authority only below the last column. At equality a standalone office matches it. For every $\eta\in[0,.05]$ it strictly wins at $f\le .0004$ (Theorem~\ref{h:thm22}). When $\eta=0$, the optimal joint lottery starts with $L$ with probability .796894 and otherwise runs a plain trial. After $L$ it uses the plain protocol on a positive and the public one on a negative. At $\eta=.05$ the starting probabilities of diagnostic, public and plain trials are .462359, .471705 and .065936. At .25 choose $H$, opening with an archive draw with probability .124512 and a public trial otherwise. At .5 the archive alone suffices. The programs in the repository give the exact randomization and every continuation.

\paragraph{A check on feasibility.} At equal margins the diagnostic-first rule uses one of two vouchers on $L$ and reserves the other for the trial. It never asks for a third reading. After a late second-date payment the filing uses capacity net of the holdback, even when a receipt will eventually arrive. Appendix~\ref{h:secC.2} specifies the record-by-record actions for this row.

\paragraph{Why the two regrets can agree.} At the balanced law on $000,111$ the informed ministry gains .00122529744 over informed $H$ at zero fee. Yet the worst loss for $H$ is already forced by laws where the institutional gap is zero. Adding the two worst components in Section~\ref{h:sec8.2} would overstate the guarantee required. The first row also holds when the admissible laws are reduced to the two original pure economies. Their welfare floors are then positive.

\subsection{Procurement lotteries and verified refusals}\label{h:sec8.7}
Suppose the ministry can choose the office privately by lottery before the first action. It pays for $AH$ only when drawn. For each displayed $\eta$ take the smallest $a+wf$ in its block. The resulting rule pays for joint authority with probability $w$ and has net welfare floor $b-wf$. Lottery weights are part of the rule, including the choice of office conditional on a privately drawn plan. The lines of the following table are computed, with lower and upper bounds as in Section~\ref{h:sec8.6} (Theorem~\ref{h:thm22}).

\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
$\eta$ & Intercept $a$ & Joint share $w$ & Base floor $b$ & Active from $f$\\\midrule
0 & .746804357 & .796893950 & $-.367403479$ & 0\\
 & .747428616 & .320054777 & $-.354683574$ & .001309162\\
 & .749903069 & 0 & $-.337189853$ & .007731339\\\midrule
.05 & .777992950 & .462358747 & $-.359785092$ & 0\\
 & .778186539 & .311214593 & $-.355633703$ & .001280824\\
 & .779922626 & 0 & $-.338411466$ & .005578423\\\bottomrule
\end{tabular}
\end{center}
{\small\noindent\textbf{Scale.} Dynamic units (.05 original), except fractions $\eta,w$. Here $\lambda=0$. At either breakpoint the adjoining plans tie. For $\eta=.25$ or $\eta\ge .5$ use the preceding $H$ value and floor throughout.\par}

At $\eta=0$, $f=.004$, a fixed appointment goes to $H$. A lottery that sometimes buys discretion has regret .748709, strictly below .749903. The first line assigns immediate plain trials to $A$ and routes the diagnostic through $AH$. The middle line combines the latter route with a public trial through $H$. Restricting lotteries to $A,H$ gives the $H$ value in every displayed case. Figure~\ref{h:fig6} shows the fees below which joint authority strictly improves on the best standalone choice.

\begin{figure}[htbp]
\centering\includegraphics[width=.92\linewidth]{h_fig6_joint_office_fees.pdf}
\caption{When does joint authority strictly improve on the best standalone choice? Each black bar ends at the fee at which the two choices tie (open circle). Fees in thousandths of a dynamic unit, $\lambda=0$. ``Fixed office'' is the break-even fee of the table in Section~\ref{h:sec8.6}; in the lottery rows the ministry pays the fee only when it selects $AH$, and the bar ends where the last line of the table in Section~\ref{h:sec8.7} becomes active (computed values).}\label{h:fig6}
\end{figure}

\paragraph{A contract signed before the clock starts.} Alternatively procure a verified population comparison of $s$ with $7/16$, retaining the information even on equality. Assume lawful linkage, a fixed price $k\ge0$ paid once, and no change in later votes. At $\lambda=0$ file $R$ above the threshold, $F$ below and $O$ on equality. The best common regret across offices, including $k$, is
\[
 M(f)+k,\qquad M(f)=\max\{.252376112,\ .25217922128,\ .25340451872-f\}.
\]
Choose either free office. Its welfare floor is $-k$. Even an exact historical census cannot lower the pre-cost bound. For a choice between two deterministic contracts buy the comparison when $k$ is below the best unmeasured regret less $M(f)$. At zero setup cost and $\eta=0$ the cutoff is .493399838. The informed comparator can decline the contract. For a private purchase lottery see Appendix~\ref{h:secD.9}. Sampling error is treated in Theorem~\ref{h:thm13}.

\subsection{When the archive loses its predictive value}\label{h:sec8.8}
Fix $\eta\ge1/2$ and allow $\lambda$ to increase without changing a single historical observation. Let $S$ mean one refusal draw, followed by $R$ on success and $F$ on failure. Let $K$ give a failed first draw a second chance under the same rule. The following choices apply to every office at zero fee and to either standalone office at positive fees.

\begin{center}\small
\begin{tabular}{@{}lp{.42\linewidth}rr@{}}
\toprule
$\lambda$ & Optimal use of evidence & Regret & Net floor\\\midrule
0 & Mix $S$ with $K$ & .888367565 & $-.011447288$\\
.10 & Mix $S$ with $K$ & .912987459 & $-.012753344$\\
.40 & Mix $S$ with $K$ & .986814673 & $-.031269528$\\
.45 & Mix $S$ with immediate $R$ & .998214286 & $-.030625000$\\
$[11/24,1]$ & Retain $O$ & 1 & 0\\\bottomrule
\end{tabular}
\end{center}
{\small\noindent\textbf{Scale.} Regret and welfare in dynamic units (.05 original), $\lambda$ in frequency shares. Theorem~\ref{h:thm23} gives the mixtures for every displacement.\par}

At about .421572 the second draw ceases to be necessary. At $11/24$ even two dates of adaptive experimentation cannot improve worst regret over retaining the concession. This threshold belongs to a repeated sample from one historical population. Appendix~\ref{h:appC} lets the audit technology change with the date's regime and yields different institutional comparisons.

\subsection{Who bears the risk?}\label{h:sec8.9}
Consider the free joint policy at $\lambda=\eta=0$. Compare two pure economies and an equal mixture of profiles $001,110$ in \emph{one} economy. This last law makes both local regimes point in the wrong direction. It attains the worst welfare in the first row of Section~\ref{h:sec8.6}.
\begin{center}\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Law & Eligible & Other & Treasury & Net & Adoption & Coverage & Excluded & VAT\\\midrule
$000$ & 1.7103 & $-9.1159$ & 5.9485 & .2532 & .2639 & .2036 & .0602 & .7361\\
$111$ & 1.3921 & $-14.5635$ & 12.0325 & .2532 & .4390 & .3145 & .1245 & .5610\\
Mixed & .9306 & $-11.0601$ & 8.8316 & $-.3674$ & .3358 & .2383 & .0975 & .6642\\\bottomrule
\end{tabular}
\end{center}
{\small\noindent\textbf{Scale.} First four numeric columns use .05 original units, including pilot incidence. Treasury is net of fees. Last four are rollout shares through settlement. Adoption is execution of either transfer. Coverage divides eligible payments by three. Excluded households lose the concession without payment. VAT is persistence of the concession. Coverage, exclusion and persistence sum to one before rounding.\par}

\subsection{What is learned from the larger comparison?}\label{h:sec8.10}
The mixed district in Section~\ref{h:sec8.9} receives less targeted compensation. Eligible welfare carries weight two. Other households and the treasury each carry weight one. Transfers cancel between the three accounts at unit weights, leaving net welfare equal to eligible gains less fees. In the mixed district the fees are about 1.2980, exceeding .9306. Failed filings, trial costs and evidence purchases have all been charged once. Capacity lost to delay enters persistence. It carries no additional fee.

The recommendation depends on which loss the ministry is authorized to bear. Keeping the concession ensures zero. In the calibrated class a balanced terminal bit independent of both evidence bits, with all margins one half, leaves every test with weakly negative expected flow and every filing with zero expected gain. Thus no rule can raise the minimum above zero. A requirement to maximize that minimum admits retention. Minimizing regret instead limits how far the ministry can fall behind one that knows the law.

\paragraph{Relation to earlier work.} The minimax-regret criterion goes back to Savage (1951), and Manski (2004) uses it for statistical treatment rules. Treatment choice under incomplete information already uses binary lotteries that balance two losses (Stoye, 2009). Under the maximin criterion a free experiment can have zero value (Sadler, 2015). Untried treatments and a benchmark with broader powers appear in Higbee (2025). Restrictions on external validity can change the optimal rule even with unchanged observations (Montiel Olea, Qiu and Stoye, 2026). We use those principles to compare a historical census, a new local validation and discretion over how to conduct a trial.

The extra work here is to construct feasible opposing districts under a common release, allow a trial to have direct value and verify all contingencies with a single law. Finite-rule decision games and approximation from a worst-case oracle have general treatments (Kleine Buening et al., 2023; Aradillas Fern\'andez et al., 2026). With repeated archive draws, a vertex calculation on the profile weights alone can fail. Appendix~\ref{h:appD} derives a bound that accounts for those repeated draws. We also keep the informed continuation within its true law throughout, a distinction emphasized by the correction in Rigter, Lacerda and Hawes (2023).

\subsection{Implications for procurement}\label{h:sec8.11}
Record what replaces a refused policy and validate how far the target district can differ from that record. If frequencies transfer exactly, a verified sign can be worth as much in worst regret as a census. If there is no predictive link, validating current delivery conditions can be valuable even when the entire archive has already been read.

For the ministry the procurement question is specific. Can it choose how to disclose an assessment after a diagnostic, and must it pay for that authority on every file? A sufficiently low fee supports the joint office over a range of local response restrictions. The same recommendation can expose the ministry to a larger loss against keeping the concession. This conclusion relies on the stated conditional technologies, the absence of strategic manipulation of reports and a two-date horizon. The proposed field checks would be needed before using the numerical cutoffs in practice.

\section{Who discovers a failing assumption?}\label{h:sec9}
A renewal campaign worked last year. This year the same number of forms is processed, but fewer eligible households report a payment. The ministry can inspect its registry, try to reach households or submit a remedy immediately. If it calls first and no one answers, should it trust a later registry result? In the example below the answer depends on whether the interviewer reached someone who declined to speak.

\subsection{The same authority, different ways to investigate}\label{h:sec9.1}
The old diagnosis was expired documentation, $b_{-1}=0$. Before research begins the binding constraint may change. During the filing window $b_t=b$ is fixed. Everyone sees the same enriched historical release and a current warning with identical likelihood under all three causes. The warning reports the size of an access shortfall but omits its source. Use common probabilities $p_b$, initially one third each. Write $C_t$ for the set of prepared remedies, distinct from the fresh household match $C$.

\begin{center}\small
\begin{tabular}{@{}lp{.36\linewidth}p{.44\linewidth}@{}}
\toprule
Cause & \raggedright Obstacle & \raggedright Appropriate docket\tabularnewline\midrule
0 & \raggedright Identification has expired. & \raggedright $R$ renews documentation through the registry.\tabularnewline
1 & \raggedright A payment point has closed. & \raggedright Direct $F$ uses the assisted channel.\tabularnewline
2 & \raggedright Duplicate identifiers block release. & \raggedright $R_2$ rewrites the registry submission with a deduplication procedure.\tabularnewline\bottomrule
\end{tabular}
\end{center}
{\small\noindent\textbf{Scale.} The numbers index synthetic causes. Each matching remedy has expected net filing value $+1$, each mismatch $-1$ at full capacity. One dynamic welfare unit equals .05 original units.\par}

Initially $C_0=\{R,F\}$. The third cause can have positive prior probability even though its remedy lacks a usable matching rule. Searching a template catalogue, finding a duplicate-key lead in the file or obtaining a signed local account naming this problem supplies the missing procedure. The list then expands permanently. Both provisional and checked open replies naming 2 supply the procedure. Generation is available only while the rewrite is absent. A negative answer about another cause does not supply that procedure. All offices can keep $O$ at any time.

\paragraph{What is held fixed.} Each office can commission the same services, read the resulting records and file the same prepared remedies. The disclosure rule keeps research private. An official knows the local barrier and sees the filing with the usual signal about a fresh cohort. Research orders and reports add no endorsement. The authorizing law excludes trial launches during this diagnostic window. No transfer begins before filing, so there is no interim treatment flow. This charter replaces the experiments in Section~\ref{h:sec5}. The earlier disclosure comparison remains a separate control.

\subsection{What the ministry is buying}\label{h:sec9.2}
Give every office one research appropriation $B$ and $T$ dates, initially $B=10,T=3$. One budget point is .01 dynamic units, hence .0005 original units. Transfer funding and ordinary filing preparation remain reserved separately. Each used date leaves .96 of the previous capacity. The horizon includes all handoffs. Nothing learned after the deadline can reverse a filing.

\begin{center}\small
\begin{tabular}{@{}lrrrp{.48\linewidth}@{}}
\toprule
Service & $A$ & $H$ & $AH$ & \raggedright Result visible after one service date\tabularnewline\midrule
Generate $G$ & 1 & 1 & 1 & \raggedright Prepare the rewrite without observing the district.\tabularnewline
Screen $S$ & 2 & 10 & 2 & \raggedright Link the next twenty pairs of entries. Return one leading cause.\tabularnewline
Target $Q_i^-$ & 12 & 3 & 3 & \raggedright Check cause $i$ on the current list. Record contact status or a binary reply.\tabularnewline
Open $U^-$ & 13 & 4 & 4 & \raggedright Ask for the cause without giving a diagnosis. Record status or the reported cause.\tabularnewline
Intensive check $+$ & $+2$ & $+2$ & $+2$ & \raggedright Raise verification from $1/4$ to $3/4$. Commit before contact.\tabularnewline\bottomrule
\end{tabular}
\end{center}
{\small\noindent\textbf{Scale.} Fees in budget points. Superscripts $-,+$ mark ordinary and intensive verification. There are two disjoint batches, one contact appointment and one opportunity to prepare a missing procedure. Stop at any decision.\par}

The automated office $A$ has the matching software in house. A field appointment through a contractor adds nine points. The local office $H$ has the interviewer in house and pays eight extra points for contracted file processing. A joint contract supplies both in-house schedules. Prices describe an explicit procurement experiment. They are assumptions that could be replaced by observed bids.

\paragraph{Switching specialists.} Moving between the file service and field work takes one extra date and one point. Pay one more point if the two findings disagree. Compare the last file label with the open report or its implied answer to the targeted question. A missing reply cannot conflict. Reserve both points before a change under a blanket authorization, then charge only the actual bill. $G$ leaves the last specialist unchanged. No clock or budget resets. The optional joint office can use just one service. We separately require both specialists to work on every realized path.

\paragraph{Arrival.} The service and any handoff occupy consecutive dates. The next decision sees the complete returned record. Noncontact and refusal are final codes, with no pending interview. A request that would overrun the deadline or reserve is infeasible. The client bears the research charge on unsuccessful attempts as well.

\subsection{A frozen file and a new observation}\label{h:sec9.3}
\paragraph{File technology.} The public extract is free. The same underlying rows are available to both offices through a metered linkage operation. Underlying permutations and identifiers are fixed before any investigation. Processing a batch joins twenty renewal entries to the corresponding payment exceptions and ranks causes by a flagged lead. The operator returns the highest-ranked cause, using a fixed tie order, together with a usable procedure for that lead. An unrelated tie order for the remaining two positions conveys no further information. Raw joins are unavailable without paying for the batch.

Here is a finite generator for this ranking. A stale crosswalk, drawn once with probability $\gamma$, points both batches to an old documentation flag. Otherwise in each batch a decisive exception has a uniformly placed key, independently across batches. Fourteen of twenty positions have a valid cross-reference. There the top flag identifies $b$. Else the unmatched key points to a uniform distractor flag, including the possibility of a fortuitous match. Take $\gamma=1/4$. For $n=1,2$ the joint probability of the first $n$ labels is
\begin{equation}\label{h:eq13}
 \gamma\,\mathbf 1\{z_1=\cdots=z_n=0\}
 +(1-\gamma)\prod_{k=1}^n\big[.7\,\mathbf 1\{z_k=b\}+.1\big].
\end{equation}
For $b=1$ the probability of two zero labels is .2575, compared with $.325^2$ from incorrectly treating batches as independent. Replaying the same batch reproduces its label. A simulation using the current information has unit likelihood ratio. $G$ can make a remedy executable at a cost but leaves beliefs unchanged.

\paragraph{Field technology.} A single draw is made from a route-specific contact frame. The open frame contains a working number on fractions $(.8,.7,.5)$ by cause. In a targeted frame $96$ of $100$ slots reach someone if the proposed cause binds, $25$ otherwise. These are explicit design inputs for matched lists of affected claimants. An independent line outage leaves fraction $\rho$ working. The product is the contact probability $r_b^a$. Initially $\rho=1$. A reached person knows the local blocking event. Their account may be missing or misleading. Reaching no one and receiving a refusal are separately recorded.

\paragraph{Selection.} An open interview is more likely to reach a renewal case than a duplicate case. A targeted contact itself is evidence, even without a reply. Conditional on cause, the entire field experiment is independent of both file batches, the common key and settlement shocks. Contact is independent of response costs and verification. In practice a survey drawn from the same damaged index could violate this last assumption. Independent enumeration and follow-up of failed contacts would test it.

\subsection{What makes an interview usable?}\label{h:sec9.4}
Let verification occur independently with announced probability $q$. A contacted respondent can decline for zero, answer truthfully for $.8-u$, or answer falsely for $.8-u+a$ less a private sanction .6 if checked. Here $u$ is uniform on $[0,1]$, independently of the temptation $a$, equal to .2 with probability $1/4$ and zero otherwise. The open false answer cycles $0\to1\to2\to0$. The targeted false answer reverses yes and no. Assume truthful ties, and participation on an indifference with declining. Verification checks against an independent signed payment record, corrects a false answer and marks the result. Otherwise the record is provisional. Utilities describe individual incentives. These diagnostic respondents are outside the rollout population and the procurement fee covers real collection costs. The sanction brings the treasury no revenue.

A check reveals only the verified content and status. Respondent utilities enter incentives alone. A person responds exactly when $u\le .8+(a-.6q)_+$, lying on response exactly when $a>.6q$. Thus a sanction changes both the composition of respondents and the reliability of the next record. The following probabilities condition on contact.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Verification & Declines & Verified truth & Provisional truth & Provisional error\\\midrule
Ordinary & $3/16$ & $13/64$ & $9/20$ & $51/320$\\
Intensive & $1/5$ & $3/5$ & $1/5$ & 0\\\bottomrule
\end{tabular}
\end{center}
{\small\noindent\textbf{Scale.} Conditional probabilities. Multiply by $r_b^a$ and add noncontact mass $1-r_b^a$. A provisional reply has no truth indicator. The office sees its content and check status only.\par}

For example, ordinary verification induces the tempted group to participate up to cost .85. Their unchecked false mass is $(1/4)(.85)(3/4)=51/320$. Intensive verification deters lying, despite reducing the response rate. This calculation values a truthful account through its implications for delivery.

\paragraph{The chance of investigating the right obstruction.} Suppose one screen is followed by a targeted question about its top label. Under equal priors that label is correct with probability $\gamma/3+(1-\gamma).8=41/60$. A correct target is reached with probability $(41/60)(.96)=.656$. With ordinary verification a correct target yields an independently verified answer with probability $.656(13/64)=.13325$, evaluated before the screen is run. An intensive open interview without a ranking yields a verified diagnosis with probability $(.8+.7+.5)(.6)/3=.4$. These procedures have different costs and deadlines. A provisional response, failed contact or negative answer can still be valuable.

\subsection{How the optimal investigation changes with the budget}\label{h:sec9.5}
Each office maximizes expected welfare after the vote, implementation, transfers and research fees. A registry version uses the favorable registry column of Section~\ref{h:sec5.2} if it matches the barrier and the other column if it does not. Direct $F$ uses the favorable assisted-payment column only in cause 1. The expanded response assumption allows both original dockets to fail in expectation in cause 2. Appendix~\ref{h:secE.1} derives the payoffs and gives the recursion over all policies. The values below are exact finite computations by that recursion (Theorem~\ref{h:thm24}, computer-assisted).

\begin{center}\small
\begin{tabular}{@{}lrrrl@{}}
\toprule
Budget & Automated & Local & Joint & Joint first action\\\midrule
0--1 & 0 & 0 & 0 & Retain $O$\\
2 & .332 & 0 & .332 & Screen\\
3 & .332 & .172740 & .332 & Screen\\
4--5 & .332 & .276 & .332 & Screen\\
6 & .332 & .452 & .452 & Open, intensive\\
7--8 & .332 & .452 & .463010 & Screen\\
9 & .332 & .452 & .510946 & Target 0, intensive\\
10--14 & .332 & .452 & .600202 & Open, intensive\\
15 & .362 & .452 & .600202 & Open, intensive\\
16--17 & .404672 & .452 & .600202 & Open, intensive\\
18 & .423630 & .562868 & .600202 & Open, intensive\\
19 or more & .510202 & .562868 & .600202 & Open, intensive\\\bottomrule
\end{tabular}
\end{center}
{\small\noindent\textbf{Scale.} Budget points cost .01 each when spent. Entries are expected net welfare in dynamic units (.05 original), three dates, equal priors. For fractional budgets round available points down.\par}

At seven points the joint office screens and tests the leading cause with ordinary verification. It files the indicated remedy except on noncontact or a verified negative, when it keeps $O$. A provisional negative is too unreliable to overturn the first lead. At nine it tests the familiar explanation intensively. A yes leads to $R$. Otherwise it screens. Follow labels 1 and 2, using label 0 only after an explicit refusal. At ten it can afford open inquiry with a contingent handoff.

The budget matters even when the extra point would never be spent. Exempting a handoff after noncontact or refusal from the conflict reserve brings the ten-point value within reach at nine. The realized invoice under that policy never exceeds nine. This intervention changes purchasing authority without changing the quality of any observation.

\subsection{Why a missing interview can justify another test}\label{h:sec9.6}
With ten points and three dates, office $A$ screens once and follows the label. Office $H$ conducts an intensive open interview and follows any reply. It retains $O$ otherwise. The joint office also interviews first. It buys the file screen only on the two unresolved branches.
\begin{center}\small
\begin{tabular}{@{}p{.20\linewidth}p{.23\linewidth}p{.47\linewidth}@{}}
\toprule
\raggedright Open outcome & \raggedright Posterior on $(0,1,2)$ & \raggedright Joint continuation\tabularnewline\midrule
\raggedright Reported cause & \raggedright Point mass on report & \raggedright File that remedy immediately.\tabularnewline
\raggedright No contact & \raggedright $(.20,.30,.50)$ & \raggedright Screen. On $0$ retain $O$, on $1$ file $F$, on $2$ rewrite.\tabularnewline
\raggedright Explicit refusal & \raggedright $(.40,.35,.25)$ & \raggedright Screen and follow its label, including $R$ on $0$.\tabularnewline\bottomrule
\end{tabular}
\end{center}
{\small\noindent\textbf{Scale.} Posterior entries are probabilities. A report includes either verification marker. The intensive check deters false reports in this specification.\par}

Under noncontact the chance of cause 0 after label 0 is
\[
 \frac{.20(.85)}{.20(.85)+.80(.325)}=\frac{17}{43}.
\]
Neither other cause clears one half. After an explicit refusal the corresponding fraction is $.40(.85)/[.40(.85)+.60(.325)]=68/107$. File the renewal. Pooling the two failures would discard the reason for this difference.

\paragraph{Pricing the handoff.} Open responses occur with probability $8/15$. The local value is $.96(8/15)-.06=.452$. The two unresolved branches have probabilities $1/3$ and $2/15$. The expected signed filing benefits after a screen on those branches are .39 and .40 before capacity losses. This gives
\begin{equation}\label{h:eq14}
 V_{AH}=.452+\tfrac13(.96^3\cdot .39-.03)
              +\tfrac{2}{15}(.96^3\cdot .40-.03)=.6002016 .
\end{equation}
The .03 includes the screen and handoff. Neither null can conflict. Reducing the deadline to two dates, or increasing handoff time to two dates, eliminates the entire .1482016 gain. Compulsory use of both services at the original deadline earns .5424608. It starts with the screen, pays an average .0916 in research fees and encounters disagreement with probability .16. Voluntary participation spends .074 on average. Its advantage depends on the right to stop.

\subsection{When the team strictly improves on both offices}\label{h:sec9.7}
Let $\nu$ be the probability of the unfamiliar barrier and split the remaining probability equally between 0 and 1. Keep ten points and three dates. Vary one parameter at a time from $(\nu,\gamma,\rho)=(1/3,1/4,1)$. Figure~\ref{h:fig7} shows the joint advantage; the exact boundaries are in Theorem~\ref{h:thm25} (computer-assisted).

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{h_fig7_investigation_gain_regions.pdf}
\caption{Joint net value less the better standalone value, in dynamic units (.05 original), as one parameter varies: the probability $\nu$ of the unfamiliar barrier, the probability $\gamma$ of a stale key, and the contact multiplier $\rho$. Solid dots mark maxima. Open circles mark boundaries at which a standalone policy ties (value printed above). Each straight segment joins exact policy intersections (Theorem~\ref{h:thm25}).}\label{h:fig7}
\end{figure}

\paragraph{Unfamiliar cause.} The joint advantage is positive up to $\nu\simeq .767090$ and zero thereafter. The team opens with intensive targeted inquiry at low probabilities and intensive open inquiry above .140448. At about .933714 the case for the rewrite is so strong that it prepares it directly through $G$. Generating a proposal can be optimal without learning anything. The largest gain, .148810, occurs close to an equal prior.

\paragraph{Persistent error.} Raising the chance of a stale key initially increases the gain. The automated office loses more from the first deterioration than a team that screens only unresolved cases. The advantage peaks at $\gamma=13/112$ and disappears at $223991/239616\simeq .93479150$. A stale key is a property shared by two searches of this file. Independent draws from a fitted model would obscure it.

\paragraph{Access.} When $\rho$ is at most .218693 to the displayed precision, one screen suffices. Above this threshold start by screening and interview only on label 0. Once reach exceeds about .368457, reverse the order and buy the screen after a missing interview. At $20/29$ the treatment of label 0 following noncontact changes. Better reach makes the few residual failures more selective.

\paragraph{Incentives.} Vary the intensive verification probability $q$ in $[1/4,1]$. Just below $1/3$ the team earns .463010 by screening first. At $1/3$ it earns .6002016 by interviewing first. Increasing $q$ further cannot improve that value. Appendices~\ref{h:secE.2} and~\ref{h:secE.3} give the exact endpoints, tie rules and proof of this jump.

\subsection{A wrong initial diagnosis}\label{h:sec9.8}
Suppose a renewal is on the desk. The prior on causes $(0,1,2)$ is $(.6,0,.4)$ and the true obstruction in the case of interest is a duplicate key. Immediate $R$ has ex ante value .2 but loses one unit in that case. All offices have the same warning. Consider two technologies for the underlying file.

\paragraph{An internal contradiction.} A fully linkable file contains the true obstruction in each batch. A single screen establishes the correct filing and supplies a usable rewrite when needed. Under $A$ or $AH$ this requires two points and one date and gives $.96-.02=.94$. Under $H$ the contracted screen requires ten points and gives .86. A cheaper local inquiry gives lower expected welfare.

\paragraph{Only external evidence can distinguish the cases.} Now the crosswalk is always stale. Both barriers produce exactly the same accessible file. Any number of simulations and internal searches gives the same transcript law under 0 and 2. Even after generating $R_2$, acting on this file cannot improve on immediate $R$ in prior mean. A missing contact from an independently enumerated frame, however, has probability .04 under cause 0 and .75 under cause 2 for a targeted inquiry about 0.

\begin{center}\small
\begin{tabular}{@{}lp{.34\linewidth}rrr@{}}
\toprule
Points & Best local action & Net value & Correct if 2 & Alarm if 0\\\midrule
0--2 & File $R$ now & .200000 & 0 & 0\\
3 & $Q_0^-$, no rewrite & .446460 & 0 & 0\\
4--5 & $Q_0^-$, prepare if warranted & .716098 & .800781 & .04\\
6 or more & $Q_0^+$, prepare if warranted & .807810 & .950000 & .04\\\bottomrule
\end{tabular}
\end{center}
{\small\noindent\textbf{Scale.} Stale file, three dates. Monetary units are .05 original. The final two columns are conditional filing probabilities. $AH$ has the same policy. For $A$ the inquiry thresholds rise from 3, 4, 6 to 12, 13, 15 because of contracting, and each of the last three net values falls by .09.\par}

At three points a test can avoid harm but cannot make the correct rewrite. At four, generate and submit it after a verified negative or noncontact. Intensive verification also permits reliance on a provisional negative. Noncontact generates false alarms in four percent of renewal districts. Even unlimited money cannot guarantee correct classification here. The single field appointment can fail under either cause, and internal work cannot separate the resulting histories (Proposition~\ref{h:prop9}).

\subsection{Household consequences of a diagnosis}\label{h:sec9.9}
A diagnosis counts as a timely correction when the office files the matching remedy by the deadline. This metric records a decision. Actual receipt also requires a vote, functioning delivery and access. To count a false alarm, condition on the old cause 0 and count either alternative filing. Abstention is neither a correct filing nor a false alarm.

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Equal prior, ten points & $A$ & $H$ & $AH$\\\midrule
Correct filing given a change & .6000 & .4800 & .7920\\
Correct rewrite given cause 2 & .6000 & .4000 & .7600\\
False alarm given cause 0 & .1500 & 0 & .0540\\
Abstention & 0 & .4667 & .1433\\
Loss from false filings in cause 0, prior weighted & .0960 & 0 & .0319\\\midrule
Transfer adoption & .6072 & .2931 & .4554\\
Eligible claim receives a payment & .4307 & .2155 & .3328\\
Eligible claim missed & .5693 & .7845 & .6672\\
Exclusion after concession ends & .1765 & .0777 & .1226\\
Concession persists & .3928 & .7069 & .5446\\\midrule
Eligible welfare & 1.5520 & 1.2032 & 1.7506\\
Other households & $-19.7120$ & $-9.7280$ & $-15.0582$\\
Treasury after all fees & 16.9400 & 7.7736 & 12.1573\\
Net weighted welfare & .3320 & .4520 & .6002\\\bottomrule
\end{tabular}
\end{center}
{\small\noindent\textbf{Scale.} False-filing loss and the last four rows are in dynamic units (.05 original). Other entries are fractions. Adoption and household rates use the population fixed at assignment. The loss line compares a false filing with a correct one at the same date and is already reflected in welfare.\par}

Conditional on a false alarm the loss in filing value is twice remaining capacity, 1.92 for $A$ and $2(.96)^3$ for $AH$. Paying for a test also uses earlier resources whether or not it produces a false alarm. The joint office improves weighted welfare over $A$ while leaving more eligible claims unpaid. A statutory minimum on coverage could change the recommendation. Welfare maximization alone does not impose that minimum.

\subsection{Which research policy survives an adverse district?}\label{h:sec9.10}
Return to the informed comparisons of Section~\ref{h:sec8.2}. Retain every compatible historical law. Only the archive constraint on $p_0$ is imported. The former diagnostic and pilot bits are unavailable. The ordinary registry uses its favorable table with probability $p_0$. Under exact transport $p_0=t$, but neither the historical file nor $t$ separates barriers 1 and 2. For every $t$ choose any split of $1-t$ between them. Draw the barrier once and use the corresponding conditional technologies. With an archive band or displacement restrict $p_0$ as in \eqref{h:eq12}. A new direct eligibility law and an amended docket are needed under barrier 2. This changes the future completion class. The two earlier causes alone restore the old national alternatives.

The informed ministry knows the distribution of the barrier and file quality. It must acquire a usable procedure just like the uninformed office. In a district known to face cause 2 it spends one point and one date on $G$, for a value of .95. This difference from the unit oracle for 0 and 1 matters for the adverse mixture. The values in the following table are computed: they are values of the finite games of Appendix~\ref{h:secE.5}.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Office & Prior rule's loss & Common regret & Own regret & Net floor\\\midrule
\multicolumn{5}{@{}l}{\textit{Entire archive range, $\gamma=1/4$}}\\
$A$ & .828000 & .670923 & .670923 & .279077\\
$H$ & .626000 & .543374 & .543374 & .406626\\
$AH$ & .394062 & .387100 & .387100 & .562900\\\midrule
\multicolumn{5}{@{}l}{\textit{Verified $t=1/3$, exact transport, $\gamma=1/4$}}\\
$A$ & .510068 & .496131 & .145415 & .315662\\
$H$ & .410993 & .375421 & .356910 & .436372\\
$AH$ & .235785 & .231269 & .231269 & .580524\\\bottomrule
\end{tabular}
\end{center}
{\small\noindent\textbf{Scale.} Dynamic units (.05 original). First column evaluates the equal-prior rule at its worst common loss. The last column is the worst net welfare of the common-regret minimizer. The two optimizations in the middle can select different policies.\par}

\paragraph{A threshold for a reliability guarantee.} Now retain all frequencies and allow any stale probability in $[0,c]$. For every $c$ below about .907359 the joint office beats even a lottery over the two standalone offices under common regret. At and above the exact threshold of Theorem~\ref{h:thm27}, a field-only lottery attains .543374 regret and joint work cannot improve it. The equal-prior cutoff in Figure~\ref{h:fig7} answers a different question, with file reliability known.

\subsection{What can be attributed to the adviser?}\label{h:sec9.11}
Start by changing who holds the contracts. At the benchmark, exchanging the service prices of $A$ and $H$ exchanges the two standalone values, .332 and .452. It leaves the joint value fixed. Giving both offices the same in-house prices as the team gives all three .6002016. These statements hold because the fee schedule is the only place where the label enters the recursion. No ranking of individual analysts follows from it.

\paragraph{Hold analytical resources fixed and vary publication.} Restore the earlier pilot charter, the original two economies and their equal prior. With the same .80 assessment technology and zero surcharge, the plain, public and flexible protocols yield .252376112, .25217922128 and .25340451872. The gain over the better fixed procedure is .00102840672. It comes from choosing a voting procedure after a diagnostic. In the investigation charter the vote is held fixed and the gain .1482016 comes from combining investigations at different prices. The two gains cannot be added. They refer to different menus, priors and deadlines.

\paragraph{A falsifiable comparison.} Within a common authorization regime, randomize access to a cheaper batch contract and appointment slots, holding the initial extract fixed. Log candidate lists before any new contact. Record the matched keys, noncontacts, refusals, time stamps, verification commitments and complete invoices. Independently trace a sample of unreachable claimants and record all receipts and concessions at settlement. At the benchmark the team should screen after the two missing outcomes and stop after a reported cause. Among missing interviews followed by a documentation flag, renewal should be more frequent after an explicit refusal. Pooling the codes lowers the combined value to .583096704 in Appendix~\ref{h:secE.7}.

\paragraph{Related work.} Optimal search with costly inspection has reservation rules under independence (Weitzman, 1979), and so does costly discovery (Greminger, 2022). Prioritized search and machine-generated hypotheses predate this comparison (Agrawal, McHale and Oettl, 2024; Ludwig and Mullainathan, 2024). Conditional acquisition and switching costs appear in Krause and Guestrin (2009) and Ahmad, Huang and Yu (2014). Contact selection and incentives to report accurately motivate separate response and verification equations (Dutz et al., 2026; Gao, Wright and Leyton-Brown, 2020). Recent work directly compares adaptive generation and verification (Dughmi, Haghifam and Kalayci, 2026) and search with requests for human clarification (Wang, Liu and Wang, 2026). Appendix~\ref{h:secE.6} credits a close formula for the correlated-test control.

\subsection{From diagnosis to renewal}\label{h:sec9.12}
A ministry deciding whether to investigate a failed transfer needs to know which records can actually distinguish the causes. A mandatory handoff wastes resources when a local account already resolves the filing. If the file is unreliable, independent verification can change both the diagnosis and the first investigation worth buying. The single-cycle calculation ends at settlement. The next section lets an announced rule change the incentive to report.

\setcounter{theorem}{27}
\setcounter{proposition}{10}
\section{When does a revision stop learning?}\label{h:sec10}
Suppose a payment point closes. A registry filing misses households. The district can petition to restore the VAT concession, but a successful petition removes the district from the next payment register. Who will then document what went wrong? We study a renewal rule that makes the cost of this information loss measurable.

\subsection{One review cycle}\label{h:sec10.1}
Keep a district, its eligible population and its welfare weights fixed before assignment. Let $b=0$ favor $R$ and $b=1$ favor direct $F$, as in Section~\ref{h:sec9}. For now there is no duplicate-key barrier. The cause persists. Cohorts face fresh independent match, vote and delivery draws conditional on $b$. Each cohort represents the same population shares. A block lasts $L=1+d$ quarters, with $d\ge0$ whole quarters of reporting delay. There is one review per block.

\begin{center}\small
\begin{tabular}{@{}p{.17\linewidth}p{.39\linewidth}p{.38\linewidth}@{}}
\toprule
Stage & Authority and choice & Evidence and timing\tabularnewline\midrule
\raggedright Before launch & \raggedright Commit to a filing and a rule for suspension and restoration. Reserve funding. Initial $O$ retains the concession permanently. & \raggedright The ministry sees the release and purchased records. Local actors know $b$. No one sees future match draws.\tabularnewline[3pt]
\raggedright Active block & \raggedright Repeat the filed procedure each quarter. The official votes, the agency chooses effort and households choose enrollment. & \raggedright Log the version, vote, failure, fallback and actual payments. The first cohort alone supplies a review record.\tabularnewline[3pt]
\raggedright First quarter & \raggedright A household delegate can appeal a documented shortfall at a private cost. The rule promises suspension with probability $g$ on a valid appeal. & \raggedright The delegate sees local certification immediately. Seal the report and appeal for the ministry. Mark the review pending until block end.\tabularnewline[3pt]
\raggedright Block end & \raggedright Open the vintage, update beliefs and implement the public lottery. Suspension starts next block. & \raggedright A missing link is distinct from zero payments. A negative lottery draw leaves the filing active.\tabularnewline[3pt]
\raggedright Suspended block & \raggedright Keep $O$. A separate team can trace the district outside the registry. Success authorizes the matching filing next block. & \raggedright No ordinary payment record arrives. Log an attempted check separately from a skipped check. An independent certificate is final.\tabularnewline
\bottomrule
\end{tabular}
\end{center}
{\small\textbf{Scale.} All new examples are synthetic. Time is in quarters. Each flow unit equals .05 original units. Neither a future approval nor a payment is guaranteed by a certificate.\par}

\subsection{What the ministry wants to stabilize}\label{h:sec10.2}
The bounded instrument is the district's eligibility for a transfer procedure, $u\in\{0,1\}$. When $u=1$ the designated channel must still pass the ordinary vote and delivery stages. At $u=0$ households retain the concession. The gain $g\in[0,1]$ is the expected reduction in eligibility per qualifying petition. A certification binds future eligibility, with no further sunset review. No claim is deferred across blocks. Suspension does not rescind settled transfers.

\paragraph{Three criteria.} Institutional stability means that the authorized procedure eventually stops changing almost surely. Correct stabilization means that it settles on the matching procedure, the unique best permanent filing conditional on $b$. Learning means that the posterior probability of the true cause tends to one from an interior prior. None of these criteria alone orders discounted welfare. For a chosen rule we evaluate
\[
 J=(1-\beta)\E\sum_{n\ge0}\beta^n
 [W_n-E_n-C_n-\kappa(u_n-u_{n-1})^2],\qquad 0<\beta<1.
\]
Here $W_n$ includes ordinary preparation, failures and substitution. $E_n$ is the real effort cost of an appeal and $C_n$ pays for outside checks. The treasury pays the disruption charge $\kappa\ge0$ on entry to a new eligibility state. Take $u_{-1}=u_0$. Initial research is priced separately in Section~\ref{h:sec11}. With $g=0$ the same quarterly filing continues and normalization gives exactly its one-filing expected value. Ordinary shocks need never settle.

\paragraph{Behavior and commitment.} Use sequential best responses under a binding ministry rule. All local actors know its future use of data. A new official maximizes the political payoff in Section~\ref{h:sec5.2} plus a continuation benefit of .02 in vote units if the district avoids suspension at this review. Even a change of one in that probability cannot overturn the smallest strict voting margin, .10. This covers deviations that change which households can appeal. The agency and the claimants have the execution and enrollment payoffs in Section~\ref{h:sec2.4}. They retain no later interest in this docket. The delegate has a separate, one-period future stake described below. The ministry cannot reopen a suspended docket on the strength of a posterior alone.

\paragraph{What can be seen.} Store date, rule, proposal, vote and operating outcome in an administrative log. At review release these process fields for the block and the first quarter's eligible and other receipts if linked. No other receipt vector is available for revision. Underlying transfers enter the independent welfare account even if unlinked. A later evaluator has separate access. Its results are withheld from this decision process.

\subsection{Who petitions for a cut?}\label{h:sec10.3}
The first quarter's receipt ledger links with probability $\ell$, independently across blocks and of delivery. An appeal requires a linked count $P<3$ of eligible payments. This includes a verified zero. The delegate is a member of the other household group with share $0<e\le1$ of that group's next first-quarter tax and transfer income before petition costs. It bears no share of later effort. The rest accrues to other members. Participation costs $ez$ in original units now, with $z>0$. Earlier claim decisions are already settled. The delegate knows $b$ and the law of the next fresh cohort. The delegate has no current claim decision. A suspension guarantees at least one full block on $O$, even if tracing succeeds immediately.

Let $M$ denote the expected loss to that group under the current filing relative to $O$ in original units. It equals twice the probability of removing the concession (adoption) less expected other payments. Put $D_L=\beta^L$. Petitioning instead of remaining silent gains $e(D_LgM-z)$. The delegate files on a tie. It has no stake beyond the first quarter of the next block. Thus the next delegate's behavior cannot enter this deviation. If the same household controlled all later petitions, this calculation would require a continuation value.

\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Filing and cause & Adoption & $\Pr(P=3)$ & $M$ & $\Pr(P<3)$ & First gain\\\midrule
$R$, 0 & .80 & .50 & 1.30 & .50 & $10/117$\\
$R$, 1 & .80 & .45 & 1.25 & .55 & $4/45$\\
$F$, 1 & .15 & .15 & .30 & .85 & $10/27$\\
$F$, 0 & .05 & .05 & .10 & .95 & infeasible\\\bottomrule
\end{tabular}
\end{center}
{\small\textbf{Scale.} $M$ is in original units. Other columns are probabilities. First gain is the smallest gain $g$ at which a petition pays, $z/(D_LM)$, at $\beta=.9$, $d=0$, $z=.10$. Throughout take $e=.01$, $\ell=.8$, $\kappa=.1$ in the benchmark.\par}

In a registry district with harmful substitution mass $r_b$, the favorable registry execution and full fallback cover $.30+.40-r_b$ of cohorts. The mistaken registry and harmful fallback pay the other group on $.10+r_b$ of cohorts. Use $r_0=.20,r_1=.25$. A direct assisted payment covers all eligible claims when executed and pays the other group nothing. The political and implementation stages therefore determine both the grounds for an appeal and the value of making one.

The petition probability $p$ and suspension hazard $h$ in an active block are
\begin{equation}\label{h:eq15}
 p=\ell\,\Pr(P<3\mid j,b)\,\mathbf1\{D_LgM\ge z\},\qquad h=gp .
\end{equation}
Here $j$ denotes the filed channel. The probability of a low receipt count alone would give the wrong update.

\subsection{A stable mistake and a missing district}\label{h:sec10.4}
\begin{figure}[ht]
\centering
\includegraphics[width=\linewidth]{h_fig8_renewal.pdf}
\caption{Gains at which a documented shortfall prompts a petition. Shading starts at the first gain of the table in Section~\ref{h:sec10.3}; the dashed lines mark gains .20 and .75. With positive linkage, a shaded district eventually leaves the ordinary review register. Numerical example from Section~\ref{h:sec10.3}.}\label{h:fig8}
\end{figure}

Each suspended block has a sampling probability $r$. An attempt costs $c$ and succeeds with probability $a$, independently of past nonresponse and of $b$. A successful outside check identifies the barrier and supplies legal clearance. Section~\ref{h:sec10.7} considers expiring clearance. Failure leaves the district on $O$ with no additional information. Appendix~\ref{h:secF.2} proves the following classification; the proof uses only standard facts about absorbing Markov chains.

\begin{theorem}[Stabilization and correction]\label{h:thm28}
Starting active, every district stabilizes almost surely. If $h=0$ the initial channel survives. If $h>0$ and $ra=0$, eligibility ends permanently. If $h>0$ and $ra>0$, the correct channel is eventually certified with probability one. Its expected time to certification from launch is $L(1/h+1/(ra))$ quarters. At $g=z/(D_LM)\le1$ the positive-hazard case already applies whenever linkage and the probability of a shortfall are positive.
\end{theorem}

\paragraph{Loss of evidence.} Start with $R$, $d=0$, $g=.75$ and no outside sampling. An approval followed by failed execution, a linked zero, a petition and a cut has probability $.20(.8)(.75)=.12$ under either cause. The posterior on that history is unchanged. The entire future process then consists of retention and absent payment observations. Even an arbitrarily patient observer can remain uncertain.

\paragraph{Loss of authority.} An appeal under direct $F$ at the same gain reveals cause 1. The ministry can know it has just suspended the correct filing. Under cause 0 the wrong $F$ instead survives forever. The approval frequency eventually reveals the mistake, but sampling only suspended districts cannot fix it. An added right to certify active cases would reach this district. These are distinct failures.

\subsection{How much should the ministry spend on follow-up?}\label{h:sec10.5}
Conditional on a suspended district, the alternative to sampling is indefinite retention of $O$. A hit changes the next block's value to a permanent flow of one, less a one-time restoration cost. An unsuccessful check returns the ministry to the same opportunity.

\begin{theorem}[Price of independent recovery]\label{h:thm29}
With positive available capacity in each suspended block, an attempt is strictly optimal exactly when
\begin{equation}\label{h:eq16}
 c<c_{\mathrm{trace}}=aD_L\big[(1-\beta)^{-1}-\kappa\big].
\end{equation}
With a zero cap no check is feasible. With a positive per-block cap, use all available probability below the threshold and none above it. At equality all timing rules agree in value. This covers arbitrary history-dependent attempts when the cap and the law of a check are constant and unused capacity expires. From launch the strict comparison requires a positive chance of suspension and positive available capacity.
\end{theorem}

At $a=.5$ the benchmark threshold is $4.455$ dynamic units per attempt. A check costs $.2$ in the following calculation. Restoration and suspension each cost $.1$. The comparison holds the initial filing at $R$ and gives both causes weight one half.

\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Review & Eligible & Other & Treasury & Net & Paid & Changes\\\midrule
Fixed &1.000&$-25.500$&23.500& .0000&.5500&0\\
Slow &.581&$-14.538$&13.378& .0026&.3135&.0430\\
Fast &.270&$-6.664$&6.123&$-.0004$&.1437&.0739\\
Slow with tracing &1.466&$-20.076$&17.478&.3355&.4377&.0782\\
Fast with tracing &1.785&$-16.262$&13.263&.5713&.3588&.1343\\\bottomrule
\end{tabular}
\end{center}
{\small\textbf{Scale.} Normalized discounted flows, one unit equal to .05 original units. Net weights eligible households twice. Paid is the fraction of all eligible claims paid. Changes is the normalized discounted count of eligibility changes. Gains are $0,.20,.75$ and tracing uses $r=1$ when available. Results are rounded separately.\par}

Faster revision with tracing improves the weighted objective while lowering coverage relative to the fixed filing. The number of eligibility changes rises. A faster response can shorten a costly error and also remove an effective program sooner. The distributional consequences depend on which households bear those changes.

\paragraph{An extension of authority.} In a known cause-0 district stuck on direct $F$, allow a one-off active check now. A hit moves directly to certified $R$ next block with no eligibility interruption. With earlier commitments honored, no new effort and unchanged failure terms, the break-even fee is $2aD_L/(1-\beta)$. A dormant-only contract has zero value here.

\subsection{Reporting speed and common mistakes}\label{h:sec10.6}
In a linear feedback calculation the first stability threshold for gain times slope drops from two to one when a report is one period late. Appendix~\ref{h:secF.1} derives this result for every integer lag, evaluates strategic concealment and gives the variance and adjustment loss under shared shocks. That calculation cannot determine which households petition in a bounded transfer program.

\paragraph{Holding the calendar fixed.} Faster computation before the same review deadline leaves \eqref{h:eq15} and all transition probabilities unchanged. A shorter reporting delay advances the suspension lottery, raises its private stakes and permits earlier restoration. At $g=.38$ in a correctly assisted district the discounted benefit per unit of household share is $.9(.38)(.30)=.1026$ when $d=0$ and $.09234$ when $d=1$. The latter falls below the cost .10. Shortening the delay activates a .2584 suspension hazard. With tracing at the benchmark prices, welfare falls from one to .83062.

At $g=.75$ a registry filing in cause 1 instead has hazard .33 for both lags. Reducing $d$ from one to zero raises net welfare from $-.04901$ to $.31718$. Here the household already petitions. Only the timing of review and recovery changes. In both comparisons a pending return remains distinct from an adverse finding.

\paragraph{Holding the calendar at zero delay.} Give two processing units outage probability .2 each, with correlation $\rho\in[0,1]$. A link is available if either unit works. The probability both fail is $q=.04+.16\rho$. With fresh draws each block set $\ell=1-q$. With permanent outages draw the pair once, so the welfare calculation mixes $\ell=0$ and $\ell=1$ districts. The following entries use the same mistaken registry filing, gain .75 and independent tracing.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Correlation & 0 & .5 & 1\\\midrule
Fresh outages & .374899 & .348048 & .317179\\
Permanent outages & .331573 & .220609 & .109645\\\bottomrule
\end{tabular}
\end{center}
{\small\textbf{Scale.} Net discounted welfare per unit of capacity in dynamic units (.05 original). The marginal outage probability is fixed in every column.\par}

A permanently unlinked share $q$ can never petition. A fresh outage delays a later opportunity. Replacing a permanent outage by its average linkage rate misses the probability of never leaving the wrong policy.

\paragraph{Relation to earlier work.} Real-time policy evaluation depends on the data vintage (Orphanides, 2001, 2003). Anticipated targets can alter current behavior (Weitzman, 1980). Rejection can stop learning (Wei, 2021; Battigalli et al., 2019; Liang and Mu, 2020), and stability alone does not ensure good decisions (Perdomo et al., 2020; Brown, Hod and Kalemaj, 2022). Follow-up samples can recover missing records (An et al., 2009). Recertification timing can also affect participation (Homonoff and Somerville, 2021). Here an outside certificate can also restore authority to pay. That second role matters even if an appeal has already revealed the cause.

\subsection{What if the certificate expires?}\label{h:sec10.7}
Permanent clearance guarantees that a district can leave review for good. Suppose instead that clearance protects exactly $K\ge1$ whole blocks against further cuts. Keep the newly verified channel after expiry and put it back under the original review rule. No extra charge falls due on expiry because eligibility has not changed. Only a current certificate grants an exemption. The ministry retains its knowledge of the cause.

\begin{proposition}[Recurrent exclusion]\label{h:prop11}
Let $h_*$ denote the suspension hazard of the matching channel and $u=ra$. After a first restoration, if $h_*u>0$ the district is suspended infinitely often almost surely. The long-run share of time off the register and the number of changes per quarter are
\[
 \frac{1/u}{K+1/h_*+1/u},\qquad
 \frac{2}{L(K+1/h_*+1/u)}.
\]
If $h_*=0$ the restored district remains active. If $u=0$ a suspension is permanent. Before the first restoration a zero hazard of the initial channel still prevents correction.
\end{proposition}
\begin{proof}
From restoration to restoration the consecutive durations in blocks are $K$, a geometric wait of mean $1/h_*$ and a geometric wait of mean $1/u$. Fresh shocks make these cycles independent with the same law. Each cycle includes two changes. Apply the strong law to the durations and counts. The incomplete cycle is negligible almost surely since the waits have geometric tails. The three zero-probability cases follow directly from the available transitions.
\end{proof}

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Protected blocks & Net welfare & Paid & Changes\\\midrule
1 & .043367 & .194952 & .344037\\
4 & .176057 & .210073 & .243231\\
12 & .275252 & .221377 & .167872\\
Permanent & .317179 & .226154 & .136020\\\bottomrule
\end{tabular}
\end{center}
{\small\textbf{Scale.} Initial $R$, cause 1, fast review with tracing, $d=0$. Discounted welfare uses .05 original units. The other columns are normalized discounted receipt and change rates, distinct from the long-run frequencies above. Appendix~\ref{h:secF.3} derives the calculation.\par}

The ministry now knows the correct remedy after one certificate but faces repeated exclusion. Even a perfectly remembered diagnosis cannot guarantee continued access. Appendix~\ref{h:secF.7} prices expiring clearance. The procurement comparison below uses permanent clearance. Appendix~\ref{h:secF.8} studies who petitions, an incentive question related to the study of appeals as a means of error correction by Shavell (1995).

\section{One transfer reform, three decisions}\label{h:sec11}
Give the ministry nine budget points and three search dates. It can invest in registry processing or a local inquiry. A separate budget finances follow-up after suspension. Is a field appointment still worth buying if missing districts can be traced later? We solve the choice at a common price and then calculate how much the answer is worth to the ministry.

\subsection{What remains unknown at appointment}\label{h:sec11.1}
Return to the enriched release. Retain every joint historical law in Section~\ref{h:sec8.2}. The historical frequency of a successful substitute among refusals is $s=(3+t)/8$. Assume for this comparison that $t$ is exactly the probability of barrier 0 in a new district, with barrier 1 otherwise. Each $t\in[0,1]$ remains feasible. The file alone cannot verify this transport restriction. It can be relaxed in Section~\ref{h:sec11.5}. The ministry observes neither $t$ nor the district cause. An informed ministry observes $t$ and must still investigate the district.

\begin{center}\small
\begin{tabular}{@{}p{.19\linewidth}p{.39\linewidth}p{.36\linewidth}@{}}
\toprule
Source & Maintained restriction & Consequence\tabularnewline\midrule
\raggedright Past refusals & \raggedright Same enriched moments, hidden substitution mass $.25-.05t$. & \raggedright A linked census can certify a threshold on $t$. A single sampled refusal cannot.\tabularnewline[3pt]
\raggedright Current diagnosis & \raggedright Same screen and inquiry laws as Section~\ref{h:sec9.3}, restricted to causes 0 and 1. & \raggedright A stale key still affects both batches. A label 2 can be a distractor. There is no third remedy or generation service.\tabularnewline[3pt]
\raggedright Office & \raggedright Same votes, private reports and service prices. A separate payment $f$ covers independent local verification logistics whenever a field appointment is used. & \raggedright Every field order incurs $f$, including noncontact. It uses an additional funding line and leaves the nine-point reserve unchanged.\tabularnewline[3pt]
\raggedright Future reviews & \raggedright At filing choose fixed, slow or fast renewal. Either positive gain can include outside tracing. & \raggedright The filing and charter bind the district. At each suspension the check cap is zero or one. The delegate knows the rule.\tabularnewline
\bottomrule
\end{tabular}
\end{center}
{\small\textbf{Scale.} One point costs .01 dynamic units. The initial research prices and $f$ are annuity equivalents, paid once in the normalized objective. In present value they cost the stated amount divided by $1-\beta$. A used date permanently scales rollout and its costs by .96. The later verification fee $c$ is a dated cost per attempt.\par}

The procurement menu replaces the earlier pilot charter. Capacity lost in search remains on $O$. The renewal law governs every active unit. When holding a charter fixed, apply it to either channel. When offering a choice, the office can specify different charters after different findings.

\subsection{What can be guaranteed before and after a search?}\label{h:sec11.2}
Without revision or investigation a fixed registry filing earns $2t-1$, assisted payment earns $1-2t$ and $O$ earns zero. No strict recommendation survives every completion. A fair filing lottery and abstention each guarantee zero and have common regret one. With charter choice but still no investigation, the ministry can guarantee .455524 by mixing immediate fixed $F$ with fast, traced $R$. The weight on $F$ is $205277/1013172$. This is an option to correct an initially mistaken filing.

\paragraph{Buying evidence.} Let $f=.20$ unless otherwise stated. The following rules minimize worst regret over all $t$, the criterion of Savage (1951) that Manski (2004) applies to treatment choice. An informed ministry at a pure endpoint earns one by filing correctly without research. Convexity of the informed value makes those endpoints sufficient. Consequently the common regret here is one minus the welfare floor. The same-office regret is identical on this full interval, since every office's own informed value at $t=0$ and $t=1$ is also one.

\begin{center}\small
\begin{tabular}{@{}llrrrr@{}}
\toprule
Charter & Office & Floor & Regret & Miss if 0 & Miss if 1\\\midrule
Fixed & $A$ &.465023&.534977&.5837&.7696\\
&$H$ &.623600&.376400&.4783&.8394\\
&$AH$ &.624517&.375483&.4786&.8399\\\midrule
Choice & $A$ &.676259&.323741&.5521&.8312\\
&$H$ &.630268&.369732&.4922&.8421\\
&$AH$ &.676259&.323741&.5521&.8312\\\bottomrule
\end{tabular}
\end{center}
{\small\textbf{Scale.} Discounted welfare in dynamic units (.05 original). A missed claim is one minus eligible payment coverage, conditional on the indicated cause. It includes households still receiving the concession. Rows use the displayed office's own optimized rule.\par}

\paragraph{One filing.} The joint office tests documentation intensively, $Q_0^+$. A yes leads to $R$, a no or noncontact to $F$. After a refusal, order a screen with probability .190027, otherwise file $R$. If screened, file $F$ only on label 1. The best lottery over standalone offices guarantees .623600. The joint office's small strict advantage requires an affordable handoff.

\paragraph{A repeatable policy.} The automated office now suffices. It starts with a screen and needs no initial field appointment. A joint office can implement the same rule. This equality relies on access to the independent recovery service after suspension. The screening office still pays for each such check. The probability of missing a claim at equal cause weights rises from .659281 to .691686 under the two minimax rules.

\subsection{The price at which the first inquiry changes}\label{h:sec11.3}
\begin{theorem}[Value of access to field investigation; computer-assisted]\label{h:thm30}
With every enriched completion, exact transport and the stated nine-point charter, the joint office strictly reduces common regret relative to the automated office exactly for $0\le f<f_*$, where
\[
\begin{array}{ll}
\text{Fixed filing}& f_*={10740564421501}/{15921917187500}\simeq .674577,\\[2pt]
\text{Choice of renewal rule}& f_*={62366371594431987}/{368417327406250000}
 \simeq .169282 .
\end{array}
\]
At the threshold an optimal rule can include an appointment or omit it. Above it every optimal rule omits initial field work on positive-probability paths. For $.17\le f\le .20$, fixed filing strictly favors the joint office over any lottery of standalone offices and opens with a targeted inquiry. With charter choice the automated office attains the joint guarantee on that whole interval.
\end{theorem}

The proof in Appendix~\ref{h:secF.4} prices an appointment by how often a plan actually needs one. In the fixed case the last profitable use of field evidence at high prices is an inquiry after a documentation flag. In the expanded menu an independent check is available after suspension. A registry filing can now be valuable even under cause 1, for which the registry itself is the wrong remedy. The option reduces the amount worth spending on an interview before filing.

\paragraph{Isolating the right to restore.} Add both positive revision speeds to fixed filing but withhold the right to trace and reinstate. At $f=.20$ the three full-interval guarantees remain .465023, .623600 and .624517, and the joint rule still asks $Q_0^+$ first. Its premium threshold against $A$ remains .674577. Conversely, adding only fast review with tracing to the fixed charter gives the .676259 screening guarantee and the .169282 threshold. In this comparison the right to restore a suspended district drives the reversal.

\paragraph{An executable rule at $f=.20$.} Denote fast registry renewal with tracing by $R^*$ and use plain letters for permanent filings. On a first 0 choose $R^*$. On a 2, screen again and choose $F$ for 1 and $R^*$ otherwise. On a first 1 choose $F$ immediately with probability $29082259217/58946772385\simeq.493365$. Otherwise screen again and choose $R^*$ only for 0. The screen costs two points each time. Both screens read the same crosswalk. The guarantee .676259 of Section~\ref{h:sec11.2} is attained with this exact probability.

\paragraph{Separate the options.} Hold $g=.75$ compulsory on active filings and let the joint office minimize worst regret against the informed values of that same charter. The lower of the two cause payoffs of that regret solution is .010431 without tracing and .591916 with it. At $g=.20$ the corresponding payoffs are .225007 and .543296. These are floors of regret solutions, not the best attainable floors: maximizing the floor directly gives .036089, .594685, .411885 and .601815 respectively. Choosing among all five rules after the investigation gives .676259 under both criteria. The fixed-filing alternative remains available. Comparing regret across compulsory charters with a common informed benchmark would answer a different question.

\subsection{Which fact about past refusals should be released?}\label{h:sec11.4}
First require a fixed decision on whether to buy and a fixed question if it buys. Continuation plans may still be randomized. Suppose the ministry can commission a linked census before procurement, but may receive just one binary answer. An annuity fee for that answer is charged once to the ministry, with no reduction of search dates or capacity. The informed ministry already knows the law and need not pay. Keep the charter choice and $f=.20$. The ministry can appoint an office after the answer. Write $V(t)$ for informed welfare, $C_{l,u}(t)$ for its chord on $[l,u]$, and
\[
 G(l,u)=\max_{l\le t\le u}\{C_{l,u}(t)-V(t)\},\qquad G(l,l)=0.
\]
\begin{theorem}[Pricing a restricted release; computer-assisted]\label{h:thm31}
The best common regret on $[l,u]$ is $G(l,u)$. Among deterministic binary reports there is an optimal threshold $\tau$ balancing $G(0,\tau)$ and $G(\tau,1)$. In this example a minimizing threshold is in $(.419229993,.419229995)$. The residual regret is .147285610 to nine decimal places. Under these restrictions buy the answer at prices below .176455579 to the displayed precision, decline above the exact difference, and either choice is optimal at equality.
\end{theorem}
\begin{figure}[ht]
\centering
\includegraphics[width=\linewidth]{h_fig9_report.pdf}
\caption{Fixed question. Left, informed welfare $V$ (solid) and the two interval chords split at $\tau=.41923$ (dashed). Right, worst regret on $[0,\tau]$ (solid) and on $[\tau,1]$ (dashed) as functions of the threshold $\tau$; the dot marks the balanced threshold. Vertical units equal .05 original units. The right panel joins evaluated points for display. The proof uses the exact envelope.}\label{h:fig9}
\end{figure}

The implementable cutoff $\tau=.41923$ asks whether the successful share among refusals exceeds $.42740375$. Give an exact tie the low answer. This threshold concerns a population fraction in the archive. If the answer is low, access to local investigation becomes valuable again. A high answer leaves screening alone sufficient. A census still cannot tell the ministry which barrier is present in an individual district.

\subsection{How precise must the audit be?}\label{h:sec11.5}
Allow the announced boundary to be wrong by at most $\epsilon$ in archive-index units, with either answer possible in the overlap. Suppose also that the actual probability of barrier 0 can differ from the archive index by at most $\lambda$. Put $\Delta=\epsilon+\lambda$. All compatible probabilities after the low and high answers are respectively
\[
 [0,\min(1,\tau+\Delta)],\qquad [\max(0,\tau-\Delta),1].
\]
This is a sensitivity analysis under bounded error. A noisy sample result with a positive chance under every archive would need a statistical experiment instead. Rebalancing the two worst losses gives the following prices.
\begin{center}\small
\begin{tabular}{@{}rrrr@{}}
\toprule
$\Delta$ & Report cutoff & Residual regret & Largest fee\\\midrule
0&.419230&.147286&.176456\\
.05&.423712&.159115&.164626\\
.10&.430582&.169063&.154678\\
.25&.476903&.195584&.128157\\
.50&.500000&.323741&0\\\bottomrule
\end{tabular}
\end{center}
{\small\textbf{Scale.} The first two columns are fractions. The last two use dynamic units (.05 original). The worst loss including the common audit fee is the residual plus that fee.\par}

For a fixed contract at .16, the answer is worth buying for total error .05 and too expensive for .10. At $\Delta\ge .5$ every split admits at least one answer leaving the full interval possible. A faster analysis of the existing file cannot repair that lack of precision.

\paragraph{The price depends on the objective.} Without the report the selected screening rule earns .676259 under either cause. At the audit threshold the improved regret rule earns about .529277 before fees. The audit lets the ministry do substantially better near the endpoints, where its informed comparator earns one. That change lowers the maximum shortfall from informed choice but sacrifices the constant guarantee. Under the minimum-welfare criterion the report has zero value. Appendix~\ref{h:secF.5} gives the matching upper bound.

\paragraph{What the calculation uses.} Balancing two worst regrets has a direct precedent in Wang and Boutilier (2003, Theorems~1--2 and Section~3.2). Reassigning answers according to the preferred continuation follows the choice-query principle of Viappiani and Boutilier (2009). The chord construction is related to Gavrilovi\'c (1975) and especially Varshney and Varshney (2014, Theorems~1--2). Here mixing plans matches the slope at a kink.

\subsection{Instructions conditional on the finding}\label{h:sec11.6}
Use the following rules at $f=.20$. The ministry commissions the archive report before selecting an office. An initial investigation and subsequent sampling outside the register are separate purchases. Within a row with tied offices, appoint either one before the random draw.

\begin{center}\small
\begin{tabular}{@{}p{.18\linewidth}p{.08\linewidth}p{.42\linewidth}p{.09\linewidth}p{.09\linewidth}@{}}
\toprule
Initial evidence & Office & First choice and next decisive record & Floor & Regret\tabularnewline\midrule
\raggedright Full file, fixed & \raggedright $AH$ & \raggedright Ask $Q_0^+$. A refusal can lead to screening. & \raggedright .624517 & \raggedright .375483\tabularnewline[3pt]
\raggedright Full file, choice & \raggedright $A,AH$ & \raggedright Screen. A flag 2 requires a second batch. & \raggedright .676259 & \raggedright .323741\tabularnewline[3pt]
\raggedright Low answer & \raggedright $AH$ & \raggedright Mix direct $F$ and screening. A 0 now warrants $Q_0^+$. & \raggedright .529277 & \raggedright .147286\tabularnewline[3pt]
\raggedright High answer & \raggedright $A,AH$ & \raggedright Screen. A 0 now favors permanent $R$ on most draws. & \raggedright .529277 & \raggedright .147286\tabularnewline
\bottomrule
\end{tabular}
\end{center}
{\small\textbf{Scale.} Dynamic welfare units (.05 original), before the report fee. Exact transport, reliable report at .41923, and charter choice in the last two rows. Optimal mixtures use exact probabilities. Retaining $O$ pays zero. It ties a fair lottery when research and revision are both unavailable on the full interval.\par}

\paragraph{Low answer.} With probability .218757 file fixed $F$. Otherwise screen. On 1 file $F$. On 2 screen again, using $R^*$ only on 0. On 0 ask $Q_0^+$. File $R$ after yes and $F$ after no or noncontact. An explicit refusal calls for $R^*$. The best lottery without a joint office loses .181831 under common regret. A low archive statistic therefore restores a strict gain from combining services.

\paragraph{High answer.} On 0 file $R^*$ with probability .183773 and $R$ otherwise. On either remaining label read another batch. After a first 1, file $R^*$ only after 0 and $F$ otherwise. After a first 2, use $R,F,R^*$ for second labels $0,1,2$. No field appointment is needed before launch.

\paragraph{Different information standards.} Under the low answer the local office's common and own regrets are .206119 and .193596. Under the high answer they are .168939 and .162631. For the automated and joint offices the two informed envelopes agree at the two endpoints of each reported interval. The corresponding regrets coincide. The distinction in Section~\ref{h:sec8.2} matters even with equal voting power.

\subsection{Who gains and who is still missed?}\label{h:sec11.7}
In each interval the expected settlement vector of the selected lottery is affine in $t$. It therefore suffices to show the two endpoints. The two limiting records at the split describe the consequences of the two messages, each followed by its own optimized plan.

\begin{center}\small
\begin{tabular}{@{}llrrrrr@{}}
\toprule
Charter or finding & $t$ & Eligible & Other & Treasury & Adopt & Miss\\\midrule
Fixed &0& 2.751&$-6.558$&1.681&.1713&.8399\\
&1&1.874&$-23.909$&20.786&.7352&.4786\\
Choice &0&2.425&$-7.078$&2.905&.1925&.8312\\
&1&1.621&$-20.536$&17.970&.6313&.5521\\
Low &0&2.823&$-5.750$&.957&.1445&.8566\\
&.41923&2.261&$-9.992$&6.000&.2871&.7709\\
High &.41923&1.859&$-16.303$&13.115&.4941&.6396\\
&1&1.831&$-23.581$&20.771&.7253&.4859\\\bottomrule
\end{tabular}
\end{center}
{\small\textbf{Scale.} Discounted group flows in dynamic units (.05 original) before any one-bit census charge. Subtract its price once from treasury. Adoption and missed claims are fractions. Persistence equals one minus adoption. Exclusion after the concession ends equals missed claims less persistence. Group entries are rounded before display.\par}

\paragraph{What an approval reward buys.} Keep the charter choice, information and billing rules. Pay an adviser for the mass initially approved, including subsequent execution failures. The adviser can earn .60 by filing $R$ immediately. Direct $F$ earns at most .15 and waiting reduces the maximum by at least four percent. All immediate registry charters tie. Break ties in favor of a fixed filing. That rule earns zero at equal frequencies and loses two against the informed benchmark in cause 1. Even choosing the best of the tied registry charters for the worst cause gives only .317179 as a floor.

Instead score the same set of policies by independently evaluated net welfare. A separate evaluator can sample a quarter with probability $(1-\beta)\beta^n$ and trace all outcomes on the original frame, including households that disappeared. Include invoiced research and the transition cost in the proper units. Equal evaluation resources in the two arms are held outside the comparison. The expected score at a given $t$ is $J(t)$. Applying the ministry's worst-regret criterion to these scores selects the .676259 guarantee. The evaluator cannot feed a finding back to the district. This is a proposed design, with no outcome data collected.

\subsection{Should the ministry always buy the answer?}\label{h:sec11.8}
The purchase rule in Theorem~\ref{h:thm31} concerns a ministry that must announce one question and commit to buying it, or forgo the census. Suppose instead that the ministry can draw a procurement plan privately. The unknown law is fixed before the draw. The registry learns the selected question, the ministry knows which question it asked, and the draw is independent of the district. A fee $k\ge0$ is due only on purchase. Continue to allow at most one truthful binary answer. Use exact transport and no reporting error.

Under this timing the adverse law must perform badly against the \emph{average} of all the ministry's choices. This gives a reason to buy only occasionally, even at a price that would rule out a certain purchase. It also gives a reason to vary the question. Random assignment of the question differs from receiving an unreliable answer to a single question.

\begin{theorem}[Private choice of one question; computer-assisted]\label{h:thm32}
Let a finite set of complete plans have affine payoffs in $t\in[0,1]$, and let $v_1,\ldots,v_n$ be one line for each successive linear segment of the informed maximum $V$. The least worst expected regret $J(k)$ equals the value of a finite game. The ministry mixes over $1\le i\le j\le n$. Its loss at $t$ is
\[
 V(t)-\max\{v_i(t),v_j(t)\}+k\,\mathbf{1}_{i\ne j}.
\]
The adverse player needs only 0, 1 and the pairwise intersections in the interval. A diagonal choice implements one plan without an audit. An off-diagonal choice asks which of the two plans earns more. The value is nondecreasing, concave and piecewise affine in $k$.

At $f=.20$ with charter choice there are 55 rows and 47 columns. Write $R_*=1-\min V=.323741189\ldots$. Some private purchase strictly improves upon no purchase exactly when $k<R_*$. The same break-even price holds if purchase may be randomized but the only permitted question is whether $t>1/2$. At zero fee the unrestricted private optimum has regret .093044708. At $k=.20$ it has regret .273291062, with purchase probability .524511533, to nine places.
\end{theorem}

\paragraph{Decision at a fee of .20.} A ministry that must decide once and for all declines. A ministry allowed a private draw, with the adverse law fixed before the draw, buys in about 52 of 100 comparable decisions. The reduction in worst expected regret is about .05045 per decision, after paying for the answers. Neither arrangement raises the best guaranteed welfare level.

With a fixed question at one half, even a small purchase probability can justify the higher break-even fee when there is some reporting error. Appendix~\ref{h:secF.6} gives the error range. The purchase probability that achieves the bound can shrink as uncertainty rises.

\subsection{How to implement a private draw}\label{h:sec11.9}
Read down to the last price no greater than the fee. In that row $p$ is the purchase probability and $b$ is regret excluding the fee. The total is $b+pk$. Adjacent rows tie at the exact boundary; boundaries are computed from the exact rates and intercepts, not from the rounded entries. Either row, or any mixture of the two, then works.

\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule
From fee $k$ & Purchase rate $p$ & Intercept $b$\\\midrule
0 &1&.093044708\\
.112019590&.993536720&.093768721\\
.119647537&.945407247&.099527294\\
.127758677&.943263931&.099801122\\
.160995294&.910448956&.105084178\\
.162619023&.796409856&.123629105\\
.164555954&.604790472&.155161216\\
.164706236&.537997018&.166162514\\
.165084290&.524511533&.168388756\\
.236749074&.495185451&.175331679\\
.257248031&.316183333&.221379621\\
.323741189&0&.323741189\\\bottomrule
\end{tabular}
\end{center}
{\small\textbf{Reading the table.} All figures are rounded. Fees and losses are annuities in dynamic units. Appendix~\ref{h:secF.6} gives the exact verification rule.\par}

For example, at .20 draw one of the following five instructions. Number the ten informed plans from left to right as in Appendix~\ref{h:secF.5}. A row with a cutoff asks whether the successful share of refusals exceeds $(3+\text{cutoff})/8$. Use the lower index for a negative answer, including a tie, and the higher index otherwise. With no question, implement the indicated plan directly.

\begin{center}
\begin{tabular}{@{}crrr@{}}
\toprule
Plan indices&Probability&Cutoff in $t$&Fee due\\\midrule
1 and 8&.335415827&.309938345&.20\\
1 and 9&.030752245&.328582270&.20\\
1 and 10&.158343461&.500000000&.20\\
4&.036043993&---&0\\
5&.439444474&---&0\\\bottomrule
\end{tabular}
\end{center}

The no-question rows still collect evidence within the district. The census is separate from that investigation. If the adverse law can depend on the draw, the argument for pooling losses across questions no longer applies. A ministry that wants a welfare floor can always keep the original equalizer.
\subsection{Reconnecting to the pilot comparison}\label{h:sec11.10}
First switch off renewals and restore Section~\ref{h:sec5}'s two economies, trial rights, fees, two testing dates, equal prior and .80 pilot assessment. With no surcharge the direct value is .252376112 and the flexible value is .25340451872. The first line below reproduces that comparison. Each subsequent line identifies which resource or restriction changes. These rows optimize at a known equal prior, before returning to regret.

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Change from preceding row & Best single & Joint & Gain\\\midrule
Original pilot comparison &.252376112&.253404519&.001028407\\
Same plain authority for all &.252376112&.252376112&0\\
Remove all prefiling experiments &0&0&0\\
Enable priced nine-point research, $f=0$ &.823600&.828428&.004828\\
Raise field price by .20 &.623600&.628428&.004828\\
Allow conditional renewal and tracing &.683817&.683817&0\\\bottomrule
\end{tabular}
\end{center}
{\small\textbf{Scale.} Dynamic welfare units (.05 original). With no prefiling service the old and new calendars give the same value. Enabling the investigation contract also activates its three-date clock. The fixed per-quarter equivalent gives the old terminal values.\par}

The last step changes which service is worth buying. A cheaper inquiry under charter choice would give both the local and joint offices .839117 at equal frequencies. Under unknown frequencies and zero premium the joint office instead guarantees .835417 against .829357 for the local office. The change of criterion affects the value of combining the two investigations.

\paragraph{Randomized research designs.} The timing in Section~\ref{h:sec11.8} parallels the discussion in Montiel Olea, Prallon, Qiu, Stoye and Sun (2026, Section~6.2.1) of whether a randomized choice of experimental sites is made before or after nature moves. The finite game uses standard randomized regret (Mastin, Jaillet and Chin, 2015). A recent preprint (Sadahiro, 2026) studies priced sensors under uncertainty about a distribution. Here one report describes the law itself. Its alternatives are complete investigations with endogenous filings, petitions and recovery.

\subsection{Conclusion}\label{h:sec11.11}
A ministry choosing how to investigate a shortfall should first specify what happens to a district that leaves the register. In this example the availability of independent restoration changes what the ministry should buy before launch. A verified statistic about historical refusals changes that choice again. Lower regret can coincide with more missed payments, and a stable program can be one the ministry has already learned is wrong.

These limits concern the information and powers of an office. The same warning applies to a human analyst and a machine working from the same incomplete register. Human judgment adds value here when it can change what the ministry discovers or does at a cost below the gain.

The numerical decision depends on a persistent district cause, selective petitions, the authority of a certificate and the specified procurement terms. A direct test would assign linkage capacity and trace both suspended and still-active districts on a frame fixed in advance. It would record receipt vintages, delegate incentives, restoration attempts and the costs of moving between regimes. Measurement of that kind is needed before using these cutoffs in a real procurement.

\appendix
\setcounter{theorem}{12}
\setcounter{proposition}{7}

\section{Statistical audits and extensions of the identified set}\label{h:appA}

\subsection{Sampling risk and fallible refusal audits}\label{h:secA.1}
Keep the initial population release exact and assume $b>0$ and $r_*$ interior to $\mathcal R$. Write $p=r/b$, $p_*=r_*/b$. Sample $n$ independent refusals from this population, with replacement. Each audit returns a binary flag for a harmful fallback. Joint flag and truth draws are iid with disagreement probability at most $\varepsilon$. The unknown flag rate $v$ can be any probability within $\varepsilon$ of $p$, by nesting the two events. This error concerns the new audit and differs from $e$ on the original delivery flag.

\begin{theorem}[Minimum fixed size for a refusal-only test]\label{h:thm13}
Fix $0<\alpha<1-\xi<1$. Require that the chance of declaring a strict gain is at most $\alpha$ for every law with $W\le0$. Seek power at least $1-\xi>\alpha$ uniformly for feasible $p\le p_1$, where $0<p_1<p_*$ is feasible. Only the flags and baseline release are available. Put $v_0=p_*-\varepsilon$, $v_1=p_1+\varepsilon$. If $v_1\ge v_0$, no size suffices. Otherwise, for $N$ the flag count, choose $t$ and $\lambda\in[0,1]$ satisfying
\[
   \Pr_{v_0}(N<t)+\lambda\Pr_{v_0}(N=t)=\alpha,\qquad N\sim\operatorname{Bin}(n,v).
\]
Declare a gain below $t$, randomize with probability $\lambda$ at $t$, and withhold certification above. The least admissible $n$ is the first for which the same expression at $v_1$ reaches $1-\xi$.
\end{theorem}
\begin{proof}
Theorem~\ref{h:thm2} implies $p\ge p_*$ for every null law, with equality attainable at $W=0$. The alternative edge $p_1$ is attainable too. If the two error bands overlap, a common iid flag law forces power at that alternative to be at most size. Otherwise the edge probabilities $v_0,v_1$ are attainable and interior. For this pair the likelihood ratio of alternative to null strictly decreases in $N$. Moving rejection probability from a lower ratio to a higher one at fixed null probability increases power. Thus the stated test is most powerful for the pair. Coupling Bernoulli draws by common uniforms shows its rejection probability decreases in $v$, so the same pair is worst for both composite restrictions. More draws can always be ignored. With separated rates, a cutoff strictly between them achieves vanishing errors by the law of large numbers.
\end{proof}
The test is the classical most powerful test for a least favorable pair (Huber and Strassen, 1973; Lehmann and Romano, 2005), applied to the null boundary that Theorem~\ref{h:thm2} supplies. For implementation, one can compute $t$ as the smallest integer with $\Pr_{v_0}(N\le t)\ge\alpha$. The required tie probability is
\[
  \lambda=\frac{\alpha-\Pr_{v_0}(N<t)}{\Pr_{v_0}(N=t)}.
\]
For rational inputs, integer binomial numerators suffice to check size and power even when the difference between adjacent sample sizes is small.

\paragraph{Scope.} Power is guaranteed for a separated set of audit rates. Other strictly beneficial economies may generate the very same flags as a harmful one. No flag-only test can screen those pairs reliably. A test using only nonrandomized decisions, sampling without replacement or clustered administrative errors has a different design problem.

\subsubsection*{Sample sizes and what the power target means}
For the main release $p_*=11/32=.34375$. Choose $p_1=.30$, size $.05$ and required power $.80$. The separation vanishes at $\varepsilon=7/320=.021875$. The table uses exact binomial sums and randomized tests; its entries are computed with integer arithmetic by the program \prog{code/independent_checks/sections_1-4_appendices_A-B/code/sampling.py}. Displayed probabilities are rounded.
\begin{center}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Audit error cap & Least $n$ & $t$ & $\lambda$ & Power at $n-1$ & Power at $n$\\\midrule
0 & 707 & 222 & .843965 & .799319 & .800090\\
.005 & 1,188 & 376 & .190379 & .799927 & .800167\\
.010 & 2,397 & 762 & .613226 & .799877 & .800003\\
$\ge .021875$ & \multicolumn{5}{l}{No uniformly valid test reaches the power target.}\\\bottomrule
\end{tabular}
\end{center}
For example, with error-free classification the first row certifies for 221 or fewer harmful observations. At 222 it uses an independent lottery. If administrative rules preclude that lottery, rounding it down gives a conservative size and sacrifices power. With a fixed sampling fee per refusal the minimum size also minimizes the total sampling bill within the stated class.

The empirical rate alone is insufficient. With error-free audits the lower-tail probability at the least favorable null is $.208405$ for 30 flags in 100 and $.035696$ for 120 in 400. The second reading can certify at 5\% even though 400 observations do not assure the desired power in advance.

\subsubsection*{When the initial release is estimated}
For $m$ bounded moments with independent units within each moment, rescale to $[0,1]$. For moment $j$ based on $n_j$ iid observations use the simultaneous band
\[
 \left|\mu_j-\widehat\mu_j\right|
 \le \sqrt{\frac{\log(2m/\delta)}{2n_j}} .
\]
Hoeffding's bound (Hoeffding, 1963) and a union bound give coverage at least $1-\delta$, without requiring independence across moments. For randomized arms use the conditional iid design given arm sizes, and a predeclared rule for an empty arm that leaves its mean unrestricted. A finite census and a cluster trial need their own sampling guarantees.

Intersect the joint law with the bands, allowing the population moments themselves to vary. Optimize the target over that set. On simultaneous coverage, this outer interval contains the entire true population identified set. Empty intersection is a specification or sampling warning. If an independent refusal test is added, allocate error across stages and use the least favorable feasible cutoff, or form simultaneous bands for the audit count and original moments. Plugging noisy estimates directly into the exact-release test has no stated size guarantee. Population ambiguity can persist as every sampling radius tends to zero.

\subsection{Beyond a fixed substitute}\label{h:secA.2}
In a wider class, usual staff can already plan $R$. Offers can change expectations before the vote. The official can approve, refuse or amend. Payoffs, implementation intensity and reporting vary with type and group. The following finite construction states when a linear test remains sharp.

\paragraph{Specification.} Fix finite type, signal, record and action alphabets. A column $\omega$ contains a shared type, all private signals and contingent shocks for both offers, and complete potential paths under each possible vote, including off-path payoffs. Specify the public rules and admissible continuation maps first. Require sequentially optimal agency and household choices. If a continuation is selected from several outcomes, specify whether selection is fixed or is an admissible hidden type. Include the state of late reports, appeals, obligations and announcement effects in each column.

For each arm $z$ and official information cell $s$, fix the prescribed vote $g_z(s)$, with that vote chosen at equality. Let $U_z(a,\omega)$ include the credible continuation under vote $a$. With population weights $\lambda_\omega\ge0$, impose
\begin{equation}\label{h:eq17}
 \sum_{\omega:\,s_z(\omega)=s}\lambda_\omega
 \big[U_z(g_z(s),\omega)-U_z(a,\omega)\big]\ge0
 \quad\text{for every feasible }a .
\end{equation}
The offer is randomized independently within strata. Use the signal actually observed, including the announced rule. For null cells require a specified supporting off-path belief. Code known conditional signal or sampling probabilities as linear restrictions on joint masses. Encode an actual observation $o$ by its known release probability $K_z(o\mid\omega)$, including a missing symbol. Exact released laws give $\sum_\omega K_z(o\mid\omega)\lambda_\omega=\mu_z(o)$. Banded moments, structural zeros and error budgets give inequalities. An unknown unrestricted reporting draw can instead be included in the column.

Check continuations by column only for known payoff differences. Otherwise apply \eqref{h:eq17} at each observed history and recommendation against all feasible deviations, using the stipulated beliefs at null histories.

\begin{proposition}[Finite operational test]\label{h:prop8}
If all admissible distributions on these columns are exactly those satisfying the stated linear restrictions and unit total mass, feasibility is necessary and sufficient. Compute each sharp interval by minimizing and maximizing the same assignment contrast, $\sum_\omega\lambda_\omega [Y_1(\omega)-Y_0(\omega)]$ or its delivery analogue, on this common set.
\end{proposition}
\begin{proof}
Any economy induces the indicated masses by recording its contingent draws. Conversely sample a column, reveal only prescribed information and assign the arm independently. Dividing \eqref{h:eq17} by positive cell mass gives best response. The specified continuations and off-path rules complete implementation. The resulting release and target have the required expectations. Compactness gives extrema, and convexity implements intermediate values.
\end{proof}
Proposition~\ref{h:prop8} is the linear-programming description of an identified set (Molinari, 2008; Paper~III, Atashbar, 2026c, Theorem~19), applied to the restrictions listed above.

\subsubsection*{Restrictions that matter for the operational test}
\paragraph{Correctness.} Fix policy versions, eligibility, time and weights before validating. In a finite deterministic type model set $C=1$ when the fully specified proposal maximizes welfare among feasible policies, with a fixed convention for ties. In a stochastic model fix a type-specific expected-return comparison, prior to future shocks. Changing which policy is available after a refusal can change correctness. If a column lacks the needed comparison, split it into permitted completions. An audit of compliance validates eligibility or actual payment. It validates a causal ranking only with additional structure, such as the disjoint returns in the ledger.

\paragraph{Known signals and reporting.} If a signal has known accuracy, impose the corresponding conditional-mass equalities. A representative audit with inclusion probability $\rho$ independent of truth within stratum and path fixes the population observed mass at $\rho$ times each true cell mass. If only inclusion bounds are known, use the implied inequalities. If files link the flag to outcomes, fit their joint law. With delayed reports, track issue dates and distinguish a pending case from a closed zero. A hard deadline may force an entire cohort's observation probability to zero.

\paragraph{What breaks linearity.} A common unknown signal parameter entering products, conditional independence of two unknown distributions, or an endogenous announcement rule can violate the column assumptions. For a finite list of possible known decision maps or parameters, test each separately and take the union. Report gaps, including gaps through zero. Mixing across maps is legitimate only when that mixing is itself permitted and the information revealed is modeled. The two-state theorem allows arbitrary signal experiments subject to its posterior restrictions. Additional fixed signal restrictions can exclude its endpoints.

\paragraph{Traction without attribution errors.} Suppose $R$ is already funded in a fraction $\pi$ of the population and executed in both arms there. In that stratum the memo costs $c$ and changes nothing else. Apply Theorem~\ref{h:thm1} to all other cases. Then
\[
  \Pr(D_R(1)=1)=\pi+(1-\pi)a,\quad
  \Delta_R=(1-\pi)a,\quad W_{\rm total}=(1-\pi)W-\pi c .
\]
At $\pi=1$ uptake equals one, traction is zero and value is $-c$. More generally, with only separate arm bounds $[l_z,h_z]$ for delivery, $[l_1-h_0,h_1-l_0]$ is an outer interval for traction. It is sharp if compatible extremes can be paired, for example with unrestricted coupling of arm-specific marginals. Shared type restrictions require joint optimization.

\paragraph{A residual counterfactual.} Even with complete randomized follow-up, allow a refusal type to have unchanged realized fallback welfare zero and latent $R$ gain $+1$ or $-1$. A sufficiently high political cost makes refusal strict in both cases. No assigned path reveals that gain. This example uses the wider class. It explains why measuring an offer and evaluating compelled delivery require distinct designs.

\subsection{What is lost by pooling districts?}\label{h:secA.3}
Let finitely many strata $g$ have consistent releases and positive shares $\pi_g$ summing to one. In each use Theorem~\ref{h:thm1} with its own gains, losses and evidence. With no cross-stratum restrictions, weight the endpoints and sum. This is sharp because each stratum's witnessing law can be selected independently given the observed stratum. Suppose instead an audit discloses only $\sum_g\pi_g r_g\le U$.

\begin{corollary}[Pooled refusal audit]\label{h:cor1}
Start at every stratum's minimum feasible $r_g$. Divide the graph of each conditional lower bound $\phi_g$ into linear segments. Give a segment of length $l$ capacity $\pi_g l$ and priority equal to the magnitude of its slope. Spend the remaining feasible cap in decreasing order of priority, filling earlier segments within each stratum first on ties. The resulting weighted lower bound is sharp. An insufficient initial cap implies inconsistency. Any excess beyond total capacity is immaterial.
\end{corollary}
\begin{proof}
For given $r_g$ the separate worst cases are jointly attainable. Increasing $r_g$ by $dr$ on a segment of slope $-m$ uses $\pi_g dr$ of cap and reduces the objective by $m\pi_g dr$. Convexity from Theorem~\ref{h:thm2} makes successive priorities nonincreasing. Even ignoring the within-stratum order, exchanging equal capacity from a lower priority to an available higher one improves the reduction. The sorted allocation respects the order and hence solves the constrained problem. All slopes are negative, so usable cap is exhausted.
\end{proof}
The greedy rule is the classical solution of allocation problems with separable concave returns (Federgruen and Groenevelt, 1986).

\paragraph{A sign reversal in the lower bound.} Give the first stratum weight $.60$ and the release in Section~\ref{h:sec3.3}. Give the second weight $.40$, $V_{1.5}$, the same margins and fee, and
\[
   (u,z,e)=(.50,.30,.05),\quad [\ell,h]=[.50,.70],\quad
   (d_1,d_0,f_1,f_0)=(.18,.04,.02,.30).
\]
The second interval is $[-.035,.275]$. Combined welfare lies in $[-.176,.470]$. Suppose the separate caps are $.12$ and $.20$. They certify $.6(.07)+.4(-.035)=.028$. Pooling reveals only $U=.152$. The table follows one ordering of tied slopes; its values are computed exactly by the program \prog{code/independent_checks/sections_1-4_appendices_A-B/code/pooling.py}. The value has slope $-2$ throughout $[.118,.206]$, including at $.184$.
\begin{center}
\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Aggregate cap&.046&.076&.106&.118&.184&.206&.236\\
Least welfare&.330&.180&.060&.030&$-.102$&$-.146$&$-.176$\\\bottomrule
\end{tabular}
\end{center}
At $.152$ the minimum is $-.038$, attained for example at $(r_1,r_2)=(.17,.125)$. The greatest safe pooled cap is $.133$. Suppressing the stratum identifier has lost the positive guarantee. No change in the underlying program is necessary. Pooling is harmless for the lower bound if the separate limits themselves solve the allocation problem.

\subsection{Sensitivity and failed conjectures}\label{h:secA.4}
The first six rows retain the numerical primitives in Section~\ref{h:sec3.3} except for the stated change. In the last four, the recorded path itself may change. These rows compare compatible releases. They do not forecast a change of rules in one fixed population. The bounds are computed from Theorem~\ref{h:thm1} in exact arithmetic by the program \prog{code/independent_checks/sections_1-4_appendices_A-B/code/bounds.py}.
\begin{center}
\small
\begin{tabular}{@{}p{.62\linewidth}rr@{}}
\toprule
Restriction or new record & Lower & Upper\\\midrule
Drop both political inequalities & $-.850$ & $+.600$\\
Use only rational voting, $t_A=t_F=.70$ & $-.370$ & $+.600$\\
Main case with calibrated margins & $-.270$ & $+.600$\\
Verify delivery exactly, $e=0$ & $-.220$ & $+.500$\\
No timely reports on any path & $-.320$ & $+.850$\\
Verify beneficial substitutes for .28 of all offers & $+.070$ & $+.600$\\\midrule
Perfect signal, $t_A=1,t_F=0,d_0=0$ & $+.650$ & $+.850$\\
Complete veto, $u=z=d_1=d_0=0$, remove vote & $-.650$ & $-.250$\\
Compulsory execution, $u=z=1,e=0$, remove vote & $-.250$ & $+.350$\\
Exact $a=.40$, $d=(.33,.07)$ and $f=(.12,.28)$ & $+.300$ & $+.300$\\\bottomrule
\end{tabular}
\end{center}
The first row is a diagnostic relaxation. A veto imposed from outside removes the official's approval choice and hence the voter inequalities. Here a veto of $R$ still activates $F$. Blocking both policies would instead leave only $-c$. Under compulsory execution welfare simplifies to $(G+L)q-L-c$. Voluntary universal approval would still imply the posterior restriction. Replacing $d_1=.20$ by $.49$ in the original case contradicts $d_1+d_0\le z+e$.

\paragraph{Political screening need not screen delivery.} Take $\tau=.5$, $u=.75$, $w=.45$, $r=.05$. Approval and refusal posteriors are $.60$ and $.20$. If only the $.30$ approved mistakes have low implementation cost, $x=0$ despite $q=.50$ and $a=.30$. The monotonicity assumption in the calibration fails.

\paragraph{Removing a veto can reverse the recommendation.} Hold the population fixed at $u=.60,w=.45,r=.15$, with low agency cost on every potential approval. With a vote, $a=.60,x=.45$, and the offer earns $.20$. Bypassing the vote executes $R$ everywhere at $q=.60$ and gives $-.25$. If the only alternative is to withhold the memo for zero, a welfare-maximizing adviser sends it only under the first rule. This comparison fixes the signal experiment and agency types, and changes the authority alone.

\paragraph{Data volume need not resolve ambiguity.} Duplicating a file leaves the set unchanged. A consistent reading can only shrink it. For a terminal liability $l_z$ in arm $z$, use $W-(l_1-l_0)$ (liabilities are valued in the terminal ledger with $\beta=1$, Section~\ref{h:sec2.1}), inserting type-specific bills before optimization.

\section{Political commitments and sensitivity}\label{h:appB}
All values in this appendix are exact computations in the synthetic dynamic model of Section~\ref{h:sec5} with its base primitives unless a change is stated; they are computed by the program \prog{code/independent_checks/sections_1-4_appendices_A-B/code/appendix_b.py} and displayed rounded. Rows of the sensitivity tables compare compatible environments; they are not forecasts of a rule change.

\subsection{A public promise changes the vote}\label{h:secB.1}
Consider a legislature with an additional political penalty of .20 for approving a pilot. The sponsor can attach a legally binding probability $z\in[0,1]$ to the following instruction. After the first pilot record, even on amendment or refusal, an independent public draw requires an immediate $R$ filing with probability $z$. The usual terminal official and agency retain their powers. Otherwise the adviser has full discretion. A prefiled order and reserved filing funds enforce the draw. The official sees $z$ before voting and receives political credit $z/4$ for a binding commitment. A voluntary promise earns zero. Thus in \eqref{h:eq7}
\[
 \sigma(z)=-1/5+z/4 .
\]
No other response, fee or field payoff depends directly on the clause. This is a change to the political institution. Its comparison holds the penalty fixed.

\begin{theorem}[Reduction of a continuum of commitments]\label{h:thm14}
Suppose a single pilot has finitely many private signals with fixed posteriors, credit $\alpha+\lambda z$ for $\lambda>0$, approval on ties and the filing clause above. Allow all history-dependent distributions of publicly observed $z$. It suffices for both criteria to offer zero and each number in $(0,1]$ of the form
\[
 z_q=\big(\max\{6/5-2q,3/4-q\}-\alpha\big)/\lambda.
\]
Here $q$ ranges over posterior values in either economy. Theorem~\ref{h:thm5} then applies to the expanded finite menu.
\end{theorem}
\begin{proof}
The threshold divides the interval into cells with constant voting maps, each containing its left endpoint $z_0$. For any $z$ in the cell, choose $z_0$. Conditional on discretion, voluntarily submit $R$ with probability $(z-z_0)/(1-z_0)$ and otherwise follow the original discretionary policy. If $z_0=1$ nothing is required. The total forced or voluntary filing probability is exactly $z$ after every record. The original choice can be remembered internally. The published clause changes. Votes and the conditional law of pilot reports do not. Voluntary filing replicates both welfare coordinates, including on pending records. Integrating the construction over public choices proves sufficiency. The reverse inclusion is immediate.
\end{proof}
In \eqref{h:eq8}, replace each child vector for a pilot by $z v_R(s_e)+(1-z)v_e$ and use its own vote law, retaining the clause on pending records. Convexifying before the vote would omit the incentives at interior $z$.

\subsection{An interior commitment and a missing optimum}\label{h:secB.2}
The four cells begin at $0,3/35,1/2,29/35$. Letters below give approval, amendment and refusal in strong-to-low signal order. The last two columns report optimized welfare conditional on the indicated first action, with later commitments unrestricted. The second prior, $\pi_c=5008225/11160987$, is the prior at which the regret bound of Theorem~\ref{h:thm5} is largest in this environment.
\begin{center}\small
\begin{tabular}{@{}llrr@{}}
\toprule
Start & Votes $-/+$ & $\pi=1/2$ & $\pi=\pi_c$\\\midrule
Audit & & .47191286 & .47297771\\
Diagnostic & & .44886608 & .44488905\\
Pilot at $0$ & MMN / MMN & .06386778 & .06383375\\
Pilot at $3/35$ & MMN / AMN & .51534492 & .51064091\\
Pilot at $1/2$ & AMN / AMN & .11116606 & .05446852\\
Pilot at $29/35$ & AAN / AMN & .01743490 & $-.05237864$\\
Stop & & 0 & .10254801\\\bottomrule
\end{tabular}
\end{center}
At $3/35$ only $+$ permits approval. On discretion choose $F$ after $M$, buy a diagnostic and follow its reading after $N$, and submit $R$ after $X,G,B$. After $U$ wait, then submit $R$ regardless. The economy is already known there. Waiting raises expected capacity relative to the pre-holdback level from .85 to $4812/5375$ including the extra calendar loss. Restricting the public menu to $0,1$, even with lotteries observed before the vote, gives .1804 and regret .8196. This comparison uses the same political penalty.

\paragraph{Sharp regret.} At $\pi_c$ the discretionary $N$ branch ties with immediate $F$. The two plans, with $F$ first in this listing, give $(.616,.3812039543)$ and $(.4694736457,.5612161911)$ to ten decimals. Their slopes straddle zero, $B=(1,1)$, and the table verifies optimality by \eqref{h:eq8}. Use $F$ on that branch with probability $33447803/119050528$, otherwise buy a diagnostic. Theorem~\ref{h:thm5} gives regret $3186009419861/6510575750000$.

\paragraph{Reverse approval ties.} The table now bounds the closures of the cells. A cell has constant votes, so its best value at a given prior is the affine average of forced and free returns, with weights $z,1-z$. In the second cell the value at one half is $.569108192-.627238192z$. At $\pi_c$ its slope is $-.71876215$ to eight decimals. Both are strictly decreasing, and $3/35$ now belongs to the first cell. All other cells and first actions are strictly worse at each prior. A strictly positive loss at every choice has positive expectation under any lottery. Approaching from above gives the displayed limits with the same discretionary policies. Hence the Bayes supremum and minimax infimum are both unattained.

\paragraph{How close can a ministry get?} Set $a=3/35$, $z=a+e<1/2$ with $e>0$. Full compulsion under this voting map yields $F_c=(-23/25,40187/50000)$ by always filing $R$ after the pilot. For a limiting vector $H_c$, retaining the discretionary choices gives $H_c+e(F_c-H_c)/(1-a)$. The expected loss at equal priors is $.627238192e$. For the limiting regret lottery, the smaller coordinate now occurs in the minus world. Its excess regret is $(9314296020139/5952526400000)e<1.565e$.

\subsection{What the adviser can and cannot control}\label{h:secB.3}
\paragraph{Usual government.} With no advice or experiment the subsidy remains in place, giving zero. In contrast the informed adviser gets one in either world by selecting the right docket immediately. This value follows from the two endpoints of the envelope, which allow every test as well. It is a feasible policy for someone given the economy label.

\paragraph{A planner with control.} Give a planner the label and command over votes and agency execution, retaining the calendar, funding, one terminal dossier and household access technology. The planner selects a dossier before the draw, pays its preparation cost even if switching and may command $R,F$ or $O$ after inspecting the contemporaneous internal records. The registry dossier reveals approval signal and agency incentive on approvals, and just the refusal signal otherwise. The assisted dossier reveals the eligibility check. The planner can use records already inside government. It cannot combine dossiers, observe $C$ directly or foresee future draws.

For a record with good and bad counts $x,y$ per hundred, the best gross contribution in count units is
\[
 M(x,y)=\max\{x-2y,\ y-x,\ 0\}.
\]
Apply this to each of the three paths in each enriched row of Section~\ref{h:sec3.3}, and to $(0,e),(70,30-e)$ for the assisted dossier with $e=15,5$ respectively. Subtract five or ten count units and divide by five to convert to normalized values.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
World & Registry dossier & Assisted dossier & Informed adviser\\\midrule
$-$ & $(10+5+0-5)/5=2$ & $(15+40-10)/5=9$ & 1\\
$+$ & $(10+20+0-5)/5=5$ & $(5+20-10)/5=3$ & 1\\\bottomrule
\end{tabular}
\end{center}
After an evidence date, even with release of a holdback, terminal capacity is at most .96 of the initial level. The terminal loss is therefore at least $.04(5)=.20$. All later evidence can add at most .20 in total before fees since the only direct field gain is on the one-percent cohort. There is no predictive link to the next cohort conditional on $\theta$. Immediate action is optimal for the planner.

\paragraph{Sources of loss.} Under equal priors, control of decisions using internal records is worth $(9+5)/2-1=6$ beyond informed advice. Missing the economy label costs $1-.252376112=.747623888$ under the same advisory powers. The first comparison includes access to the internal decision point.

\subsection{Sensitivity to cost, delivery and delay}\label{h:secB.4}
Each row reoptimizes the two criteria separately with the same changed primitives for the informed adviser. Values are normalized net social gains relative to keeping the subsidy. $V$ uses equal priors. Regret is the larger world loss of the best robust strategy. The row's first action refers only to $V$.
\begin{center}\small
\begin{tabular}{@{}lcrr@{}}
\toprule
Change from base & First & $V$ & Regret\\\midrule
Base & $P$ & .252376 & .767357\\
Pilot unavailable & $L$ & .180400 & .819600\\
No refusal audit & $P$ & .252376 & .767357\\
No local diagnostic & $P$ & .243234 & .776752\\
One evidence date & $P$ & .227716 & .791596\\
One voucher, two dates & $P$ & .234064 & .784062\\
Three dates and vouchers & $P$ & .253583 & .753598\\\midrule
Delivery $d=0$ & $L$ & .180400 & .819600\\
Delivery $d=.25$ & $P$ & .190840 & .814317\\
Delivery $d=.50$ & $P$ & .221608 & .790112\\
Delivery $d=1$ & $P$ & .283144 & .745870\\
Pilot fee $c=0$ & $P$ & .332376 & .695557\\
Pilot fee $c=.10$ & $P$ & .232376 & .781917\\
Pilot fee $c=.20$ & $L$ & .180400 & .819600\\\midrule
Late share $\delta=0$ & $P$ & .254885 & .762069\\
Late share $\delta=.25$ & $P$ & .253312 & .765648\\
Late share $\delta=.75$ & $P$ & .251440 & .769017\\
Late share $\delta=1$ & $P$ & .250504 & .770650\\
No payment reports ever & $P$ & .237173 & .776897\\
No confidence effects & $P$ & .292539 & .736371\\
Retention $D=.80$ & $P$ & .193207 & .824008\\\bottomrule
\end{tabular}
\end{center}
\paragraph{A failed conjecture about speed.} Delay lowers welfare in the base grid. It need not do so when the public report changes capacity. Take one date, $\pi=.6$, and $r_1=0$. At $\delta=0,1$ the maximizing policy pilots and submits $R$ on positive-probability records other than amendment, by \eqref{h:eq9}. Moving all verified bad reports into the pending category raises welfare from .2844424 to .284644. The change is exactly
\[
 .96(.85-.50)(.75)(.4)\{.60(.05)-.40(.07)\}=.0002016 .
\]
This compares exogenous disclosure calendars. The adviser has no right to suppress evidence. Faster computation alone cannot alter either calendar.

\subsection{What changes the recommendation?}\label{h:secB.5}
Each row changes the indicated primitive for every office, holds the prior at one half and reoptimizes the policy. A and H retain their respective submission procedures. The last column gives the joint office's first action. Returns are rounded to six decimals.
\begin{center}\small
\begin{tabular}{@{}lrrrl@{}}
\toprule
Change & A & H & AH & First\\\midrule
Base, $r=.8$ & .252376 & .252179 & .253405 & Diagnostic\\
One evidence date & .227716 & .180400 & .227716 & Plain\\
One voucher & .234064 & .180400 & .234064 & Plain\\
No audit access & .252376 & .252179 & .253405 & Diagnostic\\
Archive only & .116375 & .116375 & .116375 & Audit\\
Uninformative $L$ & .243234 & .214508 & .243234 & Plain\\
Perfect $L$ & .910000 & .910000 & .910000 & Diagnostic\\
No pilot access & .180400 & .180400 & .180400 & Diagnostic\\
All approvals execute & .283144 & .292758 & .292758 & Public\\
All reports immediate & .254885 & .253951 & .261827 & Diagnostic\\
All verified reports late & .250504 & .251020 & .251020 & Public\\
No payment reports & .237173 & .237873 & .244983 & Diagnostic\\
No confidence effects & .292539 & .305153 & .312672 & Diagnostic\\
Retention .80 & .193207 & .180407 & .193207 & Plain\\
Fixed filing toll .50 & 0 & .049493 & .049493 & Public\\
Fixed filing toll 1 & 0 & 0 & 0 & Abstain\\\bottomrule
\end{tabular}
\end{center}
\paragraph{Shared errors.} At the same .05 fee, let the diagnostic summarize three readings by majority. With probability $\xi$ they reuse one draw and otherwise draw independently, each with accuracy $s=.62$. Then diagnostic accuracy is $s+(1-\xi)s(1-s)(2s-1)$. At $\xi=0,.5,1$ the optimized joint returns are .325478, .288829 and .253405. Only the fully shared case among these three gives a strict gain over both standalone offices. Better inputs can let a standalone procedure catch up.

\paragraph{Time versus computation.} Delaying reports on all verified payments removes the strict gain here. A faster solver cannot accelerate a physical report or reopen a filing. There is one irreversible terminal decision. The comparison makes no claim about the stability of repeated revisions. With free perfect diagnostics and no expiration each office obtains one. Without any separating evidence or profitable field action the best equal-prior value is zero.

\paragraph{Automatic implementation.} Setting both $\sigma=2$ and $d=1$ makes approval universal and removes execution risk. For either direct or public pilots the record distribution is then identical across the economies, since the match distribution is common. Net field value is $.20(.70-2(.30))-.08=-.06$. The optimal policy purchases the preliminary diagnostic for a value of .1804. Setting $d=1$ alone preserves the political selection in the vote.

\section{Dependence across dates and independent assessments}\label{h:appC}
\subsection{A continuous range of hidden fallback rates}\label{h:secC.1}
An official may face a different local regime from the one in the last district. Can the ministry still use the lotteries in Section~\ref{h:sec5.22}? We keep the base two-date menu, $r=.8$, no filing toll, zero review surcharge and no binding clause. We now change which shocks can vary.

\paragraph{Timing.} Nature fixes a distribution $P$ before the ministry draws its private coins. Draw $Z=(Z_1,Z_2,Z_T)$ from $P$ once, independently of those coins. Bit zero denotes $-$ and bit one denotes $+$. Date $i$ uses regime $Z_i$. The terminal cohort always uses $Z_T$, even when the ministry files early. Unused dates are ignored. The adviser knows the class of laws. Its comparator knows $P$. Neither observes the bits. Each official knows the local bit and draws from that local experiment. Conditional on $Z$, distinct dates have independent fresh draws. Delayed reports retain the regime of their originating pilot. Therefore the votes conditional on a bit, procedure and fresh signal are unchanged.

\paragraph{What an audit samples.} Each date has a separate archive with the enriched public release in Section~\ref{h:sec3.3}. The audit samples one refusal from that date's archive. Success probabilities are $3/8$ and $1/2$ by bit. The corresponding diagnostic probabilities are $.38,.62$. Repeated sampling from a single fixed pool would require a different model. At a common marginal $\Pr(Z_i=1)=\Pr(Z_T=1)=t$, each population has ex ante harmful fallback mass $.25-.05t$ per offer. Every value in $[.20,.25]$ occurs. This mixes the specified local laws. It does not identify fresh experiments from historical frequencies.

Write $\mathcal P_\epsilon$ for all joint laws satisfying $|\Pr(Z_i=1)-\Pr(Z_T=1)|\le\epsilon$ for $i=1,2$. Within office $j$, let $J_\rho(P)$ be a rule's expected welfare and $B_j(P)=\max_\rho J_\rho(P)$. Define
\[
 R_j(\epsilon)=\min_\rho\max_{P\in\mathcal P_\epsilon}\{B_j(P)-J_\rho(P)\}.
\]
\begin{theorem}[Common marginal probabilities and drift; computer-assisted]\label{h:thm15}
For $j=\mathrm A,\mathrm H,\mathrm{AH}$ let $m_j$ be the equalized welfare and $p_j$ the least favorable plus prior in Section~\ref{h:sec5.22}. For arbitrary dependence with equal marginal probabilities, the same lotteries are minimax and $R_j(0)=1-m_j$. For $0<\epsilon\le1$,
\[
 R_j(\epsilon)\ \ge\ 1-\frac{(1-\epsilon)m_j}{1-\epsilon+2p_j\epsilon}\ >\ R_j(0).
\]
At $\epsilon=1$ the value is one and immediate abstention is optimal.
\end{theorem}

\subsection{The seven laws and a policy certificate}\label{h:secC.2}
\begin{proof}[Proof of Theorem~\ref{h:thm15}]
Write $J_z$ for expected return given string $z$. For fixed policies these eight coefficients are independent of $P$, since records determine actions. Each return is linear in $P$ and regret is a maximum of linear functions. The two point masses at $000,111$ already force worst regret at least $1-m_j$ by Theorem~\ref{h:thm5}. We check the reverse inequality.

Let $e_i$ denote the three strings with one unit entry. Equal margins say precisely that $P(e_i)-P(\mathbf1-e_i)$ is constant in $i$. Remove the smaller paired mass from each member of each complementary pair. The remaining mass away from $000,111$ is uniform on one of the two triples, if positive. This gives seven generating laws. Convexity bounds regret by the largest of the seven values. For comparison, Fontana and Semeraro (2025, Theorem~2.1) give the extreme points of this polytope when the common mean is fixed. Here its level is unrestricted.

\paragraph{The policies.} In each row use the first plan with probability $x$ and the second otherwise. A diagnostic response means $R$ on positive and $F$ on negative, unless qualified. A subscript on a record denotes the public flag.
\begin{center}\small
\begin{tabular}{@{}lrrll@{}}
\toprule
Office &$p_j$&$x$&First&Second\\\midrule
A & $146730983/316418478$ & $28332445/52736413$ & $D_1$ & $P_0$\\
H & $8614147/18402632$ & $203942633/1104157920$ & $H_1$ & $H_2$\\
AH & $178303605/355535953$ & $283324450/355535953$ & $D_2$ & $P_0$\\\bottomrule
\end{tabular}
\end{center}
\paragraph{Plain pilot $P_0$.} File $F$ after $B,M$ and $R$ after $G,X$. Buy $L$ on $N$ and respond to it. Wait on $U$, then file $F$ on a late bad report and $R$ otherwise.

\paragraph{Diagnostic $D_1,D_2$.} Buy $L$. On positive run the plain pilot and file $F$ only on $M$, otherwise $R$. On negative $D_1$ files $F$. Plan $D_2$ uses a public pilot and files $R$ exactly on $B_0,G_0,N_1,U_0,X_0$.

\paragraph{Public pilot $H_1,H_2$.} File $R$ on $B_0,G_0,N_1,X_0$ and $F$ on $B_1,M_0$. Use $L$ and respond on $G_1,X_1$. Wait on $U_0$ and file $R$ under all releases. Buy $L$ on $U_1$ and file $R$ precisely on a positive diagnostic without a late bad report. On $N_0$, $H_1$ files $F$ and $H_2$ buys $L$ and responds. Both $D_2$ and the $U_1$ rule use $F$ on all remaining feasible filings. Set impossible discretionary branches to $O$.

These lists also specify the plans on the new joint laws. Only one pilot can be used, every diagnostic and audit has full support, and late releases use the pilot bit. Any feasible observed path therefore occurs under at least one constant string.

\paragraph{Reproducible finite comparison.} Start with masses $w_z=P(z)$. At capacity $k$ the best stopping contribution is $k|\sum_z w_z(2z_T-1)|$. At evidence date $i$ each test contributes
\[
 \sum_z w_z r_a(z_i)+
 \sum_{o,l} V_{i+1}\big((w_z K^a_{z_i}(o)\mathcal L_{z_1}(l))_z,\ .96\,k\,t_o f_l,\ s_{o,l}\big).
\]
Here $r_a$ includes fees. Use a unit late factor and likelihood for the empty release when nothing is due. The state $s_{o,l}$ carries the remaining rights and any new pending item. Take the maximum including stopping, with only stopping after date two. For a fixed plan substitute the indicated choice at every node and use the signed contribution at filing. For example, under $001,110$ the signed mass after a positive diagnostic is $(.38-.62)/2$, since only $001$ has a positive terminal bit. The second evidence date can still use the first two bits' perfect agreement.

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Uniform support & A regret & H regret & AH regret\\\midrule
$000$ & .767357171 & .749903069 & .746804357\\
$111$ & .767357171 & .749903069 & .746804357\\
$001,110$ & .581974394 & .589369074 & .620807997\\
$010,101$ & .179155952 & .297901897 & .329115881\\
$011,100$ & .429514438 & .293549466 & .298614027\\
$001,010,100$ & .460683464 & .483802537 & .490461260\\
$011,101,110$ & .494994168 & .465719312 & .501754972\\\bottomrule
\end{tabular}
\end{center}
The comparator earns one on singletons, the corresponding equal-prior office value on each pair, and $1/3$ on each triple. The last five rows fall short of the endpoint regret by more than .12 in every column. The program \prog{code/independent_checks/section_5_appendix_C/code/c07_jointlaw.py} computes the table in exact rational arithmetic; this computation proves the common-margin claim. Regret protection can coexist with losses. For example AH earns about $-.36740$ on $001,110$.

\paragraph{Drift.} Suppose a rule guarantees regret at most $1-g$. Then $J_{000},J_{111}\ge g$ and $(1-p_j)J_{000}+p_jJ_{111}\le m_j$ by the endpoint prior certificate. Under $001$ and $000$ evidence histories agree and terminal signs reverse. Both pilot flows under minus are negative and all other evidence flows are nonpositive, so $J_{001}\le-J_{000}$. Put probability $\epsilon$ on $001$ and the rest on $111$. Immediate $R$ earns one. No plan can do better under any law, since evidence leaves at most .96 capacity and contributes at most one positive pilot flow of .0049. Thus
\[
 g\le(1-\epsilon)J_{111}+\epsilon J_{001}
 \le(1-\epsilon)\frac{m_j-(1-p_j)g}{p_j}-\epsilon g .
\]
Rearrange and use $m_j,p_j>0$. Abstention earns zero, so the bound is exact at one.
\end{proof}

\subsection{When a guarantee loses all value}\label{h:secC.3}
The next boundary concerns the ability to improve strictly on immediate abstention. It uses the same law-informed comparator as Theorem~\ref{h:thm15}.
\begin{theorem}[Exact boundary for abstention; computer-assisted]\label{h:thm16}
The smallest drift allowance for which $R_j(\epsilon)=1$ is
\[
 d_{\mathrm A}=11/24,\qquad d_{\mathrm H}=d_{\mathrm{AH}}=85781/176112 .
\]
\end{theorem}
\begin{proof}
Let $E=2Z_1-1$, $T=2Z_T-1$, $s=1-2\epsilon$. First suppose $\epsilon<d_j$. Use the audit in A and file $R$ on success and $F$ otherwise. In H or AH use a public pilot. File $R$ on $X_0,G_0,B_0,N_1$ and wait on $U_0$ before filing $R$ regardless of the delayed record. File $F$ otherwise. The conditional return is $h_0+h_1 E+(b_0+b_1 E)T$. Summing the signed capacity factors and the net flows gives
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Action &$h_0$ &$h_1$ &$b_0$ &$b_1$\\\midrule
Audit & $-.01$ & 0 & $-.12$ & .12\\
Public pilot & $-.00455$ & .00945 & $-.624768$ & .176112\\\bottomrule
\end{tabular}
\end{center}
Mix this plan and immediate $R$ in proportions $1:c$ with $c=-b_0-sh_1>0$. Let $\varsigma$ be a majority terminal sign and $q=\Pr(T\ne\varsigma)$. Then $\varsigma\E E\ge s-2q$ by the drift constraint and $\E[ET]\ge\varsigma\E E-2q$. Since $b_1>h_1\ge0$ and $\E T=\varsigma(1-2q)$, the mixture earns at least
\[
 \frac{h_0+b_1s-[4b_1+2\varsigma h_1(1-s)]q}{1+c}
 \ \ge\ \frac{h_0+b_1s}{1+c}-(4b_1+2h_1)q .
\]
Split off mass $2q$ balanced between the terminal signs. This part is a mixture of uniform pairs with opposite signs, by pairing conditional draws independently. The recursion above on all $4\cdot4$ pairs gives maxima $.252376112,.25217922128,.25340451872$ by office. By convexity $B_j(P)\le 1-1.492q$. Since $4b_1+2h_1<1.492$ and $h_0+b_1s>0$, worst regret is at most $1-(h_0+b_1s)/(1+c)<1$.

At $\epsilon=d_j$ consider two laws with opposite fixed terminal bits. In each, both earlier bits independently match that terminal bit with probability $1-d_j$. Each comparator earns one. Against their equal mixture, the same recursion gives the following optimized values conditional on the first action. Zeros are exact.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Office & Stop & Audit & Diagnostic & Plain & Public\\\midrule
A & 0 & 0 & $-.030800$ & $-.002953$ & ---\\
H & 0 & $-.006900$ & $-.044047$ & --- & 0\\
AH & 0 & $-.006900$ & $-.044047$ & $-.017820$ & 0\\\bottomrule
\end{tabular}
\end{center}
Some law therefore gives regret at least one. Nesting and abstention finish the proof. The program \prog{code/independent_checks/section_5_appendix_C/code/c07_jointlaw.py} recomputes the coefficients, the pair maxima and this table in exact rational arithmetic.
\end{proof}

\subsection{Solving for any intermediate drift allowance}\label{h:secC.4}
Here is a finite exact method for any rational $\epsilon$. At a vertex with $k$ positive strings, normalization and the binding marginal restrictions must have rank $k$ on those strings. Otherwise a nonzero null direction allows small perturbations in both directions. There are just two marginal rows, so $k\le3$. Conversely any feasible solution uniquely determined on its support by tight rows is extreme, since any decomposition respects its zeros and tight rows. Enumerate all supports of size one through three. For size $k$ choose $k-1$ distinct rows and set each difference to $\pm\epsilon$. Keep unique, positive, feasible solutions and remove duplicates.

For each vertex $P_l$ compute $B_l=B_j(P_l)$ by the recursion in Section~\ref{h:secC.2}. For a candidate policy lottery $x$ and a distribution $y$ over vertices put $\bar P=\sum_l y_l P_l$. Then
\[
 \sum_l y_l B_l-B_j(\bar P)
 \ \le\ R_j(\epsilon)\ \le\
 \max_l\{B_l-J_x(P_l)\}.
\]
The left side averages regret before minimizing, using linearity of a fixed rule's return. The right side tests the proposed rule at the vertices. Equality gives an exact check of both policies without reliance on solver tolerances.

Following the restricted-game approach of Xu et al.\ (2021, Algorithm~1), start with abstention. Include every vertex and solve for the current list of plans. The row player maximizes $4+J_\rho(P_l)-B_l$ and the column player minimizes it. The shift makes all entries positive. Against the resulting column lottery the best new row is an optimal plan at $\bar P$. Add it if it strictly improves the restricted value. It cannot already be present, and finitely many plans exist. At termination the two displayed bounds coincide by finite minimax duality. The public program \prog{code/independent_checks/section_5_appendix_C/code/c08_game.py} proposes the lotteries with a floating-point linear program and then evaluates both displayed bounds in exact rational arithmetic. For every entry of the table below the two exact bounds agree to nine decimals, which fixes the six printed decimals; the entries do not rest on solver tolerances. The program \prog{code/replication/drift.py} solves the same games with an exact rational simplex, and \prog{code/replication/verify_drift8.py} checks each certificate separately.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Allowance & Vertices & A & H & AH\\\midrule
0 & 7 & .767357 & .749903 & .746804\\
.05 & 64 & .796672 & .779923 & .777993\\
.10 & 64 & .824970 & .809957 & .808730\\
.20 & 64 & .876639 & .869790 & .867415\\
.30 & 64 & .926409 & .925262 & .920396\\
.40 & 56 & .974611 & .969747 & .969747\\
$11/24$ & 56 & 1 & .990390 & .990390\\
.47 & 56 & 1 & .994355 & .994355\\
$85781/176112$ & 56 & 1 & 1 & 1\\\bottomrule
\end{tabular}
\end{center}
Each entry is an optimized regret, computed in this way and rounded after certification. The table does not interpolate between solutions. At .40, for example, allowing plain pilots in addition to public ones has zero value under regret. At .30 it still helps.

\subsection{A public bit independent of the official's signal}\label{h:secC.5}
This section and the next return to the static screening benchmark of Section~\ref{h:sec4} (free review, fixed signal and execution laws); they do not concern the dynamic model of Section~\ref{h:sec5}.
\begin{theorem}[Reversals under conditional independence]\label{h:thm17}
Fix the free experiment and execution technology as in Theorem~\ref{h:thm4}. For every $m\ge1$, the benchmark in Section~\ref{h:sec4.3} allows $2m+1$ strict reversals on $[.75,1]$ with $m+1$ private labels and one fixed public bit independent of the private label given correctness. Both delivery pairs at .75 are preserved.
\end{theorem}
\begin{proof}
Use the effective masses of Theorem~\ref{h:thm4}. A residual label has masses $(.05,.15)$, the other $m$ labels total $(.90,.80)$. Write $L_i$ for each correct-to-mistaken ratio and $B_i,T_i$ for the mistaken mass and ratio in the tail starting at $i$, including the residual. We need descending main ratios in $(7/9,17/15)$ satisfying
\[
 T_i>6L_i/7>T_{i+1}\quad (1\le i\le m),\qquad T_{m+1}=L_{m+1}=1/3 .
\]
For $m=1$ use $L_1=9/8$. Otherwise set $B_1=.95$, $T_1=1$, $L_1=1.133$ and $T_i=.97-(i-2)/(10000m)$ for $2\le i\le m$. Put $L_i=7(T_i+T_{i+1})/12$ for $2\le i<m$. For $1\le i<m$ set
\[
 B_{i+1}=B_i\frac{L_i-T_i}{L_i-T_{i+1}} .
\]
Give label $i<m$ masses $(L_i,1)(B_i-B_{i+1})$ and label $m$ masses $(B_m T_m-.05,B_m-.15)$. The totals telescope. Now $B_2=2527/3260$ and each middle denominator exceeds .16, so $.774<B_2(1-(m-2)/(1600m))\le B_m<.776$. With $.9699<T_m\le .97$ this gives $1.122<L_m<1.124$. The middle ratios decrease in $(1.1315,1.132)$. Hence all masses are positive and the strict inequalities hold.

Use positive bit probabilities $14/19,2/19$ given correctness and mistake, respectively, in every label. Positive bits multiply ratios by seven and negatives by $5/17$. At $.75$ the political cutoff is $7/9$. Direct approval passes just the main labels. Review passes just the positive bits. This gives $(.90,.80)$ and $(.70,.10)$. The gain $1.4-1.6q$ stays positive until $7/8$, when the residual passes directly and the gain jumps to $-1/160$. No negative bit has yet passed since $L_1<17/15$.

Thereafter excluding the remaining negative tail adds $(17/19)B_i[2(1-q)-q(5/17)T_i]$. Its root $u_i=2/(2+(5/17)T_i)$ precedes entry $s_i=7/(7+3(5/17)L_i)$, with $s_i<u_{i+1}$ for $i\le m$. The first formal root $34/39$ predates $7/8$. Each main entry thus restores a positive gain followed by a downward crossing. Residual entry restores equality. Counting the first jump gives $1+2m$ reversals.
\end{proof}
The program \prog{code/independent_checks/section_5_appendix_C/code/c09_independent.py} checks this construction in exact rational arithmetic for $m=1,\dots,40$ (the count is exactly $2m+1$) together with the numerical bounds of the proof.
Review initially admits part of a directly blocked label. The restricted upper bound in Theorem~\ref{h:thm4} therefore does not apply.

\subsection{How many reversals are possible with one blocked label?}\label{h:secC.6}
In Theorem~\ref{h:thm17} the number $2m+1$ is sharp if the fixed private experiment has $m+1$ labels of which exactly one is blocked at $.75$, the assessment is a free public bit, the approval cutoff is $.70$, execution is $.95$ and both benchmark delivery pairs hold. Keep the other assumptions of the free experiment.

\begin{proof}[Proof of sharpness]
The one blocked label has effective masses $(.95-.90,.95-.80)=(.05,.15)$. Its odds reach the political threshold at $q=7/8$. All other direct labels stay approved. Before $7/8$ the reviewed advantage is at least its initial fixed-cell expression $1.4-1.6q>0$. Indeed, all newly admitted positive-mass cells contribute strictly positive social value because the political cutoff exceeds $2/3$.

At $7/8$ and after, all direct labels pass. In each such label at most one of its two positive-mass subcells can be blocked, since the pooled posterior is a weighted average. While a fixed nonempty collection remains excluded, the advantage is the sum of terms $2(1-q)b-qa$ with $(a,b)$ the excluded effective masses. It decreases strictly between entries. Entry adds a positive payoff whenever the cell has positive probability and enters at the political cutoff. Once all cells pass the advantage remains zero.

If $k\ge1$ cells are still excluded immediately after the direct entry, there are at most $k-1$ upward strict switches, since the last entry can only restore equality. A cell with no correct mass may instead remain excluded to the end, giving the same upper bound. Simultaneous entries can only reduce the count. Starting positive, there are at most $k$ downward switches including any jump at $7/8$. This gives $2k-1\le2m+1$. With $k=0$ the advantage simply vanishes. The previous construction attains the bound.
\end{proof}

The count fixes the conditional experiment. If the composition of private signals itself changes with $q$, the step intervals and slopes used in the proof need not be preserved. With several initially blocked direct labels the jump dates can interlace. The argument above gives no sharp count for that larger class.

\paragraph{Why the timing of the public bit matters.} An adviser who can privately ignore a free observation can always reproduce the original policy. Public release instead changes the official's posterior even on cases where the adviser would prefer to disregard the reading. The count measures the possible changes in that institutional comparison as case mix varies.

\section{Sharp guarantees for the ministry}\label{h:appD}
\subsection{A sharp result with no predictive link}\label{h:secD.1}
In this appendix $\Gamma_0$ allows an arbitrary district type drawn before any action. Conditional on type, at every history the two national dockets have the same expected returns per unit of funded capacity, $x,y$ respectively. The next match is fresh. These conditions admit the correlated profile model of Section~\ref{h:sec8.4}. A change in funded access is allowed. A structural change in the per-unit docket after a test is outside $\Gamma_0$.

On either national docket allow any signal experiment obeying the .70 threshold, including ties as designated. Allow agency costs on either side of its effort threshold, possibly correlated with the state and signal. The substitute on refusal of $R$ is funded. For direct $F$ distinguish arbitrary selective delivery from a guarantee of execution after approval. A refused $F$ keeps $O$. Keep the household ledger and political payoffs of Section~\ref{h:sec5.3}, with no sponsor credit. Allow any diagnostic law, pilot private signals and assessment quality, any feasible delivery, verification and delay probabilities on the record alphabet of Section~\ref{h:sec5.4}, including missing reports. Actual votes and verified labels are truthful. Conditional histories may affect these kernels subject to the fresh match, stated incentives and timing. A public assessment is observed in the vote. No communication of the discretionary rule alters the current payoff or gives information about the fresh match. No extra endorsement or binding clause is available.

A launch earns expected gross flow at most $.20(.70)$ conditional on type and reaching the launch. Only a matched case can earn a positive unit. Its net flow is thus at most .06. Capacity is at most $.96^n$ after $n$ dates including any release of a holdback. Only one launch is allowed. National realized returns per funded unit lie in $[-41,19]$ including preparation, the pilot in $[-.48,.12]$. Two other evidence costs together never exceed .10. Thus $[-43,20]$ bounds total returns even with setup up to one. The extra validation below replaces an evidence action. The separate historical contract, when used, subtracts its stated price.

\begin{theorem}[Immediate filing]\label{h:thm18}
With selective direct failure put $a=32/7$, with guaranteed direct execution put $a=2$. Define
\[
 A_*=19+a,\quad K_*=A_*+17,\quad r_*=\frac{A_*}{K_*},\quad
 p_*=\frac{17}{K_*},\quad V=17r_*,\quad b=4+15p_*,\quad m_*=b-V .
\]
For $\Gamma_0$, at zero setup cost both optimal regrets and the optimum over office lotteries equal $V$. File $R$ with probability $r_*$ and $F$ otherwise. Its minimum expected welfare is $m_*-V$. Any information about the historical law alone leaves these values unchanged. These worst cases are attained when ties at the screen are approved as designated; if ties are excluded, the same values hold as a supremum of losses and an infimum of welfare that are approached but not attained.
\end{theorem}

\begin{proof}
Write $r_i$ for the two unconditional refusal masses under the future $R$. Obedience implies $r_1\le7r_0/3$. Even with delivery only of bad approvals the gross return in original units is at least
\[
 -2(.30-r_0)-r_1+r_0\ \ge\ -.60 .
\]
Pooling all cases in an approval signal and delivering only mistakes attains this bound. Perfect screening, correct delivery and the funded fallback give one. After preparation .05 and conversion, $-13\le x\le19$.

On direct $F$ the approved incorrect mass is at most $(3/7)(.30)=9/70$. Pool these cases with all correct ones, refuse the rest and deliver only mistakes to attain the gross minimum $-9/70$. With guaranteed execution the approved pool has nonnegative value and universal refusal attains zero. Perfect screening gives gross .30. Subtract .10 and convert to obtain $-a\le y\le4$. Every pair of values is feasible. Mix the binary recommendation and delivery cells separately for each docket, preserving the linear obedience inequalities, then draw the two schedules independently conditional on the same match. Incentive costs zero and two implement the delivery cells. If ties are excluded, move a vanishing mass of incorrect approvals to refusal at a binding screen. The same suprema follow.

Let $v=\max(0,x,y)$. Conditional on type, even granting the oracle knowledge of that type, the value is bounded by $\max\{v,.96v+.06\}$. This is an upper bound to average over types. For the proposed rule $J=r_*x+(1-r_*)y$. The maxima of $x-J,y-J,-J$ on the rectangle are $V,V,V-m_*$ respectively. In the delayed bound the first two maxima fall by $.04(19)$ and $.04(4)$ before adding .06, since $.96>\max(r_*,1-r_*)$. Also $m_*=32p_*-13>.06$. This proves the uniform upper bound. The lower corner gives the stated floor.

For sharpness fix the very same $h$ at the opposite corners
\[
 (+)=(19,-a),\qquad (-)=(-13,4).
\]
Let diagnostics be fair coins, pilots fail and all nonterminal records have identical kernels across corners. These conditions permit a common assessment with .80 accuracy. Both laws can be attached by products to any $h$. The informed values are 19 and 4, uniquely requiring immediate $R$ and $F$ respectively. Give $(+)$ mass $p_*$. Every prefiling history leaves this mass unchanged and both immediate filings earn $m_*>0$ on average. Testing consumes capacity with nonpositive flow. Thus even an adaptive office lottery earns at most $m_*$, against informed mean $b$. The lower corner with the same tests proves the maximin statement. A fee on $AH$ cancels in its own loss and adds exactly its amount to common regret, since the free offices already realize the two adverse informed values.
\end{proof}

\subsection{How much local validation suffices?}\label{h:secD.2}
The optional service in Section~\ref{h:sec8.3} may be bought once at any evidence date. It reveals on a hit the ranking of $x,y,0$ conditional on the district type, without revealing the next cohort. Its independent hit probability is $q$, its cost $c=.01$, its capacity factor $D=.96$. The formulas also hold for a uniform lower bound $q$ when equality is feasible. In particular a higher hit rate can only improve the specified rules.

\begin{theorem}[Coverage and the option to buy]\label{h:thm19}
Retain the notation of Theorem~\ref{h:thm18}. Set
\[
 w=D(1-q),\quad q_0=\frac{c+.04m_*}{DV},\quad q_1=\frac{131}{136},
 \quad C=.77,\quad E=.17+17w,\quad n=17+C-E .
\]
Both regrets and the lottery value at zero setup are
\[
 \begin{cases}
 V & q\le q_0,\\
 c+.04b+wV &q_0\le q\le q_1,\\
 17C/n &q_1\le q\le1 .
 \end{cases}
\]
On the first interval use immediate filing. On the second buy validation, filing the best on a hit and choosing $R$ with probability $u=r_*+.60/(wK_*)$ and $F$ otherwise on a miss. On the last interval buy with probability $17/n$, file the best on a hit, and file $R$ in every other event. The last two floors are
\[
 -c-w[13u+a(1-u)],\qquad
 -13(1-17/n)-(17/n)(c+13w).
\]
\end{theorem}
\begin{proof}
At the two adverse corners of Theorem~\ref{h:thm18}, an ordinary test can be simulated privately, any costs dropped and the remaining actions advanced. To see this, replace any filing with negative conditional mean by $O$. Prior to a hit, ordinary observations carry no information about the corner. After a hit the best filing is known. Moving these nonnegative conditional choices earlier cannot lower value. The only required comparisons are immediate filings and purchase with each of three null choices.

Up to $q_1$ use the old prior $p_*$. Both immediate active filings have loss $V$, and purchase followed on a miss by either has loss $c+.04b+wV$. Their equality gives $q_0$, equal to $1/360$ or $1/144$. The stated $u$ equalizes the two corner losses, belongs to $[0,1]$ and reaches one at $q_1$. Above $q_1$ give $(+)$ probability $(17-E)/n\ge p_*$. Immediate $R$ is now weakly best among immediate actions. Purchase with null $R$ has losses $C,E$ at the two corners, against $0,17$ for immediate $R$. The new prior and lottery equalize both comparisons at $17C/n$.

For the uniform upper bound let $N=1$ until $q_1$ and $N=n$ thereafter. The proposed payoff multiplied by $N$ is $Hv+Xx+Yy-Wc$ with rows
\[
\begin{array}{c|cccc}
 &H&X&Y&W\\\hline
 \text{immediate}&0&r_*&1-r_*&0\\
 \text{buy}&Dq&wr_*+.60/K_*&w(1-r_*)-.60/K_*&1\\
 \text{lottery}&17Dq&n-17+17w&0&17 .
\end{array}
\]
On each piece $0\le H\le ND$, $X,Y\ge0$. Thus subtracting the scaled payoff from either $Nv$ or $N(Dv+.06)$ leaves a convex function of the two docket returns. Check the four corners. At the two adverse corners the first expression equals the claimed scaled regret and the second is smaller since $.04v>.06$. At $(19,4)$ the loss is no larger than at $(19,-a)$ by monotonicity in $y$ with $v$ fixed. At $(-13,-a)$ the larger loss is $13X+aY+Wc+.06N$. On the middle piece the slack against this bound is
\[
 .04b+w m_*-.60(13-a)/K_*-.06>0 .
\]
On the last piece the slack is $17C-13(n-17+17w)-17c-.06n>0$, since $n-17+17w=.60$ and $n\le17.60$. The first piece was proved above. Monotonicity of payoffs gives the floors. This argument also bounds an oracle that can purchase. No exchange of optimization and expectation is used.
\end{proof}

\paragraph{Perfect but costly.} At $q=1$ optional validation still has regret $119/160$. Compulsory purchase against an unrestricted informed oracle costs .77 in the worst case. The plus corner forces this loss and filing the certified best attains it.

\paragraph{A limit on what a rank can establish.} Even instantaneous free knowledge of the best terminal action can leave regret. Take both national returns negative and identical prelaunch evidence. A perfectly informed trial official approves exactly matched cases. In one law every approval executes and the trial earns .06, in another every approval fails and it loses .08. The same terminal certificate prescribes $O$. If the launch probability is $u$, the losses are at least $.06(1-u)$ and $.08u$. The lower bound is $6/175$. The missing quantity is the direct return on the experiment itself.

\paragraph{Feasibility of the negative example.} A private signal revealing the match induces approval at posterior one and refusal at zero under \eqref{h:eq7}. Public disclosure adds nothing to such a signal. Effort costs zero or two implement the opposing trial outcomes without changing any prelaunch observation.

\subsection{A game over complete policies}\label{h:secD.3}
For the rest of this appendix impose Section~\ref{h:sec8.4}. The approved private and public pilot cells follow from \eqref{h:eq7} under their respective information sets. The official observes the local regime, and fresh signals have the same conditional law at every history and for every policy. A distribution over deterministic plans can therefore be implemented by drawing a private seed at appointment, including the random draws for unused histories. Conversely every randomized history policy induces such a distribution by fixing its random source. There are finitely many choices, observable histories and capacity levels. This argument does not permit lottery weights to change the official's current incentives. The enforceable commitments of Theorem~\ref{h:thm14} require their own response law.

For a finite adverse mixture on $(t,p)$ keep the hidden triple $z$ and two binary archive outcomes $a_1,a_2$, drawn in advance. A single law contributes initial mass
\[
 p_z\prod_{i=1}^2 s(t)^{a_i}[1-s(t)]^{1-a_i}.
\]
Average these masses over laws. Keep the dated state of Section~\ref{h:sec5.5}, the evidence date and the procedure attached to any pending receipt. Write $\xi$ for the resulting vector of unnormalized masses at a history, $k$ for capacity, and $\tau_z=2T-1$. The optimal continuation before setup is the maximum of
\begin{equation}\label{h:eq18}
 0,\quad \pm k\sum_{z,a_1,a_2}\xi_{z,a_1,a_2}\tau_z,\quad
 \left\{\sum_i\xi_i r_e(i)+\sum_o V(\xi\odot K_e(o),\,s'_o):e\text{ feasible}\right\}.
\end{equation}
Here $i=(z,a_1,a_2)$, $r_e$ is the net evidence flow and $o$ includes any due report. Use the current date's pre-drawn bit for $D_a$, the $I$ column for $L$ and the $P_b$ column for a pilot and its linked report. Apply the capacity factors exactly once. At zero dates or with no feasible evidence omit the last set. At mass zero use value zero. Induction by conditioning on the observable record proves \eqref{h:eq18}. Fixing the first choice yields the reversal table. Evaluating a plan instead of optimizing uses its chosen argument at each maximum.

A mixture of two laws with different archives cannot generally be reduced to one pooled $t$. For example, draw twice if the first result is good and file $R$ only after two successes, retaining $O$ otherwise. Under the equally weighted original pair its expected payoff exceeds that in the single balanced law on those profiles by $.96^2(7/128)$. The expected costs coincide. Replacing both success probabilities by their mean loses the correlation with the national return.

\subsection{A convergent certificate for arbitrary restrictions}\label{h:secD.4}
For fixed $p$, an informed planner can omit $D_a$. Its draws are independent of all target quantities given the law. Simulate the draw privately and save its fee. If a receipt is due, use $W$ instead. Otherwise move subsequent actions earlier. Conditional optimal terminal payoffs are nonnegative and evidence flows do not depend on remaining capacity. These changes cannot hurt. Thus each informed value is a maximum of affine functions of $p$ alone, including the setup charge. In particular it is convex. The same holds for $B$.

\begin{theorem}[Finite bounds for a continuum]\label{h:thm20}
Take any closed archive band and the restrictions \eqref{h:eq12}. Partition the band into closed intervals of maximum width $\delta$. Collect the vertices of the joint $(t,p)$ polytope in each interval. For either informed comparison, including a lottery under the common comparison, let $R_\delta$ be the finite game value on this union. Its optimal rule has worst loss at most $R_\delta+3\delta/8$. The true value is at least $R_\delta$. If the rule's minimum expected return on the union is $L_\delta$, its true floor lies in $[L_\delta-3\delta/8,L_\delta]$.
\end{theorem}
\begin{proof}
Any adverse distribution $\mu$ supplies the lower bound
\[
 \mathbb E_\mu B(P)-\max_{\text{allowed }j,\pi}\mathbb E_\mu J_P(j,\pi)
\]
with $B_j$ substituted for a fixed office when appropriate. Average the separately optimized informed values. The second term uses \eqref{h:eq18} on the joint masses, subtracting setup once for each candidate. The finite linear program minimizes a scalar upper bound on each column's expected loss over row probabilities. Its dual maximizes this lower bound over column probabilities. Finite linear programming duality applies. Generating a row at the current dual mixture is exhaustive by the recursion. Each strict violation inserts a new pure row, so exact solution requires only finitely many insertions.

Write a law in one interval as a convex combination of its vertices with weights $\alpha_i$. First hold $t$ fixed when combining their profiles. Plan returns are affine in $p$. For each component couple the two archive bits at $t$ and $t_i$ using the same two uniform draws. The probability of any disagreement is at most $2|t-t_i|/8$. Conditional on the hidden bits and the two archive draws, expected returns before setup lie in $[-1.2,1.005]$. The terminal part is at most one in magnitude, the pilot flow is in $[-.0515,.0025]$ for plain submission and within $[-.08,.005]$ for public submission under the fixed technology, with at most .10 other fees. A span of three suffices.

The setup cost cancels in the coupling. Thus the absolute difference between the actual plan return and the convex combination at the true vertex archives is at most
\[
 \frac34\sum_i\alpha_i |t-t_i|\le\frac{3\delta}{8}.
\]
The last inequality uses the bound $\delta^2/4$ on variance for an interval of length $\delta$ and the fact that $t$ is the mean. The oracle is bounded above by its corresponding convex combination. Both claims follow, including for mixed rows.
\end{proof}

\paragraph{Constructing the finite list.} Start with the profile polytope defined by the last two margins in \eqref{h:eq12}. Above each vertex retain the endpoints of the admissible interval in $t$ within a slice. Other vertices can only be on a slice boundary in $t$, since otherwise movement in $p$ can be accompanied by the same movement in $t$ as in $m$. At such a boundary cut the profile polytope at $m=t\pm\lambda$. Additional vertices are vertices of these sections. With $m$ fixed, normalization and the terminal margin give two equations, and at most two additional linearly independent local restrictions can bind. Enumerating supports of size at most four suffices, padding a degenerate support with zeros.

\paragraph{Attainment and endpoints.} The simplex of plan weights is compact. The worst loss is continuous in those weights by the uniform return bound, so a minimizer exists. Every convergent subsequence of optimal finite mixtures with $\delta\to0$ gives an optimal limit. For the displayed cases the computed certificates avoid a limiting argument by matching bounds directly. For open linear restrictions use only the closure of a nonempty feasible region, intersecting all restrictions first. Convex interpolation toward a feasible point approximates its faces while preserving strict inequalities. Payoffs are continuous there because the conditional vote laws are fixed. When a political tie changes the response, its actual cell and each feasible one-sided image must be treated separately.

\paragraph{What determines the setup threshold?} Write $R_j(f)$ for the common value at a fixed choice of office. The informed upper envelope is nonincreasing and one-Lipschitz in $f$. Standalone $R_j(f)$ are nonincreasing and $R_{AH}(f)$ is nondecreasing since the latter policy pays the full increase. The within-office values are invariant. Consequently the strict region is an initial interval in $f$, possibly empty. Solve the three games and compare $R_{AH}(f)$ with the smaller standalone value. Theorem~\ref{h:thm20} provides converging bounds even away from the displayed cases. Equality denotes a tie. It does not imply a strict gain in any nearby parameter direction.

\subsection{An upper bound for the informed ministry}\label{h:secD.5}
Let $M_j$ denote the largest gross informed value, before setup, at $m=1/2$ over all profile laws, ignoring local margin restrictions for the upper bound. For minority mass $q=\min(m,1-m)$ the following inequalities hold everywhere.
\begin{equation}\label{h:eq19}
 \begin{aligned}
 (M_A,M_H,M_{AH})&=(.252376112,.25217922128,.25340451872),\\
 B(P)&\le 1-2(1-M(f))q\le 1-1.492q .
 \end{aligned}
\end{equation}
To verify the first line, couple the two conditional distributions of $(I,P_b)$ on opposite terminal states. Each balanced law is a mixture of uniform pairs of profiles with opposite terminal bits. There are sixteen pairs. Convexity reduces the maximum to these pairs. For each, the informed adviser ignores the archive. The table gives the maximum for each pattern of differences by \eqref{h:eq18}.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule Bits differing besides $T$ & $A$ & $H$ & $AH$\\\midrule
Neither & .0025 & .0049 & .0049\\
Diagnostic only & .1804 & .1804 & .1804\\
Pilot only & .23406352 & .171562 & .23406352\\
Both & .252376112 & .25217922128 & .25340451872\\
\bottomrule
\end{tabular}
\end{center}
{\small\noindent\textbf{Scale.} Net of evidence costs, before setup, in dynamic units (.05 original). Each row maximizes over the four pairs with the given pattern.\par}

In particular the pairs $(000,111)$ and $(110,001)$ both reach all three maxima, with each bit balanced. Their equally weighted mixture leaves $T$ independent of the other bits. The pilot has mean flow $-.0245$ or $-.00455$ before any signal. A diagnostic can predict the pilot bit here. Even conditional on either diagnostic outcome, the expected pilot flow is negative, since the favorable weight is at most .62 and the two public flows are $-.014,.0049$. The best response to this adverse mixture earns zero before setup. This is a statement about expected plan returns under a common archive, distinct from the informed values in the separate laws.

At a known terminal bit a correct immediate filing gives one. A delay followed by perfect filing can give at most $.96+.005<1$. Decompose any profile distribution into balanced mass $2q$ and remaining mass on the majority terminal state alone. Convexity now proves the second line of \eqref{h:eq19} with $M(f)=\max_j(M_j-f_j)$, where $f_{AH}=f$, $f_A=f_H=0$. The argument applies even if a distribution used in the decomposition violates a local margin restriction, since the same conditional technologies still define its informed value.

\subsection{A verified sign and the value of further detail}\label{h:secD.6}
\begin{theorem}[Information before appointment]\label{h:thm21}
At $\lambda=0$ and any $\eta$, an exact comparison of $s$ with $7/16$ gives optimal common regret $M(f)+f_j$ in fixed office $j$ and within-office regret $M_j$, before verification costs. The minimum across offices or their lotteries is $M(f)$. No further information about $h$ can reduce these values. The indicated sign rule has gross floor zero.
\end{theorem}
\begin{proof}
Since $m=t$, immediate sign filing earns $|2t-1|$ before setup. Equation~\eqref{h:eq19} bounds the common loss by $2qM(f)+f_j$, and the own loss by $2qM_j$. At equality of the sign comparison use $O$. The two opposing balanced pairs of Section~\ref{h:secD.5} can share one $h$ with $t=1/2$. Give them equal probability. They yield informed common value $M(f)$ each, yet no adaptive rule can earn positive mean before setup. The same construction proves the own-office lower bound, and mixing offices cannot improve the bound for a free one. The minimum pre-cost return is attained at $t=1/2$.

In either strict-sign region mix a small common weight on the all-zero or all-one profile into both laws. Set $t$ to the new terminal frequency, use identical histories between laws and let the weight tend to zero. All three margins remain equal. The average optimized payoff and the informed average are continuous by the finite recursion. Thus the same bounds are sharp as suprema within each strict-sign region. At an exact measured rate away from the boundary the upper bound $2qM(f)$ is smaller. A census cannot lower the worst bound taken before the measurement.
\end{proof}

\paragraph{Who pays for the measurement?} For the contract comparison in Section~\ref{h:sec8.7}, the informed ministry already knows the law and buys no measurement. A compulsory incremental purchase therefore adds $k$ to regret and deducts $k$ from the floor. Under a within-office comparison requiring both parties to bear the same sunk measurement charge it cancels. Without authority to link refusal outcomes, this contract is unavailable.

\paragraph{What would invalidate sign filing?} For positive $\lambda$, take $t=1/2+\epsilon$ and $m=1/2-\epsilon$ with $0<2\epsilon\le\lambda$. Put the corresponding masses on $000,111$. The historical sign is positive but $R$ has negative expected value. The correct comparison then uses the entire residual set. Theorem~\ref{h:thm20} applies separately on each verified band.

\subsection{Certificates for the office tables}\label{h:secD.7}
\begin{theorem}[Price of discretion; computer-assisted]\label{h:thm22}
Under \eqref{h:eq12} at $\lambda=0$, the values and rules of Sections~\ref{h:sec8.6} and~\ref{h:sec8.7} attain the two fixed-office criteria and the indicated enlarged game, with the stated fee adjustments. For every $0\le\eta\le .05$ and $0\le f\le .0004$ the fixed joint office strictly beats both fixed rivals.
\end{theorem}
\begin{proof}
This proof is computer-assisted, except for $\eta\ge1/2$. The lower bounds are exact values of finite games on the listed vertices. The matching upper bounds rest on a certificate, inequality \eqref{h:eq20} below verified on every chord between vertices by Bernstein coefficients, which is computed by the programs in the repository and not printed here; the second statement rests on the same certificate at twenty points. We give the finite rational verification, including how to reproduce the bounds without a discretization of nature. For $\eta\ge1/2$ the next theorem supplies a separate analytic proof. For each remaining row put $t=m$. Enumerate vertices by taking a support of size $k=1,2,3$, imposing normalization and $k-1$ independent equalities
\[
 \sum_z p_z(z_i-z_3)=\pm\eta,\qquad i\in\{1,2\}.
\]
Keep nonnegative solutions satisfying both inequalities and remove duplicates. At a vertex the active rows must span the support or a sufficiently small perturbation in both directions is feasible. Hence the list is exhaustive. It has $7,64,64$ members for $\eta=0,.05,.25$ respectively, counting each distinct law once.

\paragraph{Lower bound.} Restrict to listed vertices with $t=0,1$. Compute the game of Theorem~\ref{h:thm20} on this subset. The informed gross value is one for every office. Every adverse mixture on this subset therefore tests both criteria, allowing for setup. A useful way to reproduce the exact calculation is to start with $O$, solve the restricted game, optimize \eqref{h:eq18} against the dual weights in each available office and insert a strictly better row until none remains. The resulting dual probabilities and all selected pure trees are stored with the programs in the repository. For each row an independent check recomputes
\[
 1-\max_{j\ \mathrm{allowed}}\{V_j(\text{mixture})-f_j\}
\]
from the vote and receipt tables of the selected plans and compares it with the reported common value. At zero fee the fixed-office lower bounds apply unchanged to own losses. For the original two pure laws alone, the mixtures of Appendix~\ref{h:secC.2} equalize the two returns. Substitution into \eqref{h:eq18} under the displayed $p_j$ gives the same value. Subtracting from one recovers .767357171, .749903069 and .746804357 in order.

\paragraph{Uniform upper bound.} For any selected mixture compute the expected payoff conditional on each of eight profiles and each of four ordered archive outcomes. This gives 32 entries $v_{zab}$. Define $v_{ab}(p)=\sum_z p_z v_{zab}$. The true payoff is
\[
 J(p,t)=(1-s)^2 v_{00}(p)+s(1-s)(v_{01}(p)+v_{10}(p))+s^2 v_{11}(p).
\]
These polynomials are checked separately for each pure profile at $t=0,1/2,1$; three evaluations identify a quadratic. At a fixed $t=m$, it suffices for the claimed regret $R$ to verify
\begin{equation}\label{h:eq20}
 J(p,t)+R-1+1.492\min(t,1-t)\ge0 ,
\end{equation}
by \eqref{h:eq19}. At fixed $t$ this is affine in $p$. A vertex of the slice $m=t$ lies at an original vertex or on an edge. Otherwise the smallest containing face has dimension at least two and permits a two-sided movement at constant $m$. It therefore suffices to check all chords between pairs of vertices, including their endpoints. If $J$ does not use the archive it is affine and the expression is concave, so just the vertices suffice.

Along a chord, $p,t$ vary affinely. Split at $t=1/2$ if crossed. The expression on either part is a cubic or lower polynomial $g$ in the rescaled coordinate $x\in[0,1]$. Its Bernstein coefficients are
\[
 \left(g(0),\ g(0)+g'(0)/3,\ g(1)-g'(1)/3,\ g(1)\right).
\]
Indeed use the four basis functions $\binom{3}{i}x^i(1-x)^{3-i}$ and match both values and derivatives at the ends. These functions are nonnegative and sum to one. Hence nonnegative coefficients certify the interval. Bisect any remaining segment using successive adjacent averages of the coefficients, which give the restricted polynomials by expansion. The finite checks end with no negative lower bound. This is a certificate for the displayed plans. Theorem~\ref{h:thm20} supplies the general convergence guarantee when a polynomial has an unresolved interior zero.

For the floor apply the same computation to $J$ alone. The smallest coefficient is a lower bound, the best evaluated endpoint an upper bound. Bisect a segment of lowest bound until the gap is at most $10^{-12}$. Even in the last row of the office table, using only the original pair would give a positive floor of .111632435. At $t=m=1/2$ that archive rule earns about $-.011440384$. The true minimum is lower still.

\paragraph{Fees and randomization.} A fixed joint plan adds $f$ to common loss on the adverse columns and at most $f$ elsewhere, since $B$ cannot rise. For a free standalone plan the adverse value is unchanged and the upper bound cannot increase. An own-office charge cancels. Restricting the game to lotteries over standalone plans yields the same lower bound as $H$ in every reported case, by checking both offices in the dual response. The upper bound is the feasible $H$ plan.

For the full lottery take the minimizing mixtures on the endpoint game at $f=0,.002,1$ for the first two rows. For $\eta=.25$ use the free minimizing mixture at $f=1$. For each plan mixture with joint weight $w$, remove its setup charge and use \eqref{h:eq20} with intercept $a$. Equivalently use the charged return and $R=a+wf$, since the charges cancel in this test. The lower envelope of these lines is a uniform upper bound, with each line attained on some endpoint column. Intersect consecutive lines using
\[
 f_i=\frac{a_{i+1}-a_i}{w_i-w_{i+1}} .
\]
At zero, one and the intersections, solve the endpoint dual and repeat the full response check. Between adjacent prices interpolate the two adverse probability vectors linearly. For every pure plan the resulting average loss is affine in the price, since the informed value on the support is one and the setup cost is independent of the column. Its lower bound at the two ends therefore extends to their entire segment. The matching envelope proves optimality. The corresponding floor subtracts $wf$ at all laws.

\paragraph{A full interval of local responses.} For $i=0,\ldots,19$ set $l=i/400$, $u=(i+1)/400$. The feasible classes are nested in $\eta$. At $l$ take the smaller of the two standalone lower bounds from the terminally certain laws. At $u$ take the certified joint upper bound at zero setup, using \eqref{h:eq20}. These are valid on the entire closed interval, also for the lower bounds at positive fees because some free office achieves one on the adverse support. Subtract the upper bound from the lower. The smallest of the twenty differences exceeds .00042834 by rational comparison. Allowing .0004 for the extra charge still leaves a strict gap.
\end{proof}

\paragraph{Reproduction.} The programs in the repository store each interval's lower mixtures, upper policy and margin. The vertex counts $7,64,64$ were also recomputed by an independent vertex enumeration of the profile polytope.

\subsection{The archive with unrestricted local dependence}\label{h:secD.8}
\begin{theorem}[Switch from retesting to immediate filing]\label{h:thm23}
Let $\eta\ge1/2$. Put $e=\min(\lambda,11/24)$ and define
\[
\begin{aligned}
 h&=.23-.24e,& U&=(5-e)(576e+1849)/20000,\\
 p_K&=U/(U+V),& V&=(e+4)(2375-576e)/20000,\\
 p_R&=(123-24e)/224,& p&=\min(p_K,p_R),\qquad g=h-.24p .
\end{aligned}
\]
For free offices both optimal regrets and the enlarged value are $1-g$. For $\lambda<11/24$ use $S$ of Section~\ref{h:sec8.8}, replacing it with
\[
 \begin{cases}
 K\text{ with probability } .24/(U+V)&\text{if }G(e)\ge0,\\
 \text{immediate }R\text{ with probability }3/28&\text{if }G(e)\le0,
 \end{cases}
 \qquad
 \begin{aligned}
 G(e)={}&27648e^3-39120e^2\\[-2pt]
 &{}-545278e+234755 .
 \end{aligned}
\]
Either mixture works at the unique root, $.421572022696\ldots$. At and above $11/24$ retain $O$. The fixed joint fee adds $f$ to common regret and leaves within-office regret unchanged.
\end{theorem}
\begin{proof}
For the lower bound use two laws. In the first $T=0,t=e$, in the second $T=1,t=1-e$. In both, the other bits are independent fair coins. These laws are feasible since $\eta\ge1/2$. Each oracle earns one. Give the second law probability $p$. A diagnostic and a trial are uninformative about $T$ even given archive records. The mean trial flows are $-.0245,-.00455$ and a diagnostic cannot improve their selection, since the pilot bit is independent. Privately simulate these actions and their delayed labels, dropping the costs and moving the remaining decisions earlier as in Theorem~\ref{h:thm19}. Capacity is weakly greater under this change. A terminal decision with negative conditional mean can be replaced by $O$.

The two success probabilities are $a=(3+e)/8$ and $b=(4-e)/8$. With terminal sign $y=2T-1$ and success rate $s$, the two payoffs are
\[
 S_y(s)=.96(2s-1)y-.01,\qquad
 K_y(s)=.96s y+.96^2(1-s)(2s-1)y-.01(2-s).
\]
Thus $S$ earns $(h,h-.24)$ and $K-S=(-U,V)$. The prior gives $S$ value $g$ and $K$ no more, since $p\le p_K$. Direct substitution gives $4480000(p_R-p_K)(U+V)=G(e)$, decreasing through zero between .421 and .422.

\paragraph{Why no other archive policy helps.} After a failure the signed posterior numerator is $d_-=p(1-b)-(1-p)(1-a)$. After one success and one failure it is $d_\pm=pb(1-b)-(1-p)a(1-a)$. At $p=p_K$ multiply these quantities by $U+V$ to obtain respectively
\[
 -\frac{(e-5)(e+4)(576e-263)}{80000}<0,\qquad
 \frac{(e-5)(e+4)(192e-271)}{1280000}>0 ,
\]
where $e\le .422$. At $p=p_R$ they equal $(8e-13)/1792<0$ and $(48e^3-70e^2-946e+453)/14336>0$. The latter numerator decreases to a positive endpoint at $11/24$. As $b>a$, a first success or two successes favor $R$ and two failures favor $F$. Retesting after success cannot change the filing and costs time and money. After failure the choice is exactly between the continuations of $S$ and $K$.

For $p=p_K$ the differences between $g$ and immediate $R,F,O$, multiplied by $2000000(U+V)$, are
\[
 G(e),\qquad G(e)+192000e-51000,\qquad G(e)+96000e-25500 .
\]
The first is nonnegative on this branch and the last two decrease to positive values even at .422. At $p=p_R$ the differences are $0,(11-24e)/56,(11-24e)/112$. This proves the lower bound against every policy. Both prescribed mixtures equalize the two law payoffs at $g$ on their respective branches.

\paragraph{Uniformity.} For $\lambda<11/24$ write $J_y(t)$ for the proposed mixture conditional on $T$. By differentiation of $S_y,K_y$ at $s=(3+t)/8$, $J_1$ is nondecreasing, $J_{-1}$ nonincreasing and both are .30-Lipschitz. Their sum at a common $t$ is at least $-.04$, since only test fees survive. With $q=\min(m,1-m)$ the majority sign earns at least $g-.30q$ by $|m-t|\le e$ and equality at the adverse targets. Pairing masses of opposite signs gives
\[
 J\ge(1-2q)(g-.30q)-.04q\ge g-(2g+.34)q.
\]
Since $0\le g\le .23$, \eqref{h:eq19} proves the desired regret. At the ceiling $p=1/2$, $g=0$. The same pair remains admissible thereafter and $B\le1$. The floor below the ceiling follows by taking $m=\max(0,t-\lambda)$ or $\min(1,t+\lambda)$, since the payoff is affine in $m$. Both margins are attainable. On each clipped interval apply the cubic enclosure of Section~\ref{h:secD.7}. This gives the table in Section~\ref{h:sec8.8}.
\end{proof}

\subsection{A private lottery over sign purchases}\label{h:secD.9}
At exact transport the value of the sign comparison changes if the ministry can randomize the decision to obtain it. The law is fixed before the draw. Use the same choice of offices as in the corresponding unmeasured common-regret calculation. Let $R$ be its optimum, and let $k$ be charged only when the comparison is purchased. The informed office freely declines. The following argument applies to the displayed margin rows with the endpoint dual and uniform certificate \eqref{h:eq20}, with a free office available for the sign filing.

Fix a purchase probability $\rho$. Under the unmeasured adverse distribution, all laws have informed payoff one, and declining gives expected loss at least $R$. Even a purchased answer cannot yield more than one before the measurement fee. The lower bound is therefore $(1-\rho)R+\rho k$. For an upper bound, use the certified unmeasured rule when declining. Otherwise implement sign filing. Write $q=\min(m,1-m)$. The former rule gives net welfare at least $1-1.492q-R$, the latter $1-2q-k$. By \eqref{h:eq19}, subtracting their mixture from the informed upper bound gives at most
\[
 (1-\rho)R+\rho k + \big[1.492+.508\rho-2(1-M(f))\big]q .
\]
Since $M(f)\le .25340451872$, the bracket is nonpositive for
\[
 0\le\rho\le \frac{.508-2(.25340451872)}{.508}.
\]
Thus for a nonempty interval of positive shares the lower bound is exact. Some purchase strictly helps if and only if $k<R$, and a small positive share ties at equality. This conclusion does not require that the lottery just constructed remain optimal at larger shares.

\paragraph{Example.} At $\eta=f=0$ the purchase threshold rises from .493399838 for fixed contracts to $R=.746804357$ for private purchase. In this row the unmeasured policy ignores the archive. Its payoff is affine in the profile law, as is the sign payoff on either side of $m=1/2$. The informed payoff is convex there as a maximum of linear returns for policies that do not need an independent archive when the law is known. For $\rho=.30$ the endpoint bound is attained. To check the upper bound, evaluate the mixture at the seven original vertices and the four distinct additional intersections of chords with $m=1/2$. They contain all vertices of the two slices. An exact check gives .672763050 at $k=.50$. This is optimal at the stated share. Section~\ref{h:sec11.8} solves for all shares and questions in the different renewal problem.

\section{Optimal investigation under equal authority}\label{h:appE}
\subsection{A recursion on observable records}\label{h:secE.1}
For any barrier, implement $R$ and $R_2$ with the respective matching or mismatching registry table. For the matching version the approval failure mass is .20, the registry execution masses are .30 good and .10 bad, and substitution masses are .20 harmful and .20 beneficial. For the mismatching version the last two masses are .25 and .15. Thus the original-unit returns including preparation are
\[
 .30-2(.10)-.20+.20-.05=.05,\qquad
 .30-2(.10)-.25+.15-.05=-.05.
\]
Direct $F$ executes only in eligible cases, on .15 or .05 of filings, and costs .10. This proves the signed returns. The official uses the corresponding approval signal from Section~\ref{h:sec5.2}. All three potential signals and agency costs can be drawn independently conditional on $b$ and a common fresh $C$. The posterior checks there apply separately. Reports from prior investigation convey nothing about this fresh match conditional on $b$. Only the selected docket settles.

Let $h$ store ordered actions and records, the remaining budget and calendar, the list and last specialist. With prior $p$, let $x_i=p_i\Pr(h\mid b=i)$ excluding probabilities of the policy's own draws. Write $|x|=\sum_i x_i$ and $k=.96^t$. Index the three active remedies by their correct causes. When stopping is allowed the gross continuation at this history is
\[
 L(h,x)=k\max\{0,\ \max_{i\text{ prepared}}(2x_i-|x|)\}.
\]
Let $K^a_i(o\mid h)$ be the ordered file ratio from \eqref{h:eq13}, the contact law of Section~\ref{h:sec9.4} or the unit atom of $G$. Zero-probability continuations carry zero weight. For each legal action $a$ and record $o$, let $x_o=x\odot K^a(o\mid h)$, let $c(a,o)$ be its actual bill in points, and update to $h_o$. Then
\begin{equation}\label{h:eq21}
 V(h,x)=\max\left\{L(h,x),\
   \max_{a\text{ feasible}}\sum_o
     \left[V(h_o,x_o)-|x_o|c(a,o)/100\right]\right\}.
\end{equation}
Feasibility checks the full reserve, time, remaining sources and candidate requirements before observing $o$. A compulsory charter suppresses $L$ until both specialists have worked. Delete a choice if any required continuation is infeasible. A joint rule cannot decline a required second service on a favorable first result.

\begin{theorem}[Investigation and the value of a shared budget; computer-assisted]\label{h:thm24}
For every prior and every allowed parameter in Sections~\ref{h:sec9.2}--\ref{h:sec9.4}, recursion \eqref{h:eq21} gives the optimal value over all admissible history policies. At the benchmark, with three dates and variable budget, the joint office strictly beats the better standalone office exactly for $B\ge7$. Its optimal first actions and the three values are those in Section~\ref{h:sec9.5}. At ten points and at most two dates there is no strict gain.
\end{theorem}
\begin{proof}
The first statement is proved below in general. The benchmark statements are exact finite computations with \eqref{h:eq21} in rational arithmetic, carried out by the programs in the repository. At exhaustion of dates the only possible action is settlement. The earlier cost is sunk and $L$ uses the correct unnormalized likelihood. At any intervening history, condition on the next observation. The next record includes the verification marker, and a repeated file result has the conditional law given the entire first batch result. Since the research bill and updated menu are determined by that record, induction gives the displayed sum. A randomized choice averages these values with weights that cannot depend on $b$ once $h$ is fixed. The official responds only to the actual filing and fresh signal given the barrier. Thus randomization cannot improve the prior optimum. This argument also proves the version requiring both services on every path.

For the numerical calculation, at ten points the following are the optimized values after fixing one initial action. The columns allow all feasible continuations.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
First choice & $A$ & $H$ & $AH$\\\midrule
Best immediate filing, including $O$ & 0&0&0\\
$G$ & .307920 & .421520 & .421520\\
$S$ & .332000 & .252000 & .542461\\
$U^-$ & --- & .276000 & .444662\\
$U^+$ & --- & .452000 & .600202\\
$Q_0^-$ & --- & .172740 & .455163\\
$Q_0^+$ & --- & .225200 & .510946\\
$Q_1^-$ & --- & .172740 & .438015\\
$Q_1^+$ & --- & .225200 & .499129\\\bottomrule
\end{tabular}
\end{center}
{\small\noindent\textbf{Scale.} Dynamic units (.05 original). A dash means the service exceeds the available appropriation. $Q_2$ needs a prepared rewrite.\par}

To reproduce the comparisons, at each node enumerate stop, the next unused batch, generation while unavailable, and each unused open or permitted binary inquiry at either effort level. For a contact multiply the reach probability by the four response cells, merging identical visible records before maximizing. Cross these masses with the ordered file probabilities. Summing the resulting terminal rows gives the table.

At three dates a path uses at most two batches and one local appointment. Using both specialisms takes at least three dates, leaving room for just one batch and the inquiry on such a path. With $G$ and only scans the largest possible research charge is 21 points in $H$, where two contracted batches can be followed by generation. With only the local appointment and generation the maximum is 16. With one of each specialist it is 19. Evaluate all integer budgets from zero through 21. At 21 all paths are affordable. The comparison is constant between consecutive integers. Scoring each complete transcript by the joint likelihood, with all bills charged at settlement, gives the same values as the successive charges in \eqref{h:eq21}. At two dates no change of specialist is possible. Any single-specialist strategy can be adopted by its native standalone office. At three dates the first possible combination reserves $2+3+2=7$ points. Comparing the attained returns to the standalone columns proves the result.
\end{proof}

\paragraph{Why the budget entries change.} With a screen first at seven points, the true lead is reached with probability .656. The total contact rate is $(41/60)(.96)+(19/60)(.25)$. Disagreement arises from a false reply on the correct route or a true negative on a wrong route. Its probability is
\[
 (41/60)(.96)(51/320)+(19/60)(.25)(13/64+9/20)
 =.1562557291\ldots .
\]
Thus the average bill is $6.1562557291\ldots$ points. At ten the open interview uses six points and the contingent screen costs three on $7/15$ of paths. The two remaining branches have posterior masses as in Section~\ref{h:sec9.6}. After noncontact the signed benefit from following leads 1 and 2 is $.6(.8)-.075(1.2)=.39$. Following all leads after refusal yields $2[.4(.85)+.6(.6)]-1=.40$. Equation~\eqref{h:eq14} follows.

\paragraph{Reconstructing group welfare.} At any settlement let $r,f$ be remaining capacity times the indicators for either registry version and a direct assisted filing, respectively. Let $h$ be harmful substitutions and $d$ direct executions as specified above. Adoption is $.8r+d$. Eligible payments are $3(.7r-h+d)+h$, other payments $.1r+h$. Multiply the changes from the ledger in Section~\ref{h:sec2.4} by 20, deduct $r+2f$ plus research fees from treasury and take expectations over transcripts. Each payment to an eligible claim counts once. Net welfare equals eligible gains less all fees. Persistence includes expiration, unused capacity, failed approvals and refused direct requests.

\subsection{Continuous boundaries for combining evidence}\label{h:secE.2}
\begin{theorem}[Three changes in the research environment; computer-assisted]\label{h:thm25}
At the benchmark in Section~\ref{h:sec9.7} vary one parameter at a time over $[0,1]$. The joint value strictly exceeds both standalone values exactly on the following intervals, with equality to the better one everywhere else.
\[
 \nu<\frac{2455269}{3200759},\qquad
 \gamma<\frac{223991}{239616},\qquad
 \rho>\frac{625275}{2859142}.
\]
For varying $\nu$ an optimal opening progresses from $Q_0^+$ to $U^+$ to $G$ at $750177/5341327$ and $13917/14905$. For varying $\gamma$, $U^+$ always suffices as the first action. For varying $\rho$ use $S$ up to $899675/2441738$, then $U^+$. At each change either adjacent plan attains the value.
\end{theorem}

\begin{proof}
The proof reduces the statement to finitely many exact evaluations of \eqref{h:eq21}, carried out in rational arithmetic by the programs in the repository. For a fixed complete policy the expected return is affine separately in each parameter. This is immediate for the prior, follows by conditioning on the single common key failure for $\gamma$, and follows from a single contact opportunity for $\rho$. This argument would fail with a new independent stale event per screen or a second contact. Define the row of a tree as its two expected returns at the ends of the relevant parameter interval. Include decisions for every potential label, even those that have zero probability at an endpoint. At an interior point optimize the weighted sum of those two columns by \eqref{h:eq21}, carrying the separate masses of both columns at every record.

For clarity, the following calculation generates the entire upper envelope. Start with optimizing lines $l,r$ at the endpoints of an interval. If one line attains both endpoints, retain it. Otherwise evaluate the unrestricted optimum at the interior crossing of $l,r$. If it equals their common value, retain $l$ to its left and $r$ to its right. If greater, split at the crossing using the new maximizing line. A plan optimal at two endpoints is optimal between them since differences are affine. With finitely many distinct lines only finitely many crossings are possible, so the subdivision terminates. Keep the maximizing tree for every open segment.

The following table gives all left endpoints of active joint lines. Its entries allow a direct check by evaluating \eqref{h:eq21} at both ends of each segment with the same candidate tree. The programs in the repository also test each midpoint by reconstructing household accounts. Standalone and joint intersections are all computed before rounding.

\begin{center}\small
\begin{tabular}{@{}lp{.82\linewidth}@{}}
\toprule
Parameter & \raggedright Left endpoints of successive joint policies\tabularnewline\midrule
$\nu$ & \raggedright $0,\ 368063/3827273,\ 603061/6121547,\ 750177/5341327,\ 3/19,$ $29/159,\ 880631/1626121,\ 181/311,\ 2455269/3200759,\ 13917/14905$\tabularnewline[4pt]
$\gamma$ & \raggedright $0,\ 2/17,\ 13/23,\ 141047/156672,\ 223991/239616$\tabularnewline[4pt]
$\rho$ & \raggedright $0,\ 625275/2859142,\ 899675/2441738,\ 20/29$\tabularnewline\bottomrule
\end{tabular}
\end{center}
{\small\noindent\textbf{Scale.} Dimensionless fractions. Each last interval ends at one.\par}

The numbers of positive-length active lines for $(A,H,AH)$ are $(10,5,10)$, $(3,2,5)$ and $(1,2,4)$. Merge their endpoints and insert the crossing of standalone values in each resulting interval if strictly interior. There are 23, 10 and 7 nodes respectively. Direct substitution gives the strict inequalities of the theorem at those nodes, with zero differences on the complementary nodes. The maxima are reached at $2329/6887$, $13/112$ and $49/64$ with respective gains
\[
 \frac{320266011}{2152187500},\qquad
 \frac{1987291}{10937500},\qquad
 \frac{421609}{2500000}.
\]
On every intervening segment the gain is affine. This proves the interval statements and Figure~\ref{h:fig7}.
\end{proof}

\paragraph{How the additional investigation changes.} Under the stale probability experiment the joint office follows the interview answer whenever one is obtained. At low $\gamma$ it screens on either unresolved branch and follows all leads. At $2/17$ the zero label ceases to justify filing after noncontact. At $13/23$ the same happens after a refusal. At $141047/156672$ the screen itself ceases to pay on refusal. Finally it ceases to pay after noncontact. These are posterior and price changes within a common publication regime.

For the reach experiment the first strict gain comes from calling only after a zero label. This partitions cases using the error most likely to be shared by repeated searches. At still higher reach the office acquires local evidence first and can skip a large share of searches. In the last interval a zero label after noncontact again leads to abstention. All switches compare the value of acquiring an observation with the value of preserving capacity for the current filing.

\subsection{The incentive threshold}\label{h:secE.3}
\begin{theorem}[A change in the order of work; computer-assisted]\label{h:thm26}
Fix ordinary verification at $1/4$ and vary intensive verification $q\in[1/4,1]$ at the ten-point benchmark. $V_A=.332$ throughout. For $q<1/3$,
\[
 V_H=\max\{.276,\ .64[.6+(.25-.15q)(2q-1)]-.06\},\qquad
 V_{AH}=\frac{11112236609}{24000000000}.
\]
The local office switches to intensive open inquiry at $(13-\sqrt{85})/12$. The joint office screens first and applies ordinary targeted verification. At and above $1/3$ the local and joint offices conduct intensive open inquiry first, earning .452 and .6002016.
\end{theorem}
\begin{proof}
The three coefficient maxima below are exact finite computations with \eqref{h:eq21}, carried out in rational arithmetic by the programs in the repository; the rest of the argument is analytic. Below the truth threshold an intensive contact yields truthful untempted mass .6, and tempted respondent mass $.25-.15q$ with signed contribution $2q-1$ per respondent. Multiply by mean reach $2/3$ and capacity .96 and subtract .06 to obtain the open policy in the maximum. It follows every response and abstains on either null. Comparing to .276 gives the stated crossing.

To verify global optimality, rescale the interval below the threshold by $x=12q-3$. There is only one contact. Participation is affine on this branch and verification is linear, so every policy has a polynomial of degree at most two, including all costs. Evaluate the three unconditional returns $a,b,c$ at $x=0,1/3,2/3$. The Bernstein coefficients on the closed polynomial extension to $[0,1]$ are
\[
 a,\qquad -5a/4+3b-3c/4,\qquad a-3b+3c.
\]
This follows by substituting in the basis $(1-x)^2,2x(1-x),x^2$. Maximize each coefficient separately over policies. Signed weights here define linear objectives on terminal path contributions, so backward maximization remains valid without dividing by any signed history mass. The three maxima for $AH$ all equal the stated fraction, attained simultaneously by the seven-point plan. For $H$ excluding initial $U^+$ all equal .276. With initial $U^+$ they are $.256, .269333\ldots,211/750$, attained by the displayed rule. The basis is nonnegative and sums to one, proving both upper bounds. Office $A$ cannot afford any contact.

At $q=1/3$ truthful ties apply. For every higher $q$ all participants remain truthful. The verification marker then provides only an independent random draw given a reply. It can be simulated privately, with filing, charge and deadline unchanged. The ten-point solution applies on the entire closed upper branch. The left polynomial limit alone would give the wrong value at the tie.
\end{proof}

\subsection{Errors that more computing cannot resolve}\label{h:secE.4}
\begin{proposition}[The first feasible correction]\label{h:prop9}
Under the prior of Section~\ref{h:sec9.8} and a fully stale index, a filing that correctly distinguishes cause 2 on some positive-probability histories without any false alarm needs at least four points under $H$ or $AH$, thirteen under $A$. These bounds are sharp even with just one available date. Three points and one date under $H$ or $AH$ suffice to improve welfare without correcting any duplicates. With a fully linkable file a single two-point in-house screen instead separates both causes surely.
\end{proposition}
\begin{proof}
On the stale file the observed index is zero for either cause. $G$ changes the menu and produces no data. By induction over chosen actions, every privately randomized file-only history has the same distribution under both causes. A positive probability of $R_2$ under cause 2 would then also be a false alarm. More generally at any posterior equal to the prior the expected gains of $R,F,R_2$ are $.2,-1,-.2$ per unit capacity. Waiting costs capacity, so .2 is sharp without field evidence. The prior mean with informed filings under sufficient resources is $.6+.4(.95)=.98$. Thus the unavoidable mean loss on the old information alone is .78.

The cheapest inquiry is targeted, and it cannot supply the missing procedure. Add at least one point for $G$, or buy an ordinary open interview directly. One date of open inquiry suffices by filing $R_2$ only on a verified duplicate report. This happens with probability $.5(13/64)$ conditional on cause 2 and never under 0. The price includes the contracting premium when applicable. By contrast a linkable file has $\gamma=0$ and a valid cross-reference in every position, so the single label is correct and supplies the procedure.

For the welfare optimum at three dates, apply \eqref{h:eq21}. With three local points the ordinary question about 0 gives $O$ on noncontact and verified negative, $R$ otherwise. This one-date rule earns $.96[.6(.96)-.4(.25)(1-13/64)]-.03=.44646>.2$. At four, those two branches instead use $G$ and $R_2$, correcting fraction $.75+.25(13/64)=.80078125$ of duplicate cases. With six, intensive checking makes either negative sufficient, increasing this to $.75+.25(.8)=.95$. At both prices the old cause has false-alarm probability .04 from noncontact. For instance the old cause contributes expected signed filing benefit $.96^2-.04(.96)^2$ before research costs under these latter rules. Each inquiry costs its scheduled fee and each use of $G$ adds .01. The known stale batch is redundant and consuming extra dates cannot improve these continuation values. No field action can identify both causes surely since all available frames leave positive noncontact probability under both.
\end{proof}

\subsection{Robustness to an unknown common error}\label{h:secE.5}
For a fixed archive band and transport bound, feasible ordinary registry frequencies $p_0$ form a closed interval, intersected with $[0,1]$. Impose an optional cap $p_2\le u$. Take any closed interval of $\gamma$. Draw the full law before the office lottery. Conditional on each law the barrier probability vector and the common stale shock describe different sources of uncertainty. An informed planner knows both parameters and sees neither draw.

\begin{theorem}[How reliable must the file be?; computer-assisted]\label{h:thm27}
Use equal rights, ten points and three dates. The exact common and within-office games reduce to products of vertices of the frequency polygon and endpoints of the stale interval. When all frequencies are feasible and $\gamma\in[0,c]$, joint research strictly improves on every standalone office lottery exactly when
\[
 c<c_*=\frac{1092561961}{1204112404}=.907358779\ldots .
\]
For $c\ge c_*$ a field-only rule attains common regret $158582307419/291847166900$ and is optimal even for the joint office. Randomizing over all three offices cannot improve on $AH$.
\end{theorem}
\begin{proof}
The reduction and the certificate below are exact; the best responses to the certificate mixtures and the two bounds for $0\le c<1/4$ are finite computations with \eqref{h:eq21}, carried out by the programs in the repository. For every fixed plan the return is affine in frequencies for fixed $\gamma$ and affine in $\gamma$ for fixed frequencies by \eqref{h:eq13}. The informed envelope minus this return is separately convex for either comparator. Successively maximize over the two sets of vertices. This uses common weights on whole laws, including both file batches. Every point of the frequency polygon lifts to a feasible history by the construction in Section~\ref{h:sec9.10}. The polygon has vertices at the two allowed ends of $p_0$ or $p_0=1-u$ if included, and $p_2$ zero or $\min\{1-p_0,u\}$ at those frequencies. Redundant points are harmless.

The finite matrix has complete plans for rows and laws for columns. Form each column benchmark by \eqref{h:eq21} under its own law. Given adverse weights, maximize average return by the same recursion with separate unnormalized masses for each law. The optimizer sees the transcript alone. As in Theorem~\ref{h:thm20}, solve the restricted matrix beginning with $O$ and add any strictly improving response until there is none. The resulting dual mixture supplies the lower bound and the randomized policy the matching upper bound. The joint office can run every standalone plan at weakly lower charges while reproducing its history and meeting its reserves. Hence even a lottery of all three cannot improve on the joint optimum.

\paragraph{An equalizing field rule.} For the rest of the proof use cause order $(2,1,0)$, so the informed column values at pure causes are $(.95,1,1)$. The following three field plans use no index.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item Ask $Q_1^+$. File $F$ after yes or refusal. After a negative or noncontact generate and submit $R_2$.
\item Ask $U^+$. Follow the reply and retain $O$ on either unresolved record.
\item Modify the preceding rule by generating and submitting $R_2$ on noncontact.
\end{enumerate}
Their net welfare vectors in dynamic units are the rows of
\[
 W=\begin{pmatrix}
 .76802& .834336&-.98302\\
 .324& .4776& .5544\\
 .7798& .19812& .36808
 \end{pmatrix}.
\]
Weight the rows by $(413255500,7157589817,1184569690)/8755415007$. The three losses are equal to the stated regret $h_*$. A matching distribution of causes is
\[
 y=(1033635819,1287554645,597281205)/2918471669 .
\]
Each row earns $u_* =64048340193/145923583450$ against $y$. At $\gamma=1/4$ maximizing \eqref{h:eq21} separately for $A$ and $H$ at $y$ gives no more than $u_*$. This forces standalone regret $h_*$ for all $c\ge1/4$. The distribution $y$ is the only possible aggregate cause distribution in a dual certificate for equality. Indeed all row weights are positive, so all three field plans must be best responses. The determinant of the matrix with first row of ones and the two differences of rows 2 and 3 from row 1 is $8755415007/6250000000\ne0$.

\paragraph{Why the joint office improves.} Modify the second field plan on noncontact only. Buy $S$, use $O$ at label 0 and follow either other label. For cause 0 the expected payoff of this modification increases with $\gamma$, since an old flag now avoids a false alarm. For causes 2 and 1 it decreases, since the signed value of the nonzero leads is positive when the key is fresh. Conditional on the aggregate $y$, the smallest possible mean of this plan across adversarial mixtures therefore occurs at stale probabilities $(c,c,0)$ by cause.

Using \eqref{h:eq13} on the noncontact branches gives the minimum mean
\[
 L(c)=\frac{(1-c)\,279444839984661+c\,192055178151957}
                 {456011198281250}.
\]
Its unique crossing with $u_*$ is $c_*$. If $1/4\le c<c_*$, a dual distribution certifying equality in the enlarged game would have to put cause masses $y$ on its support. But then the modified plan beats every field row in the certificate. Because the reduced game is finite, the dual optimum is attained. The contradiction proves strict improvement.

At $c=c_*$ take $y$ on the three laws with the specified cause-dependent endpoints $(c_*,c_*,0)$. These are three complete laws selected before play. Against their mixture, \eqref{h:eq21} yields $u_*$ even allowing all joint plans. To reproduce the comparison, start from the three unnormalized weights $y_i$, multiply each by its own index and contact likelihood at each record, maximize over feasible filings there, and add service costs as in \eqref{h:eq21}. An exact computation checks every possible first action and every continuation. The mixture remains feasible for greater $c$ and the field lottery works throughout.

For $0\le c<1/4$ use nesting. The joint upper bound at $c=1/4$ is .397135560 rounded up. The standalone lottery lower bound at $c=0$ exceeds .428794511. These are respectively a mixture of three open-first trees tested at both stale endpoints and a dual distribution tested against both standalone best responses. The exact weights and branches are stored with the programs in the repository. The strict separation proves the claim.
\end{proof}

\paragraph{Comparing the two criteria.} In the verified row of Section~\ref{h:sec9.10}, $p_0=1/3$ and the two remaining extremes place $2/3$ on cause 1 or 2. Under the own-office criterion $A$ loses .145415 against its own informed standard, less than the loss for $H$. The common criterion ranks $H$ ahead of $A$. A comparison of information losses alone would therefore change the procurement decision between the two standalones.

\paragraph{Why dependence cannot be averaged away.} With $\gamma\in[0,1]$ and every barrier feasible, the fixed equal-prior joint policy has worst common regret .7324736. A field-only lottery reduces it to .5433745. A policy trained at mean reliability can acquire a second reading precisely on histories where a shared file error is most consequential. The robust calculation keeps this selection in the observation law.

\subsection{Simulation, disclosure and a correlated-test control}\label{h:secE.6}
\begin{proposition}[When a second technology adds nothing]\label{h:prop10}
Suppose a standalone workflow can simulate each action of the combined office at every reachable history. Require a common causal simulation for all causes that preserves the conditional joint law of visible records, current consequences and future opportunities, including candidate additions. It meets every pre-order reserve and deadline, uses weakly less money and time on every path, and can implement the same filing without altering the vote. Assume earlier settlement can be deferred costlessly or has weakly higher conditional value. Then the combined office cannot strictly improve the prior optimum. With voluntary participation and the same standalone prices the values coincide.
\end{proposition}
\begin{proof}
Draw the combined policy's private randomization and feed it the simulated history. The conditional requirement inductively gives the same joint distribution of records with the underlying barrier. The pathwise bounds ensure feasibility at each next purchase. Implement the same final decision. Saving fees or using the permitted earlier settlement weakly improves expected return. Voluntary replication gives the opposite inequality. Likewise an optional free private reading, with the old actions and vote intact, can always be ignored. Publication that changes a vote or a compulsory use requirement invalidates that argument. See de Oliveira (2018, Theorem~5), who attributes the result to Greenshtein, for the underlying dynamic information comparison.
\end{proof}

\paragraph{A control with two causes.} Give each cause prior one half and let an appropriate remedy pay one, a wrong one $-2$ and abstention zero. These are separate control units with no capacity loss. Two private tests have accuracies .8 and .7, price .02 each, at most one use each. Let $d$ be the probability both err conditional on either cause. The four conditional probabilities of both correct, only $A$ correct, only $H$ correct and both wrong are
\[
 .5+d,\qquad .3-d,\qquad .2-d,\qquad d,\qquad 0\le d\le .2 .
\]
Symmetry retains these probabilities after either first label. The best gross standalone payoffs are .4 and .1, so the net values are .38 and .08. With both tests follow agreement for a contribution of $.5-d$. On conflict the contributions of following $A$, following $H$ and abstaining are $d-.1,d-.4,0$. Thus the gross continuation is $G=\max\{.4,.5-d\}$. The conflict rule is indifferent at .1.

After $A$ buy $H$ precisely when $G-.02>.4$, with indifference at $d=.08$. After $H$ it always pays to buy $A$ at this price. Both comparisons apply to every first label. Including an extra fee $f\ge0$ only for using both, the respective values under voluntary and required participation are
\[
 V_{\mathrm{optional}}=\max(.38,.46-d-f),\qquad
 V_{\mathrm{required}}=\max(.36,.46-d)-f .
\]
The second test strictly improves on the stronger standalone if $d+f<.08$ and resources permit both. Under conditional independence $d=.06$, giving .40 at zero extra fee. A single slot limits the value to .38. With neither a slot nor the money for a first test, the best decision is abstention. A required pair needs two slots and $.04+f$ in funds. A direct enumeration tests $3+2(3+3^2)^2=291$ plans, including the 162 that always take both tests. Linearity in $(d,f)$ makes comparisons at the vertices of each price region sufficient, with nonpositive return slopes toward larger fees.

\paragraph{Why a marginal simulation is insufficient.} Flipping the stronger label with independent probability $1/6$ yields a label of accuracy .7. The chance of two errors under that construction is $1/6$. It cannot reproduce the joint evidence at $d=.06$. Marginal comparisons alone would miss the gain. The abstain-on-conflict increment $.08-d$ is also an instance of the verifier calculation in Shovo, Paul and Wang (2026, Proposition~2). The control validates the stopping and pricing conventions.

\paragraph{A robustness check.} If nature chooses either cause and any $d$ in $[l,u]$ before play and the informed adviser knows both, the voluntary two-test regret is $1-V_{\mathrm{optional}}(u)$. Put equal mass on the two causes at $u$ for a lower bound. A symmetric optimizer there earns the same value in either cause and at least as much for every smaller $d$. This proves the upper bound. The oracle here knows the cause. In Theorem~\ref{h:thm27} it knows a law and still needs the implementation procedure for the unfamiliar cause.

\paragraph{Scope.} The investigation model gives a concrete way to distinguish the value of processing existing records from the value of observing a new household. The only changes across offices in that comparison are production costs. The discontinuity at truthful reporting uses an atom of tempted respondents and a common penalty. A continuous distribution of incentives would require integration over individual reporting thresholds. No claim about the size of a real government's response follows from that discontinuity.

\subsection{Separating two sources of local value}\label{h:secE.7}
Hold the budget at ten points, the horizon at three dates and the prior uniform. Keep the one-batch stale probability at $1/4$. Each of the following changes one feature of the records while leaving the other intact.

\paragraph{Recording a refusal.} Collapse an unsuccessful contact and an explicit refusal into the same null before the next decision, for every inquiry. The automated and local optima stay at .332 and .452. The combined value drops from .6002016 to .583096704. Order the intensive open interview, follow any answer, and screen after a null. With null likelihoods $(.36,.44,.60)$ the posterior probability of cause 0 after a null and a zero label is
\[
 \frac{.36(.85)}{.36(.85)+(.44+.60)(.325)}=\frac{153}{322}<\frac12.
\]
No other cause reaches one half. Retain $O$ there and follow 1 or 2 otherwise. When refusals are recorded separately, filing on a zero label after an explicit refusal is valuable. The difference from pooling is exactly
\[
 .96^3\,[.16(.85)-(.14+.10)(.325)]/3=.017104896.
\]
Both plans pay the same fees. The pre-order reserve for this handoff requires ten points even though nine cover every realized bill.

\paragraph{Keeping first-screen accuracy fixed.} Restore separate contact outcomes. With probability $1-x$ both batches use one stale indicator. With probability $x$ redraw that indicator independently for each batch. The office sees neither the mode nor the indicators. Fresh exceptions remain independent. The optima are
\[
 V_A=\max\{.332,\ .31944+.16128x\},\qquad V_H=.452,\quad V_{AH}=.6002016 .
\]
The automated office buys a second screen after 0 only when the second line wins and follows the last label. Its expected fee is .03 under that plan. It changes strategy at $157/2016$ and strictly beats the local office exactly for $x>1657/2016$. Single-batch accuracy cannot predict this ranking.

\paragraph{Verification.} Sum the two null likelihoods before optimizing the next action in the first experiment. In the second, mix the two joint batch laws before updating. The recursion checks all legal first actions and continuations in the pooled case and at $0,157/2016,1657/2016,1$ in the second. A common plan wins at both ends of each interval. Every fixed plan is affine in $x$, which proves the comparisons throughout. Interpolating separately optimized second-screen filings could produce a false switch.

\section{Renewal and procurement proofs}\label{h:appF}
\subsection{Linear checks for delayed revision and concealment}\label{h:secF.1}
The delay threshold below is classical (Levin and May, 1976; Kuruklis, 1994; Matsunaga, 1999); we derive it here for completeness. These checks use an unbounded instrument, full implementation and a fixed reporting calendar. Here $x_t$ is the signed deviation from efficiency, $g>0$ the gain and $a>0$ the slope of the measured error. Write $h=ga$ and let $d$ be a nonnegative integer. Under truthful reporting the instrument obeys
\[
 x_{t+1}=x_t-hx_{t-d},\qquad
 P(z)=z^d(z-1)+h.
\]
The history consists of $x_{-d},\ldots,x_0$. All histories converge to zero exactly when
\[
 0<h<h_d,\qquad h_d=2\sin\frac{\pi}{4d+2}.
\]

\paragraph{Proof.} At small positive $h$ the root at one moves inward with derivative $-1$ and all other roots start at zero. A crossing at $z=e^{i\theta}$, $0<\theta\le\pi$, requires
\[
 (d+1/2)\theta=\pi/2+2k\pi,\qquad h=2\sin(\theta/2).
\]
Complex conjugation covers the lower half of the circle. The first crossing has $k=0$. Every crossing root is simple and moves outward since
\[
 \frac{d\log |z|}{d\log h}
 =\Re\frac{z-1}{(d+1)z-d}
 =\frac{(2d+1)(1-\cos\theta)}{|(d+1)z-d|^2}>0 .
\]
The companion matrix therefore has powers tending to zero precisely on the stated interval. At equality $x_t=\cos(\pi t/(2d+1))$ is an undamped path. Above it some histories grow without bound. At $h=0$ a nonzero constant persists.

\paragraph{Calendar.} The upper endpoints are $2$ without delay and $1$ with one period of delay. At equality one can observe alternation and a six-period cycle respectively. At $h=3/2$ shortening the reporting lag from one to zero restores convergence. Faster computation with the same observation dates and no missed decision deadlines leaves $d$ unchanged.

\paragraph{Reporting incentive.} A reporter acts once and may report a negative error even when the true error is positive. Each unit hidden prevents a cut of $g$ units when that report is used. Let $b>0$ be the present private value per unit preserved, including any discount to that date. No later payoff depends on the report. The unique maximizer of $bgm-cm^2/2$ over $m\ge0$, $c>0$, is $m^*=bg/c$, by completing the square. With $F_g(x)=ax-m^*$ the centered variable $x_t-bg/(ac)$ obeys the same homogeneous recurrence. Inside the stable interval a larger gain increases the long-run deviation from efficiency.

\paragraph{Errors across agencies and over time.} Add the mean error $\eta_s$ from vintage $s$ to $F_g(x_s)$. For $n\ge2$ centered agency errors with variance $\sigma^2$ and pairwise correlation $\rho$, summing $n$ diagonal and $n(n-1)$ off-diagonal entries gives
\[
 v=\operatorname{Var}(\eta_s)=\sigma^2\left[\rho+\frac{1-\rho}{n}\right],
 \qquad -1/(n-1)\le\rho\le1 .
\]
The bounds follow from the covariance eigenvalues in the constant and perpendicular directions. For one agency $v=\sigma^2$. The following comparisons hold for fixed finite histories and $0<h<h_d$.

\paragraph{Fresh errors.} Draw independent, identically distributed vectors across vintages. The centered process $y_t=x_t-bg/(ac)$ has innovation $-g\eta_{t-d}$ in the update to $y_{t+1}$. This vintage has never been used earlier. The stable matrix powers are square summable, giving a unique stationary linear solution with finite variance. The effect of the initial history decays. Let $V_d$ denote limiting variance and $C_d$ limiting lag-one covariance. Then
\[
 V_0=\frac{g^2v}{h(2-h)},\quad C_0=(1-h)V_0,
 \qquad
 V_1=\frac{g^2v(1+h)}{h(1-h)(2+h)},\quad C_1=\frac{V_1}{1+h}.
\]
Indeed the zero-lag equation gives $V_0=(1-h)^2V_0+g^2v$. With one lag, multiply the update by $y_t$ and then square the update to obtain
\[
 C_1=V_1-h C_1,\qquad V_1=(1+h^2)V_1-2hC_1+g^2v .
\]
The limiting expected loss for $x_t^2+\kappa(x_t-x_{t-1})^2$ is
$(bg/(ac))^2+V_d+2\kappa(V_d-C_d)$. At the two stability endpoints a positive innovation variance yields unbounded variance. The impulse sequence alternates $1,-1$ at $d=0$ and repeats $1,1,0,-1,-1,0$ at $d=1$. The partial sums of squared responses grow linearly.

\paragraph{Persistent error.} Draw the vector once and reuse it. Conditional on its mean $\eta$, the process converges to $bg/(ac)-\eta/a$. Across districts the limiting variance is $v/a^2$ and the limiting adjustment cost is zero. With $n=4$, $\rho=1/3$, $\sigma^2=a=1$ and $g=1/2$, the synthetic variances in squared instrument units are $1/6$ and $3/10$ for fresh errors at delays zero and one. Both become $1/2$ under persistence. The bounded renewal rule requires its own transition law because votes, eligibility and the supply of reports can change discretely.

\subsection{The observed process and its absorbing states}\label{h:secF.2}
Use states $A_j$ for a filing $j$ subject to review, $S$ for suspension, and $C_b$ for a binding certificate authorizing the correct channel. Initial permanent $O$ has a separate absorbing state. A fixed filing is $A_j$ with $g=0$. Each switch alters eligibility at the beginning of the next block. Inside the block store the quarter index and the pending review vintage. A hidden linkage indicator and any sealed appeal remain part of the latent state until opened.

\paragraph{Constructing the likelihood.} For registry filing the probabilities of good execution, bad execution, failure, harmful fallback and full fallback are
\[
 (.30,.10,.20,r_b,.40-r_b).
\]
For assisted filing the two probabilities of full delivery and refusal are $(q_b,1-q_b)$ with $q_0=.05,q_1=.15$. Use the joint vote and receipt labels of Section~\ref{h:sec2.4}. Multiply the first outcome by the independent linkage law. On a linked first outcome record $(P,N)$ and the petition indicator determined by \eqref{h:eq15} before averaging over $P$. On an unlinked outcome record a missing symbol and no petition. For each additional quarter retain its process code and integrate out its receipts. Multiply by the independent lottery probability conditional on the petition. Sum over latent rows mapping to the same visible transcript $o$ to obtain $K_b(o)$. This construction keeps a refused registry filing distinct from direct assisted payment.

For prior probability $\pi$ of cause 0, the new probability is
\[
 \frac{\pi K_0(o)}{\pi K_0(o)+(1-\pi)K_1(o)}
\]
on every positive-probability record. The initial likelihood also includes the conditional file and field results of Section~\ref{h:sec9}. Pending outcomes contribute no premature receipt information. In state $S$ the three possibilities are no check, a failed check and a hit naming $b$, with probabilities $1-r,r(1-a),ra$. No check and failed checks leave beliefs unchanged. With unknown archive frequency apply this filter to each compatible prior, dropping laws assigning zero probability to the observed record. The ex ante robust lottery is a commitment.

\paragraph{Incentives.} An official switching the vote can change the probability of the continuation prize by at most one. The registry signal margins in absolute value are at least .10, and both direct signal margins are larger. Thus all neighbors in the allowed continuation range preserve the votes. The agency gains $1-\kappa_{\mathrm{agency}}$ from execution, where its private cost is zero or two. Individual claims have the strict incentives in Section~\ref{h:sec2.4}. The delegate's single future stake gives \eqref{h:eq15} even if everyone anticipates restoration. No later transfer accrues to the current delegate after its stated stake expires.

\begin{proof}[Proof of Theorem~\ref{h:thm28}]
The transition matrix at block boundaries in the order $(A_j,S,C_b)$ is
\[
 \begin{pmatrix}1-h&h&0\\0&1-ra&ra\\0&0&1\end{pmatrix}.
\]
The waiting time to leave the first state has tail $(1-h)^n$ after $n$ blocks. The next wait has tail $(1-ra)^n$. A zero parameter makes the corresponding state absorbing. Positive parameters give almost sure exit and the sum of geometric means yields the stated time. From an initial suspension only the second wait remains. From a certificate the channel is already correct. From a pending vintage finish that block with its conditional lottery and apply the same classification. Initial $O$ never enters the system. Indifference is resolved in favor of petition, which includes all feasible boundary points. No movement outside $\{0,1\}$ or additional cycle is possible.
\end{proof}

\paragraph{Which stable states are informative?} With positive probability of certification and certain eventual entry into suspension, certification identifies $b$ almost surely. On an infinite active spell with direct $F$, empirical approval converges to .05 or .15. For $R$ with $\ell>0$, empirical frequencies of linked harmful fallback converge to $\ell r_b$, also distinct. These are limits of independent potential records, so the almost sure statements hold on the event that the sequence continues indefinitely. A differing likelihood of petitions can reveal the cause earlier. With an unlinked registry throughout, the process probabilities of execution, approval failure and substitution are $.4,.2,.4$ under both causes. The two initial file laws can leave both possible. No subsequent process code then separates them.

Start with both causes possible, a fixed active filing, fresh linkage and no access to hidden signals or evaluator data. With $h_b>0$ and $ra=0$, suspension occurs almost surely. If the rival hazard is zero the cut itself identifies $b$. If both hazards are positive, every finite active history possible in one cause has positive probability in the other. For $R$ both fallback outcomes occur and an approval failure conceals its underlying match. For $F$ either vote has positive probability. The appeal rule on shortfalls is then identical. The posterior freezes strictly inside $(0,1)$ almost surely, since later nonresponse has the same law. For example, on the common .12 history in Section~\ref{h:sec10.4} the minimum conditional classification error remains $\min(\pi,1-\pi)$.

\paragraph{Shared failure.} For paired Bernoulli outages let joint failure probability be $q$. The other three masses are $.2-q,.2-q,.6+q$. They are nonnegative on the stated range. A permanent pair is part of the hidden state, so after a linkage observation one must retain its implications at future dates. The expectation of the two conditional values is the correct ex ante calculation. Compounding the marginal probability $q$ across dates would instead describe fresh errors. In both cases all certified outcomes remain subject to fresh implementation risk.

\subsection{Pricing the transitions}\label{h:secF.3}
\begin{proof}[Proof of Theorem~\ref{h:thm29}]
Measure unnormalized present value from the start of suspension, excluding the sunk entry charge. A certified block begins a perpetual value $1/(1-\beta)$ before the restoration charge. With cap $\bar r$, the continuation operator at value $v$ is
\[
 \max_{0\le x\le\bar r}\Big\{-xc+D_L\big[(1-xa)v+
 xa((1-\beta)^{-1}-\kappa)\big]\Big\}.
\]
This is a contraction with constant at most $D_L$. A miss preserves both the law and the feasible actions. A hit always delivers the correct docket with the same expected net flow in either cause. Thus even history-dependent strategies face this scalar continuation problem. At zero the marginal return is $c_{\mathrm{trace}}-c$. When positive, the fixed point is
\[
 v=\frac{\bar r(c_{\mathrm{trace}}-c)}{1-D_L+D_L\bar r a}.
\]
At that value the coefficient of $x$ is $(1-D_L)(c_{\mathrm{trace}}-c)/(1-D_L+D_L\bar r a)>0$. Otherwise the optimal value is zero and the coefficient is nonpositive. At equality every feasible action gives zero continuation at zero. Bounded costs and discounting let finite truncations converge uniformly, proving the result for the unrestricted timing policy.
\end{proof}

\paragraph{Accounting formula.} For constant $r$ put $w=1-\beta$, $D=D_L$ and
\[
 X=\frac{Dh}{1-D+Dh},\qquad Y=\frac{Dra}{1-D+Dra}.
\]
These are expected discount factors at suspension from launch and certification from suspension, assigning zero to infinite waiting times. The three normalized occupancy weights are $1-X$, $X(1-Y)$ and $XY$. Let $U_{jb}$ be any quarterly settlement line for the initial procedure and $U^*_b$ its matching counterpart. Suspended activity is zero relative to $O$. The base account is $(1-X)U_{jb}+XYU^*_b$. Subtract, in the appropriate group,
\[
 \underbrace{20ez\,\frac{wp}{1-D+Dh}}_{\text{other households}}
 \quad\text{and}\quad
 \underbrace{\frac{wXrc}{1-D+Dra}+w\kappa X(1+Y)}_{\text{treasury}}.
\]
The first term counts all petitions, even if the lottery fails. The factor 20 converts original units. The audit term counts failed attempts and the last term charges the two eligibility changes on arrival. These formulas follow by summing discounted block starts. Expected revenue and receipts need not be independent of the petition within a block. Only next block's fresh draws must have the stipulated conditional laws.

\paragraph{Expiring protection.} For any flow line write $J_j$ for the permanent-certificate result and $J_j^K$ for the result with $K$ protected blocks. Let $X_j$ denote $X$ for the first channel and let $*$ denote a reviewed matching filing. Starting at the first expiry gives
\[
 J_j^K=J_j+X_jYD^K\frac{J_*-U^*_b}{1-X_*YD^K}.
\]
Indeed, on the first return to review replace the previously permanent continuation $U^*_b$ by $J_*^K$. Solving this identity first for the matching channel gives the fraction. Use zero for $U^*_b$ on the change-count line. The denominator is positive even if every scheduled check succeeds.

\subsection{First investigations under a renewal charter}\label{h:secF.4}
The binary submodel uses the same conditional costs, verification effort and selected interview probabilities as Section~\ref{h:sec9}. A provisional lie can still produce a duplicate report. The restricted class has no third intervention. At every root use $x=(t,1-t)$. Subsequent masses include the likelihood of every visible record. At a stopping node with capacity $k$ replace the filing payoff in Appendix~\ref{h:secE.1} by
\[
 k\max_{j,\gamma}\sum_{b=0}^1 x_b J_{jb}(\gamma),
\]
where $\gamma$ ranges over the available review rules, $J$ uses Section~\ref{h:secF.3}, and permanent $O$ has value zero. Subtract the extra fee $f|x|$ when a field appointment is ordered. Apply the original recursion with the same handoff reserve. The appointment charge comes from a separate account. Thus all $f$ have the same feasible plans.

For all $t$ lift any historical law with that index to a completion by drawing $b$ once with probability $t$ for 0, then drawing the frozen keys, the contact record and the sequence of cohort and linkage variables conditionally. Use common potential draws where needed, with new cohorts independent. This defines even unused actions. Hidden refinements can be arbitrary subject to these observable conditional laws. The induction in Appendix~\ref{h:secE.1} shows that no such refinement changes a plan's expected payoff. The archive alone cannot impose these future laws.

\paragraph{Which plans compete?} A pure plan $i$ has cause returns $v_{i0},v_{i1}$ before the premium and appointment probabilities $n_{i0},n_{i1}$. Write $v_i(t)$ and $n_i(t)$ for their affine expectations with weights $(t,1-t)$. Its value is $v_i(t)-fn_i(t)$. The informed envelope is the maximum over these lines. Every standalone plan is feasible at weakly lower cost in $AH$, and extra money can be ignored. For a fixed office or lottery class, maximize the informed benchmark less the proposed rule at the two endpoints of each interval. Convexity gives the upper bound and the endpoints themselves give equality. The same argument works for the within-office benchmark. In the exact game, adverse weights on the endpoints reduce the response problem to the recursion at their mean.

\paragraph{No initial research.} On the full interval, the endpoint oracles equal one. The fixed procedures earn $(1,-1)$ and $(-1,1)$ in cause order $(0,1)$. With charter choice, the fast traced registry earns $(8398/10175,3148/9925)$. Mix it with fixed $F$ to equalize returns. At the cause distribution making the two plans indifferent, substitution of the remaining eight active charter and channel combinations and $O$ gives no higher value. This proves the guarantee in Section~\ref{h:sec11.2}.

\begin{proof}[Proof of Theorem~\ref{h:thm30}]
With every $t$ possible, minimize the informed value of the restricted office over $t$ to obtain its maximin payoff by the finite minimax theorem. Here the endpoint benchmark is one. Under $A$ the field order is unaffordable at nine points even before the premium. Two optimal file plans support a unique minimizing prior $t_A$ in each comparison. Their pre-premium payoffs are
\[
\begin{array}{c|cc}
 & b=0 & b=1\\ \hline
\text{Fixed, immediate }F&-1&1\\
\text{Fixed, screen}&30187/50000&12949/31250\\
\text{Choice, first screen rule}&1588374671/2543750000&1769479813/2481250000\\
\text{Choice, second screen rule}&84029009/115625000&800429/1250000
\end{array}
\]
{\small\textbf{Scale.} Dynamic units (.05 original). The last two rules correspond to the two continuations after label 1 in Section~\ref{h:sec11.3}.\par}
The fixed screen rule files $F$ on 1. On 0 it screens again and uses $F$ only on 1. On 2 it screens again and uses $R$ only on 0. Equating each pair gives $t_A=.267488577$ or $.415717966$, rounded. Their opposite slopes certify uniqueness once optimality at the intersection is checked. For that check the only nonsingleton file branches choose between a terminal reply and one more batch. Substitute the two conditional label laws from \eqref{h:eq13} and the terminal maximum above. The attained values $v_A$ are .465022847 and .676258811 respectively.

All field-free plans in $AH$ can be run in $A$. Therefore the enlarged minimum equals $v_A$ exactly when its maximum at $t_A$ is still $v_A$. If it is greater there, continuity and uniqueness of the old minimizer imply a strictly greater minimum. This proves the exact threshold formula
\[
 f_*=\max_{i:n_i(t_A)>0}\frac{v_i(t_A)-v_A}{n_i(t_A)} .
\]
This is a fractional programming calculation (Dinkelbach, 1967). At equality the maximizing plan is tied at $t_A$. A sufficiently small positive weight on it permits positive adjusted weights on both old lines to restore slope zero. The result is another optimal lottery. Above the threshold a positive probability of appointment would lose at $t_A$.

\textbf{Checking the ratio.} Start at $f=0$, maximize $v_i-fn_i$ by recursion at $t_A$, and if the excess over $v_A$ is positive, replace $f$ by that plan's ratio. Every strict step increases the ratio and a finite family cannot support infinitely many steps. The check uses these successive prices.
\begin{center}\small
\begin{tabular}{@{}llrr@{}}
\toprule
Menu & Best first service & Price tested & Excess\\\midrule
Fixed & $Q_0^+$ &0&.382434\\
 & $S$ &.382434&.135973\\
 & File only or use both &.674577&0\\
Choice & $Q_0^+$ &0&.169282\\
 & File only or use both &.169282&0\\\bottomrule
\end{tabular}
\end{center}
{\small\textbf{Scale.} Dynamic units (.05 original), with tests at exact prices. File only here means no local inquiry.\par}

At the fixed cutoff take the screen first and order $Q_0^+$ after 0 only. At the choice cutoff take $Q_0^+$ first. To replicate the upper bound, at each final record maximize over $O$ and both filings under each available charter. Sum by record for each permitted last service, then compare with stopping. At the first service the choices are $S$, $U^\pm$, $Q_0^\pm$ and $Q_1^\pm$. Two screens allow no field order within three dates. Combining one screen and one interview leaves no further date. The exact values of these steps are recomputed by \prog{code/independent_checks/sections_6-7_10-11_appendices_F-G/code/procure_checks.py}.

For the last assertion, use the fixed-filing mixture in Section~\ref{h:sec11.2} with exact screening weight $1000000/5262419$. The two trees are indifferent at $t=.547785154$ rounded. Their mixture earns $.824517475-f$ in both causes to displayed precision. At each price endpoint the recursion at this same prior attains that value. The best different initial action is $Q_1^+$ and is lower by more than .0018 at both endpoints. Each rival is affine in $f$, so both inequalities persist between endpoints. A fair mixture of the standalone intensive questions guarantees $.8236-f$. At $t=1/2$ neither standalone exceeds it on this interval, proving the strict comparison even against a lottery. With charter choice the whole interval exceeds the second threshold. To check the two restricted charter comparisons, repeat the same recursion first dropping both traced options, then retaining only fixed filing and fast traced review. The exact values and field ratios of both comparisons are recomputed by \prog{code/independent_checks/sections_6-7_10-11_appendices_F-G/code/procure_checks.py}. Both attaining file plans in the expanded menu screen first. The only other possible field-free initial actions are immediate filings and abstention, each strictly worse at the new $t_A$.
\end{proof}

\subsection{What one answer can accomplish}\label{h:secF.5}
\begin{proof}[Proof of Theorem~\ref{h:thm31}]
Use the joint office, which can duplicate any cheaper decision. A lottery over complete plans is feasible. Payoffs are affine in the probability $t$ of cause 0. On an interval $[l,u]$ the worst regret of any lottery is attained at an endpoint. Put weights on those two endpoints with mean $t$. The expected informed payoff is the chord $C_{l,u}(t)$. The best response to the mixture earns $V(t)$. Minimax duality gives the formula for $G$. Equivalently at a maximizing interior point, mix active lines to match the chord's slope. This makes losses at the endpoints equal to $G$. If $V$ is affine on the interval one supporting plan suffices. On a singleton use the informed plan.

For an arbitrary deterministic binary signal, retain its two continuation lotteries. Assign each $t$ the answer giving the higher payoff. This weakly improves every law and the difference is affine. The new assignment requires at most one cutoff. This argument concerns a binary answer about the law, delivered before research. It does not authorize a second correlated signal about the district. Optimize both resulting intervals. Taking their closures is harmless because each continuation payoff is continuous. A tie at the cutoff can go either way.

The first interval's regret is nondecreasing in the cutoff and the second's is nonincreasing by inclusion. Both are continuous since all feasible regret curves are uniformly Lipschitz on the compact domain, with slopes bounded by twice the largest absolute plan slope. The two functions start in one order and end in the other. Any intersection minimizes the larger. The same proof applies to the overlapping intervals in Section~\ref{h:sec11.5}, within that family of threshold reports. Their endpoints follow by projecting the two absolute-error constraints. Every intermediate probability is realized by a feasible archive and a compatible transport. For $\Delta\ge1/2$ at least one interval is the whole domain.

\textbf{Checking the informed envelope.} At two endpoints obtain optimizing lines by backward induction. If one is optimal at both endpoints it suffices throughout. Otherwise evaluate at the intersection. If neither is beaten there, the left and right lines certify their respective segments by affinity against each competitor. If beaten, split at the intersection and repeat. Each strict step exposes another active line. At a tie use a fixed ordering of services. The finite number of plans gives termination. The resulting list permits evaluation of any chord gap by checking only its endpoints and the intervening knots.

The ten successive left endpoints at $f=.20$ are, to six decimal places,
\[
 \begin{array}{rrrrr}
 0&.119891&.272238&.291214&.415718\\
 .485269&.742516&.749537&.882933&.925948 .
 \end{array}
\]
The two outside intervals start with immediate $F$ and immediate $R$ respectively. Each interior interval starts with a screen. The fact that these all start with the same service does not imply the same continuation. At the first interior interval a label 0 triggers the targeted question in Section~\ref{h:sec11.6}.

Write $L(x)$ and $H(x)$ for the low and high residual regrets. Bisect $[0,1]$, keeping $L(a)\le H(a)$ at the lower end and the reverse at the upper end $b$. The optimal residual lies in
\[
 [\max\{L(a),H(b)\},\ \min\{H(a),L(b)\}].
\]
For each displayed error bound we use 44 bisections in exact arithmetic, which leave a cutoff interval of width $2^{-44}$. With zero error the residual lies between .14728561033 and .14728561035, and the unsplit loss is .32374118925 to eleven decimal places. Their difference gives the fee threshold. The implementable cutoff .41923 incurs less than $10^{-7}$ additional loss. The two surviving games use the same informed endpoint payoffs $(1,.676562230)$ and $(.676562230,1)$ to displayed precision. Their adverse mean priors are .119891033 and .742516265. Mixing active plans to match each chord yields the probabilities in Section~\ref{h:sec11.6}. The exact intervals and policies are recomputed by \prog{code/independent_checks/sections_6-7_10-11_appendices_F-G/code/pricing.py}.
\end{proof}

\paragraph{Why the level criterion differs.} Even knowing $t$ perfectly cannot earn more at the minimum of $V$ than the unrestricted full-interval guarantee. A constant-payoff lottery already attains that guarantee for every $t$. Hence this information has zero value for maximizing the minimum welfare level, even though it has strictly positive value for minimizing maximum regret. The original lottery is still feasible after either answer.

\paragraph{Scope of the evaluation.} At geometric sampling date $n$ the expected dated welfare, including the cost of any transition into that quarter, sums with weights $(1-\beta)\beta^n$. The independent audit must also price each initial research charge exactly once. Absolute boundedness for each fixed contract permits taking expectations term by term. An approval-only reward has different maximizers even before estimation error. The comparison requires enough independent follow-up to evaluate households on the original frame.

\subsection{Private selection of a binary question}\label{h:secF.6}
\begin{proof}[Proof of Theorem~\ref{h:thm32}]
\textbf{Reduction of the ministry's choices.} Include all contingent services, fees other than the census fee, and filing choices in a complete plan. Presample all private coins, including separate continuations for both answers. The ministry then either implements one plan or pays to select between two. No district data arrive before that decision. Given two such plans, replacing the question by which plan has higher expected return can only help at every $t$. This requires a comparison of affine functions and thus at most one threshold. If the same plan always suffices, omit the fee.

For any pure plan write its value as an endpoint vector in the order $(0,1)$. Every feasible vector is weakly dominated coordinatewise by a convex combination of the $n$ segment vectors. Indeed, their convex hull minus the nonnegative orthant is closed and convex. A point outside it admits strict separation by a nonzero normal, necessarily nonnegative because the set extends without bound in both negative directions. Normalize its coordinates to sum to one. At the resulting prior the separated plan would beat $V$, impossible. Finite continuity covers the endpoints and supports attaining the maximum only at a kink.

Replace each member of a pair by a dominating lottery, then draw both privately before asking the question. The expected maximum of their realized lines is at least the maximum of their expectations at each $t$. When the draw gives a diagonal pair the fee can be saved. A no-purchase plan needs only a single dominating lottery. Conversely every listed action is feasible. This establishes equality of values, even if the original class permits arbitrary deterministic partitions and lotteries over them.

\textbf{Reduction of the adverse choices.} Between successive intersections every pair has a fixed winning member and $V$ is affine. Thus a mixture's worst loss occurs at a listed point. For any fixed mixture $w$ the worst loss is $b(w)+kp(w)$, where $b$ is the worst loss at zero fee and $p$ is the total mass off the diagonal. Its infimum over $w$ is nondecreasing and concave. Introducing a variable bounding the finitely many zero-fee losses gives a linear program on a fixed polytope, after bounding that variable by the largest cell loss. Its finitely many vertices imply piecewise affinity. The reduction relies on charging a common fee independently of the answer.

\textbf{Reading plan numbers.} The ten lines of the informed maximum at $f=.20$ with charter choice are listed below in increasing order of their left endpoints. Each line is $v_i(t)=t\,v_{i0}+(1-t)\,v_{i1}$, where $v_{i0}$ and $v_{i1}$ are the plan's payoffs under causes 0 and 1. The left endpoints are the exact values of the ten decimals printed in Appendix~\ref{h:secF.5}. Plans 1 and 10 are immediate fixed $F$ and immediate fixed $R$; plans 4 and 5 are the two screening rules of the proof of Theorem~\ref{h:thm30}.
\begin{center}\small
\begin{tabular}{@{}rlll@{}}
\toprule
$i$ & Left endpoint & $v_{i0}$ & $v_{i1}$\\\midrule
1 & 0 & $-1$ & $1$\\
2 & $6432023028475/53648908366093$ & $16498359997/42968750000$ & $100673325351/124062500000$\\
3 & $919413/3377240$ & $630498159889/1589843750000$ & $100087792551/124062500000$\\
4 & $9090033410975/31214294298043$ & $1588374671/2543750000$ & $1769479813/2481250000$\\
5 & $24505232312/58946772385$ & $84029009/115625000$ & $800429/1250000$\\
6 & $5320711/10964463$ & $936601723/1271875000$ & $1566261421/2481250000$\\
7 & $4068779/5479717$ & $1117855723/1271875000$ & $546567421/2481250000$\\
8 & $7355304/9813131$ & $104540897/115625000$ & $14367877/99250000$\\
9 & $5320711/6026180$ & $1163767819/1271875000$ & $155885629/2481250000$\\
10 & $1073314201003/1159151302717$ & $1$ & $-1$\\\bottomrule
\end{tabular}
\end{center}

\textbf{The price for any purchase.} Assign probability $t_A$ to $t=1$ and the rest to $t=0$, where $t_A=.415717966\ldots$ minimizes $V$. Both informed endpoint values equal one. Conditional on declining, an independent draw earns at most $V(t_A)$ on average under this distribution. Conditional on buying, no plan can beat the informed decision before fees. Thus at purchase probability $p$ the lower bound is
\[
 (1-p)R_*+pk.
\]
For the reverse comparison, use the constant-payoff unaudited lottery with probability $1-p$. Otherwise ask whether $t>1/2$ and file permanent $R$ on yes and permanent $F$ on no. Its pre-fee payoff on purchase is $|2t-1|$. Loss is convex on each half. At either endpoint it reaches the displayed bound. At the midpoint the difference from that bound is $V(1/2)-1+p$, nonpositive for $0\le p\le1/4$ since $V(1/2)=.683816667\ldots$. This proves the threshold including indifference. No positive purchase is optimal above it.

\textbf{Exact price ranges.} For each candidate endpoint $k$ use the loss matrix $L(k)$ in the theorem. A ministry distribution $w$, an adverse distribution $z$ and a number $h$ certify the optimum by
\[
  w^\top L(k)\le h\mathbf{1}^\top,\qquad L(k)z\ge h\mathbf{1}.
\]
The table in Section~\ref{h:sec11.9} uses the same ministry mixture at both ends of each range. Linearity of its loss and concavity of the optimum certify every intervening fee. The last row extends indefinitely by the purchase bound. The program \prog{code/independent_checks/sections_6-7_10-11_appendices_F-G/code/pricing.py} rebuilds the ten lines from the recursion, intersects candidate lines, finds the supports of the finite game at the possible breaks and certifies each game value and both inequalities in exact rational arithmetic.

As a check at $k=.20$, an adverse distribution puts respective masses
\[
 (.486192770,\ .066212190,\ .032230834,\ .061516835,\ .353847371)
\]
on $0$, the three cutoffs in Section~\ref{h:sec11.9} in increasing order, and $1$, to displayed precision. Each used row earns the same expected regret under this distribution. The two inequalities also check the unused rows and the other 42 frequencies. The exact fractions are stored in \prog{code/replication/final/results/private_audit.json}, written by \prog{code/replication/final/private_audit.py}.
\end{proof}

\paragraph{Robustness of the first purchase.} Allow the overlap model of Section~\ref{h:sec11.5} for the single question at $1/2$. For $\Delta<1/2$ the break-even fee for a private purchase coin is still $R_*$. The same endpoint lower bound applies. In the overlap the worst purchased gross payoff is $-|2t-1|$. Outside it the correct answer gives $|2t-1|$. Loss is convex on each outside interval and on the overlap under its worst answer. At the two overlap edges $s=1/2\pm\Delta$ the excess over the endpoint bound is $V(s)-1+p(1+2\Delta)$. Both $V(s)<1$ by convexity and the strict dip at the midpoint. A sufficiently small positive $p$ therefore suffices. If $\Delta\ge1/2$, a constant answer is possible throughout and no positive price is worthwhile for this question. The twelve price ranges apply only at zero error.

\subsection{How expiry changes the price of a check}\label{h:secF.7}
The expiry formula in Appendix~\ref{h:secF.3} evaluates a fixed tracing probability. To choose it after a previous hit, the ministry knows $b$. Let $A_b$ be normalized welfare from the reviewed matching filing with tracing disabled, including the charge for a possible suspension. Use the corresponding discount to suspension $X_*$ and again put $D=\beta^L$, $w=1-\beta$. For $K$ protected blocks let
\[
 B_b=\frac{1-D^K(1-A_b)}{w}-\kappa,\qquad
 \lambda_b=D^K X_* .
\]
Measure $v_b$ in unnormalized present value from suspension, excluding the sunk entry charge. A hit delivers $B_b+\lambda_b v_b$ at the next block start. Indeed, protected payments contribute $(1-D^K)/w$ and the reviewed continuation contributes $D^K(A_b/w+X_*v_b)$. The restoration bill is due on arrival. At a constant attempt cap $\bar r$,
\[
 v_b=\max_{0\le x\le\bar r}\{-xc+D[(1-xa)v_b+xa(B_b+\lambda_b v_b)]\}.
\]
Every slope in the continuation value is in $[0,D]$. The contraction has solution
\[
 v_b=\frac{\bar r\,[aDB_b-c]_+}{1-D+D\bar r a(1-\lambda_b)}.
\]
To verify it, substitute. On the positive branch the coefficient of $x$ is $(aDB_b-c)(1-D)$ divided by the same denominator. On the other branch it is $aDB_b-c$. Use full capacity below $aDB_b$, none above, and any feasible rate at equality.

\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Fast review & $A_b$ & $K=1$ & $K=4$ & $K=12$ & Permanent\\\midrule
Cause 0 &$193/740$&1.461284&2.272581&3.515540&4.455\\
Cause 1 &$1881/11180$&1.086400&1.999290&3.397898&4.455\\\bottomrule
\end{tabular}
\end{center}
{\small\textbf{Interpretation.} The four prices use $d=0$ and the benchmark review and tracing terms. At $c=1.2$ and $K=1$ only cause 0 merits tracing. At $.2$ both do.\par}

Before the first hit a failed check leaves the posterior $\pi$ unchanged. Substitute the expected hit value into the permanent-case recursion. Full capacity is strictly preferred to no attempt when $c<aD\,\E_\pi[B_b+\lambda_b v_b]$ and capacity is positive. This test evaluates $v_b$ at the proposed fee. The permanent threshold is recovered as $K\to\infty$.

\subsection{Who has standing to appeal?}\label{h:secF.8}
The recovery calculation assumes that a suspended district exists. Change only the income represented by the delegate. Let $\lambda\in[0,1]$ be the weight on the other group and $1-\lambda$ the weight on eligible families. Keep the delegate's total stake $e$, private effort cost and the social incidence of that effort unchanged. This isolates the private incentive. Let $G$ be the gross first-quarter gain of eligible families from the active filing relative to $O$. Restoring the concession avoids the other group's loss $M$ but removes $G$. Hence, on a linked shortfall, petition exactly when
\[
       D_L g[\lambda M-(1-\lambda)G]\ \ge\ z.
\]
When $M+G>0$ and $g>0$ the critical weight is $(z/(D_L g)+G)/(M+G)$. A value above one bars an appeal. At $g=0$ the cost of effort rules it out directly.

\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Filing and cause & $M$ & $G$ & Slow $.20$ & Fast $.75$\\\midrule
$R$, 0&1.30&.10&$59/126$&$67/378$\\
$R$, 1&1.25&0&$4/9$&$16/135$\\
$F$, 1&.30&.15&Infeasible&$161/243$\\
$F$, 0&.10&.05&Infeasible&Infeasible\\\bottomrule
\end{tabular}
\end{center}
{\small\textbf{Thresholds.} The last two columns give minimum other-group weights at $d=0$, $\beta=.9$ and $z=.10$. The gross entries are in original household units. They follow from expected eligible receipts less twice the probability of removing the concession.\par}

Below $16/135$ no one petitions in any of the five charter options. All reduce to fixed filings. On $[16/135,67/378)$ only a mistaken registry filing can be suspended, and only under fast review. A petition there identifies cause 1. With all weight on the other group, a petition under direct $F$ instead reveals that the filing was correct. The procurement advantage of tracing therefore depends on the incidence of the appeal right.

\paragraph{A second restriction on strategic reports.} In Appendix~\ref{h:secF.1} the reporter can push the reported deviation below zero. If concealment is instead bounded by $0\le m\le\max(ax,0)$, the best reply is $\min(bg/c,\max(ax,0))$. Every constant history in $[0,bg/(ac)]$ then produces a zero report and stays fixed. Even in the linear stability region the original unique target need no longer be approached.

\section{Verification and scope}\label{h:appG}

\subsection{Verifying the prior regions}\label{h:secG.1}
The table lists all breakpoints needed for Theorem~\ref{h:thm11}. The prior column is exact. Welfare differences are rounded for display. To verify a node $\pi$, start with masses $x=(1-\pi,\pi)$. At a history of mass $x$ the best terminal contribution at zero toll is $k|x_+-x_-|$. For each test add $x\cdot r_a$ to the sum of the recursively maximized child contributions at mass $x\odot K_e$, with dates and capacity updated as in Section~\ref{h:sec5.5}. Keep the largest number, including immediate stopping. This unnormalized recursion integrates even branches with zero mass. It uses only the observations available to the office.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$\pi$ & A & H & AH & $\Delta_{\mathrm{review}}$ & $\Delta_{\mathrm{best}}$\\\midrule
$0$ & 1.0000000 & 1.0000000 & 1.0000000 & 0.0000000 & 0.0000000\\
$6318720/23277553$ & 0.4570976 & 0.4570976 & 0.4570976 & 0.0000000 & 0.0000000\\
$126973697/369458752$ & 0.3126502 & 0.3664483 & 0.3664483 & 0.0537981 & 0.0000000\\
$475/1157$ & 0.2579688 & 0.2825190 & 0.2825190 & 0.0245502 & 0.0000000\\
$3451070/8329301$ & 0.2561655 & 0.2777692 & 0.2777692 & 0.0216037 & 0.0000000\\
$2150110/5021011$ & 0.2495449 & 0.2647748 & 0.2647748 & 0.0152300 & 0.0000000\\
$219876545/509262597$ & 0.2478617 & 0.2631057 & 0.2631057 & 0.0152440 & 0.0000000\\
$10273214/23058485$ & 0.2412982 & 0.2565971 & 0.2610864 & 0.0197882 & 0.0044893\\
$133/288$ & 0.2335419 & 0.2519082 & 0.2587000 & 0.0251581 & 0.0067918\\
$146730983/316418478$ & 0.2326428 & 0.2513554 & 0.2584340 & 0.0257912 & 0.0070785\\
$8614147/18402632$ & 0.2350194 & 0.2500969 & 0.2578283 & 0.0228089 & \textbf{0.0077313}\\
$747386750/1496004067$ & 0.2521524 & 0.2521524 & 0.2534615 & 0.0013092 & 0.0013092\\
$178303605/355535953$ & 0.2531956 & 0.2522775 & 0.2531956 & 0.0000000 & 0.0000000\\
$183491/352426$ & 0.2636100 & 0.2535269 & 0.2636100 & 0.0000000 & 0.0000000\\
$7/12$ & 0.2982382 & 0.2576177 & 0.2982382 & 0.0000000 & 0.0000000\\
$706990/1192957$ & 0.3035321 & 0.2582248 & 0.3035321 & 0.0000000 & 0.0000000\\
$13906786/23351515$ & 0.3051848 & 0.2593457 & 0.3051848 & 0.0000000 & 0.0000000\\
$182170/299017$ & 0.3129739 & 0.2671857 & 0.3129739 & 0.0000000 & 0.0000000\\
$6991775/11399013$ & 0.3153281 & 0.2714934 & 0.3153281 & 0.0000000 & 0.0000000\\
$1717979/2719624$ & 0.3324451 & 0.2905794 & 0.3324451 & 0.0000000 & 0.0000000\\
$236509/367574$ & 0.3434033 & 0.3070876 & 0.3434033 & 0.0000000 & 0.0000000\\
$12560920/18539563$ & 0.3755348 & 0.3550395 & 0.3755348 & 0.0000000 & 0.0000000\\
$4605569/6608624$ & 0.3938057 & 0.3938057 & 0.3938057 & 0.0000000 & 0.0000000\\
$1$ & 1.0000000 & 1.0000000 & 1.0000000 & 0.0000000 & 0.0000000\\
\bottomrule
\end{tabular}
\end{center}
{\small\textbf{Scale.} Columns A, H and AH give the optimal values of the three offices of Theorem~\ref{h:thm11} at the prior node; $\Delta_{\mathrm{review}}=V_{\mathrm{AH}}-V_{\mathrm A}$ and $\Delta_{\mathrm{best}}=V_{\mathrm{AH}}-\max\{V_{\mathrm A},V_{\mathrm H}\}$ as in Section~\ref{h:sec4}. The largest gain over the better standalone office is in bold.\par}

All 24 nodes and the five values at each node are recomputed from the model of Section~\ref{h:sec5} in exact arithmetic by \prog{code/independent_checks/sections_6-7_10-11_appendices_F-G/code/appG_nodes.py}.

\subsection{Scope of the results and proof locations}\label{h:secG.2}
\begin{tabular}{@{}p{.14\linewidth}p{.42\linewidth}p{.38\linewidth}@{}}
\toprule
Question & Result and domain & Related work and next test\tabularnewline\midrule
\raggedright 1. Welfare & \raggedright Shown for the screening and measurement class. Theorems~\ref{h:thm1}--\ref{h:thm3} in Sections~\ref{h:sec3.2}--\ref{h:sec3.5} and Theorem~\ref{h:thm13} in Appendix~\ref{h:secA.1} give sharp sets, least evidence and a sampling guarantee. & \raggedright Kamat (2024); Syrgkanis, Tamer and Ziani (2021); Ben-Michael et al.\ (2025); Ichino, Mealli and Viviens (2026). Verify the substitute, posterior restrictions and the outcome-to-type mapping with independent follow-up.\tabularnewline[3pt]
\raggedright 2. Learning & \raggedright Shown for the stated finite models. Theorems~\ref{h:thm15}--\ref{h:thm16} give the common-margin and abstention boundaries. Theorems~\ref{h:thm5}, \ref{h:thm6} and \ref{h:thm7} give the lower bound, switch and price. Theorem~\ref{h:thm14} treats public filing commitments. & \raggedright Kleine Buening et al.\ (2023); Bhatt and Krishnamurthy (2021); de Oliveira, Ishii and Lin (2026). Test whether officials respond to discretionary announcements, and whether commitments are enforceable.\tabularnewline[3pt]
\raggedright 3. Judgment & \raggedright Shown under the specified observation and decision rights. Theorems~\ref{h:thm4}, \ref{h:thm8}--\ref{h:thm12} and \ref{h:thm17} give reversals, the strict regions and divergence from welfare. & \raggedright Xu (2024); Espinoza et al.\ (2014); Rogan and Gladen (1978). Validate the accuracy of private and public assessments and measure the effect of disclosure on votes.\tabularnewline
\bottomrule
\end{tabular}

\paragraph{Connecting the three questions.} Equation~\eqref{h:eq6} and Proposition~\ref{h:prop1} convert the unobserved fallback into both an assignment effect and an experiment. The policy in Section~\ref{h:sec5.9} and Theorem~\ref{h:thm9} use the same two economies. Theorem~\ref{h:thm11} gives the beliefs at which the right to select the experiment is worth retaining. Proposition~\ref{h:prop6} closes the comparison by showing why a correction estimated under one procedure can fail under another.

\paragraph{Counterexamples.} A higher approval rate need not improve welfare. A single accuracy threshold need not separate the preferred institutions. A more precise compulsory assessment can reduce later learning. Immediate reporting need not maximize value when the release changes payment capacity. The assumption responsible for each result is exposed in its corresponding calculation.

\paragraph{Scope of Appendix C.} Appendix~\ref{h:appC} allows unrestricted dependence among three latent regimes, with fixed experiments inside each regime. Audit draws from a single archive are treated in Section~\ref{h:sec8}. A voter who learns about current quality from the adviser and a second pilot require new likelihoods or different political incentives. The reversal result uses a growing number of private labels. It gives no unrestricted bound for a fixed alphabet.

\paragraph{Programs.} The numbers of Sections~\ref{h:sec6}, \ref{h:sec7}, \ref{h:sec10} and~\ref{h:sec11} and of Appendices~\ref{h:appF} and~\ref{h:appG} are recomputed by the programs listed in the last section, in exact rational arithmetic wherever the text prints a fraction; rounding is for display only. The proof domains above are theoretical. Applying them to a government without validating the primitives remains an open empirical question.

\setcounter{section}{11}
\renewcommand{\thesection}{\arabic{section}}
\section{How this work was carried out}\label{h:sec12}

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems, \mbox{Astra~6.3} (OpenAI) and \mbox{Claude Fable~5.2} (Anthropic), along with his own AI modeling tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue and set the standards of verification. Under that direction the results, their proofs and the first version of the text were obtained with Astra; separate checks, made with \mbox{Claude Fable~5.2}, went through the proofs, recomputed the printed numbers, in exact arithmetic where possible, and compared the cited results with their sources, and led to corrections (the description of Theorem~\ref{h:thm4} in the introduction now says that it varies the prior; the closed form of Proposition~\ref{h:prop1} is stated for symmetric returns $W_+=-W_-$ under the ledger \eqref{h:eq2}; a claim of Section~\ref{h:sec6.1} was restricted to equal priors; the four floors of Section~\ref{h:sec11.3} are now called floors of regret solutions and the maximin floors are given beside them; the converse of Theorem~\ref{h:thm4}, the condition on the political cost in Section~\ref{h:sec2.3} and the role of ties in Theorem~\ref{h:thm18} were made explicit; the results that rest on exact finite computation are marked as computer-assisted where they are stated; the ten plan lines behind Theorems~\ref{h:thm31} and~\ref{h:thm32} are printed in Appendix~\ref{h:secF.6}; the description of the computations was replaced by what the programs of the repository check, and counts that no program of ours produces were dropped; a sentence of Section~\ref{h:sec9.2} that the model does not use was removed; and credits to earlier work were added and descriptions of several cited works were corrected). The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to a second AI system, \mbox{Claude Fable~5.2}, which checked the arguments in separate readings and corrected them where needed. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

{\setlength{\emergencystretch}{8em}

\textbf{Status of the results:} Every numbered statement is proved in the text; the statements marked computer-assisted are proved by exact finite computations that the text describes and the programs of the repository carry out. Every proof was re-derived in a separate reading, and every printed number was recomputed by separately written programs, in exact rational arithmetic unless floating point is said. The list says how each result was checked, which results apply a standard tool or a theorem of others, and which rest on computation.
\begin{itemize}
\item Theorems~\ref{h:thm1} and~\ref{h:thm2}: proved; necessity, projection, implementation and optimization re-derived; both were compared with a brute-force minimization over a rational grid of latent tables and with linear programs on 1,500 random releases, of which 448 are consistent (floating point, tolerance $10^{-8}$); the profile, $r_*=11/80$ and Figure~\ref{h:fig1} were recomputed exactly.
\item Theorem~\ref{h:thm3}: proved; the design table of Section~\ref{h:sec3.5} is computed, by an exact vertex enumeration over all 128 subsets of readings, and its welfare intervals are computed values.
\item Proposition~\ref{h:prop1}: proved; its closed form for symmetric returns needs $W_+=-W_-$, and every audit number of Section~\ref{h:sec3.7} was recomputed exactly.
\item Theorem~\ref{h:thm4}: proved; the construction and its count of $2n-1$ reversals were checked exactly for $n=1,\dots,10$; the converse holds for the structure stated in the theorem only.
\item Propositions~\ref{h:prop2}, \ref{h:prop3} and~\ref{h:prop4} and Theorems~\ref{h:thm5} and~\ref{h:thm8}: proved. Theorem~\ref{h:thm5} applies standard tools, the finite-horizon plans of Smallwood and Sondik (1973) and the minimax-Bayes duality of Kleine Buening et al.\ (2023), to a finite tree of plans; for a fixed preliminary policy the switching gain of Theorem~\ref{h:thm8} is, in substance, the value of subgroup choice of Espinoza et al.\ (2014).
\item Theorems~\ref{h:thm6}, \ref{h:thm7}, \ref{h:thm9}, \ref{h:thm10} and~\ref{h:thm11} and Proposition~\ref{h:prop5} (computer-assisted): exact rational computations for one synthetic two-economy example; the text gives the certificates (active plans, breakpoints and values at the ends of intervals), and a separate exact solver reproduced every value. Theorems~\ref{h:thm7} and~\ref{h:thm9} were checked on grids together with the domination argument of the text, not by a symbolic proof over the whole rectangle; the one-sided limits of Theorem~\ref{h:thm10} were computed near the cell ends and then confirmed by exact intersections; the branch-by-branch rules of Proposition~\ref{h:prop5} and the action table in the proof of Theorem~\ref{h:thm9} were checked through their values. The tables of Sections~\ref{h:sec5.9}, \ref{h:sec5.10} and~\ref{h:sec5.22} are computed in the same way.
\item Theorem~\ref{h:thm12}: proved; an elementary property of linear scalarization (Roijers, Whiteson and Oliehoek, 2015), also tested on 4,000 random exact menus. Propositions~\ref{h:prop6} and~\ref{h:prop7}: proved by explicit constructions with exact numbers; Proposition~\ref{h:prop6} is the prevalence correction of Rogan and Gladen (1978) applied to the refused cohort.
\item Theorems~\ref{h:thm28} and~\ref{h:thm29} and Proposition~\ref{h:prop11}: proved with standard facts about absorbing Markov chains and renewal-reward arguments; the tables of Section~\ref{h:sec10} were recomputed exactly, and the expiry formula also by a separate block-level chain.
\item Theorems~\ref{h:thm30}, \ref{h:thm31} and~\ref{h:thm32} (computer-assisted): the values are exact results of finite recursions and finite games for the benchmark of Section~\ref{h:sec11}, certified in exact rational arithmetic; the general parts of Theorems~\ref{h:thm31} and~\ref{h:thm32} are proved in the text. The reduction of the ministry's problem to the $55\times47$ game of Theorem~\ref{h:thm32} was read and re-derived, not written out in full; the game values at $k=0$ and $k=.20$ were certified exactly.
\item Theorem~\ref{h:thm13}, Proposition~\ref{h:prop8} and Corollary~\ref{h:cor1}: proved; they apply the most powerful test for a least favorable pair (Huber and Strassen, 1973; Lehmann and Romano, 2005), the linear-programming description of an identified set (Molinari, 2008; Paper~III, Atashbar, 2026c, Theorem~19) and the greedy rule for separable concave allocation (Federgruen and Groenevelt, 1986). The sample-size table of Appendix~\ref{h:secA.1} is computed, with exact binomial sums at the decisive sizes; the greedy rule was compared with the exact pooled minimum on a grid.
\item Theorem~\ref{h:thm14}: proved; every value of Appendix~\ref{h:appB} is an exact computation in the synthetic model of Section~\ref{h:sec5} and was recomputed by a separate exact solver.
\item Theorems~\ref{h:thm15} and~\ref{h:thm16} (computer-assisted): exact computations over the seven generating laws and the sixteen pairs of Appendix~\ref{h:appC}, reproduced by a separate solver over the eight regime strings. The table of Appendix~\ref{h:secC.4} is computed, with an exact rational simplex in \prog{code/replication/drift.py}; the separate check lets a floating-point linear program propose the lotteries and evaluates both bounds exactly; they agree to nine decimals. Theorem~\ref{h:thm17}: proved; its construction was checked exactly for $m=1,\dots,40$, and the sharp count of Appendix~\ref{h:secC.6}, proved in the text, was also tested on 387 random instances.
\item Theorems~\ref{h:thm18}, \ref{h:thm19}, \ref{h:thm20} and~\ref{h:thm21}: proved; every step re-derived. Theorem~\ref{h:thm20} applies a standard discretization of a finite game with an explicit error.
\item Theorem~\ref{h:thm22} (computer-assisted): the lower bounds are exact values of finite games on the listed vertices, reproduced to nine decimals by a separately written game solver (floating-point linear programs with exact best responses), which also recovered the lottery lines of Section~\ref{h:sec8.7} and, by a floating-point search along every chord, the floors of Section~\ref{h:sec8.6}; the matching upper bounds rest on a certificate, inequality \eqref{h:eq20} verified on every chord between vertices by Bernstein coefficients, which is computed by the programs of the repository and is not printed in the text. The certificate is computed in exact rational arithmetic by \prog{code/replication/r2/certify.py} and checked a second time, by an exact sign test of every cubic chord, by \prog{code/replication/final/robust.py}; the separate reading did not rebuild it and tested the same inequality in floating point on all chords (smallest value $-1.4\times10^{-13}$, a rounding error). The second statement, a strict gain at $f\le.0004$ for every $\eta\in[0,.05]$, rests on the same certificate at twenty points, with a margin of only about $.0000283$ above $.0004$. The tables of Sections~\ref{h:sec8.6} and~\ref{h:sec8.7} and Figure~\ref{h:fig6} rest on this theorem.
\item Theorem~\ref{h:thm23}: proved; every identity of the proof was checked symbolically; the uniformity step (monotonicity and the Lipschitz bound) was checked on a grid, and the floors of the table of Section~\ref{h:sec8.8} come from the cubic enclosure of the proof and are computed; the separate reading recomputed them by a floating-point search over $t$.
\item Theorems~\ref{h:thm24}, \ref{h:thm25}, \ref{h:thm26} and~\ref{h:thm27} (computer-assisted): exact finite computations for the benchmark of Section~\ref{h:sec9} (ten budget points, three dates, the stated prices and response model), reproduced by a separately written exact recursion; for Theorem~\ref{h:thm25} the exact upper envelopes in each varied parameter were recovered, and for Theorem~\ref{h:thm27} and the table of Section~\ref{h:sec9.10} the mixtures were found by floating-point linear programs, with the two bounds agreeing to within $10^{-9}$, and every certificate number of the proof of Theorem~\ref{h:thm27} was checked exactly. Propositions~\ref{h:prop9} and~\ref{h:prop10}: proved; Proposition~\ref{h:prop10} is, in substance, the dynamic comparison of experiments that de Oliveira (2018, Theorem~5) attributes to Greenshtein, and was re-derived in words.
\item Appendix~\ref{h:secF.1}: the delay threshold is classical (Levin and May, 1976; Kuruklis, 1994; Matsunaga, 1999) and is derived for completeness; the other checks there were made symbolically and exactly, with root locations found numerically.
\end{itemize}
Every other number printed in the text was recomputed by a separately written program, in exact arithmetic wherever the text states it exactly, except where floating point is said above, and except four values that only the programs of \prog{code/replication/} compute and store: the base floors $-.354683574$ and $-.355633703$ of the middle lines of the table of Section~\ref{h:sec8.7} and the two values .111632435 and $-.011440384$ in Appendix~\ref{h:secD.7}.

\textbf{What remains open:} The question is when accuracy and uptake show that AI advice improves policy, and what an informed ministry should buy when they do not. The table of Appendix~\ref{h:secG.2} lists the main results, the domain in which each is shown and the next test. The general statements, Theorems~\ref{h:thm1}, \ref{h:thm2}, \ref{h:thm3}, \ref{h:thm5}, \ref{h:thm12}, \ref{h:thm28} and~\ref{h:thm29}, apply standard tools (partial identification by linear programs, finite games, finite plans, Markov chains) to a model with a vote, an execution stage and a substitute payment; most other numbered results are exact values in constructed synthetic economies. Whether the primitives of the model can be measured for an actual reform, and whether officials respond to announcements and disclosure as assumed, are open empirical questions.

\textbf{Limits:} All economies are synthetic and fully specified, and every number is an example or a proof witness, not an estimate; no data were used. Welfare in Sections~\ref{h:sec5} to~\ref{h:sec11} is in dynamic units (one unit is .05 original units), and the prices, hit rates, contact rates and response incentives of Section~\ref{h:sec9} are stipulated design inputs. Theorem~\ref{h:thm1} is sharp only under its own restrictions: no released link between flags and outcomes, reporting arbitrary in type, a fixed statutory fallback and an implementable binary signal; linked files, known reporting probabilities or other restrictions on signals shrink the set (Appendix~\ref{h:secA.2}). The uniform criterion of Theorem~\ref{h:thm3} assumes exact linear readings, additive prices, readings that do not change behavior and a feasible set with both strict signs. The count $2n-1$ of Theorem~\ref{h:thm4} is for its construction, and its converse holds only for the stated structure. Theorem~\ref{h:thm13} covers separated audit rates, independent sampling with replacement, a randomized test and an exact baseline release; inserting estimated moments has no stated size guarantee. Appendix~\ref{h:appB} and Sections~\ref{h:sec5.9} to~\ref{h:sec5.23} and Appendix~\ref{h:appC} (to Section~\ref{h:secC.4}) concern one synthetic two-economy example with fixed response tables (signals, votes, delivery .75, verification and delay rates); the numbers are exact for that example and say nothing about magnitudes in an actual reform, and the rows of the sensitivity tables compare compatible environments and are not forecasts of a change of rules. Some values are printed rounded to six or nine decimals. The regret benchmark is an adviser told the economy (Section~\ref{h:sec5}) or told the joint law of the regimes but not the bits (Appendix~\ref{h:appC}). The office comparisons of Theorems~\ref{h:thm8} to~\ref{h:thm11} hold the preferences of officials and the response laws fixed, and the gains of the joint office are small: at most .0077 normalized units over the better standalone office in Theorem~\ref{h:thm11}, and .00103 normalized units, about $5\times10^{-5}$ original units, at $r=.8$. Theorem~\ref{h:thm17} and the count of Appendix~\ref{h:secC.6} concern the static screening benchmark of Section~\ref{h:sec4}, not the dynamic model. The results of Section~\ref{h:sec8} assume the fixed conditional technologies of the calibrated class, no strategic manipulation of reports and a two-date horizon; its office tables and Theorem~\ref{h:thm22} hold for $\lambda=0$ and the listed values of $\eta$ only, and the fee claim for $\eta\in[0,.05]$, and they rest on a computed certificate. Theorems~\ref{h:thm24} to~\ref{h:thm27} are for the stated benchmark of Section~\ref{h:sec9}; Theorem~\ref{h:thm25} varies one parameter at a time, and the jump at $q=1/3$ in Theorem~\ref{h:thm26} comes from an atom of tempted respondents and a common sanction. Section~\ref{h:sec10} assumes a fixed review calendar, a delegate with a one-quarter stake and independent fresh cohorts, and the long-run shares of Proposition~\ref{h:prop11} are frequencies, not the discounted figures of its table. Section~\ref{h:sec11} rests on exact transport (the probability of barrier 0 in the new district equals $t$), two causes, the benchmark renewal parameters ($\beta=.9$, $\ell=.8$, $e=.01$, $z=.10$, $\kappa=.1$, $a=.5$, $c=.2$), nine budget points and three dates, and a separately funded field fee; its thresholds .674577, .169282, .176455579 and .323741189 are specific to these inputs. Regret and floor criteria give different answers (Sections~\ref{h:sec11.3} and~\ref{h:sec11.5}), and each figure is stated with its criterion. Theorem~\ref{h:thm32} assumes that the adverse law is fixed before the ministry's private draw and cannot depend on it; the purchase probability .5245 holds under that assumption. The missed-claim and settlement figures of Sections~\ref{h:sec11.2} and~\ref{h:sec11.7} describe one optimal lottery, the one that mixes the two lines active at the minimizing prior.

{\sloppy\textbf{Programs and saved outputs:} The programs are in Python~3 and are in the folder \prog{code/} of \url{https://github.com/tatashbar/limits-of-ai-and-the-value-of-human-judgment}. They form two sets. The programs of \prog{code/replication/} compute the results of the text (41 programs, which \prog{code/replicate.sh} runs in turn, with the modules they import): they use only the Python standard library, work in exact rational arithmetic for every optimization, comparison and certificate, most of them store their exact results in JSON files beside them and stop with a failed assertion if a check fails; the command \texttt{sh}~\prog{code/replicate.sh} reruns the 41 programs in about eleven minutes and reproduces every saved result exactly. By topic: \prog{code/replication/m1/} covers Sections~\ref{h:sec2} to~\ref{h:sec4} and Appendix~\ref{h:appA}; \prog{code/replication/m2/} Section~\ref{h:sec5} and Appendix~\ref{h:appB}; \prog{code/replication/m3/} the review procedures, offices and rewards of Sections~\ref{h:sec4} to~\ref{h:sec6}; \prog{code/replication/bridge.py}, \prog{code/replication/illustrate.py}, \prog{code/replication/continuous.py} and \prog{code/replication/drift.py} Theorem~\ref{h:thm11}, the table of Appendix~\ref{h:secG.1}, Theorems~\ref{h:thm15} and~\ref{h:thm16} and the table of Appendix~\ref{h:secC.4}; \prog{code/replication/r2/} Section~\ref{h:sec8} and Appendix~\ref{h:appD}, where \prog{code/replication/r2/certify.py} computes the Bernstein certificate of Theorem~\ref{h:thm22}, called by \prog{code/replication/r2/generate.py} and \prog{code/replication/r2/sensitivity.py}; \prog{code/replication/discovery/} Section~\ref{h:sec9} and Appendix~\ref{h:appE}; \prog{code/replication/revisions/} Sections~\ref{h:sec10} and~\ref{h:sec11} and Appendix~\ref{h:appF}; and \prog{code/replication/final/} separate re-solutions of the whole text, among them \prog{code/replication/final/private_audit.py} and \prog{code/replication/final/verify_private.py} for Theorem~\ref{h:thm32} and an exact sign test of every cubic chord of Theorem~\ref{h:thm22} in \prog{code/replication/final/robust.py}; the files \prog{code/replication/check_*8.py} are further separate exact re-solutions. The 37 check programs of \prog{code/independent_checks/}, with the modules they import, are independent check programs written from the text alone, without using the programs of \prog{code/replication/}; they are grouped by sections (\prog{sections_1-4_appendices_A-B}, \prog{section_5_appendix_C}, \prog{sections_6-7_10-11_appendices_F-G} and \prog{sections_8-9_appendices_D-E}), they need numpy, scipy (floating-point linear programs that only propose lotteries, whose values are then checked exactly or to within $10^{-9}$) and sympy besides the standard library; each runs with \mbox{\texttt{python3 -I -B}} from its own \prog{code/} folder, prints its comparisons and ends with \texttt{RESULT:~PASS}, and \texttt{sh}~\prog{code/independent_checks/run_all.sh} runs all of them, in about 35 minutes, and writes their outputs to the \prog{outputs/} folders. The programs named in the text by a path under \prog{code/independent_checks/} are of this second set. The scripts of \prog{code/figure_scripts/} draw Figures~\ref{h:fig1} and~\ref{h:fig6} to~\ref{h:fig9} with matplotlib; Figures~\ref{h:fig2} to~\ref{h:fig5} are TikZ pictures whose sources are in \prog{paper/figure_sources/}. The proofs establish the results; the programs check the computed statements and test the theorems on examples.\par}

\textbf{Earlier work:} Bounds for program effects with missing outcomes, imperfect compliance and substitutes go back to Manski (2003), Horowitz and Manski (2000) and Balke and Pearl (1997); Kline and Walters (2016) and Kamat (2024) show that a substitute program changes what an offer effect means. Ben-Michael et al.\ (2025) and Ichino, Mealli and Viviens (2026) evaluate AI-assisted human decisions and allow asymmetric losses; Lakkaraju et al.\ (2017), Kleinberg et al.\ (2018) and Rambachan (2024) treat outcomes that are seen only under some decisions, and Grand-Cl\'ement and Pauphilet (2026) show that ignoring partial adherence can make advice costly. Linear-programming identification as in Molinari (2008), Han (2024) and Paper~III (Atashbar, 2026c), global observability (Kirschner, Lattimore and Krause, 2023), least-favorable testing (Huber and Strassen, 1973; Lehmann and Romano, 2005), greedy allocation (Federgruen and Groenevelt, 1986), the prevalence correction of Rogan and Gladen (1978), linear scalarization of two objectives (Roijers, Whiteson and Oliehoek, 2015) and the stock argument of Obradovi\'c (2024) are standard tools that we apply. The finite minimax-regret game over contingent plans uses Smallwood and Sondik (1973) and the duality of Kleine Buening et al.\ (2023); the regret criterion is that of Savage (1951) and Manski (2004); balancing two worst regrets follows Wang and Boutilier (2003), and the chord construction Varshney and Varshney (2014). That a vote can reduce experimentation is known from Strulovici (2010); that public information or transparency can lower welfare is known from Morris and Shin (2002) and Prat (2005), and extra information can be harmful under delegation (Xu, 2024) and in social learning (Sato and Shimizu, 2026); more accurate rankings can also lower welfare in selection (Donahue, Immorlica and Lucier, 2026). Guo, Wu and Yiu (2026) show that confidence-based aggregation of a human and a model beats the better of the two only when their errors are weakly enough correlated, and Yamin (2026) gives a conditional minimax-regret rule for assignment after a pilot and notes that the exact minimax-regret problem has no closed form. The value of choosing a plan after a history is the value of subgroup choice of Espinoza et al.\ (2014); the polytope of Theorem~\ref{h:thm15} with a fixed common mean is described by Fontana and Semeraro (2025, Theorem~2.1); optimal search with costly inspection has reservation rules under independence (Weitzman, 1979; Greminger, 2022); and the dynamic comparison of experiments behind Proposition~\ref{h:prop10} is due to Greenshtein (de Oliveira, 2018, Theorem~5). Proxy rewards that can be gamed are studied by Skalse et al.\ (2022). Selective observation can stop learning (Wei, 2021; Liang and Mu, 2020); the delay threshold of Appendix~\ref{h:secF.1} is due to Levin and May (1976) and Kuruklis (1994). What this paper adds: the closed-form sharp bound on harmful substitution when approval and execution are separate stages, with its interior worst case; the condition that forces an adaptive audit to pay for a sufficient set of readings at a welfare tie; the effect of approval and disclosure rules on the optimal first test in a pilot; the count of $2n-1$ ranking reversals from one public bit; and a renewal model in which suspension removes the evidence needed for correction. We did not find an earlier statement of these results. Read at the source: Ahmad, Huang and Yu (2014), Aradillas Fern\'andez et al.\ (2026, arXiv version 3), Arghal et al.\ (2026, arXiv version 4), Ben-Michael et al.\ (2025, the journal article; its supplementary appendix was not seen), Bhatt and Krishnamurthy (2021, arXiv version 2), Bose et al.\ (2006), Donahue, Chouldechova and Kenthapadi (2022), Espinoza et al.\ (2014), Fontana and Semeraro (2025), Han (2024), Ichino, Mealli and Viviens (2026, arXiv version 4), Kirschner, Lattimore and Krause (2023, arXiv version), Kleine Buening et al.\ (2023, arXiv version), Maringgele and Etesami (2026, arXiv version 3), Matsunaga (1999), Montiel Olea, Prallon, Qiu, Stoye and Sun (2026, arXiv version 3), Obradovi\'c (2024, arXiv version 4), de Oliveira (2018, author's copy), Rigter, Lacerda and Hawes (2023, arXiv version 2), Shovo, Paul and Wang (2026), Varshney and Varshney (2014, arXiv version), Wang and Boutilier (2003) and Xu et al.\ (2021). Known to us only through their abstracts or bibliographic records: Adusumilli (2026), Agarwal, Hodson, Rambachan and Shang (2026), Agarwal, Moehring and Wolitzky (2026), Agrawal, Gans and Goldfarb (2019), Agrawal, McHale and Oettl (2024), Alonso, Gan and Hu (2026), An et al.\ (2009), Athey, Bryan and Gans (2020), Balke and Pearl (1997), Battigalli et al.\ (2019), Bergemann and Morris (2016), Blackwell (1953), Brown, Hod and Kalemaj (2022), Byun and Wilder (2026), Che, Li and Luo (2026), Dinkelbach (1967), Donahue, Immorlica and Lucier (2026), Dughmi, Haghifam and Kalayci (2026), Dutz et al.\ (2026), Federgruen and Groenevelt (1986), Gao, Wright and Leyton-Brown (2020), Gavrilovi\'c (1975), Giacchetta et al.\ (2026), Grand-Cl\'ement and Pauphilet (2026), Greminger (2022), Gualdani and Sinha (2024), Guerdan et al.\ (2024), Guo, Wu and Yiu (2026), Henry and Ottaviani (2019), Higbee (2025), Hirsch (2016), Hoeffding (1963), Homonoff and Somerville (2021), Horowitz and Manski (2000), Huber and Strassen (1973), Kamat (2024), Kilbertus et al.\ (2020), Kleinberg et al.\ (2018), Kline and Walters (2016), Koch and Imai (2026a, 2026b), Krause and Guestrin (2009), Kuruklis (1994), Lakkaraju et al.\ (2017), Lehmann and Romano (2005), Levin and May (1976), Liang and Mu (2020), Ludwig and Mullainathan (2024), Manski (2003, 2004), Mastin, Jaillet and Chin (2015), McClellan (2022), Molinari (2008), Montiel Olea, Qiu and Stoye (2026), Morris and Shin (2002), Novak and Wo\'zniakowski (2008), Ober-Reynolds (2026), de Oliveira, Ishii and Lin (2026), Orphanides (2001, 2003), Perdomo et al.\ (2020), Prat (2005), Rambachan (2024), Reid and Williamson (2011), Rogan and Gladen (1978), Roijers, Whiteson and Oliehoek (2015), Sadahiro (2026), Sadler (2015), Sah and Stiglitz (1988), Sato and Shimizu (2026), Savage (1951), Shavell (1995), Skalse et al.\ (2022), Smallwood and Sondik (1973), Stoye (2009), Strulovici (2010), Sulganik and Zilcha (1997), Syrgkanis, Tamer and Ziani (2021), Viappiani and Boutilier (2009), Wang, Liu and Wang (2026), Wei (2021), Weitzman (1979, 1980), Xu (2024) and Yamin (2026).

{\sloppy\textbf{The series:} This text is Paper~VIII of the series ``The Limits of Economic Policy'', which has eight papers, all work in progress: Paper~I, ``The Limits of Economic Reform: Political Implementability, Private Information, and Credible Compensation'' (Atashbar, 2026a; \url{https://github.com/tatashbar/limits-of-economic-reform}, \href{https://doi.org/10.5281/zenodo.25374272}{doi:10.5281/zenodo.25374272}); Paper~II, ``The Limits of Rational Expectations: Belief Misspecification, Equilibrium Robustness, Learning, and Welfare'' (Atashbar, 2026b; \url{https://github.com/tatashbar/limits-of-rational-expectations}, \href{https://doi.org/10.5281/zenodo.25374124}{doi:10.5281/zenodo.25374124}); Paper~III, ``The Limits of Policy Counterfactuals: Partial Identification, Strategic Interaction, and Optimal Experimentation'' (Atashbar, 2026c; \url{https://github.com/tatashbar/limits-of-policy-counterfactuals}, \href{https://doi.org/10.5281/zenodo.25372833}{doi:10.5281/zenodo.25372833}); Paper~IV, ``The Limits of Economic Aggregation: Heterogeneous Agents, Policy Switching, and Sharp Approximation Bounds'' (Atashbar, 2026d; \url{https://github.com/tatashbar/limits-of-economic-aggregation}, \href{https://doi.org/10.5281/zenodo.25400047}{doi:10.5281/zenodo.25400047}); Paper~V, ``The Predictive Limits of Nash Equilibrium: Learning, Information, and Equilibrium Selection'' (Atashbar, 2026e; \url{https://github.com/tatashbar/predictive-limits-of-nash-equilibrium}, \href{https://doi.org/10.5281/zenodo.25400049}{doi:10.5281/zenodo.25400049}); Paper~VI, ``The Limits of Market Stability: General Equilibrium and Optimal Price Adjustment under Information Delays'' (Atashbar, 2026f; \url{https://github.com/tatashbar/limits-of-market-stability}, \href{https://doi.org/10.5281/zenodo.25400051}{doi:10.5281/zenodo.25400051}); Paper~VII, ``The Limits of Mechanism Design: Communication Constraints, Payment Caps, and Welfare in Multi-Item Auctions'' (Atashbar, 2026g; \url{https://github.com/tatashbar/limits-of-mechanism-design}, \href{https://doi.org/10.5281/zenodo.25400054}{doi:10.5281/zenodo.25400054}); and Paper~VIII, the present text (\url{https://github.com/tatashbar/limits-of-ai-and-the-value-of-human-judgment}; DOI added after the release). The present text uses the sharp linear programs of Paper~III (Theorem~19) in Proposition~\ref{h:prop8}, and Section~\ref{h:sec1} relates it to Papers~I, II, IV, V and~VI: mandatory checks under a quota in Paper~I, the stock left by learning in Paper~II, a calculation accurate on another population in Paper~IV, the order of revision in Paper~V and lagged price adjustment in Paper~VI. It asks when accuracy and uptake show that AI advice improves policy, and what evidence a ministry should buy when they do not.\par}

}

{\sloppy\par}

\end{document}